\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}

\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\newcounter{record}
\theoremstyle{plain}

\AtBeginEnvironment{recordtheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{recordlemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{recordcorollary}{\Needspace{4\baselineskip}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Exact mimicking networks and the geometry, complexity and arithmetic of the holographic entropy cone}}
\title[The limits of graph cuts]{Exact mimicking networks and the geometry, complexity and arithmetic of the holographic entropy cone}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For $k$ terminals put $b_k=\binom{k}{\lfloor k/2\rfloor}$. The worst minimum order of an exact mimicking network is $2^{\Theta(b_k)}$, even on extreme rays. The same exponent governs the auxiliary count in submodular quadratization. The holographic entropy cone has $2^{2^{\Theta(b_k)}}$ facets and as many extreme rays. For full integer tables, real membership and inequality validity are EXPTIME-complete. Integral membership is NEXPTIME-complete even with a half-integral witness.

Every nonempty additive set of positive integers occurs as the integral scales of a cut rank. The largest first scale is $2^{2^{\Theta(b_k)}}$. We prove universality near a uniform star and classify the scales for singleton and pair data. For each fixed $D$ some fixed positive error forces hidden treewidth at least $2^{k^D}$. We characterize doubly exponential order at constant error by the information in a single query. The uniform star is incident with $2^{2^{\Theta(b_k)}}$ facets for even $k$. Universality persists with a bounded number of variable middle layers.
\end{abstract}
\maketitle
Parts~I and~IV sharpen the bounds in Problems~1 and~4 of Avis and Hern\'andez-Cuenca and answer their facet question, Problem~5. Parts~III and~V settle the two decisions in Problem~2. For the error and scale questions the following distinctions are useful.
\[
\begin{array}{rl}
\text{Fixed error chosen for each }D & M_\epsilon(k)\ge 2^{k^D},\\
\text{Error of order }k^{-1/2}&\log_2\log_2 M_\epsilon(k)=\Theta(k).
\end{array}
\]
Part~VI characterizes the stronger fixed-error bound. In Part~VII every additive scale set occurs for full data. Parts~XIII and~XIV show that on pairs the eventual obstruction is parity.

\noindent A terminal table forgets every minimizing shore. Parts~I and~II recover a joint law that every realization must encode, first from exact ties and then under perturbation. The same law controls graph order, computational complexity, faces and integral scales. Parts~IX and~XII recover it from a connected family of addresses and locate these obstructions at one vertex of the normalized cone.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part-Mimicking]{The sharp exponent for exact mimicking networks} & \pageref{part-Mimicking}\\
II. & \hyperref[part-Approximate-Cuts]{Exponential lower bounds for undirected cut sparsifiers at fixed error} & \pageref{part-Approximate-Cuts}\\
III. & \hyperref[part-Cut-Complexity]{Recognizing graph cuts and holographic entropy vectors is EXPTIME-complete} & \pageref{part-Cut-Complexity}\\
IV. & \hyperref[part-Cut-Facets]{The holographic entropy cone has triply exponentially many facets and extreme rays} & \pageref{part-Cut-Facets}\\
V. & \hyperref[part-Cut-Validity]{Validity of holographic entropy inequalities is EXPTIME-complete} & \pageref{part-Cut-Validity}\\
VI. & \hyperref[part-Cut-Sketches]{The size of cut sparsifiers and the information in terminal cuts} & \pageref{part-Cut-Sketches}\\
VII. & \hyperref[part-Cut-Denominators]{Every additive set of integral multipliers occurs for a matroid rank} & \pageref{part-Cut-Denominators}\\
VIII. & \hyperref[part-Cut-Levels]{How many distinct values does a hard cut table need?} & \pageref{part-Cut-Levels}\\
IX. & \hyperref[part-Small-Cuts]{Cut sparsifiers and recognition on small terminal sets} & \pageref{part-Small-Cuts}\\
X. & \hyperref[part-Cut-Sensitivity]{Simultaneous sensitivity of minimum terminal cuts} & \pageref{part-Cut-Sensitivity}\\
XI. & \hyperref[part-Integral-rounding]{Integral capacities in the interior of the terminal cut cone} & \pageref{part-Integral-rounding}\\
XII. & \hyperref[part-Star-faces]{Universality near a uniform star} & \pageref{part-Star-faces}\\
XIII. & \hyperref[part-Integral-Pairs]{Integral terminal cuts and triangle decompositions} & \pageref{part-Integral-Pairs}\\
XIV. & \hyperref[part-Odd-Scales]{Odd integral multiples of terminal cut data} & \pageref{part-Odd-Scales}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\clearpage
\begingroup
\def\theHsection{I.\arabic{section}}
\def\theHmaintheorem{I.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{I.\arabic{figure}}
\def\theHtable{I.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{I.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{I. The sharp exponent for exact mimicking networks}{chapterI}
\phantomsection\label{part-Mimicking}
\markboth{Eren Ercan}{Part I}
\begin{center}
{\scshape Part I}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries The sharp exponent for exact mimicking networks\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Mimicking:#1]{Theorem~\ref*{Mimicking:#1}}}
\newcommand{\pglink}[1]{\hyperref[Mimicking:#1]{p.~\pageref*{Mimicking:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Mimicking:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{How many vertices does a cut table need?}
An undirected graph with $k$ labelled terminals assigns to each subset of them the least capacity of a cut inducing that subset. An exact mimicking network has the same table. Its graph and nonnegative real capacities are free to change. Let $M(k)$ count all vertices in the worst smallest such network, and let $M_*(k)$ restrict the maximum to extreme rays of the cone of these tables. With one terminal as purifier this is the graph model of the holographic entropy cone on $k-1$ parties \cite{bao,avis}.

Write $b_k=\binom{k}{\lfloor k/2\rfloor}$. A directed cut table on $k$ bits is a function
\begin{equation}\label{Mimicking:quad}
 f(x)=\min_y\left(c+\sum_i b_i z_i-\sum_{i<j}w_{ij}z_i z_j\right),
 \qquad z=(x,y),\quad w_{ij}\ge0,
\end{equation}
with Boolean auxiliary variables $y$. This is equivalent to minimizing an outgoing cut with two pinned vertices and an additive constant, since $u(1-v)=u-uv$. Let $a(k)$ be the largest minimum number of auxiliaries among such functions. We may also take extreme rays modulo affine functions, giving $a_*(k)$.

\begin{maintheorem}\label{Mimicking:size}
For each of $L=M,M_*,a,a_*$,
\[
             \log_2\log_2 L(k)=k-\tfrac12\log_2 k+O(1).
\]
The lower estimates hold for the size of the largest component after removing terminals and pins. The unrestricted examples have integral tables with $O(k)$ bits per entry. The undirected examples admit simple unweighted input graphs.
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Mimicking:size]{Minimum order}&The central binomial coefficient gives the order of the logarithm, also on extreme rays.&\pglink{pf:size}\\
\hyperref[Mimicking:mesh]{Small capacities}&The edges appearing in chosen optimal shores already force fine precision.&\pglink{pf:mesh}\\
\hyperref[Mimicking:weights]{Capacity per word}&An explicit family has least integral multiplier $2^{d-6}$ with $d$ of middle-layer order.&\pglink{pf:weights}\\
\hyperref[Mimicking:transport]{Common couplings}&Terminal values bound the joint laws of the labels of two cuts in every representation.&\pglink{pf:transport}\\
\hyperref[Mimicking:swaps]{Address sets}&Six matchings connect a positive fraction of a middle layer.&\pglink{pf:swaps}
\\\bottomrule\end{tabularx}\end{center}\smallskip

In the notation of \cite[Problems 1 and 4]{avis}, $m(n)=M(n+1)$ and $m_{\rm ext}(n)=M_*(n+1)$. Both logarithms have order $b_n$, since $b_{n+1}=\Theta(b_n)$. The corresponding result for spanning facets is proved in \hyperref[Cut-Facets:mine]{Part~IV, Theorem~B}. For the two decision problems of \cite[Problem 2]{avis} see \hyperref[part-Cut-Complexity]{Part~III} and \hyperref[part-Cut-Validity]{Part~V}.

Eriksson \cite[Theorem 1, Proposition 9 and Corollary 11]{erik} proved a doubly exponential lower bound. His second version gives $k/2-O(\log k)$ for the double logarithm. We use his idea of transporting words between cuts and forcing invariance under permutations. In his construction the two ends of a path use disjoint sets of address terminals. A single set would allow a change at one end to alter the network at the other.

Two observations allow a common address. First, if the untested terminal costs separate, all address settings have a common set of vertices on which the energy is the same. Second, an input test can move up in the address order while an output test moves down. Their effects can only grow. Thus we need a meeting address for each requested comparison. The tests need not agree anywhere else.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth, every node/.style={font=\small}]
\fill[MidnightBlue!5,rounded corners] (0,0) rectangle (6.85,3.9);
\node at (3.4,3.55) {Two positions differing by a swap};
\node[draw=MidnightBlue,fill=white,rounded corners] (a) at (1.75,.62) {$E_i=\{1,2,5\}$};
\node[draw=MidnightBlue,fill=white,rounded corners] (b) at (5.1,.62) {$E_j=\{1,3,5\}$};
\node[draw=BrickRed,fill=white,rounded corners] (c) at (3.4,2.65) {$E_i\cup E_j=\{1,2,3,5\}$};
\draw[->,very thick,MidnightBlue] (a) -- node[left] {$x_i$} (c);
\draw[->,very thick,MidnightBlue] (b) -- node[right] {$x'_j$} (c);
\node[BrickRed] at (3.4,1.48) {$y_i$};
\begin{scope}[xshift=7.2cm]
\fill[BrickRed!4,rounded corners] (0,0) rectangle (7.45,3.9);
\node at (3.72,3.55) {Why the two exits occur in order};
\node (p) at (.4,1.95) {$P_r$};
\node (q) at (7,1.95) {$Q_s$};
\node[circle,fill=MidnightBlue,inner sep=2pt] (u) at (2.3,1.95) {};
\node[circle,fill=BrickRed,inner sep=2pt] (v) at (5.1,1.95) {};
\draw[->,thick] (p)--(u);\draw[->,thick] (u)--(v);\draw[->,thick] (v)--(q);
\draw[MidnightBlue,dashed,thick] (2.74,.5)--(2.74,3.1) node[below right] {$C_r$};
\draw[BrickRed,dashed,thick] (4.63,.5)--(4.63,3.1) node[below right] {$D_s$};
\draw[->,MidnightBlue,thick] (u) -- (1,.57) node[below] {$R_r$};
\draw[<-,BrickRed,thick] (v) -- (6.37,.57) node[below] {$S_s$};
\node at (3.73,.38) {$S_s\not\leadsto R_r$};
\end{scope}
\end{tikzpicture}
\caption{Left, two input readings meet the same output reading. Markers selecting the two rows are suppressed. Right, every first exit can continue to $R_r$, and every second exit can be reached from $S_s$. Reversing their order would create a forbidden path. The dashed lines indicate order along a flow path. The shores need not be nested.}\label{Mimicking:pic}
\end{figure}

\section{Common cuts for several tests}
We give a terminal criterion that will also apply when the prescribed relations are not permutations. Use row indices $r$ and column indices $s$. For each row take terminals $P_r,R_r$ and for each column take $S_s,Q_s$. Write $M$ for these terminals, $M_0$ for all $R_r,Q_s$. In a terminal assignment, membership means bit one. The remaining terminals specify an address $A$ (a subset of a fixed set), input tags $X$ selected and output tags $Y$ \emph{omitted}. Write $H\subseteq M$ for the selected ports. A representation gives the values $f(A,X,Y,H)$.

Suppose that
\begin{equation}\label{Mimicking:baseline}
 f(A,\varnothing,\varnothing,H)=g(A)+h(H),\quad
 h\ge0,\quad h(\varnothing)=h(M)=h(M_0)=0 .
\end{equation}
Fix $c>0$. For every $r,s$ require
\begin{equation}\label{Mimicking:bnd}
 h(\{P_r\})=h(M\setminus\{Q_s\})=c,\quad
 h(H)\ge c\quad\text{if $H$ separates }
 P_r\to Q_s,\ P_r\to R_r,\ S_s\to Q_s .
\end{equation}
Here the lower bound applies to each of the three separations individually. Separation puts the first terminal in and the second out. We also assume
\begin{equation}\label{Mimicking:zeroprivate}
       h(\{S_s:s\}\cup\{Q_s:s\})=0 .
\end{equation}

At address $A$ normalize a one-sided change by
\[
 u_A(X)= f(A,X,\varnothing,M)-g(A),\quad
 v_A(Y)= f(A,\varnothing,Y,\varnothing)-g(A).
\]
An input coordinate $i$ of row $r$ has a lower address $A_i$ and one tag per letter $b$ of an alphabet, written $X_b$ as a singleton. More generally each letter can select a nonempty set of tags, disjoint for letters of that coordinate. Grouping the tags on a given test preserves unions and intersections, which is all the proof requires. The output convention is the same with omission in place of selection. Tags may be reused at different coordinates. Let $X_*$ be their union. At $A=A_i$ assume $u_A$ is additive on these tags. With $g(A)+u_A(X_*)$ subtracted, the values for $X_*,Y=\varnothing$ must
\begin{itemize}
\item equal zero at $M_0$ and $c$ at $\{P_r\}$,
\item be at least $c$ whenever $Q_s$ is absent, for every $s$.
\end{itemize}
An output coordinate $j$ of column $s$ has an upper address $B_j$ and tags $Y_b$. Require the reverse conditions. At $B_j$, $v$ is additive on these tags. With $g+v(Y_*)$ subtracted, the output-only values for $Y_*$ are zero at $M_0$, equal $c$ at $M\setminus\{Q_s\}$ and at least $c$ whenever any $P_r$ is present.

Compare $i,j$ at any $A_i\subseteq A\subseteq B_j$. Put
\begin{equation}\label{Mimicking:test}
 t_{ij}(b,e)=f(A,X_b,Y_e,M_0)-g(A)-u_A(X_b)-v_A(Y_e).
\end{equation}
For each coordinate require at least one comparison with a coordinate on the other side in which off-diagonal entries vanish, after a possible renaming of letters. Call these the equality comparisons.

\begin{theorem}\label{Mimicking:transport}
Suppose every port has a coordinate. Under these hypotheses any representation \eqref{Mimicking:quad} gives a measure of mass $c$ on the words at each port (one letter per coordinate of that row or column). For every pair $r,s$ there is a coupling of its two measures, simultaneously satisfying
\[
        \operatorname{mass}\{x_i=b,\ y_j=e\}\le t_{ij}(b,e)
\]
for all comparisons of the pair. Integral representations give integral measures and couplings.

The mass at each port is carried by vertices in the auxiliary graph. The couplings pair vertices in the same connected component. Each vertex at a given port carries only one word there.
\end{theorem}

The coupling is fixed for a pair of ports before any comparison entry is tested. No joint coupling of all ports is asserted. A second proof, allowing additive errors in the tests, appears in \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1}. We give the direct proof for exact data.

\subsection{The common interval}
Let $F$ be the quadratic cost, regarded as a submodular set function. A minimum lift of a visible set is a minimizing choice of the other bits. The least minimum lifts are nested, by applying submodularity to intersection and union. In this paragraph tags are inactive. Write $U$ for the least lift with all addresses and $H=\varnothing$, and $V_A$ for the least lift at $A,M$. Set
\[
       V=V_\varnothing,\quad K=V\setminus U,\qquad U_A=U\cap V_A .
\]
We use the following consequence of submodularity. For any two lifts the slack in their uncrossing is bounded above by the visible slack if both are optimal, since the two new lifts cost at least the visible minima. By \eqref{Mimicking:baseline}, uncrossing $U,V_A$ is tight. Hence $U_A$ minimizes at $A,\varnothing$ and $V_A\cup U$ minimizes at full address and $M$. Taking $A=\varnothing$ shows that $V\cup U$ is an optimum at full address and $M$. The least lift there lies in $V\cup U$. Nesting thus gives $V\subseteq V_A\subseteq V\cup U$, whence $V_A=U_A\cup K$. Equality for $U,V$ forbids quadratic interactions between $K$ and $U\setminus V$, since the slack is the sum of their cross coefficients $w_{ij}$.

Minimize $F$ outside $K$ at fixed address and tags and with $Z\subseteq K$ selected inside. Denote the result by $F_{A,X,Y}(Z)$. The only visible vertices in $K$ are $M$. For inactive tags one can clamp every candidate between $U_A$ and $V_A$ by union and intersection. Neither operation changes $Z$ or increases cost, by optimality at the two ends and submodularity. Consequently
\begin{equation}\label{Mimicking:interval}
 F_{A,\varnothing,\varnothing}(Z)=F(U_A\cup Z)=g(A)+G(Z)
\end{equation}
with the same quadratic $G$ for every $A$, since the varying part of $U_A$ lies in $U\setminus V$. We have $G\ge0$ and $G(\varnothing)=G(K)=0$. Write $G$ as outgoing capacity on $K$. Indeed realize the quadratic by arcs and two pins, send a maximum flow between the pins and take residual capacities. The two zero minima eliminate outgoing contributions from the source and into the sink. Integral coefficients allow integral flows. Between distinct free vertices the residual uses only original interactions.

\subsection{What a change of tags costs}
Define
\[
 D_{A,X}(Z)=F_{A,X,\varnothing}(Z)-g(A)-u_A(X)-G(Z)
\]
and define $E_{A,Y}$ in the other direction. Partial minimization preserves submodularity in the unminimized bits. Comparing with the inactive case shows that $D$ decreases with $Z$, and $E$ increases. Their minima at $K,\varnothing$ are zero. For instance at $H=M$ the minimum of $G+D$ is zero by definition, and $K$ minimizes both terms. Also
\begin{equation}\label{Mimicking:joint}
 F_{A,X,Y}(Z)-g(A)-u_A(X)-v_A(Y)
 \ \ge\ G(Z)+D_{A,X}(Z)+E_{A,Y}(Z).
\end{equation}
Here increasing $X$ and omitting $Y$ are changes in opposite directions. More explicitly,
\[
 D_{A,X}(Z)=F_{A,X,\varnothing}(Z)-F_{A,X,\varnothing}(K)-G(Z).
\]
For $A\subseteq A'$ apply submodularity to $(A,K)$ and $(A',Z)$ at fixed tags. It gives $D_{A,X}(Z)\le D_{A',X}(Z)$. Decreasing $A$ likewise increases $E$. This is the step which permits the meeting address to depend on \emph{both} tested coordinates.

At a lower test address, $D$ is jointly submodular in $X,Z$ on its tag group. Indeed subtracting $G$ removes the internal products in $K$ before minimization, leaving a submodular cost, and the tag correction is modular. The same holds for $E$ with the selected output bits. The order on omitted tags alone is reversed here. Subtracting the tag correction is justified only at the appropriate one-sided address. Thus the zero sets of $D_{A,X_b}$ have least members $T_b$, and that of $D_{A,X_*}$ has least member $\bigcup_b T_b$. To see the latter claim, take unions of zero pairs and use nonnegativity. Conversely enlarging $X$ increases $D$ by diminishing differences against $K$. In the reverse direction $E_{B_j,Y_e}$ vanishes exactly when $Z$ avoids a set $O_e$, and the full test uses their union.

\subsection{The two cuts}
\begin{proof}[Proof of Theorem~\ref{Mimicking:transport}]\phantomsection\label{Mimicking:pf:transport}
In the network of $G$ take the greatest optimal shore $C=C_r$ for $\{P_r\}$ and the least $D=D_s$ for $M\setminus\{Q_s\}$. Such greatest and least shores exist by closure under union and intersection at a fixed mask. Both are minimum $P_r,Q_s$ cuts by \eqref{Mimicking:bnd}. Each positive outgoing arc of $C$ has its tail reachable inside $C$ from $P_r$ and its head able to reach $R_r$. Indeed a maximum $P_r,R_r$ flow saturates all those arcs with zero return and decomposes into paths after discarding cycles. Similarly each exit of $D$ is on a path from $S_s$ to $Q_s$.

There is no path from any $S_s$ to any $R_r$, by \eqref{Mimicking:zeroprivate}. Hence in a path decomposition of any maximum $P_r,Q_s$ flow, the exit of $C$ strictly precedes the exit of $D$. If the exits coincided, this arc would lie on a walk from $S_s$ to $R_r$. If the second came earlier, one could go from $S_s$ to its tail, along the flow path through the first exit and on to $R_r$. This proves the assertion of Figure~\ref{Mimicking:pic} even if the shores overlap in the opposite order elsewhere.

For an input coordinate, $\bigcup_b T_b\subseteq C$. In fact the full test at $\{P_r\}$ attains $c$, and $G$ alone costs at least $c$ there, so some minimizing shore contains the union. Use maximality of $C$. Let $H_b$ be the vertices reachable from $T_b$ inside $C$, including $T_b$. Every exit tail is in some $H_b$. Otherwise their union has outgoing capacity less than $c$ and full input penalty zero, although it excludes $Q_s$. Dually, every exit head of $D$ can reach some $O_e$ outside $D$. These facts apply to every coordinate independently.

Read all such letters at these tails and heads. At a zero comparison entry there is no path from $T_b$ to $O_e$. Indeed \eqref{Mimicking:joint} and address monotonicity give a zero outgoing cut containing $T_b$ and avoiding $O_e$. Each exit lies on a flow path for every opposite port. In an equality comparison concatenate a path from $T_b$, the intervening flow segment, and a path to $O_e$. Every pair of readings on that segment must be matched letters. Since both sets of readings are nonempty, each is a singleton. Every first exit is saturated in the flow to the designated partner column, and every second exit in the flow from its designated partner row. Thus uniqueness holds on the full exit capacities, independently of which opposite port is used later. Moreover a zero for the full input test at $M_0$ prevents any path from its $T_b$ to a $P$ or $S$. A zero for the full output test prevents a path from any $Q$ or $R$ to its $O_e$. Thus the segment from the first tail to the second head lies entirely in the auxiliary graph. The masses are sums of exit capacities, grouped by tail at $C$ and by head at $D$. The path weights give the required couplings with those marginals.

The zero tests suffice to transport permutations. For general joint probabilities the magnitudes matter. A path of given letters can escape a test cut in either of two ways. Its first tail may already be outside the cut, or its second head may still be inside. We charge these two losses in disjoint parts of the network. For any $Z\subseteq K$, let
\[
 L=C\cap\{v:v\leadsto R_r\},\qquad J=(K\setminus D)\cap\{v:S_s\leadsto v\}.
\]
They are disjoint. Write $G_L(Z)$ for capacity crossing out of $Z$ on arcs internal to $L$. The first exits labelled $b$ whose tails lie outside $Z$ have total capacity at most
\begin{equation}\label{Mimicking:loss}
                         G_L(Z)+D_{A_i,X_b}(Z).
\end{equation}
To prove this, use the full input test on
\[
       Z'=(C\setminus L)\cup(Z\cap C)\cup\bigcup_{b'\ne b} H_{b'} .
\]
Its penalty is at most $D_{A_i,X_b}(Z)$. Indeed $D_{A_i,X_b}(C)=0$ since $C$ contains $T_b$. Submodularity at $Z,C$ and nonnegativity at $Z\cup C$ give $D_{A_i,X_b}(Z\cap C)\le D_{A_i,X_b}(Z)$. Adding the other tag sets with their zero shores uses joint submodularity, and enlarging the shore decreases the penalty. There is no arc inside $C$ from $C\setminus L$ to $L$ or out of any $H_{b'}$. Thus the internal cost is at most $G_L(Z)$. Every tail can reach $R_r$, and uniqueness keeps the specified missing tails out of $Z'$. Comparing with the lower bound $c$ proves \eqref{Mimicking:loss}.

Reversing arcs and complementing shores bounds the mass at second heads of letter $e$ inside $Z$ by $G_J(Z)+E_{B_j,Y_e}(Z)$. Every remaining path of the designated letter pair crosses out of $Z$ between its first tail and second head. This segment uses no internal arc of $C$ or of $K\setminus D$ because a maximum flow has zero return across either cut. The three arc classes are disjoint. In particular the arc leaving $C$ and the arc leaving $D$ may both be used by the middle charge. Neither is internal to $L$ or $J$ on such a path. Flow capacity bounds the combined path weights on each charged arc even when different paths meet. In detail, for path weights $\lambda_\gamma$ this gives
\[
 \sum_{\gamma:\,b,e}\lambda_\gamma
 \le G(Z)+D_{A_i,X_b}(Z)+E_{B_j,Y_e}(Z)
 \le G(Z)+D_{A,X_b}(Z)+E_{A,Y_e}(Z).
\]
 Minimizing \eqref{Mimicking:joint} at $M_0$ proves the bound. Integral path decompositions apply for integral capacities.
\end{proof}

\section{Constructing the table}
We describe the forward construction with general word distributions. Give the words $x$ at row $r$ masses $\mu_r(x)$ and those $y$ at column $s$ masses $\nu_s(y)$, each port having total $c$. Use the following directed paths:
\[
 P_r\longrightarrow L_{rx}\xrightarrow{\ \mu_r(x)\ } U_{rx}
 \longrightarrow V_{sy}\xrightarrow{\ \nu_s(y)\ } B_{sy}\longrightarrow Q_s,
 \qquad U_{rx}\longrightarrow R_r,\qquad S_s\longrightarrow V_{sy}.
\]
There is a middle arc for each permitted pair $x,y$ at $r,s$. For every row and column require a coupling supported by their permitted pairs. Unmarked capacities can all be $(a+b+1)c$ for $a$ rows and $b$ columns, since cutting all priced arcs costs $(a+b)c$. Omit words of zero mass.

A signal on the input side forces a subset of the $L$ vertices in, and one on the output side forces a subset of the $B$ vertices out. An input signal is triggered by a conjunction of selected address terminals and a tag. For an output signal use omitted address terminals and an omitted tag. We allow several triggers for the same signal. A signal for $i,b$ forces the words having that letter. We may force a whole row when signals for two distinct coordinates of it fire, by using all pairwise unions of their triggers. We may likewise force all rows when two rows fire. Use the reverse rules on the output side.

For a trigger on a nonempty set $I$ of pins, use a gate of local minimum cost
\begin{equation}\label{Mimicking:gate}
             W\min(|I\cap A'|,|I|-1)
\end{equation}
where $A'$ denotes active pins on that side and $W=(a+b+1)c$. Give the input gate incoming arcs of weight $W$ from the pins, an arc of weight $(|I|-1)W$ to the zero pin, and arcs of weight $W$ to the designated $L$ vertices. Reverse directions and bits on the output side. All triggered gates can be made active and all others inactive. Ignoring a trigger costs more than cutting all priced arcs, and an inactive choice at a tie imposes fewer conditions.

After the sum of \eqref{Mimicking:gate} is removed, the cost has a short description. A row word is active if $P_r$ is in or its $L$ is forced. A column word is active if $Q_s$ is out or its $B$ is forced. Pay for every active row word with $R_r$ out and every active column word with $S_s$ in. On the remaining active words pay the minimum weighted vertex cover of the permitted pairs. Indeed the paid vertices cut their priced arcs. Every remaining permitted pair with both ends active requires one such cut. Conversely closing forward from the prescribed sources after these deletions gives a feasible shore. Equivalently the cover cost is the maximum transported mass with the given vertex bounds, by max-flow min-cut.

\begin{lemma}\label{Mimicking:forward}
The table has baseline \eqref{Mimicking:baseline}, \eqref{Mimicking:bnd}, \eqref{Mimicking:zeroprivate}. The one-sided conditions hold when the specified tags at their test address activate just their own coordinate, with no saturation on any subset of those tags. For the comparison formula assume also that at the meeting address the two singleton tags signal exactly their respective letter classes, with no other words activated by signals. Then \eqref{Mimicking:test} equals the maximum transported mass between those classes.
\end{lemma}
\begin{proof}\phantomsection\label{Mimicking:pf:forward}
With tags inactive, \eqref{Mimicking:gate} gives $g(A)$. The active words have no dependence on $A$. The prescribed lower bounds follow by routing $c$ along the paths for the indicated ports, using the coupling where needed. Cutting a single whole row or column proves the equalities. The zero masks give no required path. With a single side tested, the change of gate costs equals $u_A$ or $v_A$ since all ports can be on that same side. Each active single-tag trigger has a linear cost on its one tag. An untriggered conjunction is linear on the entire tag group if it stays untriggered with all its tags present. The full test forces every word of its row or column, giving the required one-sided bounds. At $M_0$ all port activations disappear. By the meeting hypothesis only the two designated letter classes remain. The gate contributions cancel because each gate uses tags of just one side.
\end{proof}

Isolation at the meeting must be checked separately. For example let the two row words $00,11$ of equal mass copy to a column bit by their first letter. Let one input tag read a zero in either position, with lower addresses $\{1\},\{2\}$. At $\{1,2\}$ both triggers fire. With the saturation rule this fills the row and gives positive transport to the output letter one, although the first letter zero never pairs with one. Our addresses below exclude precisely this interference.

\section{A connected family in the middle layer}
We need many positions and few permutations of them. Each permutation will exchange neighbouring positions in a graph on subsets. We use a restriction on prefixes to specify the place of a swap with a bounded number of markers.

\begin{lemma}\label{Mimicking:swaps}
There is a family $\mathcal E_m$ of $d=\Theta(\binom m{\lfloor m/2\rfloor})$ subsets of size $\lfloor m/2\rfloor$ and six matchings whose union connects them. Orient each matching. Among the positions of one matching with a specified orientation role (tail or head), only the designated endpoint of an edge is contained in the union of that edge's endpoints.
\end{lemma}
\begin{proof}\phantomsection\label{Mimicking:pf:swaps}
Use all binary strings of the indicated weight whose every prefix of length $j$ has weight in
$[\lfloor j/3\rfloor,\lceil 2j/3\rceil]$.
A positive fraction survive. For example prescribe an alternating prefix of even length $J$, fixed and large. Given the prefix, the remaining bits are sampled without replacement. The conditional mean weight at length $j>J$ differs from $j/2$ by at most one. By Hoeffding's bound \cite{hoeff}, for $J\ge42$ the probability of a violation at $j$ is at most $2\exp(-2j/49)$. Choose $J$ so the sum is below one half. The prescribed prefix has limiting probability $2^{-J}$.

For $p=2,3,4$ swap positions $p-1,p$ in a separate matching for each $p$. For $p\ge5$ use three more matchings indexed by $p\bmod 3$, requiring the prefix
\[
                 (10)^{t-1}01,\qquad t=\lfloor(p-2)/3\rfloor .
\]
In every case exchange $10$ with $01$ only when both strings are allowed, directing the edge from $10$ to $01$. At different $p$ of the same matching the required prefixes disagree on a whole pair, with equal weight on that pair. The swap is later than the shorter prefix in both strings. Thus neither endpoint at one place can lie below the union at the other. At fixed $p$, containment leaves only the two endpoints among strings unequal on the swapped pair. This proves both the matching and the asserted uniqueness.

For connectivity induct on length $p$ at each admissible weight $w$. Each nonempty class of fixed last bit is connected. If both occur, $w-1,w$ are admissible at $p-1$, so $w-1$ is admissible at $p-2$. We can reach that weight at length $p-2$ starting from the prescribed prefix of length $2t$ and weight $t$ (empty for the first three swaps). Indeed at every length $l\ge 2t$ the reachable interval is
\[
 [\max(t,\lfloor l/3\rfloor),\ \min(l-t,\lceil 2l/3\rceil)] .
\]
This follows by adjoining a zero or one and intersecting with the allowed interval. At $p-2$ it is the whole interval. Append $10$ and $01$ to join the two classes.
\end{proof}

\section{Forcing all words}
Refine the matchings into a bounded number of induced matchings in their union graph. Greedily separate two edges of the same matching when their endpoints are adjacent. At most twelve other edges of that matching conflict with any edge. Two refined matchings together have components on at most three vertices, since a path of three edges would contradict inducedness.

There are two rows, both with words in $\{0,1\}^d$. Columns have the same words. At every column the permitted partner of row zero is the identical word. For row one use one identity column, one column flipping a fixed bit, and a column for each refined matching, permuting the positions by its transpositions. Denote these bijections by $\pi_s$. Use uniform masses $c/2^d$. In every column the output at $i$ reads the input at $i$ or its designated partner, with a possible flip.

Use $m$ address bits for the sets $E_i$ of Lemma~\ref{Mimicking:swaps}. For each matching $s$ and each row use three additional markers encoding tail, head or fixed. There are two tags per port. An input coordinate $i$ has a test at $A_i$ consisting of $E_i$ and all markers, separately in either row. At this address its tag triggers the designated letter. Allow also the smaller trigger consisting of $E_i$, the tag and the one marker for the role of $i$ in matching $s$ for that row, for every $s$.

An output coordinate $i$ of the identity or flip column has upper address $E_i$ with all markers. For a matching column let $j$ be the partner of $i$, allowing $j=i$. Use
\begin{equation}\label{Mimicking:meeting}
 (E_i\cup E_j)\ \cup\
 \{\text{row zero marker for $i$ in $s$, row one marker for $j$ in $s$}\}.
\end{equation}
An output triggers on omission of its tag and all address bits outside its upper address. At \eqref{Mimicking:meeting} the only coordinate that can fire in row zero is $i$, and in row one it is $j$, by Lemma~\ref{Mimicking:swaps}. For a fixed point this follows from equal sizes. These upper addresses form an antichain in one column, since containment would allow the smaller address's row zero trigger at the larger one. Thus only one output coordinate of that column can fire there.

To apply Theorem~\ref{Mimicking:transport}, treat each smaller trigger as a separate input coordinate with its own lower address, besides the one with all markers. This is needed because $E_i$ with all markers need not lie below \eqref{Mimicking:meeting}. Each smaller test meets the identity column at $E_i$ with all markers, so every reading at that row position agrees with the same identity reading along the same coupling. For row one this uses the identity entry of its row. In particular the copies agree on every positive-mass row word. The smaller tests meet \eqref{Mimicking:meeting} in the required order, and the role and antichain checks isolate both signals there. At an identity or flip meeting $E_i$ with all markers, equal site sizes isolate $i$ even though several triggers of that same position may fire. All tags at any one of these input tests address a single position. Repeated triggers of the same position and letter count only once when deciding saturation. Use the saturation rules of Section 3 for distinct positions and for distinct ports.

\begin{maintheorem}\label{Mimicking:weights}
For $d\ge6$ take $c=64$. The resulting directed table on $m+O(1)$ variables has nonnegative integer entries of $O(m)$ bits. In every representation its port measures, after identifying copies, have mass $2^{6-d}$ per word. Their restrictions to each auxiliary component are uniform with the same total at all ports. Its positive integral multipliers admitting integral coefficients in \eqref{Mimicking:quad} are exactly the multiples of $2^{d-6}$.
\end{maintheorem}
\begin{proof}\phantomsection\label{Mimicking:pf:weights}
The forward lemma and the single permitted partner give zero for every wrong letter. Apply Theorem~\ref{Mimicking:transport}. Row zero identifies all column laws, and the identity column identifies both row laws. The common law is invariant under every $\pi_s$. The group of position permutations acts transitively since the union of the matchings is connected. Conjugating the single flip gives every bit flip, so the law is uniform. The same argument works inside each auxiliary component, since each coupling stays within components. Integral coefficients force integral masses in the residual network. Scaling the displayed construction proves the converse.

To check the entries, in the cover calculation each side has at most one partially active port. Its active words depend on a single coordinate. Forced payments are integral. Discard the ports already paid for and the empty ones. If the numbers of full ports differ, the smaller side including its partial port can all be matched into distinct full ports on the other side. The matching value then equals its total mass. Equal counts with at most one partial port are equally immediate by matching the full ports.

With two partial ports and equal full counts there are at most two columns left. Take the union $I$ of the orbits of the two tested positions under the underlying position permutations of these columns. We have $|I|\le6$ by inducedness. Project each word to $I$. Each permitted bijection induces a bijection on projected words and a bijection of the corresponding fibres, including for a flip. The projected transport has the same optimum. One direction sums the flows on fibres. In the other direction split each projected edge flow equally along its fibre bijection. Each projected vertex has integral weight $64/2^{|I|}$, so integral max-flow gives an integer value. Finally there are $O(d^2)$ gates with $O(m)$ pins each, since the port and marker counts are bounded. This proves the stated bit bound.
\end{proof}

\section{The two graph models}
We record the conversion with integer coefficients. It will be useful when the table has prescribed values even away from the slice with distinct pins.
\begin{lemma}\label{Mimicking:pins}
Suppose a directed table $f$ on $n$ bits has an expression \eqref{Mimicking:quad} of coefficient norm (sum of absolute coefficients including the constant) at most $W\ge0$. For integer $B\ge1000W$ the undirected table
\[
 F_B(x,p,q)=p(1-q)f(x)+(1-p)q f(1-x)
 +B\left(|p-q|+\sum_i(|x_i-p|+|x_i-q|)\right)
\]
is realizable, with integer edge weights if the coefficients are integral. Every realization restricts to one of $f$ with the same auxiliary vertices and no new auxiliary adjacencies. These assertions commute with positive integer scaling of $f,W,B$ together.
\end{lemma}
\begin{proof}\phantomsection\label{Mimicking:pf:pins}
Replace each product $-wuv$ by
\[
           \min_{t=0,1} w(3t-2ut-2vt).
\]
On $p=1,q=0$ this uses edges $ut,vt,tq$ of weight $w$ and unary corrections $-wu-wv$. Realize the two corrections separately by edges to $p$, up to a constant. Each original visible unary term of magnitude $a>0$ goes on a private copy held to its original by a disagreement edge of weight $2a$. All remaining unary terms use edges to the pins up to constants. Thus there are no edges between visible variables, and each visible degree $d_i$ is even for integral data. The initial edge sum is at most $8W$ and the discarded constant has magnitude at most $4W$.

At each hidden vertex add its current weighted degree (measured before any of these additions) to each pin edge. The sum added on either side is at most $16W$. When pins agree all hidden vertices may be put with them, and when they disagree the addition is constant. Thus the split value is $f+C$ with $|C|\le20W$ and the value at $p=q=0$ is $\sum d_i x_i$. Add $B-d_i/2$ from $i$ to both pins and $B+\sum d_i/2-C$ between the pins. Complementation gives the two remaining slices. Conversely fix the pins and subtract the constant $B(n+1)$. This only changes unary and constant costs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Mimicking:size}]\phantomsection\label{Mimicking:pf:size}
By Theorem~\ref{Mimicking:weights}, the presence of positive total mass forces at least $2^d$ vertices in one component. Its construction has coefficient norm $2^{O(m)}$, since the total word mass at a port is constant. In making this estimate replace each large arc between words by the mass of its matched word, and the large arcs incident to a single word by that word's mass. This preserves the cover formula. In a cut, replace every broken implication between words by the deletion of its row priced arc, and every broken terminal or gate implication by deletion of its incident word’s priced arc. The resulting deletions cover every required path at no larger cost. Hence Lemma~\ref{Mimicking:pins} gives the claimed bit bound in the undirected case as well. Clear denominators for an integral input graph and subdivide each unit of capacity by a private midpoint to obtain a simple unweighted input. The scaled graph is used for the unweighted assertion only.

For the upper bound choose least minimizing lifts, which are monotone. Merge hidden vertices having identical columns of values. All selected minima survive and any new cut lifts at unchanged cost. The number of monotone Boolean functions on $k$ variables is $2^{(1+o(1))\binom{k}{\lfloor k/2\rfloor}}$ by Kleitman \cite{kor}. This suffices in either model, even with the extra $k$ terminals. For lower bounds at every large $k$ use $m=k-C_0$ with a fixed upper bound $C_0$ for all overhead and add isolated terminals. Pinning them back cannot increase the size of any component.

Each cone is finitely generated. With the vertex bound just proved, fix the optimizing lifts and impose optimality by linear inequalities in the coefficients. There are finitely many choices, each with polyhedral image, and addition is realized by disjoint union over the visible vertices. The directed lineality space is affine by submodularity, and the undirected cone is pointed. Decompose the example into extreme rays, allowing an affine remainder in the directed case. If every summand admitted smaller components, summing these realizations would contradict the component bound. Stirling's formula finishes the proof.
\end{proof}

\section{Capacity precision}
A large representation may have most of its edges far from the minimizing cuts. The following bound concerns edges that a prescribed family of minima actually uses. It also applies to approximations.

\begin{proposition}\label{Mimicking:mesh}
Let $m$ terminal masks have undirected minimum cuts at most $B$. Suppose that agreeing with these values requires a component with at least $u$ nonterminals. In any realization choose one optimal shore for each of these masks. At least $u$ distinct positive edges cross the chosen shores in aggregate, and at least $u/2$ of them have weight at most $2mB/u$. In particular a capacity mesh $\Delta$ requires $B/\Delta\ge u/m$.
\end{proposition}
\begin{proof}\phantomsection\label{Mimicking:pf:mesh}
Discard zero edges. Contract connected components of edges crossing none of the chosen shores, keeping distinct terminals separate. If several terminals occur in such a component then they have identical prescribed bits. Merge them for the calculation, retaining isolated copies of all but one in the new graph. Every cut of the contracted graph at a tested mask lifts, and every chosen optimum survives. A connected component with $u$ hidden vertices in this graph needs at least $u$ surviving edges, counting its attachment to the terminals. Components without an attachment can be deleted. The total weight of all surviving edges is at most $mB$. This gives both claims.
\end{proof}

In particular the constant-relative-error examples of \hyperref[Approximate-Cuts:gauss]{Part~II, Theorem A} with $u=2^{k^D}$ require $B/\Delta\ge 2^{k^D-k}$ even for approximations, taking $B$ to bound the approximating table. Arbitrary real capacities satisfy the small-edge conclusion. For the examples of Theorem~\ref{Mimicking:size} one can take $B=2^{O(k)}$ and $u=2^{\Omega(b_k)}$ where $b_k=\binom k{\lfloor k/2\rfloor}$. Thus doubly exponentially many edges must be doubly exponentially small in those units. This estimate uses only the minimizing cuts and holds without a common denominator.

\section{The sharp number of tests in a comparison of laws}

Comparing the first and second moments of monotone Boolean functions determines the minimum number of hidden vertices even at positive error.

Let $V$ be a family of distinct nonconstant increasing Boolean functions on the $k$-cube containing the projections. Put $L(x)=(v(x))_{v\in V}$ and write $\pi$ for projection to the original $k$ bits. Given laws $P,Q$ on the two cubes write $X\sim P$, $Z\sim Q$. In the directed case call the pair admissible if
\[
 \mathbb E Z_v=\mathbb E v(X),\qquad
 \mathbb E Z_vZ_w\ge\mathbb E v(X)w(X)\qquad(v,w\in V).
\]
In the undirected case require instead
\[
        \Pr(Z_v\ne Z_w)\le\Pr(v(X)\ne w(X))\qquad(v,w\in V).
\]

\begin{theorem}[Comparison at prescribed accuracy]\label{Mimicking:profiles}
Let $a,b$ be arbitrary finite tables with $a\le b$. In the undirected case impose $a(0)=b(0)=0$. A graph with table $a\le h\le b$ exists with at most $s$ hidden vertices if and only if some such $V$ of size at most $k+s$ satisfies
\[
                \mathbb E a(\pi Z)\le\mathbb E b(X)
                  \quad\text{for every admissible pair.}
\]
The directed model permits a constant. In the undirected model the zero at the empty set fixes the normalization. If the test fails for a fixed $V$, it fails with the sum of support sizes of the two laws at most $\binom{|V|}2+|V|+3$.
\end{theorem}
\begin{proof}\phantomsection\label{Mimicking:pf:profiles}
Choose the least minimizing extension at every input. Meet and join of optimal shores for comparable inputs are again optimal at the smaller and larger input respectively. Hence every hidden column is increasing. Pin constants and identify equal columns. In the undirected model an identically zero column comes from a component meeting no terminal, by the least optimum on the full terminal set. There are no identically one columns. The resulting energy $q$ satisfies
\[
           q(z)\ge a(\pi z)\quad\text{for all }z,\qquad
           q(L(x))\le b(x)\quad\text{for all }x.
\]
Conversely such an energy gives the required graph by minimization. The specified lift need not minimize in this direction.

These linear constraints involve free constant and unary coefficients and nonnegative coefficients of $-z_vz_w$ in the directed case. In the other case the only generators are disagreements, with nonnegative coefficients. Taking expectations gives necessity. By the finite theorem of alternatives, infeasibility gives nonnegative measures on the two lists of constraints such that the lower integral strictly exceeds the upper one. Their difference on each free generator is zero and on each nonnegative generator is nonpositive. These are exactly the displayed moment tests. The constant equates masses in the directed case. In the undirected case add missing mass at the zero vector on the smaller side, preserving both the objective and the tests. Normalize to probability measures.

Maximize the violation over admissible probability pairs. A vertex optimum has total support at most the number of moment constraints plus the two mass equations, by linear dependence of the corresponding columns. The stated bound follows.
\end{proof}

\begin{corollary}\label{Mimicking:orderprofiles}
Even for individual extreme rays, the worst minimum number of additional functions needed to test exact equality is $2^{\Theta(b_k)}$ in both models. In the undirected model the same order holds at relative error $2^{-Ck}$ for a sufficiently large absolute $C$. For every fixed $D$ there is a fixed positive relative error at which $2^{k^D}$ additional functions can be necessary.
\end{corollary}
\begin{proof}\phantomsection\label{Mimicking:pf:orderprofiles}
Use $a=b=f$ and Theorem~\ref{Mimicking:size} for the first claim. For the others put $a=f$ and $b=(1+\epsilon)f$. Apply \hyperref[part-Approximate-Cuts]{Part~II, Theorems A and B} for the lower bounds, decreasing the error if necessary. The exact representations give the upper bound.
\end{proof}

Taking all monotone functions tests unrestricted feasibility, since a feasible energy can ignore extra coordinates. For additive approximation one takes $a=f-\epsilon$ and $b=f+\epsilon$, resetting the empty entry to zero in the undirected model. In the directed case the optimal error for a prescribed budget is therefore half the minimum, over the eligible families, of the maximum of $\mathbb E f(\pi Z)-\mathbb E f(X)$. The maximum is nonnegative by $Z=L(X)$.

\subsection{One pair of input laws for all bounded components}
Let $\mathcal V_s$ consist of all eligible families with at most $s$ additional functions. The next test distinguishes an arbitrary number of small components from one small representation. Only the two visible laws must agree between experiments.

\begin{theorem}\label{Mimicking:componentdual}
A table between $a$ and $b$ can be realized with every hidden component of size at most $s$ if and only if
\[
                       \mathbb E_R a\le\mathbb E_P b
\]
whenever $P,R$ are input laws such that for each $V\in\mathcal V_s$ there exists a law $Q_V$ projecting to $R$ for which $(P,Q_V)$ is admissible. There is no consistency requirement between the hidden coordinates of the $Q_V$. The test applies to both graph models with the preceding normalizations.
\end{theorem}
\begin{proof}\phantomsection\label{Mimicking:pf:componentdual}
After deleting terminals and pins the energy separates by components, with visible terms assignable to any component. Choose least extensions within each component and identify equal columns there. Components with the same remaining family can be added on a single copy of its variables. Indeed their chosen lifts agree and minimize each summand. Conversely one energy on each family suffices by disjoint union over the visible vertices and pins.

Use a separate copy of every family's extra coordinates and impose the two inequalities in the proof of Theorem~\ref{Mimicking:profiles}, with $q$ the sum of the component energies and the lift the tuple of all family lifts. The moment restrictions now involve only pairs within individual families. A joint law gives the required marginals. Conversely sample the common visible assignment from $R$, then sample the separate extra assignments independently given this value by the conditional laws of $Q_V$. This realizes all required moments and the same visible objective. The separation argument therefore applies verbatim.
\end{proof}

\begin{corollary}\label{Mimicking:commonwitness}
For every fixed $D$ there is $\epsilon>0$ such that for all large $k$ one undirected extreme ray $f$ and two input laws $P,R$ satisfy
\[
             \mathbb E_R f>(1+\epsilon)\mathbb E_P f,
\]
although every family of at most $2^{k^D}$ additional monotone functions admits a disagreement comparison with these same two laws. At relative error $2^{-Ck}$ the budget can be $2^{c b_k}$ for absolute $C,c>0$.
\end{corollary}
\begin{proof}\phantomsection\label{Mimicking:pf:commonwitness}
Apply the component bounds of \hyperref[part-Approximate-Cuts]{Part~II, Theorems A and B} with a larger fixed exponent or a smaller absolute $c$, followed by Theorem~\ref{Mimicking:componentdual} with $a=f$, $b=(1+\epsilon)f$.
\end{proof}

There is also an exact test for a specified hidden adjacency graph. Keep a separate slot for each hidden vertex, allow repetitions of the monotone functions, and impose pair comparisons only for permitted edges. All first moments are retained in the directed case. Constant slots may be discarded by substitution, and components without terminals in the undirected case may be deleted. The proof of Theorem~\ref{Mimicking:profiles} uses precisely these moments once the other quadratic generators have been removed. Thus minimizing the treewidth of the allowed hidden graph gives the minimum hidden treewidth even when order is unrestricted. Identifying repeated columns across different slots before taking this minimum would be unjustified.

\clearpage
\endgroup
\begingroup
\def\theHsection{II.\arabic{section}}
\def\theHmaintheorem{II.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{II.\arabic{figure}}
\def\theHtable{II.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{II.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{II. Exponential lower bounds for undirected cut sparsifiers at fixed error}{chapterII}
\phantomsection\label{part-Approximate-Cuts}
\markboth{Eren Ercan}{Part II}
\begin{center}
{\scshape Part II}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Exponential lower bounds for undirected cut sparsifiers at fixed error\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Approximate-Cuts:#1]{Theorem~\ref*{Approximate-Cuts:#1}}}
\newcommand{\pglink}[1]{\hyperref[Approximate-Cuts:#1]{p.~\pageref*{Approximate-Cuts:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Approximate-Cuts:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{A fixed relative error}
For a graph with $k$ terminals let $f(H)$ be the minimum capacity of a cut with precisely the terminals $H$ on its first side. A cut sparsifier of quality $1+\epsilon$ has the same terminals and table $\widehat f$ satisfying
\[
            f\le\widehat f\le(1+\epsilon)f.
\]
It may use any graph with nonnegative real capacities. Allowing two-sided relative error gives equivalent bounds after rescaling and adjusting constants. Write $M_\epsilon(k)$ for the worst minimum number of vertices in the undirected case. All logarithms have base two.

\begin{maintheorem}\label{Approximate-Cuts:gauss}
There are absolute constants $c,\epsilon_0>0$ such that for all large $k$ and $0<\epsilon\le\epsilon_0$,
\[
   \log\log M_\epsilon(k)\ \ge\ c\,\epsilon^{-2}\log(1+k\epsilon^2).
\]
The bound holds for the largest component, and even for treewidth, after deleting the terminals. It holds on some extreme ray of the cone of undirected terminal cut tables. One can also take simple unweighted inputs. Both statements extend to fractional multicommodity flow sparsifiers. The treewidth assertion is proved in Section~8.
\end{maintheorem}

Exponentiating once gives
\[
 \log M_\epsilon(k)\ge (1+k\epsilon^2)^{c/\epsilon^2}.
\]
Given $D$, first choose $0<\epsilon\le\epsilon_0$ with $c/\epsilon^2>D$ and then take $k$ large. This yields $M_\epsilon(k)\ge 2^{k^D}$. For $k\epsilon^2=O(1)$, use $\log(1+x)\asymp x$ on bounded positive intervals and the exact upper bound in Part~I. The double logarithm then has order $k$. The same tests work against directed cuts with two pins and a free additive constant, using only additive error on a specified list of terminal sets.

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Approximate-Cuts:gauss]{Undirected graphs}&The exponent in an exponential lower bound grows at least as $1/\epsilon^2$ in the fixed-error regime.&\pglink{pf:gauss}\\
\hyperref[Approximate-Cuts:width]{Treewidth}&The same bounds hold after deleting the terminals, even with unlimited graph order.&\pglink{pf:width}\\
\hyperref[Approximate-Cuts:bank]{Reading one bit}&Only one family of cube edges is cut. Its cost controls the probability of changing that bit.&\pglink{pf:bank}\\
\hyperref[Approximate-Cuts:signal]{Arbitrary words}&Two correlated samples can test any one letter of any prescribed word distribution.&\pglink{pf:signal}\\
\hyperref[Approximate-Cuts:budget]{Terminal weights}&A matching entropy bound limits the number of Gaussian projections the terminals can encode.&\pglink{pf:budget}\\
\hyperref[Approximate-Cuts:stable]{Stability}&Cut values control individual joint probabilities even at tied minima.&\pglink{pf:stable}\\
\hyperref[Approximate-Cuts:approx]{Sharp order}&At exponentially small error both leading terms of the double logarithm persist.&\pglink{pf:approx}\\
\hyperref[Approximate-Cuts:flows]{Terminal demands}&All the lower bounds transfer to flow sparsification.&\pglink{pf:flows}\\
\bottomrule\end{tabularx}\end{center}

Chalermsook et al.\ \cite{chal} ask for size $\widetilde O(k\,\mathrm{poly}(1/\epsilon))$. Theorem~\ref{Approximate-Cuts:gauss} excludes every polynomial in $k$ for sufficiently small fixed $\epsilon$, even with degree depending on $\epsilon$. For planar graphs near-linear bounds hold. For quasi-bipartite graphs Chen and Tan \cite{ct} show that requiring contractions can make sparsification much more expensive. Chen, Tan and Yang \cite{cty} study contraction-based flow sparsifiers and their convex combinations. Our approximating graphs have no such restriction. The question of polynomial size at some larger, unspecified constant quality is separate.

At zero error Eriksson \cite{erik} obtained the first doubly exponential lower bound, using flows between shores labelled by words. We need two kinds of stability. First, a cut of near-minimum cost must read a designated bit reliably. Second, an entirely different graph with nearby cut values must still carry a large set of words. We prove the second assertion first. The first uses a Gaussian identity and leads to the dependence on $\epsilon$ in Theorem~\ref{Approximate-Cuts:gauss}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\fill[MidnightBlue!5,rounded corners] (0,0) rectangle (6.45,4.18);
\fill[BrickRed!4,rounded corners] (6.67,0) rectangle (14.45,4.18);
\node at (3.22,3.83) {Reading coordinate $i$ of $x$};
\foreach \t/\x in {0/1.4,1/4.45}{
\foreach \u/\a/\b in {0/0/0,1/.82/.52,2/.82/1.82,3/0/1.3}{
\coordinate (v\t\u) at (\x+\a,.93+\b);}
\draw[black!60] (v\t0)--(v\t1)--(v\t2)--(v\t3)--cycle;}
\foreach \u in {0,1,2,3}{
\draw[MidnightBlue,very thick] (v0\u)--(v1\u);
\fill[MidnightBlue] (v0\u) circle (2.2pt);
\filldraw[draw=MidnightBlue,fill=white] (v1\u) circle (2.2pt);}
\draw[dashed,BrickRed,thick] (3.35,.71)--(3.35,3.10);
\node at (1.8,.38) {$x_i=-1$};
\node at (4.86,.38) {$x_i=+1$};
\node at (10.56,3.83) {Excess on a fibre in direction $i$};
\foreach \x/\a/\b/\c/\d in {8.05/-/+/0/0,10.55/+/+/1/1,13.05/+/-/2/4}{
\node[draw,circle,inner sep=2pt,fill=white] (a\d) at (\x-.68,2.78) {$\a$};
\node[draw,circle,inner sep=2pt,fill=white] (b\d) at (\x+.68,2.78) {$\b$};
\draw[MidnightBlue,very thick] (a\d)--(b\d);
\node at (\x,2.03) {$\c$ wrong};
\node at (\x,1.41) {$\ifnum\d=0 0\else\ifnum\d=1 b\else4b\fi\fi$};}
\node at (10.56,.59) {$b\,(\tfrac12|\Delta|-\Delta+1),\qquad \Delta=y_+-y_-$};
\end{tikzpicture}
\caption{Only the four highlighted edges cross the intended cut of a three-dimensional cube. After integration by parts each such edge of weight $b$ charges at least $b$ for every wrong endpoint. All other directions have nonnegative excess. The two constant labellings of a fibre cost the same.}\label{Approximate-Cuts:fibrepic}
\end{figure}

\begin{maintheorem}\label{Approximate-Cuts:approx}
Put $b_k=\binom k{\lfloor k/2\rfloor}$. For an absolute $C$ and $0\le\epsilon\le2^{-Ck}$,
\[
       \log\log M_\epsilon(k)=k-\tfrac12\log k+O(1).
\]
The lower bound $2^{\Omega(b_k)}$ holds for a single component and on extreme rays.
\end{maintheorem}

\begin{maintheorem}\label{Approximate-Cuts:fixed}
For every large $d$, a fixed positive error can require a component of size $2^{\Omega(d)}$ with $O(d\log^{O(1)}d)$ terminals in a directed graph. For undirected graphs $O(\log d)$ terminals suffice at error $1/(d\log^{O(1)}d)$. The unrestricted inputs in all three theorems can be simple and unweighted.
\end{maintheorem}
In the directed case count arcs leaving the first side and use weak components. The simpler direct tests in Theorem~\ref{Approximate-Cuts:fixed} will also be used to prove Theorem~\ref{Approximate-Cuts:gauss}, which improves both ranges. An undirected edge can be simulated by two opposite arcs.

\section{A quantitative form of the common-cut theorem}
A table on Boolean terminals is represented if it is the minimum over hidden bits of a quadratic
\[
           F(z)=a+\sum b_i z_i-\sum_{i<j} w_{ij}z_i z_j,\qquad w_{ij}\ge0 .
\]
The hidden graph has edges where $w_{ij}>0$ between hidden bits. This includes pinned directed and undirected cuts with an arbitrary additive constant. We give all the hypotheses, so this proof can also be used independently for the exact theorem of \hyperref[Mimicking:transport]{Part~I, Theorem 2.1}.

Use address bits $A$, input tags $X$ selected, output tags $Y$ \emph{omitted}, and a selected subset $H$ of the set $M$ of ports, two terminals $P_r,R_r$ per row and $S_s,Q_s$ per column. Write $0$ for empty sets in the corresponding arguments. There is at least one row and one column. Put $M_0=\{R_r,Q_s:r,s\}$ and $B_0=\{S_s,Q_s:s\}$. Use the following differences of the represented table $f$:
\begin{align*}
 u_A(X)&= f(A,X,0,M)-f(A,0,0,M),\\
 v_A(Y)&= f(A,0,Y,0)-f(A,0,0,0),\\
 t_A(X,Y,H)&=f(A,X,Y,H)-f(A,0,0,H)-u_A(X)-v_A(Y).
\end{align*}
Diminishing differences give $t_A\ge0$, by adding $X$ and then omitting $Y$. Fix $c>0$. Allow error $\delta\ge0$ in each of the following numerical tests. A lower bound may decrease by $\delta$.

\smallskip\noindent\textit{Inactive tags.}
We require $f(A,0,0,H)=g(A)+h(H)$ within $\delta$, with $h\ge0$ vanishing at $0,M,M_0,B_0$. At $\{P_r\}$ and $M\setminus\{Q_s\}$ the value of $h$ is $c$. It is at least $c$ on any mask separating $P_r$ from $R_r$, $S_s$ from $Q_s$ or $P_r$ from $Q_s$, in the indicated direction. We take these conditions on the template $h$ without error.

\smallskip\noindent\textit{One side.}
Each row has one or more coordinates $i$, with lower addresses $A_i$. Each has an alphabet of at most $q$ letters, one nonempty set of tags per letter, disjoint within that coordinate. Sets from different coordinates may overlap arbitrarily. Write $X_b$ for a letter's set and $X_*$ for their union. We test only unions of whole letter sets in a group. Grouping disjoint bits this way preserves intersections and unions, hence submodularity. At $A=A_i$ the function $u_A$ on that group is within $\delta$ of a modular function. Put
\[
           I_{A,X}(H)= f(A,X,0,H)-g(A)-u_A(X).
\]
For $X_*$ require value zero at $M_0$, value $c$ at $\{P_r\}$ and a lower bound $c$ whenever any $Q_s$ is missing. Each column coordinate $j$ with upper address $B_j$ has the reversed conditions on $v$ and $f(A,0,Y,H)-g(A)-v_A(Y)$ at $B_j$. The masks are $M_0$, $M\setminus\{Q_s\}$, and any mask containing some $P_r$, respectively.

\smallskip\noindent\textit{Comparisons.}
At any specified meeting $A_i\subseteq A\subseteq B_j$ use the numbers $t_{ij}(b,e)=t_A(X_b,Y_e,M_0)$. Each coordinate participates in an equality comparison, meaning the off-diagonal numbers are at most $\delta$ after a bijective relabelling. No smallness condition is needed on any other entry.

Let $p$ bound the number of coordinates per port. One may use $p=1$ regardless of their number if the following extra tests hold. In each row there is an address above all its lower addresses and a set of tags containing all its groups for which $I(\{P_r\})\le c+\delta$. Require the reversed test in each column. We call these simultaneous tests. They need no modularity.

\begin{theorem}\label{Approximate-Cuts:stable}
Set $L=6\cdot10^6(p+1)(q+1)^2$. There is a measure of mass $c$ on words at each port, with a coupling for each row-column pair, such that
\begin{align}
 \operatorname{mass}\{x_i=b,y_j=e\}&\le t_{ij}(b,e)+L\delta,\label{Approximate-Cuts:num}\\
 t_{A_i}(X_b,0,0)&\le \operatorname{mass}\{x_i=b\}+L\delta .\label{Approximate-Cuts:reward}
\end{align}
Here $t_{ij}$ denotes the test at the given meeting, with no restriction on how many such tests use a coordinate. The words assign one letter to every coordinate of their port. Mass is carried by hidden vertices, each with one word at that port, allowing also one dummy per port. In every coupling all but $L\delta$ mass pairs real vertices in the same component. If $\delta=0$, integral $F$ gives integral measures and couplings.
\end{theorem}

\section{Controlling the error}
\subsection{A common quadratic}
\begin{proof}[Proof of Theorem~\ref{Approximate-Cuts:stable}]\phantomsection\label{Approximate-Cuts:pf:stable}
Use optimal lifts $U,V$ at the two inactive settings $(A_{\max},0)$ and $(0,M)$ of address and ports. Let $K=V\setminus U$. Its only terminals are $M$. The slack in uncrossing $U,V$ is at most $4\delta$ by the inactive tests. Hence their intersection and union cost at most $4\delta$ above their respective minima. The sum of $w_{ij}$ between $K$ and $U\setminus V$ is at most $4\delta$, by expanding the slack.

Write $F_{A,X,Y}(Z)$ for the result of fixing $Z\subseteq K$ inside $K$ and minimizing outside at the displayed terminals. Use $F_A$ for inactive tags. At full address a candidate lift can be clamped between $U$ and $U\cup V$ at extra cost at most $4\delta$. Indeed union with $U$ costs nothing by submodularity and optimality on the intersection mask. Intersecting with $U\cup V$ loses at most its optimality error by the union mask. Neither changes $Z$. At empty address clamp between $U\cap V$ and $V$ in the same way. Consequently the increments $F_A(Z)-F_A(0)$ at the two ends differ from
\[
                   G_0(Z)=F(U\cup Z)-F(U)
\]
by at most $8\delta$, using the cross-coefficient bound. Partial minimization preserves submodularity, so every intermediate increment lies between these two.

We have $G_0\ge-2\delta$, $G_0(0)=0$ and $G_0(K)\le6\delta$. Represent this quadratic by a directed cut with two pins and a constant, writing $-wxy=wx(1-y)-wx$. Send a maximum flow between pins. The residual cut gives the excess above the global minimum. Deleting the pins loses at most $10\delta$, since their two possible contributions are bounded by the residual costs at $0,K$. The resulting outgoing capacity $G$ on $K$ therefore differs from $G_0$ by at most $12\delta$. It has the original pair coefficients on $K$, and uses no new hidden adjacencies. At zero error the construction preserves integrality.

Minimizing the increment estimate with empty port mask, where $G$ has minimum zero, gives
\[
 |F_A(Z)-g(A)-G(Z)|\le 50\delta,\qquad
 |\min_{Z\cap M=H}G(Z)-h(H)|\le 51\delta .
\]
Define $D_X(Z)=F_{A,X,0}(Z)-g(A)-u_A(X)-G(Z)$ and $E_Y$ with the output change. We display $A$ when it varies. The following bounds use $\eta=10^3\delta$.
\begin{enumerate}
\item $D,E\ge-\eta$. Enlarging $Z$ decreases $D$ up to $\eta$ and increases $E$ up to $\eta$. Enlarging $X$ or $A$ increases $D$ up to $\eta$. Enlarging $Y$ or decreasing $A$ increases $E$ up to $\eta$.
\item At a tested group and address, $D$ is jointly submodular up to $\eta$ in $X,Z$, and $E$ in the \emph{selected} output bits and $Z$.
\item At a meeting and any $Z$ of trace $M_0$,
\[
 F_{A,X,Y}(Z)-f(A,0,0,M_0)-u_A(X)-v_A(Y)
 \ge G(Z)+D_{A,X}(Z)+E_{A,Y}(Z)-\eta .
\]
\end{enumerate}
For the first assertion subtract the inactive value at $Z$. The change decreases with $Z$ for inputs and increases for outputs. Comparing $Z$ with $K$ for inputs shows that $F_{A,X,0}(K)$ lies between $f(A,X,0,M)$ and that value plus $100\delta$, since $G(K)=0$. Hence $D$ is within $101\delta$ of $F_{A,X,0}(Z)-F_{A,X,0}(K)-G(Z)$. This expression increases with $X,A$ by submodularity. Use $0$ for outputs. For the second assertion subtract $G$ before minimizing. This removes precisely the internal products, and subtracting the nearly modular correction costs at most $4\delta$ in the submodularity inequality. The third assertion follows by uncrossing opposite changes of tags and using the inactive estimate.

\subsection{Exits and their order}
At the singleton $P_r$ take a minimizing trace in $K$ for each full group of row $r$. Each has $G\le c+2\eta$ and full penalty at most $2\eta$, since $G\ge c-\eta$ there. Take their union $C=C_r$. Each intersection in making the union still costs at least $c-\eta$, so
\[
             G(C)\le c+3p\eta,\qquad D_{A_i,X_*}(C)\le 4\eta
\]
for every coordinate of the row. A simultaneous test gives this directly, using monotonicity in address and tags. Dually take the intersection $D=D_s$ at the complement of $Q_s$, with the corresponding bounds for $G,E$. Here $D$ without subscripts is a shore. Take a shore $B$ of trace $B_0$ with $G(B)\le\eta$.

For any pair take a $P_r,Q_s$ flow of value $(c-\eta)_+$, possible by the separation bound. Decompose into simple paths. For either shore the unused exit capacity and total flow on returning arcs sum to at most $(3p+1)\eta$, by net flux. The same estimate for a $P_r,R_r$ flow across $C$ shows that exits of $C$ with head in $B$ have total capacity at most $(6p+3)\eta$. Indeed, charge every exit after the first on a path to a return. The first exits on paths with returns also cost at most the return flow. On the remaining paths such an exit entails leaving $B$ on the way to $R_r$. This gives twice the slack plus $G(B)$. The reversed argument with $S_s,Q_s$ bounds exits of $D$ with tail outside $B$. In particular exits of $C$ with tail in $B$ and exits of $D$ with head outside $B$ cost at most $(6p+4)\eta$ each.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\fill[MidnightBlue!6,rounded corners] (0,0) rectangle (6.5,3.3);
\fill[BrickRed!6,rounded corners] (6.5,0) rectangle (14,3.3);
\draw[dashed] (6.5,0)--(6.5,3.3);
\node[MidnightBlue] at (3.2,2.97) {$K\setminus B$};
\node[BrickRed] at (10.1,2.97) {$B$};
\foreach \x/\l/\id in {0.55/P_r/K0,2.5/u/K1,4.2/u'/K2,8.7/v'/K3,10.4/v/K4,13.4/Q_s/K5}{
\node[fill=white,draw,circle,inner sep=2pt] (\id) at (\x,1.9) {$\l$};}
\draw[->,thick] (K0)--(K1);\draw[->,very thick,MidnightBlue] (K1)-- node[above] {$C$ exit} (K2);
\draw[->,thick] (K2)--(K3);
\draw[->,very thick,BrickRed] (K3)--node[above] {$D$ exit}(K4);
\draw[->,thick] (K4)--(K5);
\draw[->,thick] (K2)--(5,.58) node[right] {$R_r$};
\draw[<-,thick] (K3)--(7.9,.58) node[left] {$S_s$};
\draw[->,dashed,BrickRed] (7.5,2.58)--(5.5,2.58) node[midway,above] {$\le\eta$};
\node at (2.4,.55) {$u\in C\setminus B$};
\node at (11.25,.55) {$v\in B\setminus D$};
\end{tikzpicture}
\caption{The private flows control the positions of the two exits. The capacity going from right to left is small. All charges before the first exit and after the second can therefore be made on disjoint sets of arcs.}\label{Approximate-Cuts:ordered}
\end{figure}

Discard from the pair flow paths returning across either shore, using exceptional exits just bounded or leaving $B$. The loss is at most $50(p+1)\eta$. The first exit, from $C$, now strictly precedes the second, from $D$, since going from $B$ back to its complement would cross the small cut. Each surviving segment starts at a tail in $C\setminus B$ and ends at a head in $B\setminus D$.

\subsection{Reading one coordinate without accumulating errors from the others}
For every coordinate designate one equality comparison. At any off-diagonal entry take an optimizing trace $Z$ of the meeting test. Then $G(Z)\le4\eta$ and both one-letter penalties at their own test addresses are at most $5\eta$, by the three bounds above. At each coordinate also take the full one-sided optimizing trace at $M_0$. It has $G\le2\eta$ and every individual penalty there is at most $2\eta$.

For each input letter $b$ intersect its full one-sided trace with all its off-diagonal traces in its own designated comparison, giving $T_b$. For an output letter $e$ take the corresponding union $W_e$. We will also use the same construction temporarily including the off-diagonals of one further equality comparison. Every set has trace $M_0$. Submodularity and the lower bound on the penalties give
\[
    G(T_b),\ D_{A_i,X_b}(T_b),\ G(W_e),\ E_{B_j,Y_e}(W_e)
        \ \le 20(q+1)\eta .
\]
Indeed each intersection or union adds at most the next cost plus $2\eta$. For $T=\bigcup_b T_b$, joint submodularity applied to the pairs of tags and shores bounds $D_{A_i,X_*}(T)$ by $22(q+1)^2\eta$. The same bound holds for $G(T)$ by ordinary submodularity. Intersecting with $C$ adds at most $6\eta$ to the penalty. Since $C\cap T$ misses every $Q_s$, the full test gives
\[
 c-30(q+1)^2\eta\le G(C\cap T)
 \le G(C)-\sum_{uv\in\partial^+ C:\ u\notin T}w^G_{uv}+G(T),
\]
where $w^G$ denotes arc capacities of $G$. The second inequality separates exits of $C$ from internal arcs leaving $T$.

Read $b$ if a first tail belongs to $T_b$, and $e$ if a second head lies outside $W_e$. For each coordinate the capacity with no reading is at most $a=100(p+1)(q+1)^2\eta$, by the last display and its reverse. To see uniqueness up to small error for a fixed input coordinate, use the flow to its designated partner's port. Temporarily include this comparison also on the partner side. This preserves the missing-letter estimate there. Discard paths crossing any of the at most $q^2$ off-diagonal traces, losing at most $4q^2\eta$. For unequal letters the corresponding trace contains $T_b$ and is included in the temporary $W_e$. The two readings cannot coexist along a surviving segment. Thus whenever the partner has a reading, the input has at most one. Reversing the roles proves the same assertion for outputs. This argument does not require the two designated comparisons to be reciprocal.

After removing paths with missing readings at the two coordinates, these segments stay in hidden vertices except for a further loss of $4\eta$ per pair of coordinates. In fact the input full trace contains the starting tail and omits all $P,S$, while the output full trace excludes the last head and contains all $R,Q$. A visit to a terminal entails leaving one of these two traces. To bound bad capacity at a given coordinate use the flow to the designated partner, with the temporary partner refinement. The exits absent from the ordered segments have capacity at most $(3p+1)\eta+50(p+1)\eta$. Indeed, all unused capacity and exits beyond the first are covered by the net flux estimate, and each discarded path has just one first exit. Charge at most $2a$ for a missing reading at either end, $4q^2\eta$ for the off-diagonals and $4\eta$ for the full traces. Thus capacity ambiguous, missing or carried by a terminal is at most $5a$.

Group exit capacities by tail for a row and head for a column. Assign each vertex the unique readings where present and arbitrary letters elsewhere. Replace terminal mass by a dummy. Trim or pad each measure to mass $c$, changing at most $(3p+1)\eta$. The component assertion uses just one fixed coordinate on each side of a pair. Retain the ordered segments avoiding terminals for these two coordinates, cutting back any excess at a trimmed endpoint. Complete the two residual marginals arbitrarily. The added mass is at most $30a$. For this bound the two fixed coordinates cost at most $2a+4\eta$ on the ordered segments, and the two trims remove at most $2(3p+1)\eta$. All other coordinates stay assigned at the same vertices. For zero error these operations can be made integrally by integral flows and matching integer units.

\subsection{Numerical entries}
Write $L_1=C\setminus B$, $L_2=B\setminus D$ and $G_I(Z)$ for the outgoing charge of $Z$ on arcs internal to $I$. For an arbitrary trace $Z$ test the full input on
\[
     Z'=(C\cap B)\cup(C\cap Z)\cup\bigcup_{b'\ne b}(C\cap T_{b'}).
\]
Its full penalty is at most $D_{A_i,X_b}(Z)+a$. Indeed intersecting with $C$ adds at most $7\eta$ to each individual penalty by submodularity and the full bound at $C$. Join the pairs for the other letters at cost at most $20(q+1)\eta+9\eta$ each and then enlarge by $C\cap B$. Internal exits in $C$ cost at most $G_{L_1}(Z)+G(B)+\sum_{b'\ne b}G(T_{b'})$. Every uniquely labelled tail of letter $b$ outside $Z$ and $B$ is missing from $Z'$. Since the full test costs at least $c-\delta$, the total first-exit capacity assigned $b$ outside $Z$ is at most
\[
                G_{L_1}(Z)+D_{A_i,X_b}(Z)+10a .
\]
Reversing all arcs and complementing shores gives the second-head bound $G_{L_2}(Z)+E_{B_j,Y_e}(Z)+10a$ for letter $e$ inside $Z$. The remaining segments of this pair of letters must cross out of $Z$ between their endpoints. They use no internal arcs of $C$ or of the complement of $D$ because returns were discarded. Hence the three arc charges are disjoint. Apply the bound at a minimizing trace for the comparison and use address monotonicity and the opposite-change inequality. Including the completed mass gives \eqref{Approximate-Cuts:num} with error at most $60a$.

For \eqref{Approximate-Cuts:reward} use $C\cap T_b$ at empty mask. Its individual penalty is at most $20(q+1)\eta+7\eta$. The outgoing cost is bounded by $G(T_b)$ plus the first-exit mass with tail in $T_b$. Except on capacity at most $5a$ the latter carries $b$. Including trimming and the inactive error gives a loss at most $10a$. Since $60a=L\delta$, both estimates follow.
\end{proof}

\section{Direct signals and address bits}
Consider fixed numbers of row and column laws of mass one on words with bounded alphabets. For each pair suppose we have a coupling supported on specified allowed pairs of words. A forbidden pair of letters in a comparison never occurs in that coupling. Include an equality comparison for each coordinate.

\begin{lemma}\label{Approximate-Cuts:encode}
Let $N\ge2$ bound the total number of coordinates. These conditions can be tested by cut values as follows.
\begin{enumerate}
\item With $O(N)$ terminals there is an unpinned directed graph with all values bounded by a constant.
\item With $O(\log N)$ terminals there is an undirected graph with all values $O(N\log N)$.
\end{enumerate}
A sparsifier of relative error $\epsilon$ yields laws and pair couplings as in Theorem~\ref{Approximate-Cuts:stable}, with error on each forbidden cell and on the component assertion at most $O(\epsilon)$ in the first case and $O(\epsilon N\log N)$ in the second. The constants depend only on the port and alphabet bounds.
\end{lemma}

\begin{proof}\phantomsection\label{Approximate-Cuts:pf:encode}
For a word $x$ in row $r$ and a word $y$ in column $s$ use the network
\[
 P_r\to L_x\to U_x\to V_y\to B_y\to Q_s,\qquad
 U_x\to R_r,\qquad S_s\to V_y .
\]
Index the nodes also by their ports. Use the word masses on $L_xU_x,V_yB_y$, coupling masses on $U_xV_y$, and the incident word mass on the remaining arcs. A row signal forces $L_x$ in for each word of the selected letter, and a column signal forces $B_y$ out. The implication arcs implementing this have the incident word mass. A cut violating a terminal or signal implication can pay the corresponding word arc instead. Formally, delete the priced word arcs for the violations together with all other cut arcs and close forward from the required sources. Each violating arc was on paths using the corresponding word arc, so restoring it cannot create a source-to-target path. Signals on the output side act as targets.

At inactive tags, pay the mass of active row words with $R_r$ absent and active column words with $S_s$ present. Here $P_r$ activates the whole row and omission of $Q_s$ activates the column. With these payments made, whole ports match in pairs by the given couplings, until the smaller side is exhausted. This gives exactly the inactive tests at $c=1$. The tests of one full coordinate simply activate its whole port. At $M_0$ a pair of letter signals with no coupling edge between them has cost zero. Every statement also follows by deleting the indicated arcs for an upper bound and sending their masses along the indicated paths for a lower bound.

For direct signals give every coordinate its own tags. Use arcs from each input tag to the corresponding $L_x$ and from the corresponding $B_y$ to each output tag. All costs are bounded by the sum of the word masses over ports. Selecting all input tags of one row, or omitting all output tags of one column, gives the simultaneous test.

For the second construction use separate address blocks. Give each input coordinate a distinct middle-layer set in the first block and each output coordinate one in the second. Take lower addresses $(E_i,0)$ and upper addresses $(\mathrm{all},F_j)$, meeting at $(E_i,F_j)$. Use one tag per letter per port. Each signal requires its tag and all lower bits, or on the output side omission of its tag and of every bit outside the upper address. Thus at each test and each meeting the active tags on that side select just the requested coordinate. For the simultaneous test use full address on the input side and empty address on the output side.

A conjunction on $I$ uses a gate with incoming arcs of weight $W$ from the bits and an arc of weight $(|I|-1)W$ to a zero pin, where $W$ exceeds the sum of all port masses. Direct its implications to the appropriate word nodes. Reverse arcs and bits for an output gate. With $j$ active bits the gate contributes $W\min(j,|I|-1)$. At a tie leave it inactive. Missing a trigger would cost more than all word arcs. At each address these charges are modular in tags and independent of ports, so the differences in Theorem~\ref{Approximate-Cuts:stable} remove them. In particular they are included in $g,u,v$. No condition on unintended pairs is needed because we use only specified tests.

Total arc capacity is $O(N\log N)$. For every arc of capacity $w$ use undirected edges of that weight between its endpoints and from its tail to the zero pin and its head to the one pin. With pins split the cost is $w(1+2x(1-y))$ for tail and head bits $x,y$. Keep the pins as terminals. Restrict any proposed sparsifier to this slice, subtract the known constant and halve. This gives a represented table with uniform additive error $O(\epsilon N\log N)$ and the same hidden graph. In either model the displayed tests are linear combinations of boundedly many entries, so the theorem applies with $p=1$ and a constant multiple of the additive error. Rational choices allow clearing denominators and subdividing parallel units individually, preserving relative error after rescaling.
\end{proof}

\section{A coded expander}
\begin{proof}[Proof of Theorem~\ref{Approximate-Cuts:fixed}]\phantomsection\label{Approximate-Cuts:pf:fixed}
Take the set $\Omega=(\ZZ/2^d\ZZ)^2$. The permutations
\[
   (x,y)\mapsto(x+2y+b,y),\qquad
   (x,y)\mapsto(x,y+2x+b),\qquad b=0,1
\]
and their inverses give the Margulis--Gabber--Galil expander \cite{gg,hlw}. In particular a set of at most half the vertices sends at least a constant times its size in directed edges to its complement. Each permutation is computed by a linear-size Boolean circuit.

Encode the $2d$ message bits by a binary linear code of length $n=O(d)$ and relative distance $\rho>0$ with a linear-size membership circuit. Take $n=4d$, $n/2$ checks and send four independent uniform incidences from each bit to checks, counting multiplicities modulo two. A support of $j$ ones satisfying all parity checks meets at most $2j$ checks. For $j\le\rho n$ the probability that some such support occurs is at most
\[
 \binom nj\binom{n/2}{2j}(4j/n)^{4j}
       \le (Cj/n)^j .
\]
For small fixed $\rho$ the sum tends to zero, by splitting at $\sqrt n$. Choose an information set and fix excess information bits to zero. The remaining $2d$ positions read the message and the checks take linear total size.

Consider nine blocks of $n$ bits. A linear-size predicate requires the first to encode $\omega$ and each remaining block to encode one of the eight neighbours $\sigma\omega$ in the indicated order. Use Dinur's assignment tester \cite[Definition 2.2 and Corollary 8.4]{dinur}. It produces a constraint graph of size $N=O(d\log^{O(1)}d)$ on the original bits and additional variables over a constant alphabet. Every legal block tuple has an extension satisfying all constraints. For any assignment, the fraction violated is at least an absolute constant times the relative Hamming distance of the original bits from a legal tuple. Only constant soundness at distance $\rho/40$ is needed below.

Use two row copies of the entire assignment. A checking column copies both by coordinate equalities. Compare the first row with this column across every constraint, forbidding pairs that fail it. Use the appropriate variable domains, or forbid invalid diagonal symbols. For each $\sigma$ use another column of $n$ bits, copying the first block of row zero and the $\sigma$ block of row one. There is a solution. Take uniform $\omega$, fix one legal extension per message, and use identical copies in the checking column. The other columns have the same distribution whichever row supplies their block, so the required pair couplings exist.

Apply Lemma~\ref{Approximate-Cuts:encode}. Write $\tau$ for its error bound. Attach a component identifier to each word, with a special value for dummies. Under the first row law the expected fraction of failed constraints is $O(\tau)$. Indeed, in the one coupling to the checking column each constraint fails only if its comparison fails or the copied variable disagrees. Take each original bit domain to be binary from the start, restrict each incident constraint to that domain, and use the same domain in all copies. We use this convention. Consequently, except with probability $O(\tau)$, the block tuple differs from a legal tuple in fewer than $\rho n/4$ places by the tester bound and Markov's inequality.

Decode every block to the nearest codeword, breaking ties deterministically. With probability $1-O(\tau)$ the decoded neighbours in row zero are the stated permutations of its first message. The joint laws of the decoded $\sigma$ block of row zero and the decoded first block of row zero, each taken with its component identifier, differ in total variation by $O(\tau)$. To see this, couple along the chain
\[
 \text{row zero}\ \longrightarrow\ \text{checking column}\
 \longrightarrow\ \text{row one}\ \longrightarrow\
 \text{column for }\sigma\ \longrightarrow\ \text{row zero}.
\]
Glue successive pair couplings by conditional sampling on the full intermediate vertex. The $\sigma$ block travels to the first block with expected Hamming loss $O(\tau n)$ by the letter bounds. With probability $1-O(\tau)$ all component identifiers agree and the loss is below $\rho n/4$. Starting within $\rho n/4$ of a codeword ensures identical decoding at the end.

For the law $\mu(h,\omega)$ of the first message together with its component, we have proved
\[
             \sum_{h,\omega}|\mu(h,\omega)-\mu(h,\sigma\omega)|=O(\tau)
\]
for each generator. If all real components carry at most half the possible messages, integrate the expander boundary bound on the sets $\{\omega:\mu(h,\omega)>t\}$ over $t>0$ for each such $h$. The sum of the displayed differences over generators is at least a positive constant times the total real mass, which is $1-O(\tau)$. This is impossible for sufficiently small constant $\tau$. One component therefore has more than $|\Omega|/2$ distinct messages, each requiring a different vertex. Lemma~\ref{Approximate-Cuts:encode} gives both ranges of the theorem, and the uniform law and its couplings can be taken rational.
\end{proof}

\section{Reading a coordinate by an undirected cut}
\subsection{The cost of changing one bit}
An undirected graph in this section has terminals and vertices indexed by sign words $x\in\{-1,1\}^N$. For each query $i$ prescribe a sign on each terminal. Thus each terminal has a profile in $\{-1,1\}^N$. Write $E_i(y)$ for the cost when vertex $x$ receives sign $y(x)$ and write $\pi_i(x)=x_i$.

\begin{lemma}\label{Approximate-Cuts:bank}
Fix any $\xi>0$. There are constants $h>0$, $C>1$ and an absolute $a>0$ with the following property. For $r,l\ge1$ integers, $m=rl$ sufficiently large and $N\le 2^{am}$ there exist unit vectors $v_i\in\{\pm1/\sqrt m\}^m$ and an undirected graph using at most $r C^l$ terminals such that
\begin{equation}\label{Approximate-Cuts:diaggap}
 E_i(\pi_i)\le C\sqrt r,\qquad
 E_i(y)-E_i(\pi_i)\ \ge\ h\big(\Pr[y(X)\ne X_i]-\xi\big).
\end{equation}
Here $g$ is a standard Gaussian vector in $\RR^m$. Given $g$, the $X_i$ are independent signs with
\[
    z_i=\langle v_i,g\rangle,\quad
    \Pr(X_i=1\mid g)=p(z_i),\quad
    p(z)=\tfrac12(1+[z]_T/T),\qquad [z]_T=\max(-T,\min(z,T)),
\]
for a constant $T\ge 2$. The probability $u=\mathbb E\min(p(z_i),1-p(z_i))$ is at least $1/4$. At either constant terminal assignment, changing the constant labelling on a set of probability $s$ costs at least $hs$. At arbitrary terminal assignments some cut costs at most $C\sqrt r$.
\end{lemma}

\begin{proof}\phantomsection\label{Approximate-Cuts:pf:bank}
Choose independent uniform sign vectors scaled by $1/\sqrt m$. Hoeffding's inequality and a union bound give a choice with
\[
                       |\langle v_i,v_j\rangle|\le 1/2\qquad (i\ne j)
\]
for a sufficiently small absolute $a$. Choose $T\ge2$ with $\Pr(|z_i|\ge T)\le\xi/2$. The assertion about $u$ follows from $\mathbb E|z_i|\le1$.

For each $j$ and word $w$ on the other positions join the two extensions of $w$ by an edge of weight
\[
                  b_j(w)=\mathbb E\big[p'(z_j)\Pr(X_{-j}=w\mid g)\big].
\]
Write $\Delta_j y(w)=y(w,+)-y(w,-)$. The internal cost is $\tfrac12\sum_{j,w} b_j(w)|\Delta_j y(w)|$. We first consider adding the linear term $-\mathbb E[z_i y(X)]$. Gaussian integration by parts gives
\begin{equation}\label{Approximate-Cuts:ibp}
      \mathbb E[z_i y(X)]
         =\sum_{j,w}\langle v_i,v_j\rangle b_j(w)\Delta_j y(w).
\end{equation}
Indeed the conditional expectation of $y$ is multilinear in the conditional probabilities. Its derivative in the $j$th probability is the conditional average of the difference along the $j$th edges. Apply the directional derivative in direction $v_i$ and integrate. The function of $g$ is bounded and Lipschitz for each finite $N$, and the two breakpoints of $p$ occur on null sets.

For $j\ne i$ the combined term is nonnegative and vanishes at $\pi_i$. For $j=i$ its excess above the cost at $\pi_i$ is
\[
                   b_i(w)\big(\tfrac12|\Delta_i y|-\Delta_i y+1\big).
\]
The expression in parentheses is $0,1,4$ for differences $2,0,-2$, respectively. It dominates the number of wrong endpoints as in Figure~\ref{Approximate-Cuts:fibrepic}. Their conditional error probability is at most that number. Since $p'(z)=\ind_{\{|z|<T\}}/(2T)$ almost everywhere, the excess summed over all edges is at least
\[
                 \frac1{2T}\big(\Pr[y(X)\ne X_i]-\xi/2\big).
\]
Put $h=1/(2T)$.

\smallskip\noindent\textit{Realizing the linear term with few terminals.}
Separate the $m$ coordinates into $r$ blocks of length $l$. Write $s_i=\sqrt m\,v_i$ and
\[
        Z_{it}=l^{-1/2}\sum_{j\text{ in block }t}s_{ij}g_j,\qquad
        z_i=r^{-1/2}\sum_{t=1}^r Z_{it}.
\]
We approximate $Z_{it}$ by a bounded function $U_{it}$ of a finite alphabet. Take an odd scalar quantizer $Q$ of finite range, obtained by symmetric truncation and rounding, and put
\[
 U_{it}=\left[l^{-1/2}\sum_{j\text{ in block }t}s_{ij}Q(g_j)\right]_B .
\]
For any fixed $\eta>0$ one can choose $B\ge1$ and $Q$ independently of $r,l$ so that $\|U_{it}-Z_{it}\|_2\le\eta$. First clip the standard normal $Z_{it}$ at $B$ with error at most $\eta/2$. Before clipping, the error caused by quantization has norm $\|Q(g_1)-g_1\|_2$ by centring and independence. Clipping is $1$-Lipschitz. The block errors are themselves independent and centred, so
\[
        \left\|r^{-1/2}\sum_t U_{it}-z_i\right\|_2\le\eta .
\]
This last estimate is why no finer rounding is needed as the number of blocks grows.

Draw a uniform block $J$ and an independent uniform threshold in $[-B,B]$, independently of $g,X$. Let $A_i$ be $+1$ if $U_{iJ}$ is at least the threshold and $-1$ otherwise. Given the block and its quantized Gaussian coordinates there are at most $2^l$ distinct projected values, hence at most $2^l+1$ profiles. Use a terminal for every possible profile $A$, and join it to $x$ with weight
\[
                         2B\sqrt r\Pr(A, X=x),
\]
where the probability specifies that profile and word. The number of terminals is at most $r|\operatorname{range} Q|^l(2^l+1)$. At query $i$ the added cost is
\[
 B\sqrt r-B\sqrt r\,\mathbb E[A_i y(X)]
       = B\sqrt r-\mathbb E\left[y(X)r^{-1/2}\sum_t U_{it}\right].
\]
Thus the linear term has error at most $\eta$ uniformly over all cuts, apart from a constant. Taking $\eta\le h\xi/4$ proves \eqref{Approximate-Cuts:diaggap}. Only the $i$th internal edges cross $\pi_i$ and their weights sum to at most $h$. The terminal edges have total weight $2B\sqrt r$ and weight $2B\sqrt r\Pr(X=x)$ incident to each $x$. This proves the remaining bounds by taking $C$ large enough.
\end{proof}

\subsection{Two copies for each letter}
Return to the laws of Lemma~\ref{Approximate-Cuts:encode}. We describe the cost of testing them using ordinary undirected edges. The alphabet and the number of ports are fixed. In particular the next constants are independent of the lengths of the words.

\begin{lemma}\label{Approximate-Cuts:signal}
For every $\tau>0$ there are $C_1>1$, $\kappa>0$ and $a>0$ such that, with $r,l$ as above and at most $2^{arl}$ coordinates in total, one can use at most $r C_1^l$ terminals in an undirected graph of maximum terminal cut value at most $C_1\sqrt r$. There is a list of $O(1)$ masks per coordinate and per specified comparison such that any represented table within $\kappa$ on these masks yields laws of mass one as in Theorem~\ref{Approximate-Cuts:stable}. Each forbidden cell has mass at most $\tau$, and each coupling pairs real vertices in the same component except on mass at most $\tau$. The masks have two terminals fixed on opposite sides.
\end{lemma}

\begin{proof}\phantomsection\label{Approximate-Cuts:pf:signal}
Use one pair of disjoint copies of Lemma~\ref{Approximate-Cuts:bank} for each letter of each port, repeated $R$ times. On the row side an inactive copy has all terminals at $-1$, interpreted as bit zero. To test letter $b$ at position $i$, set all copies for that letter to query $i$. This selects a set of terminals. The sets for different letters are disjoint. On the column side reverse all bits, so that testing a letter omits a set of terminals. One may include isolated dummy terminals with the all-plus profile to ensure nonempty sets.

\smallskip\noindent\textit{Attaching the words.}
Draw a word $w$ at a port from its prescribed law. For a given pair of copies draw $g$ independently and use $g,-g$ to produce $X,X'$ respectively. At each position $i$ their conditional probabilities of a plus sign are $p=p(z_i)$ and $1-p$. Couple these two signs by the following rule, independently at different positions given $g,w$.
\[
\begin{array}{c|cccc}
 & ++ & +- & -+ & --\\\hline
 w_i\ne b &0&p&1-p&0\\
 w_i=b &v&p-v&1-p-v&v
\end{array}
\qquad v=\min(p,1-p).
\]
Both marginals are the required word law of Lemma~\ref{Approximate-Cuts:bank} even conditional on $w$. Draw the pairs independently for all letters and repetitions given $w$. Adjoin their sign vectors to $w$ to form a finite atom $\alpha$, integrating out the Gaussian variables. Extend each original pair coupling by sampling these additions independently given its two words.

When the copies carry the intended cuts, two plus signs at position $i$ certify $w_i=b$. Conversely, conditional on such a word the probability of missing this certificate in all $R$ trials is $(1-u)^R\le(3/4)^R$. The certification is needed separately at each tested position. Taking a union over the positions here would lose the fixed-error bound.

\smallskip\noindent\textit{Connecting the copies to the graph.}
Use the word network of Lemma~\ref{Approximate-Cuts:encode} with the new atoms. For each row atom $\alpha$ of mass $m_\alpha$ and each letter and repetition, add a gate with two incoming arcs of capacity $2m_\alpha$ from the vertices $X,X'$ specified by $\alpha$ in that pair of copies. Give it an arc of capacity $2m_\alpha$ to a zero pin and an arc of capacity $m_\alpha$ to $L_\alpha$. Reverse arcs and bits at the column end, using $B_\alpha$ and a one pin. At fixed inputs with $j$ plus signs the gate costs
\[
              2m_\alpha\min(j,1)
              +m_\alpha\ind_{\{j=2\}}\ind_{\{L_\alpha=0\}}
\]
after minimization, in row notation. Thus two plus signs activate the word with precisely the penalty of its priced word arc. Repeated activation still costs at most one such arc, by cutting it. Only these gates and the word network are directed. Replace each of their arcs by the three undirected edges in Lemma~\ref{Approximate-Cuts:encode}, now of half the arc capacity. On the split slice this adds a constant. The total directed capacity is bounded solely in terms of $R$, the alphabet and the ports.

Multiply the undirected graphs of Lemma~\ref{Approximate-Cuts:bank} by $4/h$. At any one copy a change of its labelling on mass $s$ can save at most $2s$ in the directed part, since the marginal of its incident atoms is precisely the prescribed law of $X$. Returning that copy to its intended labelling therefore costs at most $4\xi$ extra by \eqref{Approximate-Cuts:diaggap}, with no loss for the constant settings. This comparison keeps the gate bits fixed and works for every choice of the other cuts. With $J_0$ copies, the minimum is within $4J_0\xi$ of the minimum requiring all intended labellings.

\smallskip\noindent\textit{Checking the measured values.}
At those labellings the split constant, the terminal and internal edges of the copies and the first terms of the gate costs give a constant plus separate charges for the tested letters. The remaining minimum is the word cost. With inactive tags it gives $h(H)$ of Lemma~\ref{Approximate-Cuts:encode}, using $h(H)$ here for the port template. For row tests at $M$ and column tests at $0$ it vanishes, giving the required additivity. At $M_0$ a single side costs zero. Two forbidden letters also cost zero there, since every triggered atom has the requested letter and there is no coupling edge between the two activated sets.

The full input group activates mass at least $1-(3/4)^R$ of the row. At $\{P_r\}$ the row is already active, so the word cost is one. Whenever $Q_s$ is absent, send the activated mass to that column through the given coupling. This proves the required lower bound with loss $(3/4)^R$. The column check is the reversal. For simultaneous tests select every terminal of all copies in the row, or omit every such terminal in the column. The constant labellings activate all words in that port. Their copy and gate costs cancel with their own one-sided normalizations.

The total value on any terminal assignment is $O(\sqrt r)$ by taking constant labellings in the copies and bounding all remaining edges by their total weight. Apply Theorem~\ref{Approximate-Cuts:stable} with no addresses and $p=1$. Each test uses boundedly many table entries, so we may take
\[
                 \delta=20\big((3/4)^R+4J_0\xi+\kappa\big).
\]
Choose first $R$, then $\xi$ and $\kappa$ so that $(L+1)\delta\le\tau$. The number of copies is fixed before choosing $\xi$. Absorbing these constants and the extra terminals into $C_1$ gives the lemma.
\end{proof}

We record three features of the construction for use with linear inequalities. All hold with arbitrarily small fixed tolerance $\nu>0$, by the same choices of $R,\xi$ with smaller constants. First, for a single input letter $b$ the number $t(X_b,0,0)$ differs from the prescribed probability of that letter by at most $\nu$. At the empty mask the triggered mass is paid privately, and the chance of missing a trigger on the desired letter is at most $(3/4)^R$. For a group of letters the classes are disjoint, so their charges add at this mask as well as at $M$. The reversed assertion holds for columns. Second, the full group on a row has the same normalized values as adjoining $P_r$ at \emph{every} port mask up to $\nu$. To make up the missing words pay their priced arcs, of total mass at most $(3/4)^R$. Reversing gives the deletion of $Q_s$ for columns. In these statements the error $4J_0\xi$ is allowed for every value in a difference.

Third, the list of masks is independent of the solution, and can be written in polynomial time for $rl=O(\log N)$ and $N$ coordinates. Choose the sign vectors greedily by enumerating all signs, since the same tail estimate excludes a fraction at most $2\exp(-m/8)$ for each earlier vector. Use a fixed rational grid for $Q$. For each block and grid vector list all threshold profiles of the untruncated sums by sorting integral multiples of the mesh. Include the two constant profiles. Clipping introduces no new ordering. Keep unused terminals isolated. This fixes the tests without evaluating a single Gaussian integral. In particular a specified list of $N$ positions can be handled with $O(N^\alpha)$ terminals for any fixed $\alpha>0$, by fixing $r$ sufficiently large and then taking $l=\lceil(\log N)/(ar)\rceil$ for large $N$. The cost bound in that case is constant in $N$.

\subsection{The number of terminals}
\begin{proof}[Proof of Theorem~\ref{Approximate-Cuts:gauss}]\phantomsection\label{Approximate-Cuts:pf:gauss}
Take the coded expander tests in the proof of Theorem~\ref{Approximate-Cuts:fixed}. Their soundness argument gives a constant $\tau>0$ such that the conclusions of Lemma~\ref{Approximate-Cuts:signal} force more than $2^{2d-1}$ vertices in one component. Only a constant number of ports and a constant alphabet are used. The number of coordinates and comparisons is $O(d\log^{O(1)} d)$. For $m=rl$ take $d=\lfloor 2^{am/2}\rfloor$, so this number is at most $2^{am}$ for large $m$. Any graph matching the specified cut values within $\kappa$ has the asserted component. In particular this applies to directed representations of the restricted table. A relative error $\epsilon$ suffices if $\epsilon C_1\sqrt r\le\kappa/2$.

Increase $C_1$ to at least two. Choose a small constant $\theta>0$ with $\theta\le C_1^{-2}$ and $C_1\sqrt\theta\le\kappa/2$. Put
\[
 r=\lfloor\theta\min(k,\epsilon^{-2})\rfloor,\qquad
 l=\lfloor\log_{C_1}(k/r)\rfloor .
\]
Take $\epsilon_0$ sufficiently small and $k$ sufficiently large that the first floor loses at most a factor two. The second does too. We have $r C_1^l\le k$. If $k\epsilon^2\le1$ then $rl=\Omega(k)$, while otherwise
\[
                   rl=\Omega\big(\epsilon^{-2}\log(1+k\epsilon^2)\big).
\]
In both cases $rl$ tends to infinity uniformly. Pad by isolated terminals, fixing their bits in the tests. This gives the claimed exponent.

The graph is finite. Perturb its weights to nonnegative rationals with total absolute error at most $\kappa/8$ and take $\epsilon_0\le1$. Every cut changes by at most this amount, so a relative approximation to the perturbed graph is still within $\kappa$ of the original tests. Clear denominators and realize each unit by a separate two-edge path. Each path contributes one precisely when its ends disagree, after minimizing over its internal vertex. This gives simple unweighted inputs.

The undirected cone is pointed and polyhedral. Indeed merging vertices of identical membership in one chosen optimal cut per mask bounds the number of vertices, and fixing the minimizing cuts gives a finite union of polyhedral cones closed under addition in aggregate. If every extreme summand had a relative approximation with smaller components, adding these approximations on disjoint hidden vertex sets would preserve both the error and the component bound. The demand assertion follows from Corollary~\ref{Approximate-Cuts:flows}.
\end{proof}

\section{The sharp double logarithm}
\begin{proof}[Proof of Theorem~\ref{Approximate-Cuts:approx}]\phantomsection\label{Approximate-Cuts:pf:approx}
Use the middle-layer table of \hyperref[part-Mimicking]{Part~I, Sections 4--6}. We recall the parameters needed for the error bound. On $k=m+O(1)$ terminals its two row words have $d=\Theta(b_m)$ positions. Every column copies row zero. From row one the columns copy, respectively, the word itself, the word with one fixed bit flipped, and its images under the position permutations exchanging the ends of each of a bounded number of matchings. Their union is connected. Each position may be read several times, with all copies compared to the same position in an identity column. There are $O(d)$ tests of bounded alphabet and only polynomially many gates in $d$. The exact construction uses mass $64$ per port. The split-pin table has magnitude polynomial in $d$, so a relative error $\epsilon$ perturbs all normalized tests by at most $d^{O(1)}\epsilon$.

Apply Theorem~\ref{Approximate-Cuts:stable} with $p=O(d)$ and normalize masses to one. In any one pair coupling all required bit equalities and component identities hold simultaneously outside mass $d^{O(1)}\epsilon$, by a union bound. In particular the copies agree to this accuracy in the row law itself by their common identity comparison. Keeping the component identifier, the first row law thus differs in total variation from each permuted or flipped law by at most $d^{O(1)}\epsilon$. This follows by comparing both rows to the identity column and then to the indicated column, using the triangle inequality.

A path of length at most $d-1$ in the matching graph moves the flipped bit to any position by a product of matching permutations. Conjugating gives any single flip, hence every translation of the Boolean cube in $O(d^2)$ operations. Averaging over translations puts the law within $d^{O(1)}\epsilon$ of the product of its component marginal and the uniform law. For $C$ sufficiently large this tends to zero at $\epsilon=2^{-Ck}$. Dummy mass tends to zero too. Some real component must therefore support $(1-o(1))2^d$ words, by testing the support in each fibre. Padding with isolated terminals gives every large $k$. The rational construction gives simple unweighted inputs by rescaling and subdivision.

The cone of undirected tables is polyhedral and pointed \cite{bao} and \hyperref[part-Mimicking]{Part~I}. If every extreme summand admitted an approximation with smaller components, summing the approximations using disjoint hidden sets would preserve the relative error and the component bound. Finally the exact upper bound $2^{O(b_k)}$ of \hyperref[part-Mimicking]{Part~I} suffices at any error. Stirling's formula gives the assertion.
\end{proof}

\section{Treewidth without a bound on the number of vertices}
We now measure the treewidth of the graph left after deleting all terminals and pins, forgetting directions. A tree decomposition assigns a bag of vertices to each node of a tree. The bags containing a vertex form a nonempty connected subtree and the endpoints of each edge share a bag. The width is the largest bag size minus one, minimized over decompositions.

\begin{maintheorem}\label{Approximate-Cuts:width}
The lower bounds in Theorems~\ref{Approximate-Cuts:gauss}, \ref{Approximate-Cuts:approx} and~\ref{Approximate-Cuts:fixed} hold for treewidth, with possibly different absolute constants. In the range of Theorem~\ref{Approximate-Cuts:approx} the worst minimum treewidth therefore has double logarithm $k-\frac12\log k+O(1)$.
\end{maintheorem}

A vertex separator in an arbitrarily large graph can leave many copies of the entire set of messages on both sides. We use a reversible walk whose steps follow paths of the couplings. A tree decomposition makes some bag predictable from the starting point of the walk. Expansion on the messages prevents this prediction.

\subsection{A separator in a reversible walk}
Consider a stationary reversible Markov chain of finite state space. Locate each state at a vertex of a finite graph. Decorate each step by a random walk in the graph between the two locations, allowing a single vertex. Conditional on the states the decorations are independent, with a law depending on the ordered pair, reversed for the reversed pair. Time counts steps of the chain. A block includes both endpoints and all its decorations.

\begin{lemma}\label{Approximate-Cuts:late}
For any tree decomposition and any integer $t\ge1$, one can choose a bag for each starting state so that with probability at least $1/200$ the walk visits the chosen bag in the block from time $t$ to time $3t$.
\end{lemma}
\begin{proof}\phantomsection\label{Approximate-Cuts:pf:late}
Suppose the best probability is $\beta$. It bounds the success probability even if the bag is chosen randomly using the past, because past and future are conditionally independent given the starting state. It also applies in reverse time.

Root the decomposition and give a bag height minus its depth. The bags meeting a block form a connected subtree, so there is a unique highest bag. Denote the maximum heights in four consecutive blocks of length $t$ by $A,B,C,D$. From the state at the beginning of $B$, the top bag of its location is known. All higher levels reached by the growing block are reached through the corresponding ancestors of this bag.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\foreach \x/\lab/\col in {0/A/black,3/B/MidnightBlue,6/C/BrickRed,9/D/black}{
 \fill[\col!6] (\x,0) rectangle ++(3,1.03);
 \node[text=\col] at (\x+1.5,.52) {$\lab$};}
\draw[->] (0,0)--(12.45,0);
\foreach \x/\lab in {0/{-t},3/0,6/t,9/{2t},12/{3t}}{
 \draw (\x,.08)--(\x,-.08) node[below] {$\lab$};}
\draw[MidnightBlue,->,thick] (1.5,1.17) to[bend left=24] node[above]{choose height $A+1$} (5.8,1.17);
\draw[BrickRed,|-|,thick] (6,1.27)--(12,1.27) node[midway,above]{late visits};
\end{tikzpicture}
\caption{The past supplies a threshold. If $B\le A$ and a later block rises above $A$, the walk has to visit the indicated ancestor during the last two blocks.}\label{Approximate-Cuts:timefig}
\end{figure}

Consequently $\Pr(B\le A,\max(C,D)>A)\le\beta$. When the indicated ancestor does not exist the event is impossible. By reversibility and stationarity, $A$ and $D$ are interchangeable, as are $A$ and $B$. If $p_x$ denotes the conditional height distribution of a block from state $x$, the probability $\Pr(A=B)$ is $\mathbb E\|p_x\|_2^2$ by conditioning on the shared state. On conditioning at the two ends of the intervening blocks, $\Pr(A=D)=\mathbb E\langle p_x,p_y\rangle\le\mathbb E\|p_x\|_2^2$. Thus $\Pr(B>A)\le\Pr(D>A)$. Subtract the common event that both exceed $A$. This gives
\[
 \Pr(B>A,\ D\le A)\le\Pr(B\le A,\ D>A)\le\beta .
\]
It follows that $\Pr(\max(B,C)>A\ge D)\le2\beta$. Reverse the argument and add to obtain
\[
            \Pr(\max(B,C)>\max(A,D))\le4\beta .                 \tag{*}
\]
The same argument on three blocks gives $\Pr(B>\max(A,C))\le2\beta$, since in that case $C$ takes the place of $D$ in the subtraction.

Set $q=\Pr(B=C)$. On $B=C$ and $A\ge C$, start from the common endpoint of $B,C$ and run backwards. Use $C$ to predict the ancestor at height $C$, or its parent. If $A=C$, the same highest bag is visited in $A$, by connectedness. If $A>C$, its parent is visited in $A$. Thus this event costs at most $2\beta$. The same bound holds with $D$ in place of $A$. All remaining ties $B=C$ are counted in $(*)$, so $q\le8\beta$.

Break ties by independent uniform priorities on the blocks, using lexicographic order. Given the middle block $B$, including its priority and end states, the two neighbouring blocks are independent. The conditional probabilities $U,V$ of beating the left and right neighbours respectively each have the uniform distribution on $[0,1]$ before conditioning. Indeed, given the left endpoint the two compared heights are independent with the same law, and the priority makes the conditional rank uniform. The right endpoint works identically. Thus the probability of a middle maximum with ties broken is $\mathbb E[UV]\ge1/6$, by $\mathbb E[(U+V-1)^2]\ge0$. Removing ties gives $1/6-2q\le2\beta$, which proves the lemma.
\end{proof}

\subsection{An obstruction from labelled paths}
The next argument allows errors in the couplings. Let $\Omega$ be a finite set with a symmetric stochastic matrix $P$. Let a set of states of weights $\nu_x>0$, of sum one, have labels $a(x)\in\Omega$. Suppose $T$ is a nonnegative substochastic kernel reversible for $\nu$, with
\[
 \langle 1,T1\rangle_\nu\ge 1-\zeta,\qquad
             \sum_{y:a(y)=j}T(x,y)\le P(a(x),j).
\]
Each positive transition has a path as above. Assume each graph vertex $v$ has a list of at most $b$ labels containing the starting label of every transition whose path visits $v$, in either direction.

\begin{lemma}\label{Approximate-Cuts:spread}
If $0\le\zeta<1$ and a decomposition has bags of size at most $w$, then for every integer $t\ge1$,
\[
 \frac1{200}\ \le\ (2t+1)(1-\zeta)^{-3t}
   \sqrt{\max_{i,\ t\le j\le 3t,\ |U|\le bw}P^j(i,U)} .
\]
\end{lemma}
\begin{proof}\phantomsection\label{Approximate-Cuts:pf:spread}
Take a nonnegative top eigenfunction $\phi$ of $T$ with $\|\phi\|_{2,\nu}=1$. Its eigenvalue $\lambda$ is at least $1-\zeta$ by the constant test. On its positive support take the stochastic kernel $T(x,y)\phi(y)/(\lambda\phi(x))$. This is reversible with stationary probabilities $\nu_x\phi(x)^2$. Use the same paths conditionally.

Choose the bags of Lemma~\ref{Approximate-Cuts:late}. A visit on step $j$ to $j+1$ implies that the label at $j$ lies in the union $U_x$ of the lists in the bag chosen at starting state $x$. Write $p$ for the maximum under the square root. By iteration of label domination,
$\sum_{y:a(y)\in U_x}T^j(x,y)\le p$.
Under the stationary stochastic walk the probability of this label event is
\[
 \lambda^{-j}\sum_{x,y}\nu_x T^j(x,y)\phi(x)\phi(y)\ind_{\{a(y)\in U_x\}}
       \le\lambda^{-j}\sqrt p .
\]
Indeed use Cauchy--Schwarz, the row bound with $\phi(x)^2$, and $\nu T^j\le\nu$ with $\phi(y)^2$. Sum over the late steps, including the endpoint if necessary.
\end{proof}

\subsection{Decoding along an entire path}
Consider the paths retained in the proof of Theorem~\ref{Approximate-Cuts:stable} before the arbitrary completion. For a fixed equality comparison, after relabelling, one can assign a letter to \emph{each hidden vertex} such that, outside mass $O(L\delta)$, every vertex on the path has the common letter of its ends. The assignment can depend on the comparison.

Indeed for this comparison temporarily refine both ends as in Section~3. For each $b$ use the intersection of its off-diagonal minimizing traces $Z_{be}$ over $e\ne b$. Assign $b$ at a vertex belonging to this intersection alone. Ignore paths whose endpoints lack unique refined readings, paths crossing out of one of the traces, and the completed mass. The estimates of Section~3 apply also to refined readings. A unique original reading agrees with any refined reading because refinement shrinks each input set and enlarges each excluded output set. If the ends read $b$, the starting vertex lies in all $Z_{be}$, and the final vertex is outside all $Z_{eb}$ for $e\ne b$. Since none of these traces is left, every intermediate vertex belongs to the prescribed intersection and to no other. The traces also exclude unequal endpoint readings. For a one-letter alphabet assign the sole letter everywhere.

\begin{proof}[Proof of Theorem~\ref{Approximate-Cuts:width}]\phantomsection\label{Approximate-Cuts:pf:width}
Use the construction of Section~5. The states are the vertices of row zero of positive mass, with the row measure and the decoded first message. For each generator $s$ glue the pair couplings in the order used there, including the actual paths in the hidden graph. The end marginal equals the starting marginal. Discard the exceptional transitions as follows.
\begin{itemize}
\item Require the first row tuple to be within $\rho n/4$ of its legal tuple, and every segment to be retained.
\item Along the four segments transport block $s$ to block zero as in Section~5. For each segment, count as errors the positions for which decoding along the entire segment fails. Require their sum over all segments to be below $\rho n/4$.
\end{itemize}
Only $O(\tau)$ probability is lost. For the second condition the expected sum is $O(\tau n)$ by the preceding argument and the segment marginals. The endpoint label is $s$ applied to the initial label. At each vertex of the concatenation decode the vector of letters for its segment by nearest codeword. It gives the same transformed label throughout, by summing all errors including the initial distance. Each vertex therefore needs only a constant list, allowing all choices of generator, segment and direction and applying the inverse permutation for the initial label.

Average the retained transition masses over generators and symmetrize by averaging with their reversals. Divide by the initial weights to obtain a reversible substochastic matrix. Mix equally with holding, using paths of one vertex and including the state's own label in its list. One may delete the dummy before normalizing the real weights, since only retained paths are used. This gives the hypotheses of Lemma~\ref{Approximate-Cuts:spread} with $\zeta=O(\tau)$ and $P$ the lazy expander walk. A state here is a vertex at a single port, so there is at most one holding label per location.

Put $M=|\Omega|=2^{2d}$. For $t=\lceil C\log M\rceil$ with fixed sufficiently large $C$ we have $P^j(i,U)\le |U|/M+M^{-1}$ for $j\ge t$, by the spectral gap. With $w\le\sqrt M$ the right side of Lemma~\ref{Approximate-Cuts:spread} tends to zero if $\tau$ is sufficiently small. This proves the treewidth bound in Theorem~\ref{Approximate-Cuts:fixed} and, by the parameter choice in Section~6, in Theorem~\ref{Approximate-Cuts:gauss}.

For Section~7 take the same four segments, using the identity column in place of the checking column. Require all equalities, including the repeated position identifications, to hold along the corresponding paths. The total exceptional probability is $d^{O(1)}\epsilon$. Each segment carries a full word in an indicated permutation or flip, so the same constant list bound holds. On the $2^d$ words the lazy walk generated by the matchings and the flip has inverse spectral gap polynomial in $d$. Indeed write any translation as a product of $O(d^2)$ generators, telescope a function along that product and apply Cauchy--Schwarz. Each intermediate permutation preserves uniform measure, so averaging the squared difference over uniform translations bounds twice the variance by $O(d^4)$ times the Dirichlet form. Thus a polynomial $t$ gives the same mixing estimate. Choose $C$ in $\epsilon\le2^{-Ck}$ large enough that $\zeta t=o(1)$. Lemma~\ref{Approximate-Cuts:spread} again excludes $w\le\sqrt M$ with $M=2^d$.

All uses of extreme rays remain valid, since treewidth of disjoint unions is the maximum of their treewidths. The graph constructions and the unweighted reductions are unchanged. The upper bound follows from the vertex bound.
\end{proof}

\section{Terminal demands}
For a network $G$ let $\mathcal F(G)$ be its downward closed set of simultaneously routable fractional terminal demands, with ordered pairs in the directed case. Quality $1+\epsilon$ means
$\mathcal F(G)\subseteq\mathcal F(G')\subseteq(1+\epsilon)\mathcal F(G)$,
allowing an initial rescaling. Exact flow sparsification can require unbounded order already at six terminals \cite{km}. Lower bounds with a positive error permit a separate comparison with results for contractions \cite{cty}.

\begin{corollary}\label{Approximate-Cuts:flows}
The treewidth and component lower bounds of Theorems~\ref{Approximate-Cuts:gauss}, \ref{Approximate-Cuts:approx} and~\ref{Approximate-Cuts:fixed} hold for arbitrary multicommodity flow sparsifiers in the corresponding graph models at the same qualities. For each fixed $D$ some fixed positive error forces a component with at least $2^{k^D}$ vertices.
\end{corollary}
\begin{proof}\phantomsection\label{Approximate-Cuts:pf:flows}
For a terminal subset $H$ maximize the sum of demands from $H$ to its complement over $\mathcal F(G)$. Every separating cut bounds this sum. Conversely attach a supersource to the terminals in $H$ and a supersink to the others. A maximum flow decomposes into paths furnishing a demand of this total value. If paths are required to have no internal terminals, truncate each path at its first terminal outside $H$ and start it at the preceding terminal in $H$. Thus the maximum equals the cut value. The two inclusions imply the required cut bounds. In the extreme-ray assertion use any graph realizing the hard cut ray.
\end{proof}

\section{How many projections can the terminals encode?}
The number of queries in Lemma~\ref{Approximate-Cuts:bank} is optimal in order of its logarithm for representing the Gaussian linear term by terminal edges. We can allow the edge weights to depend arbitrarily on the entire word. This converse concerns the mechanism of \eqref{Approximate-Cuts:ibp}. It leaves open the size of arbitrary sparsifiers.

\begin{theorem}\label{Approximate-Cuts:budget}
Use the Gaussian law of Lemma~\ref{Approximate-Cuts:bank} with $T$ fixed and $|\langle v_i,v_j\rangle|\le1/2$ for $i\ne j$. Let $a_1,\ldots,a_k\in[-1,1]^N$ be fixed. Suppose there are real coefficients $w_t(X)$ with $\mathbb E\sum_t|w_t(X)|\le A$, $A\ge1$, and
\[
 \mathbb E\left|\mathbb E[z_i\mid X]-\sum_{t=1}^k w_t(X)a_{t,i}\right|\le\eta
                   \quad (1\le i\le N).
\]
For sufficiently small constant $\eta$ depending only on $T$,
\[
                   \log N=O_T\big(A^2\log(1+k/A^2)\big).
\]
In particular this applies to uniform additive approximation of the linear term against \emph{all} sign labellings $y$ by edges of total weight $2A$ to $k$ terminals, up to query-dependent constants.
\end{theorem}

\begin{proof}\phantomsection\label{Approximate-Cuts:pf:budget}
Put $Z_i=\mathbb E[z_i\mid X]$. For $i\ne j$,
\[
 \mathbb E|Z_i-Z_j|\ge \mathbb E[X_i(z_i-z_j)]
    =(1-\langle v_i,v_j\rangle)\mathbb E[z_i[z_i]_T/T]\ge b_T>0.
\]
All these conditional means have second moment at most one.

We compress the list of coefficients to an unordered sample. Set $L=K A$ for a large fixed $K$. Where $\sum|w_t|>L$ send a single exceptional message and predict zero. This event has probability at most $1/K$, so each $Z_i$ loses at most $1/\sqrt K$ in mean absolute error there. Else draw $s=\lceil K^2 L^2\rceil$ independent vectors given $X$, using $\operatorname{sign}(w_t)a_t$ with probability $|w_t|/L$ and zero with the leftover probability. Send just their counts as a message $J$. The prediction $\widehat Z$ is $L$ times the sample mean. The sampling error per coordinate is at most $L/\sqrt s$ in mean absolute value. Thus
\[
 \mathbb E|Z_i-\widehat Z_i|\le\eta+K^{-1/2}+K^{-1}<b_T/8
\]
by fixing $K$ large and $\eta$ small. The message takes at most $1+\binom{2k+s}{s}$ values.

Put $U=\mathbb E[g\mid J]$ and $V=\mathbb E[UU^\top]$. Since $J$ is drawn from $X$ with independent coins, the sign of $\widehat Z_i-\widehat Z_j$ has correlation at least $b_T/2$ with $z_i-z_j$. Indeed a wrong sign loses at most twice the absolute error in the predicted difference when paired with $Z_i-Z_j$. Consequently
\[
 (v_i-v_j)^\top V(v_i-v_j)\ge b_T^2/4 .
\]
We have $0\preceq V\preceq I$ and $\operatorname{tr}V\le2H(J)$, where entropy uses natural logarithms. For the trace bound, on a message of probability $p$ and conditional mean $u$, Jensen gives
$p\exp(\|u\|^2)\le\mathbb E\exp(\langle u,g\rangle)=\exp(\|u\|^2/2)$.
Average the resulting bound on $\|u\|^2$.

On the span of eigenvectors with eigenvalues at least $b_T^2/32$, the projected $v_i$ are separated by at least $b_T/\sqrt8$, since the discarded quadratic form is at most $4b_T^2/32$ on their differences. The dimension is $O_T(H(J))$, so packing disjoint balls gives $\log N=O_T(H(J))$. For $k\ge A^2$ use $\binom{2k+s}{s}\le(e(2k+s)/s)^s$ in the message count. For $k<A^2$ use a direct packing argument. In $L^1$ of the law of $X$, the functions $\sum_t w_t a_{t,i}$ lie in a space of dimension at most $k$, have norms at most $1+\eta$, and are separated by at least $b_T-2\eta$. Volume comparison gives $\log N=O_T(k)$ directly.

Finally, edges of weights $c_{xt}$ contribute a constant minus $\mathbb E[y(X)\sum_t w_t(X)a_{t,i}]$ with $w_t(x)=c_{xt}/(2\Pr[X=x])$ on the support. Test both $y$ and $-y$ to eliminate constants and maximize against the sign of the discrepancy. This gives precisely the hypothesis.
\end{proof}

For $A$ of order $\sqrt r$ and $k$ of order $r C^l$ this bound is $O(rl)$. Lemma~\ref{Approximate-Cuts:bank} attains $\log N=\Omega(rl)$, decreasing the projection error there if needed. In particular a fixed total terminal weight in this construction permits only polynomially many queries.

\subsection{A common obstruction against every graph of bounded treewidth}

A comparison on a finite graph assigns a nonconstant monotone Boolean function to every vertex, using the coordinate projections at the terminals. Given two input laws $P,R$, ask for a joint bit law on the vertices whose terminal marginal is $R$ and whose disagreement probability on each edge is at most the disagreement probability of its two assigned functions under $P$. The graph may contain arbitrarily many copies of any function. The law is allowed to depend on the entire labelled graph.

\begin{theorem}\label{Approximate-Cuts:treewitness}
For every fixed $D>0$ there is $\epsilon>0$ such that for all large $k$ an extreme undirected cut table $f$ admits two input laws $P,R$ with
\[
                \mathbb E_R f>(1+\epsilon)\mathbb E_P f
\]
which pass the comparison on \emph{every} labelled graph of hidden treewidth at most $2^{k^D}$, of arbitrary order. At $\epsilon=2^{-Ck}$ one can allow treewidth $2^{c b_k}$ for absolute $c,C>0$.
\end{theorem}
\begin{proof}\phantomsection\label{Approximate-Cuts:pf:treewitness}
More generally suppose $f\ne0$ is an undirected cut table admitting no quality $1+2\epsilon$ representation of hidden treewidth at most $w$. Put $m=\min_{f(x)>0}f(x)$, $N=2^k$ and
\[
            \delta=\frac{\epsilon m}{4(N+1)(1+\epsilon)} .
\]
No graph of this width can have table $h$ satisfying
\[
          f-\delta\le h\le (1+\epsilon)f+\delta .
\]
Indeed delete the edges crossing a chosen minimum shore at each zero of $f$. At most $N\delta$ total capacity is removed. All prescribed zeros are now exact and every positive entry is at least $(1-(N+1)\delta/m)f(x)$. Dividing capacities by this factor gives quality at most $1+2\epsilon$ and preserves the width bound.

Take any finite list of labelled graphs of width at most $w$. Form their disjoint union with corresponding terminals identified. Hidden treewidth stays at most $w$. For nonnegative edge weights the lower constraints on every assignment and the upper constraints at the labelled lifts are infeasible for the displayed relaxed bounds. Separation as in \hyperref[Mimicking:profiles]{Part~I, Theorem~8.1} gives nonnegative measures on the two sets of assignments. Before normalization their objective satisfies
\[
           \int f(\pi z)\,dQ-(1+\epsilon)\int f(x)\,dP
                     >\delta(\|P\|+\|Q\|),
\]
where the norms are total masses. Balance by adding mass at zero and divide by the larger mass. The resulting probability laws have gap at least $\delta$, and the common pair $P,R=\pi_*Q$ passes every comparison on the finite list.

For any one graph the set of pairs passing its comparison is compact by projection of a closed subset of a product of finite probability simplices. The gap condition with weak inequality is closed. The finite intersection property now gives a single pair for all graphs, preserving the positive gap. Apply Theorems~\ref{Approximate-Cuts:gauss}, \ref{Approximate-Cuts:approx} and~\ref{Approximate-Cuts:width}, increasing $D$ in the first lower bound and decreasing $c$ in the second.
\end{proof}

Conversely any such strict gap excludes every approximating network of the specified width and quality $1+\epsilon$. Label the actual vertices by their least optimal shores and compare the expected cost edge by edge. Thus up to arbitrarily small relaxation of the quality, an unbounded collection of graphs can be tested by a single pair of input distributions.

\clearpage
\endgroup
\begingroup
\def\theHsection{III.\arabic{section}}
\def\theHmaintheorem{III.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{III.\arabic{figure}}
\def\theHtable{III.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{III.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{III. Recognizing graph cuts and holographic entropy vectors is EXPTIME-complete}{chapterIII}
\phantomsection\label{part-Cut-Complexity}
\markboth{Eren Ercan}{Part III}
\begin{center}
{\scshape Part III}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Recognizing graph cuts and holographic entropy vectors is EXPTIME-complete\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Cut-Complexity:#1]{Theorem~\ref*{Cut-Complexity:#1}}}
\newcommand{\pglink}[1]{\hyperref[Cut-Complexity:#1]{p.~\pageref*{Cut-Complexity:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Cut-Complexity:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{Recognition from every value}
Can a given list of numbers be the minimum cut costs of a single graph? A list on $n$ bits has $2^n$ entries. We measure the running time in the length of the entire list.

Let $\D_n$ consist of the functions
\[
 f(x)=\min_y\left(a+\sum_i b_i z_i-\sum_{i<j}w_{ij}z_i z_j\right),
 \qquad z=(x,y)\in\{0,1\}^{n+t},\quad w_{ij}\ge0,
\]
with arbitrary finite $t$. Equivalently use directed cut capacities with pins and a constant. Write $\U_k$ for the undirected minimum cut tables on $k$ terminals, with arbitrary nonnegative capacities and no pins. Entries specify the minimum over cuts with precisely the indicated terminals on one side. Complement symmetry and the zero constant entries identify $\U_{n+1}$ with the holographic entropy cone $H_n$ in the graph model \cite{bao,avis}. A superscript $\ZZ$ requires integral coefficients or integral capacities, respectively.

\begin{maintheorem}\label{Cut-Complexity:complexity}
With all entries listed as binary integers, membership in $\D_n$ and in $\U_k$ is $\mathrm{EXPTIME}$-complete. Membership in $\D_n^{\ZZ}$ and in $\U_k^{\ZZ}$ is $\mathrm{NEXPTIME}$-complete. All hardness statements hold under polynomial-time many-one reductions. For integral membership hardness holds even when a polynomial-size half-integral realization is given with the table.
\end{maintheorem}

This answers the membership part of Avis and Hern\'andez-Cuenca's Problem~2 \cite{avis}. The validity part is answered in \hyperref[part-Cut-Validity]{Part~V}. Binary submodular expressibility was already known to impose restrictions in arity four \cite{zcj}. A reduction using a polynomial or a circuit for the input function can use exponentially many unlisted values. Here the reductions write the whole input.

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Complexity:complexity]{Full tables}&Real and integral recognition in both graph models.&\pglink{pf:complexity}\\
\hyperref[Cut-Complexity:bounded]{Unary entries}&Integral recognition becomes NP-complete, even with a half-integral graph given.&\pglink{pf:bounded}\\
\hyperref[Cut-Complexity:partial]{Partial tables}&A fixed additive gap on the listed entries is NP-hard in both models.&\pglink{pf:partial}\\
\hyperref[Cut-Complexity:circuit]{Circuits}&Equal laws of prescribed tuples are equivalent to graph representation. Integer multipliers prescribe the sample count.&\pglink{pf:circuit}\\
\hyperref[Cut-Complexity:compiler]{Local information}&Pairwise probabilities can be prescribed on sparse comparisons with logarithmically many terminals.&\pglink{pf:compiler}\\
\hyperref[Cut-Complexity:upper]{Upper bounds}&One exponential-size linear program and its integral version suffice.&\pglink{pf:upper}
\\\bottomrule\end{tabularx}\end{center}\smallskip

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},x=1cm,y=1cm]
\fill[MidnightBlue!4,rounded corners] (0,0) rectangle (7.0,4.6);
\fill[BrickRed!4,rounded corners] (7.3,0) rectangle (14.5,4.6);
\node at (3.5,4.22) {Equality of two tuple laws};
\begin{scope}[every node/.style={circle,draw=MidnightBlue,fill=white,minimum size=7mm,font=\small}]
\node (a) at (1.15,2.33) {$R$};
\node (b) at (2.55,3.46) {$C_1$};
\node (c) at (4.52,3.46) {$R_2$};
\node (d) at (5.95,2.33) {$C_2$};
\node (e) at (4.52,1.18) {$R_3$};
\node (f) at (2.55,1.18) {$C_3$};
\end{scope}
\draw[thick,->] (a)--node[above left] {$u$}(b);
\draw[thick,->] (c)--(b);\draw[thick,->] (c)--(d);
\draw[thick,->] (e)--(d);\draw[thick,->] (e)--(f);
\draw[thick,->] (a)--node[below left] {$v$}(f);
\draw[dotted,thick,BrickRed] (a)--(d);
\node at (3.53,.37) {$u(W)\ \overset{\rm law}=\ v(W)$};
\node at (10.9,4.22) {Two partially selected ports};
\node (r) at (8.62,3.27) {row $r$};
\node (s) at (13.12,3.27) {column $s$};
\node (i) at (8.62,1.3) {full row $i$};
\node (j) at (13.12,1.3) {full column $j$};
\draw[thick,->,MidnightBlue] (r)--(j);
\draw[thick,->,MidnightBlue] (i)--(s);
\draw[dashed] (r)--(s);
\draw[very thick,->,BrickRed] (i)--(j);
\node[fill=white] at (10.9,1.30) {$1-\delta$};
\node at (9.35,2.36) {$\delta$};
\node at (12.47,2.36) {$\delta$};
\node at (10.9,.41) {Unrestricted pair $ij$ absorbs the rest.};
\end{tikzpicture}
\caption{Each solid edge on the left equates the joint laws of the tuples it copies. The dotted pair is unrestricted. Six edges avoid a constrained rectangle, so whenever full ports are also present the value on the right depends only on the two selected masses.}\label{Cut-Complexity:hex}
\end{figure}

\section{The upper bounds}
\begin{lemma}\label{Cut-Complexity:upper}
For fully listed tables, real feasibility belongs to $\mathrm{EXPTIME}$ and integral feasibility belongs to $\mathrm{NEXPTIME}$.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Complexity:pf:upper}
For each of the $N$ visible masks choose one optimal assignment. Merge hidden vertices with identical strings of $N$ bits. It suffices to use one vertex per possible string, including unused vertices of weight zero. Keep the visible vertices, and pins when needed, separate. This determines all the proposed optimal shores in advance. Impose their costs and certify each minimum by a flow of that value, after identifying the prescribed vertices of each side. In the directed case subtract a common unknown constant from the prescribed costs. The pinned sides are nonempty, and trivial undirected masks need only a zero check.

The resulting rational linear program has size $2^{O(N)}$ times a polynomial in the input length, and is feasible precisely when the table is representable. Polynomial-time linear programming proves the first assertion. Integrality of max-flow makes the all-integer system equivalent to integral representation. Integer feasibility has polynomial certificate length in the written system \cite{pap}. This gives the second assertion.
\end{proof}

\section{A table for prescribed comparisons}
We use the common-cut theorem of \hyperref[Mimicking:transport]{Part~I, Theorem 2.1}, which develops the transport argument of Eriksson \cite{erik}. We specify the interface and all values used below.

Take fixed numbers $a,b$ of row and column ports. Each port has finitely many coordinates with letters in a fixed alphabet. A probability law on its words assigns a letter to all its coordinates jointly. Specify single-coordinate probabilities and, on selected pairs of a row coordinate and a column coordinate, a joint probability matrix with these marginals. Write $F$ for the set of port pairs containing comparisons. Assume the following.
\begin{enumerate}
\item Every coordinate occurs in a comparison imposing equality, possibly with a permutation of the letters. Each port has a coordinate.
\item The bipartite graph $F$ contains no quadrilateral. Each column coordinate is compared with at most a fixed number $\Delta$ of row coordinates.
\end{enumerate}
A solution consists of a word law at each port and a coupling for each pair in $F$ meeting all its comparisons simultaneously. A solution in $l$ samples has masses in $\frac1l\ZZ$ for the laws and couplings. Different pairs may use different couplings.

\begin{theorem}\label{Cut-Complexity:compiler}
For $p$ coordinates in total and rational input probabilities, one can write in polynomial time a table on $O(\log(p+2))$ bits which belongs to $\D$ precisely when a solution exists. For every positive integer $l$ clearing the specified probabilities, its $l$-fold multiple belongs to $\D^\ZZ$ precisely when a solution in $l$ samples exists. Both statements hold also for a corresponding table in the undirected model on two more terminals. The tables have polynomially bounded magnitudes. The same formulas and the equivalence over the reals extend to arbitrary real probabilities.
\end{theorem}

\subsection{Addresses for arbitrary comparisons}
Assign pairwise incomparable binary sets $E_i$ to row coordinates and $F_j$ to column coordinates, in separate blocks of $O(\log(p+2))$ bits (encode each index bit by $01$ or $10$). In a third block take sets $L_i$ such that none lies under the union of at most $\Delta$ others. Indeed in each independent fair bit the probability of witnessing a required noncontainment is at least $2^{-\Delta-1}$. The expected number missed by $C_\Delta\log(p+2)$ bits is below one. Fix the bits one by one without increasing that expectation, computing the probabilities for each of the polynomially many requirements. With $N(j)$ the neighbours of $j$, put
\[
 A_i=(E_i,\varnothing,L_i),\qquad
 B_j=(\mathrm{all},F_j,\bigcup_{i\in N(j)}L_i).
\]
Then $A_i\subseteq B_j$ precisely for requested comparisons. At $(E_i,F_j,L_i)$ just the indicated coordinates are available, since $A_{i'}\subseteq A$ and $A\subseteq B_{j'}$ would require $i'=i,j'=j$.

\subsection{Writing all entries without a solution}
Besides addresses use terminals $P_r,R_r$ per row, $S_s,Q_s$ per column, and a tag per letter at each port. At address $A$, coordinate $i$ is available if $A_i\subseteq A$, and $j$ if $A\subseteq B_j$. A selected input tag or omitted output tag signals its letter at every available coordinate of its port. If signals occur at two coordinates of one port, signal the whole port. If two ports on one side signal, signal that entire side. These extra rules concern the tags alone.

For each basic signal use the trigger consisting of its address requirement and tag, with pins selected on the input side and omitted on the output side. For each saturation use all unions of the corresponding pairs of basic triggers. Add to the value, for every trigger $I$ on either side, the cost
\[
          (a+b+1)\min\{\text{number of active pins in }I,\ |I|-1\}.
\]
These are the gate costs of \hyperref[part-Mimicking]{Part~I, Section 3}. Keep a fixed list, counting repetitions. A row with $P_r$ selected is full, otherwise take its signalled part. A column with $Q_s$ omitted is full, otherwise take its signalled part. The specified one-coordinate marginals give the mass of every part. A row with $R_r$ omitted or a column with $S_s$ selected is now paid at its active mass and removed. Ignore zero masses and treat mass one as full.

On each side at most one port is partial. Add the smaller of the two remaining total masses, with one exception. If there are no full ports and both partial ports are present and form a pair in $F$, add the probability of the selected rectangle of letters in their specified joint matrix instead. This comparison exists by the address property. This finishes the table.

\begin{proof}[Proof of Theorem~\ref{Cut-Complexity:compiler}]\phantomsection\label{Cut-Complexity:pf:compiler}
First suppose the table has a representation. In the notation of \hyperref[Mimicking:transport]{Part~I, Theorem 2.1} the baseline is the inactive-tag gate sum plus a port cost independent of $A$. With $M_0$ selecting just the $R,Q$ terminals, the port cost vanishes at the two constants, at $M_0$ and with just the $S,Q$ selected. It is one at the singleton $P_r$ and at the complement of $Q_s$. Separating $P_r$ from $R_r$ or $S_s$ from $Q_s$ pays at least one directly. Separating $P_r$ from $Q_s$ pays at least one directly or leaves a full port on each side.

At $A_i$ the input tags of that row signal just this coordinate and at $B_j$ the analogous statement holds on the output side. The gate sum is additive in the tested tags after subtracting its baseline, because every multi-tag trigger on distinct coordinates or ports stays incomplete there. The normalization at all ports selected for an input, or all omitted for an output, removes exactly this change in gate sum. Testing all letters fills one port. Its normalized cost is zero at $M_0$, one at the singleton $P_r$ for a row or the complement of $Q_s$ for a column. It is at least one whenever any $Q_s$ is omitted for a row test or any $P_r$ is selected for a column test. At the meeting address with $M_0$ and one tag from each side, the normalized cost is the prescribed cell. This also holds for zero or unit marginal mass by consistency. Thus the theorem gives couplings with cell masses bounded above by the specified cells. Both totals are one, so every bound is an equality. At scale $l$ the same proof gives integral counts if coefficients are integral.

For the reverse implication use a solution, with masses scaled by $l$ in the integral case. We describe the unit scale. Use the construction of \hyperref[part-Mimicking]{Part~I, Section 3}. In particular each row word $x$ has a single priced arc $L_{rx}\to U_{rx}$ of capacity equal to its mass, and each column word $y$ has one $V_{sy}\to B_{sy}$ of its mass. Port implications are $P_r\to L_{rx}$, $U_{rx}\to R_r$, $S_s\to V_{sy}$ and $B_{sy}\to Q_s$. Active input gates force their $L$ vertices in and active output gates force their $B$ vertices out. The intermediate arcs run from $U$ to $V$. On a constrained pair give the intermediate arcs the capacities of its coupling. On an unrestricted pair use a private intermediate vertex with all row words leading to it and all column words reached from it. Give each of these arcs the mass of its incident word. Terminal and gate implications to or from a word can also use that word's mass. Indeed cutting one such implication can be replaced by deleting the word's priced arc at no higher cost. The local trigger penalties dominate the sum of all priced arcs, so precise triggering is optimal. The remaining cut value is the maximum flow with active word capacities and these intermediate arcs. Forced payments at private terminals can be made first. Equivalently one can route the whole active mass of each such word privately and omit it from the remaining problem, since any flow using it contributes at most that mass.

Between two full ports one can transport a full unit. A partial port can send its entire mass into a full one or receive that mass from a full one by restriction. Thus unequal full counts, or equal counts with at most one partial port, give the advertised minimum. With only two partial ports the intermediate capacities or the free intermediate vertex give the specified rectangle or the smaller mass. For a constrained pair every unit entering the selected rectangle is bounded by the corresponding coupling cell. Sending the restriction of the coupling to that rectangle attains the sum of these bounds.

Suppose now there are equal positive full counts and partial ports $r,s$. Match all but one full port on each side, leaving $i,j$. Write $\delta$ for the smaller partial mass. If $rs$ is free, match it directly and match $ij$ fully. Otherwise one of $ij,rj,is$ is free. Send $\delta$ from $r$ to $j$ and from $i$ to $s$, and $1-\delta$ from $i$ to $j$. If $ij$ is free, it absorbs the remaining marginals of the two other shipments. If $rj$ is free, first send $i$ to $s$, then use the unused part of $i$ along its coupling to $j$. Finally $rj$ fills the deficit. When $is$ is free reverse this argument. In each step a free intermediate vertex realizes any requested submarginals of equal total. Figure~\ref{Cut-Complexity:hex} illustrates the first case. This proves all values simultaneously.

The number of gates and pins is polynomial in the number of coordinates. Even when the supports are large the sum of arc capacities is polynomial, since a coupling has total one, each free pair uses two units and each incidence of a gate with a word class uses at most one unit in total. For example, with $g$ triggers and maximum trigger size $h$, the sum is bounded by
\[
     (2h+1)(a+b+1)g+g+4(a+b)+2ab.
\]
Take $W$ equal to four times this bound plus one for the quadratic coefficient norm, and $B=1000W$ in \hyperref[Mimicking:pins]{Part~I, Lemma 6.1}. The resulting two-pin symmetric table is computable from the written table. Fixing the pins recovers the latter up to a constant. The construction preserves integrality after multiplying by $l$, and the displayed bound scales with $l$. This proves the undirected claims.
\end{proof}

\section{Equal distributions on a circuit}
Let $W$ be a bit string satisfying a Boolean circuit predicate $P$. Prescribe a fixed number of pairs of circuits $u_j,v_j$ with equal output lengths within each pair. We ask for a probability measure on satisfying strings such that
\begin{equation}\label{Cut-Complexity:laws}
                         u_j(W)\ \overset{\rm law}=\ v_j(W)
                         \quad\text{for every }j .
\end{equation}
An empirical solution of size $m$ is a multiset of $m$ such strings with identical output histograms in each pair. The string length, all circuits and all output positions are written explicitly.

\begin{maintheorem}\label{Cut-Complexity:circuit}
For circuits of total description length $s$ one can compute integer tables $f,F$ in the two models on $O(\log(s+2))$ bits, of magnitudes polynomial in $s$. The real membership tests for $f,F$ are both equivalent to feasibility of \eqref{Cut-Complexity:laws} on $P$. For every positive integer $m$,
\[
      mf\in\D^\ZZ\quad\Longleftrightarrow\quad
      mF\in\U^\ZZ\quad\Longleftrightarrow\quad
      \text{there is an empirical solution of size }m .
\]
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Complexity:pf:circuit}
Use a graph whose proper three-colourings encode satisfying computations. We may pad empty collections by a constant bit, and make separate occurrences of repeated outputs. A triangle gives an ordered palette $\pi=(F_0,T_0,B_0)$ of distinct colours. Boolean vertices adjacent to $B_0$ use the first two colours. An edge between two such vertices gives complementation. Introduce gate bits and clauses of length at most three by forbidding the wrong rows of each binary gate table and fixing the accepting output. Repeat literals to length three. A clause $(a\vee b\vee c)$ requires that $(a,b,c,F_0)$ are not all equal. This is equivalent to the existence of a bit $z$ for which both $(a,b,z)$ and $(\neg z,c,F_0)$ are nonconstant. A triangle with its vertices adjacent respectively to the three inputs enforces a nonconstant triple. In fact the excluded colours on the three vertices must allow three different choices, which holds precisely when they are not all identical. These operations give extensions of every permitted computation.

We will also read the bits of $W$ in two permuted palettes. This can be enforced by edges. To recode a bit from colours $A,B$ into $A,C$, form a triangle of vertices restricted respectively to $\{A,B\},\{A,C\},\{B,C\}$ by adjacency to the missing palette colour. The first vertex determines the second by $A\mapsto C,B\mapsto A$. Complement on a pair if necessary. To keep degree bounded split a vertex with many incidences into copies along a path, imposing equality between consecutive copies by joining each to both ends of a fresh edge. Distribute incidences one per copy. This includes the palette itself. All prescribed readings can use separate copies.

Let the main row $R$ read all vertex colours. A single column copies them by equality comparisons and compares each edge's endpoints across the two copies, requiring inequality. Use marginal $1/3$ for each colour, joint $1/3$ on the diagonal for equality and $1/6$ off the diagonal for inequality, zero elsewhere. The column must then copy an entire proper colouring almost surely.

For each equality of laws in \eqref{Cut-Complexity:laws}, append the ordered palette to both tuples of Boolean output colours. Impose equality of the resulting colour tuple laws by the six-cycle of Figure~\ref{Cut-Complexity:hex}. Each of its five new ports has one coordinate per tuple position. Along the four intermediate edges copy the tuple coordinate by coordinate. The two edges at $R$ read respectively the first and second tuples. A coupling with zero off-diagonal comparisons transports a whole tuple unchanged, since the union of its disagreement events still has mass zero. Conversely identical distributions permit such couplings, using projections to the tuples at the two ends and identical copies in between. This also works for multisets without changing the sample count.

Add two further cycles for generators $\sigma$ of the permutation group on the palette, for example the two adjacent transpositions. Each compares the tuple consisting of $\pi$ and all input bits in that palette with the tuple consisting of $\sigma\pi$ and the \emph{same bits} recoded in $\sigma\pi$. Hence the distribution of $(\pi,W)$ is invariant under every permutation of the palette alone. The constrained port graph consists of six-cycles meeting only at $R$ and one pendant edge. Different copies of the same vertex colour can be checked against the copied graph across that pendant edge. An equality gadget uses two fresh adjacent vertices, each joined to the two copies. All its edges therefore use the same off-diagonal prescription as the original colouring edges. The occurrence bound for a column coordinate is constant by the bounded degree and separate copies. Every coordinate has an equality comparison.

Apply Theorem~\ref{Cut-Complexity:compiler}, multiplying its tables by six. In a solution the main word decodes to a satisfying $W$ and the tuple comparisons give \eqref{Cut-Complexity:laws}. With $6m$ samples, all six palettes occur equally often for each $W$, so the decoded counts are divisible by six. Division gives $m$ samples satisfying \eqref{Cut-Complexity:laws}. Conversely extend each satisfying input to one proper colouring, then use all six permutations equally. This produces the specified joint probabilities on every edge of the graph. The tuple laws agree because the palette is uniform independently of the input. In the empirical case the $6m$ samples give integral counts throughout. This proves both equivalences.
\end{proof}

\section{Exponential computations}
\begin{proof}[Proof of Theorem~\ref{Cut-Complexity:complexity}]\phantomsection\label{Cut-Complexity:pf:complexity}
The upper bounds are Lemma~\ref{Cut-Complexity:upper}. For hardness fix a machine with time bound $2^{q(n)}$ for a polynomial $q$. Use a single tape, increasing $q$ if necessary. Pad the computation after halting by returning the head to a marked origin with an absorbing accepting or rejecting state. The tape can be taken one-sided with the origin marked. Choose a power of two $T$ with polynomial bit length and enough slack that the padded state has been reached by time $T-1$ and no computation approaches the far end of a circular tape of length $L=4T$. For instance take $T=2^{q(n)+4}$ after allowing for the input length. At the mark forbid leftward motion across the boundary. Store the mark in the local symbol.

A symbol records tape content and, if present, the head state. For nondeterministic transitions include the choice of the next legal instruction at the head. Thus a triple of neighbours determines the central symbol at the next time up to the next instruction at a newly present head. The head's previous choice is seen by all cells whose updates depend on it. The local rule checks legality of any new choice. For a deterministic machine the update is a function. Hardwire the input in a polynomial-size circuit for the initial row, and check acceptance at the origin on the final row.

Use a string consisting of
\[
       (t,i),\quad z,\quad z_{-1},z_0,z_1,\qquad
       (t,i)\in\ZZ/T\ZZ\times\ZZ/L\ZZ .
\]
The predicate requires a legal current symbol $z$, the initial condition if $t=0$, the update from the three predecessor symbols if $t>0$, and the final condition at $(T-1,0)$. Include the three equalities in distribution
\begin{equation}\label{Cut-Complexity:step}
            (t,i,z)\ \overset{\rm law}=\ (t-1,i+b,z_b)
                    \qquad (b=-1,0,1),
\end{equation}
using cyclic indices. The predecessor variables at time zero refer to the final row and impose no update there. All circuits have polynomial size. The address marginal is invariant under $(-1,0)$ and $(-1,1)$, hence uniform on all $TL$ cells.

For a deterministic machine every feasible law has the prescribed symbol at every cell. Induct on time. If the preceding row is determined, then each of the three predecessor symbols at a fixed address is determined by \eqref{Cut-Complexity:step}. All three hold simultaneously with probability one, so the deterministic update fixes the current symbol. The last test forces acceptance. Conversely an accepting computation gives the uniform law on its cells. The real part of Theorem~\ref{Cut-Complexity:circuit} therefore gives $\mathrm{EXPTIME}$-hardness.

For a nondeterministic machine demand $m=TL$ samples. Uniformity places one sample at each address. Thus \eqref{Cut-Complexity:step} identifies the three predecessor symbols with the ones in the preceding row. Starting from the unique initial head, the common instruction at that head gives a legal transition of the whole row and again one head. Induction yields an accepting computation. Every accepting computation supplies such a multiset. Multiplication by $TL$ costs only polynomially many bits. The integral part of Theorem~\ref{Cut-Complexity:circuit} proves $\mathrm{NEXPTIME}$-hardness.

\smallskip\noindent\textit{An explicit half-integral realization.}
For the stronger assertion use odd $T=2^{q(n)+4}+1$ and odd tape length $L=4T+1$, rejecting out-of-range codes. Cyclic addition still has polynomial circuits, and the same translations act transitively. Adjoin two extra states of a second kind whose masses must be equal. Each law test carries the kind bit. The computation tests use a common dummy on the second kind, and one additional test exchanges the two new states while fixing computation states. The total sample count $m=TL$ is odd. Thus a multiset must include a computation state. Uniformity within this kind requires at least $TL$ such samples, exhausting the entire multiset. Acceptance is therefore still equivalent to integral representation.

On the other hand, taking just the two extra states with equal weights always gives a real solution. Use $2m$ samples, $m$ of each. The construction of Theorem~\ref{Cut-Complexity:circuit} uses at most twelve positive main words, one colouring extension for each state in each of six palettes. All other port words are copies or projections of them. Construct the networks for the doubled target and halve the coefficients. The couplings and all arc capacities are obtained from these bounded lists using binary counts. The number of gates is polynomial and the two-pin conversion adds only polynomially many vertices. This gives a half-integral graph of polynomial description length in either model, explicitly and independently of acceptance.
\end{proof}

\subsection*{Submodular inputs}The real lower bound already holds for polynomially bounded integers in an explicitly written table. One can also impose submodularity as a promise. Check the elementary squares during the reduction and, on a failure, substitute a fixed submodular nonmember. Such a nonmember in the directed model is given in \cite{zcj}. In the undirected model apply the two-pin formula of \hyperref[Mimicking:pins]{Part~I, Lemma 6.1} to it with sufficiently large $B$. For pairs of old variables submodularity follows on each slice, and every other mixed difference has a negative contribution growing with $B$. The split slice still certifies nonmembership.

\section{What small integral entries change}
\begin{maintheorem}\label{Cut-Complexity:bounded}
With unary integers, integral recognition is $\mathrm{NP}$-complete in both models, even given a half-integral realization. This holds also for binary integers under a fixed polynomial bound on their magnitudes in the number of entries, with hardness already for a linear bound.
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Complexity:pf:bounded}
For an integral directed realization pass to a pinned network and send a maximum flow from the one pin to the zero pin with the other vertices free. Residual capacities are integral and the cost on every shore is its old cost less the flow value. Thus the new table is $g=f-\min f$, regardless of the original additive constant. In the undirected case use $g=f$.

Choose one minimum shore per input and mark every arc leaving at least one of these shores. For undirected graphs mark every edge cut by at least one of them. Ignore zero capacities. The total marked capacity is at most
\[
                               S=\sum_X g(X).
\]
Keep the visible vertices, pins and endpoints of marked arcs. There are at most $2S$ further vertices besides the visible ones and pins. In the directed case join every ordered pair of retained vertices linked by an unmarked directed path by an arc of capacity $1+\max g$. In the undirected case use an edge for unmarked connectivity. Keep the marked arcs with their old capacities.

The chosen shores respect every added implication and still attain their old values. Conversely a minimum shore respects every implication because cutting one is too expensive. Close its first side forward along unmarked arcs in the original graph. It meets no excluded retained vertex, so it lifts with exactly the marked cost. For undirected edges use whole unmarked components. Restore the constant $\min f$ in the directed case. This proves the vertex bound even when the original realization had arbitrarily large capacities on arcs that never left a chosen optimum. In particular it gives a polynomial certificate checked by minimum cuts in either encoding of the theorem.

For hardness take a Boolean formula and three kinds of states, namely its satisfying assignments and two special states. Equate the law of a state to its image under the permutation exchanging the two special states and fixing all assignments. Take the table of Theorem~\ref{Cut-Complexity:circuit} at sample count one. A one-sample solution must be fixed by the permutation, so exists precisely for satisfiable formulas. Two samples always suffice using the special states once each. As in Theorem~\ref{Cut-Complexity:complexity}, constructing the doubled realization on their twelve coloured words and dividing by two gives the required half-integral graph. Table magnitudes are polynomial in formula size, as is the number of entries. Add $O(\log s)$ isolated bits for a formula of size $s$, if necessary, to make every magnitude at most the number of entries. Restricting the new bits back, or identifying new undirected terminals with the purifier, preserves integrality. This proves the linear bound.
\end{proof}

\section{When only some values are known}
\begin{maintheorem}\label{Cut-Complexity:partial}
There are fixed rational $0<\eta<\gamma<1$ for which the following distinction is $\mathrm{NP}$-hard in either model. The input lists terminal masks and rational values in $[0,1]$. In the first case a graph with all table values in $[0,1]$ matches the list within $\eta$ in maximum norm. In the second case no graph matches the list within $\gamma$, even with no restriction on unlisted entries. The given values may be taken from a fixed finite set.
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Complexity:pf:partial}
Use a binary constraint graph over a fixed alphabet, with the promise of satisfiability or a constant lower bound $\rho$ on the fraction violated, as in the PCP theorem \cite{dinur}. Take one row and a copying column, with one coordinate per vertex. Compare across each edge to forbid its disallowed pairs. Use the undirected construction of \hyperref[part-Approximate-Cuts]{Part~II, Section 6} with one block, so the number of terminals and specified masks is polynomial. We describe how to prescribe the \emph{values} before knowing a satisfying assignment.

At each letter and repetition add a second pair of graphs sampled independently conditional on the word. Interchange the two cases of the sign coupling, so that a double plus is possible precisely on the complementary event. Give this extra pair the same gates, with no implication to a word vertex. Do the same on the reversed column side. Include these terminals in the letter's tag set and in the simultaneous test. On the intended labellings, the sum of the two local gate charges for a letter test is now independent of the word. Indeed with incident mass $m$ the local term is $2m$ unless both signs are minus. One pair has conditional probability zero of this event, the other has probability $\min(p,1-p)$, in the notation of \hyperref[part-Approximate-Cuts]{Part~II}. After integrating and summing over atoms the charge is $2(2-u)$ per repetition. At constant settings both charges are known. The proof by returning a changed copy to its intended cut applies without change since each copy has the same incident weight as before.

The cost of the intended coordinate cut in a single copy is independent of the query and of the sign code. Its internal cost is $\mathbb E p'(Z)$ for a standard normal $Z$. The terminal term depends only on the joint law of the signed Gaussian projection and its clipped quantized version. This law is independent of the signs by oddness of the quantizer, and the projection error can be made arbitrarily small as in \hyperref[part-Approximate-Cuts]{Part~II}. More precisely one may replace the terminal term by $B-\mathbb E[Z(2p(Z)-1)]$ with arbitrarily small error for the chosen clipping constant $B$. Here there is only one block. The split constant is fixed by the total directed capacity, determined by the numbers of gates per atom and the unit masses at the ports.

List the masks of the quantitative coupling theorem, including simultaneous tests and forbidden cells, omitting individual private letter masses. After subtracting the known charges the inactive value for one row and column is
\[
           \min\{P+S(1-Q),\,P(1-R)+1-Q\}.
\]
Here $P,Q,R,S$ are the four port bits. For a full-group row switch set $P=1$, for a column switch set $Q=0$. One-sided normalizations and forbidden comparisons have value zero. Thus the target list is independent of a solution. The two constant profiles make every query proper and nonempty. A grid vector supported on one differing position and threshold zero distinguish any two sign vectors. Repeated masks consequently agree.

Fix the tolerance first. On a satisfied instance take sufficiently many repetitions and then sufficiently accurate copies. There are constantly many copies with error at most $4\xi$ each once the repetition count is fixed. Choose the clipping and scale of the conditional probabilities, then the grid accuracy for this scale. Approximate the finitely many real constants by rationals, applying the projection estimate before multiplication by the fixed scale.

Conversely on any table sufficiently close to the targets, the numerical tests of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} hold with error at most a fixed multiple of that distance plus the rounding tolerance. The coefficient bound is independent of the number of bits in a tag set. With the simultaneous tests this gives one coupling in which each edge fails on the row word with probability below $\rho/2$, by charging also the disagreement at its copied endpoint. A sampled assignment contradicts the gap in the second case. Hence one can fix a positive soundness radius first and make the completeness and rounding errors less than a tenth of it. Divide all values by one fixed sufficiently large integer bounding the entire construction, and take rational radii between the resulting bounds. Use the same split assignments for the undirected graph, or pin the two terminals for the directed table.
\end{proof}

\section{Recognition of submodular polynomials}
The choice of encoding matters for Question~8 in \cite{zthesis}. A full polynomial gives the integer coefficient of every squarefree monomial, including the constant. Input size includes the zero coefficients.

\newpage\begin{corollary}\label{Cut-Complexity:dense}
For a full polynomial promised to define an integer polymatroid with strictly positive single-element increments, recognition by real quadratic submodular minimization is $\mathrm{EXPTIME}$-complete. Recognition by integral quadratic submodular minimization is $\mathrm{NEXPTIME}$-complete even with a polynomial-size half-integral representation supplied. Both statements hold also for the corresponding full value tables.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Complexity:pf:dense}
The subset sum transform and its inverse take $O(n2^n)$ integer additions or subtractions. Each intermediate value sums at most $2^n$ signed inputs. Thus the two full formats are polynomially equivalent, including bit lengths. Submodularity is checkable in polynomial time in this length by the elementary two-coordinate differences. In the real reduction of Theorem~\ref{Cut-Complexity:complexity} replace any nonsubmodular output by a fixed submodular negative instance, such as a four-variable obstruction in \cite{zcj} scaled to integer entries. In the integral reduction the provided half-integral realization already implies submodularity.
For $H=\max_X|f(X)|$ replace the output by
\[
      g(X)=f(X)-f(\varnothing)+(2H+1)|X|.
\]
Every increment is at least one. Adding or subtracting this integer affine correction preserves each representation problem and updates the extra witness in polynomial time. The upper bounds follow from the reverse transform and Theorem~\ref{Cut-Complexity:complexity}.
\end{proof}

Thus a polynomial-time algorithm on sparse lists of monomials would also solve an $\mathrm{EXPTIME}$-complete problem in polynomial time, since such a list can be produced from the full vector by deleting zeros. Completeness above uses the full encoding.

The case of a bounded number of distinct table entries is addressed by \hyperref[Cut-Levels:threshold]{Part~VIII, Theorem~A}. Even a sublinear number of distinct values excludes the unary hardness conclusion unless $\mathrm{coNP}\subseteq\mathrm{NP}/\mathrm{poly}$.

\clearpage
\endgroup
\begingroup
\def\theHsection{IV.\arabic{section}}
\def\theHmaintheorem{IV.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{IV.\arabic{figure}}
\def\theHtable{IV.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{IV.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{IV. The holographic entropy cone has triply exponentially many facets and extreme rays}{chapterIV}
\phantomsection\label{part-Cut-Facets}
\markboth{Eren Ercan}{Part IV}
\begin{center}
{\scshape Part IV}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries The holographic entropy cone has triply exponentially many facets and extreme rays\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Cut-Facets:#1]{Theorem~\ref*{Cut-Facets:#1}}}
\newcommand{\pglink}[1]{\hyperref[Cut-Facets:#1]{p.~\pageref*{Cut-Facets:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Cut-Facets:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{How large are the two descriptions?}
Let $H_n$ be the cone of minimum terminal cut tables of undirected graphs on $n+1$ labelled terminals with nonnegative capacities. Complement symmetry allows us to drop one terminal from the index set and omit the empty entry. This is the holographic entropy cone in the graph model \cite{bao,avis}. Let $D_n$ be the cone of functions on $n$ bits obtained by minimizing submodular quadratics over auxiliary bits, taken modulo affine functions. For integral coordinates in this quotient subtract the unique affine function interpolating the empty and singleton entries.

Write $H_{N,n}$ for the convex hull of the tables realized on at most $N$ total vertices. It is an inner cone. Denote by $m_{\rm ine}(n)$ the least $N$ at which every facet of $H_n$ is a facet inequality of $H_{N,n}$, in the sense of \cite[Problem 5]{avis}. Thus one asks for enough small graph vectors to span each supporting facet. The graph needed for one extreme ray may depend on that ray.

\begin{maintheorem}\label{Cut-Facets:facets}
For either cone $K=H_n,D_n$, with $b_n=\binom n{\lfloor n/2\rfloor}$,
\[
 \log_2 f(K)=2^{\Theta(b_n)},\qquad
 \log_2 r(K)=2^{\Theta(b_n)},\qquad
 \xc(K)=2^{\Theta(b_n)} ,
\]
where $f,r$ count facets and extreme rays, and $\xc$ is the minimum number of inequalities in a linear extended formulation. The largest binary length of a coefficient of a primitive integer facet normal, and of a primitive integer ray generator, are both $2^{\Theta(b_n)}$. The two counts have the same estimates up to relabelling.
\end{maintheorem}

\begin{maintheorem}\label{Cut-Facets:mine}
The facet problem satisfies
\[
        m_{\rm ine}(n)=2^{\Theta(b_n)},\qquad
        \log_2\log_2 m_{\rm ine}(n)=n-\tfrac12\log_2 n+O(1).
\]
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Facets:facets]{Face counts}&Triple exponential counts and doubly exponential binary lengths in both cones.&\pglink{pf:facets}\\
\hyperref[Cut-Facets:sdp]{Semidefinite lifts}&At error $\epsilon$ the double logarithm of the size is at least $c\epsilon^{-2}\log(1+n\epsilon^2)$ for small $\epsilon$.&\pglink{pf:sdp}\\
\hyperref[Cut-Facets:mine]{Spanning facets}&The logarithm of the necessary graph order has middle-layer order.&\pglink{pf:mine}\\
\hyperref[Cut-Facets:polygon]{Plane sections}&An affine section has $2^L+1$ vertices, with $L=2^{\Theta(b_n)}$.&\pglink{pf:polygon}\\
\hyperref[Cut-Facets:universal]{Universality}&Every bounded rational polytope is an affine section, with logarithmically many terminals in its description length.&\pglink{pf:universal}\\
\hyperref[Cut-Facets:local]{Circuit constraints}&A tree of $d$ local sites fits into $m+O(1)$ terminals for $d=\Theta(b_m)$.&\pglink{pf:local}
\\\bottomrule\end{tabularx}\end{center}\smallskip

Eriksson \cite{erik} established doubly exponential minimum order, even on individual extreme rays. For the distinct question of linear images of exposed faces see \hyperref[part-Cut-Validity]{Part~V}. The proof of \hyperref[part-Mimicking]{Part~I} gives its sharp double logarithm. A large extreme ray by itself gives little control of facet spans. Our lower bound uses a section with so many edges that even the number of supporting hyperplanes obtainable from smaller graphs is insufficient.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\foreach \k/\x in {1/0,2/5,3/10}{
\begin{scope}[xshift=\x cm,x=4cm,y=3.65cm]
\pgfmathtruncatemacro{\n}{2^\k}
\draw[->] (-.04,0)--(1.1,0) node[below] {$x$};
\draw[->] (0,-.04)--(0,1.12) node[left] {$y$};
\fill[MidnightBlue!9] (0,0) -- (1,1) \foreach \i in {\n,...,0}{--({\i/\n},{(\i/\n)^2})} -- cycle;
\draw[thin,MidnightBlue!60] (0,0)--(1,1);
\draw[densely dashed,BrickRed,domain=0:1,samples=70] plot (\x,{\x*\x});
\draw[MidnightBlue,thick] (0,0) \foreach \i in {1,...,\n}{--({\i/\n},{(\i/\n)^2})};
\foreach \i in {0,1,...,\n}{\fill[MidnightBlue] ({\i/\n},{(\i/\n)^2}) circle[radius=1.25pt];}
\node at (.40,.96) {$L=\k$};
\node at (.5,-.17) {$\n$ lower edges};
\end{scope}}
\end{tikzpicture}
\caption{In the section, each step inserts all the new midpoints at once. The new chords meet $4^{-L}$ below the old chords at the new vertices. A law on $d$ bits permits $2^d-1$ steps.}\label{Cut-Facets:chords}
\end{figure}

\section{Probability laws as sections}
We recall precisely the representation results used from Parts I--III. Take a fixed number of ports on either side of a bipartite graph with no four-cycle. Each port carries a random word on a fixed alphabet. On each edge require a coupling of its endpoint laws, prescribing joint matrices on selected pairs of coordinates. Couplings on different edges have common port marginals. The construction of \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1} uses terminal coordinates to test these matrices.

Its necessity proof uses \hyperref[Mimicking:transport]{Part~I, Theorem 2.1}. A row test reads one coordinate with all its letter tags available at a lower address $A_i$ and a column test reads one at an upper address $B_j$. For $A_i\subseteq A\subseteq B_j$, single-letter tests meeting at $A$ give upper bounds on cells of one common coupling. At the lower and upper addresses the full sets of letters have to activate precisely their respective coordinates. Every reading must be in some equality comparison. The common-cut theorem then assigns an unambiguous letter to each positive-mass exit. When the specified joint matrices sum to one, the cell bounds are equalities. Integrality at scale $l$ gives $l$ samples.

For clarity, the forward table uses one selected input tag or omitted output tag per letter at a port. Signals from two distinct coordinates at a port fill the port, and those from two different ports fill their side. Multiple signals for the same coordinate are combined as a union of letter classes. Gate costs and private terminal payments are as in \hyperref[part-Cut-Complexity]{Part~III, Section 3}. After these payments at most one partially active port remains on each side. The remaining cost is the lesser of the two masses except when only the two partial ports remain on a constrained pair. In that case the cost is their prescribed rectangle probability. This formula uses the absence of a constrained four-cycle. It requires that whenever two coordinates can signal together on a constrained pair, their joint matrix be prescribed. Thus, with fixed single-letter marginals, every entry is affine in the prescribed matrices. The same holds under the two-pin transformation of \hyperref[Mimicking:pins]{Part~I, Lemma 6.1}, with the common bound on total capacity from \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1}.

For a predicate on Boolean strings $W$ impose finitely many tuple constraints
\begin{equation}\label{Cut-Facets:law}
                 u_j(W)\ \overset{\rm law}=\ v_j(W)
\end{equation}
on a probability measure supported on satisfying strings. The number of constraints is fixed, but their output lengths can grow. Theorem B of \hyperref[part-Cut-Complexity]{Part~III} represents this system by a three-colouring. A main row lists all graph colours, and a column copies them and checks adjacent vertices for inequality. Six-cycles of ports equate the two tuple laws and enforce invariance under permutations of the three palette colours. Every coordinate has marginal $1/3$. An empirical law on $l$ samples is equivalent to integral representation at scale $6l$ because every Boolean word occurs equally often in the six palettes.

We may also prescribe the expectation $p$ of a Boolean output bit. Compare its colour with the copy of the true palette colour in the checking column. Use the joint matrix
\begin{equation}\label{Cut-Facets:prob}
       J_{aa}=p/3,\qquad J_{ab}=(1-p)/6\quad(a\ne b).
\end{equation}
Use fresh copies joined by equality gadgets for each comparison. A uniform random permutation of the palette gives precisely this matrix. Conversely the diagonal sum reads $p$. Even if an affine parameter outside $[0,1]$ is inserted in the formula, representation is impossible since a negative cell cannot bound a nonnegative mass. The entry for the two singleton tests recovers the parameter after the known gate correction. This also works modulo affine functions. Indeed the cost of those two tests minus their separate costs plus the inactive cost at the same address and neutral ports is just the cell, and the alternating sum kills every affine function. Thus independent parameters read this way give an injective affine map.

\begin{theorem}\label{Cut-Facets:universal}
Every nonempty bounded rational polytope given by inequalities of total binary length $s$ is affinely isomorphic to an affine section of each cone on $O(\log(s+2))$ bits. The same holds for the convex hull of all satisfying inputs of a Boolean circuit of description length $s$ including its input list.
\end{theorem}
\begin{proof}\phantomsection\label{Cut-Facets:pf:universal}
For a circuit, prescribe by \eqref{Cut-Facets:prob} the probability of a one on each input. The possible vectors are exactly the convex combinations of satisfying inputs. Give each observation a fresh equality copy of the true vertex in the checking column, so the comparison degree stays bounded. This uses the general logarithmic address construction of \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1}. No extra six-cycles are needed for the observations.

For a rational polytope first translate and rescale its coordinates into $[0,1]$ by a common rational box of polynomial bit length, using the determinant bound on vertex coordinates. Clear denominators and move negative terms to the other side. Introduce a variable for one, slacks for inequalities and repeated doublings for terms with integral coefficients. This gives polynomially many equations between sums of nonnegative variables. All variables including slacks have bounds of polynomial bit length. Include a tautological occurrence of each observed variable if needed.

Take a state per occurrence of each variable, plus an unused state. Impose two equalities of laws. The first is invariance under the permutation cycling the occurrences of each variable. The second compares the maps that output the equation index on left and on right occurrences respectively, and a common dummy elsewhere. Hence all occurrences of a variable have equal mass and the equations hold for these masses. Choose a common positive integer $B$ larger than the sum of the bounds over occurrences. Prescribe by \eqref{Cut-Facets:prob} mass $1/B$ for a designated occurrence of one, and $x_i/B$ for an occurrence of each rescaled coordinate. Unused mass goes to the extra state. The predicate and both maps are finite lists of polynomial length, implementable by polynomial-size circuits. Multiplying masses by $B$ proves the converse. The recovery by alternating sums above gives affine isomorphism in the quotient as well.
\end{proof}

\section{Addressing local comparisons}
Take the $d=\Theta(b_m)$ sites of \hyperref[Mimicking:swaps]{Part~I, Lemma 4.1}, identified with distinct middle sets $E_s\subseteq[m]$. Fix a spanning tree of the six matchings in that lemma. Its degree is at most six. For each matching the role of a site is tail, head, or unmatched. Only one endpoint with a given matched role lies under $E_s\cup E_t$ among \emph{all} sites of that role for an edge $st$ of that matching.

Say a circuit description is local on the tree if it uses boundedly many bits and gates per site, wires only within or across adjacent sites, and a bounded number of corresponding tuple positions per site in \eqref{Cut-Facets:law}, with both outputs for each position at the same site. We allow a bounded number of output probabilities. The bounds are absolute throughout a family.

\begin{lemma}\label{Cut-Facets:local}
For such descriptions the law construction uses $m+O(1)$ terminal bits in either model. In the absence of prescribed probabilities the integer tables, already multiplied by six, have magnitude polynomial in $d$ and realize the empirical equivalence at every integer scale.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Facets:pf:local}
The colouring uses a constant number of vertices per site. Keep a local palette and equate adjacent palettes by the usual equality graph (two vertices joined to both ends of a new edge). Copy bits at the ends of long local wires across a tree edge in the same fashion. Clauses, colour recodings and all other gates are local. Put the relay coordinates of each six-cycle at the site of the tuple position. Thus each comparison is local or joins adjacent sites. The constant number of palette coordinates in a tuple can be placed at the root. We describe how to address this list.

Add a private column copying all coordinates of each original row, and a private row copying all coordinates of each original column. Each private port uses its own tags. These are leaves of the constrained port graph. A row coordinate $i$ at site $s$ has a slot $\alpha_i$ specifying its port and local index. A column coordinate $j$ at $t$ has a slot $\beta_j$ specifying also the vector of its six roles. Each original comparison $e=ij$ has a type $\tau_e$ giving both slots and either the common-site designation or the matching and direction from $s$ to $t$. Use one extra bit per type and per slot in three separate blocks. Their numbers are bounded independently of $m$.

For every original comparison make a separate occurrence of each test in the following table. In a slot or type block a single symbol denotes a singleton and $*$ denotes the whole block.
\[
\begin{array}{lcccc}
\toprule
 &\text{sites}&\text{types}&\text{row slots}&\text{column slots}\\
\midrule
 \text{row $i$ at $e$}& E_s&\tau_e&\alpha_i&\varnothing\\
 \text{column $j$ at $e$}& E_s\cup E_t&\tau_e& *&\beta_j\\
 \text{private copy of $i$}&E_s& *&\alpha_i&\varnothing\\
 \text{private copy of $j$}&E_t&\varnothing&\varnothing&\beta_j\\
\bottomrule
\end{array}
\]
Rows trigger above the given address, columns below it. An original row address lies below an original column address only for the same comparison. Indeed the types agree and the row site lies under the union. For a tree edge its specified role identifies the endpoint, whose partner in that matching is unique. For a common site equal sizes suffice. A meeting address takes $E_s,\tau_e,\alpha_i,\beta_j$.

An original row address lies under a private copy in its copying column precisely for that coordinate, by the site and slot. In the reverse comparison the column slot specifies all roles, so a private row address below an original column address identifies the proper endpoint even under the two-site union. Thus every occurrence can be compared with its private copy. At the private address all available occurrences at the opposite port are of this one coordinate. At an original lower address only that row coordinate fires, and at an original upper address only that column coordinate fires, by matching type and the same uniqueness property. The same holds on the two sides at the indicated meeting address.

Use one group of tags per port as before. Saturate on distinct original coordinates, allowing different triggers for a single coordinate. These tests have additive tag charges at the required addresses, since a conjunction for distinct coordinates stays incomplete there. Apply the common-cut theorem treating the occurrences as separate readings. All readings of one coordinate agree almost surely by their equality comparisons with the same private copy in the same coupling. The preceding incidence check ensures that every needed rectangle has prescribed entries. This proves necessity and permits the forward construction with the original words and their copies. On an original pair, simultaneous availability of a row and a column occurrence implies containment of their test addresses and hence a prescribed comparison. On a private pair the only possible simultaneous readings are of one coordinate and its copy. These are exactly the cases in which the table formula asks for a joint matrix. The number of triggers is polynomial in $d$, and the coefficient bound in \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1} is polynomial too.
\end{proof}

It is useful to spell out which operations are local. Order the sites in preorder from a root and take them as the digits of a binary integer, least significant first. Testing for all zeros or all ones uses a conjunction from each subtree. Increment uses the all-ones flags sent upwards and a carry sent downwards. The carry into a child is the incoming carry at the parent times the parent's bit and the all-ones flags of earlier children. Thus successor, predecessor and conditional selection on an entire string use bounded local work, broadcasting any constant number of control bits. This applies to arbitrary tree height.

\section{An affine section with many vertices}
\begin{theorem}\label{Cut-Facets:polygon}
Let $L=2^d-1$. In each of the two cones on $m+O(1)$ variables there is a two-dimensional affine section isomorphic to
\[
       \operatorname{conv}\{(j/2^L,(j/2^L)^2):0\le j\le 2^L\}.
\]
\end{theorem}
\begin{proof}\phantomsection\label{Cut-Facets:pf:polygon}
Use nonnegative variables $w_i,z_i$ for $0\le i\le L$ with
\begin{align}
 w_0&=1,\qquad 0\le z_0=x\le1,\qquad y=x-\sum_{i=1}^L z_i,\label{Cut-Facets:xy}\\
 4w_i&=w_{i-1},\qquad 2z_i\le z_{i-1},\qquad
 2z_i+z_{i-1}\le w_{i-1}\qquad(1\le i\le L).\label{Cut-Facets:tent}
\end{align}
A law on the indices avoids listing the variables individually. Replace each inequality in \eqref{Cut-Facets:tent} and $z_0\le w_0$ by equality using a separate nonnegative slack. Every variable is at most one. Use a state consisting of a $d$-bit index and a type from a constant list, one per variable kind and a bounded number of copies of each kind, with a separate unused state. Forbid invalid indices for each type. Use four copies per kind, of equal mass. For each pair of copies, equate laws of the maps reading the index on the designated copy and a dummy symbol elsewhere. For each equation family, output its equation index on the states representing the terms on one side, and the dummy elsewhere. Equate this law to its counterpart on the other side. Repeated terms use distinct copies. Terms at $i-1$ return $i$, while excluded boundary indices return the dummy. Equality at the dummy follows from total mass one.

Use a constant $C$ greater than the number of types and put $B=C(L+1)$. Read each variable as $B$ times its first copy's probability. Prescribe three probabilities by \eqref{Cut-Facets:prob},
\[
              1/B,\qquad x/B,\qquad (x-y)/B ,
\]
for the first copies respectively of $w_0,z_0$ and the union of $z_i$ with $i\ge1$. Surplus mass goes to the unused state. These constraints are equivalent to \eqref{Cut-Facets:xy}--\eqref{Cut-Facets:tent}. The only operations required are boundary tests, type selection and increment. Lemma~\ref{Cut-Facets:local} gives the two-parameter affine section.

For fixed $x$ the largest sum of the $z_i$ is obtained by taking the upper bound at every step. In fact for a preceding value $z$ the next upper bound $\min(z,w_{i-1}-z)/2$ is $1/2$-Lipschitz. By backward induction the optimal remaining sum over $j$ steps is $(1-2^{-j})$-Lipschitz in the preceding value. Adding the next value to the continuation therefore gives a strictly increasing function of that value, proving the claim and the inductive bound.

Writing $T(u)=2\min(u,1-u)$, the maximizing sequence has $z_i=4^{-i}T^i(x)$. Subtracting its $i$th term from the preceding interpolation inserts the midpoints shown in Figure~\ref{Cut-Facets:chords}. Indeed $T^i$ is zero at the old knots, one at the new midpoints and linear between them, and the chord of $x^2$ over length $2^{1-i}$ exceeds the midpoint value by $4^{-i}$. Starting at $y=x$ gives the desired lower boundary. Taking all subsequent $z_i$ zero gives the upper chord, and convexity fills the interval.
\end{proof}

\section{Counting faces and bounding coefficients}
\begin{proof}[Proof of Theorem~\ref{Cut-Facets:facets}]\phantomsection\label{Cut-Facets:pf:facets}
Choose $m=n-O(1)$ so that Theorem~\ref{Cut-Facets:polygon} fits, adding unused bits or isolated terminals. Pinning these back preserves necessity. In the undirected case the purifier counts as the extra terminal. In the directed quotient its affine normalization preserves the injectivity already checked. Thus $d=\Theta(b_n)$. Restrict an irredundant half-space description of the cone to the plane. Discard inequalities that vanish identically there. At the relative interior of each polygon edge at least one remaining inequality is tight, and its line cannot support a second edge. Thus distinct edges require distinct facets, even if the whole plane lies on other supporting hyperplanes. Hence
\[
                    f(K)\ge 2^L+1 .
\]
If the dimension is $D\le2^n$, each facet is spanned by at most $D$ extreme rays. The cones are pointed in the indicated coordinates, so $f(K)\le (1+r(K))^D$. This gives both count lower bounds. Dividing by $(n+1)!$ leaves their orders unchanged. A polyhedron with $s$ inequalities has at most $2^s$ faces, and every facet pulls back to a distinct face of an extension. This gives $\xc(K)\ge\log_2 f(K)$.

For the upper bound use the least minimizing assignment for each visible mask. Every hidden column is monotone by uncrossing. Thus we can reserve one vertex for each monotone Boolean column, at most $2^{O(b_n)}$ vertices by the Dedekind bound \hyperref[part-Mimicking]{Part~I}. Unused vertices are isolated. For each mask impose the cost of this prescribed cut as a linear equality and certify minimality by a flow of the same value between the two identified sides. Use pins in the directed case and account for the common constant and affine normalization. This homogeneous linear extended formulation has at most $s=2^{O(b_n)}$ rows and variables with bounded integral entries. It proves the upper estimates for extension complexity and, by face counting, both face numbers.

For the coefficient upper bounds, replace free variables by differences and add slacks. Every extreme ray of the resulting nonnegative kernel is supported on a minimally dependent set of columns, by perturbing in a second kernel direction on that support if one exists. Its coordinates are minors after rescaling. Every extreme ray downstairs is the image of at least one such ray up to scale. Hadamard's inequality gives $O(s\log(s+1))$ bits after increasing $s$ by a constant factor. The cones are full dimensional in their chosen coordinates. For $H_n$ this is \cite[Proposition 1]{avis}. For $D_n$ the negative squarefree monomials of degree at least two are a basis and have the representations $\min(0,|I|-1-\sum_{i\in I}x_i)$. Taking minors of independent spanning rays of a facet gives the claimed bit upper bound on its primitive normal. Conversely the number of distinct integer vectors of length at most $2^n$ with at most $h$ bits per coefficient is at most $2^{(h+2)2^n}$ in fixed dimension. Apply the two count lower bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cut-Facets:mine}]\phantomsection\label{Cut-Facets:pf:mine}
There are at most $2^{N2^n}$ choices of one optimizing shore for every coordinate on a graph of order $N$. For a fixed choice the feasible edge weights are determined by nonnegativity and at most $2^{n+N}+N^2$ homogeneous linear inequalities in at most $N^2$ variables. The cone is pointed, so it has at most $(2^{n+N}+N^2+1)^{N^2}$ extreme rays, by choosing defining equalities. Their images over all choices generate $H_{N,n}$. Thus its number of facets is at most
\[
                2^{O(2^n(N2^n+N^2(n+N)))} .
\]
If all the required facets occur, Theorem~\ref{Cut-Facets:facets} forces $N\ge 2^{\Omega(b_n)}$. For the spanning interpretation one may first enlarge $N$ to at least the order of a spanning family of $H_n$. In fact graphs on $n+1$ terminals and one additional vertex already span. A star with unit leaves on a subset $I$ of parties and weight $t$ at the purifier gives $\min(|X\cap I|,|I\setminus X|+t)$. Taking $t=|I|$ and $|I|-1$ and subtracting isolates $\ind_{I\subseteq X}$ for each nonempty $I$. Thus the inner cone has full dimension for $N\ge n+2$. If its vectors span a facet of $H_n$, that supporting inequality defines a facet of the inner cone as well. The upper bound follows from the representation on all monotone columns.
\end{proof}

\section{Approximating the cones by semidefinite lifts}
Write $\widetilde D_n$ for the directed cone before taking the quotient. For $K=H_n$ or $\widetilde D_n$ let $P(K)=K\cap[-1,1]^{\dim K}$ in the original table coordinates, and use maximum norm. A semidefinite lift of size $s$ is an affine image of an affine slice of the cone of real symmetric positive semidefinite matrices of order $s$. Multiple blocks are counted by their total order.

\begin{maintheorem}\label{Cut-Facets:sdp}
For absolute $c,\epsilon_0>0$, any set with a semidefinite lift of size $s$ at Hausdorff distance at most $0<\epsilon\le\epsilon_0$ from $P(K)$ satisfies
\[
             \log_2\log_2 s\ \ge\ c\,\epsilon^{-2}\log_2(1+n\epsilon^2)
\]
for all large $n$. In particular any semidefinite lift of either full cone, also after the directed quotient, has size $2^{2^{\Omega(n)}}$.
\end{maintheorem}

The proof uses the semidefinite lower bound of Kothari and Lin \cite[Definitions 1.3--1.4 and Theorem 2.1]{kl}. A relaxation of Max 3-XOR on $d$ variables has one spectrahedron, a feasible matrix for each assignment, and a linear functional for each instance whose values at those matrices are the fractions satisfied. If its supremum is at most $3/4$ for every instance of optimum at most $5/8$, its size is at least $2^{d^{\Omega(1)}}$. The uniform law on a parity class is pairwise uniform, so the hypothesis of their theorem holds. We use this result only in Theorem~\ref{Cut-Facets:sdp}.

\begin{proof}\phantomsection\label{Cut-Facets:pf:sdp}
Use a row listing $d$ bits and a coordinate with eight letters for every ordered triple of positions. A column copies the row by equality at every coordinate. Forbid a triple in the row and a bit in the column whenever they disagree at one of its positions. There are $O(d^3)$ coordinates and tests. An assignment gives a solution concentrated on one word.

We describe a system of linear tests on a table $f$ on a split slice. Use the construction of \hyperref[part-Approximate-Cuts]{Part~II, Section 6}, taking its two integers $r,l$ with $d=\lfloor 2^{arl/4}\rfloor$ for a sufficiently small constant $a$. There are at most $r C^l$ terminals and the table on \emph{all} masks has norm at most $B=C\sqrt r$. The same table restricted to the split slice is in $\widetilde D$ with this bound. Set $c=1$ in the tests of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1}, use no addresses and take $g=f(0,0,0)$ in its input, output and port notation. The fixed inactive template is the one-row, one-column case of \eqref{Cut-Facets:sdph}. For clarity, writing $P,R,S,Q$ for the four selected-bit indicators it is
\begin{equation}\label{Cut-Facets:sdph}
       h(H)=\min(P+S(1-Q),P(1-R)+1-Q).
\end{equation}
Impose every test there with tolerance $\delta$, including simultaneous tests and the upper bound $\delta$ on each forbidden cell. Additivity on a group can be tested against the sum of its singleton changes. For every triple $I$ and letter $b$ introduce $0\le z_{I,b}\le1$ with
\[
                 z_{I,b}\le t(X_{I,b},0,0)+\delta .
\]
Here $X_{I,b}$ is the letter's set of tags and $t$ is the normalized difference in that theorem. Every linear form has bounded coefficient sum in absolute value. There are $O(d^3)$ conditions. By the one-letter calculation of \hyperref[part-Approximate-Cuts]{Part~II, Section 6}, each assignment has a table satisfying these tests within $\delta/4$ with its true triple indicators as $z$. Choose the construction tolerances after fixing $\delta$.

Conversely if a represented table passes with tolerance $2\delta$, the quantitative coupling theorem with simultaneous tests gives a distribution on row words. Each copied coordinate disagrees with its column copy with probability $O(\delta)$. The listed forbidden pairs likewise have probability $O(\delta)$ each. Hence for each fixed $I$ the triple letter differs from the corresponding three row bits with probability $O(\delta)$, by summing over three comparisons in the same coupling. The one-letter upper bound in that theorem gives
\[
            z_{I,b}\le\Pr[\text{the row bits on }I\text{ equal }b]+O(\delta).
\]
All constants are independent of $d$. No simultaneous correctness of the entire list is required.

Let $Y$ be the proposed approximation. Apply the linear tests to $B y$ for $y\in Y$ on the specified masks, with tolerance $\delta$. If $2B\epsilon$ times the maximum coefficient norm is at most $\delta/2$, the Hausdorff condition gives a feasible point for every assignment, retaining its exact indicators. In the reverse direction every feasible point is within $2B\epsilon$ of an appropriately scaled table from $P(K)$, so the preceding soundness estimate applies. The factor two allows unattained distances. The extended system has size $s+O(d^3)$ by using nonnegative diagonal entries for slacks and $z$, and a fixed unit entry for constants. An instance reads the average of the sums of its satisfying triple entries. This gives its true value at the chosen assignment points. The supremum is at most the true optimum plus $O(\delta)$, by taking expectations in a single row law. Fix $\delta$ small enough for the stated Max 3-XOR bound.

As in \hyperref[Approximate-Cuts:gauss]{Part~II, Theorem A}, choose $r=\lfloor\theta\min(n,\epsilon^{-2})\rfloor$, $l=\lfloor\log_C(n/r)\rfloor$ with sufficiently small fixed $\theta$ and $\epsilon_0$. Pad unused terminal positions and fix them when reading the tests. The lower bound on $s+O(d^3)$ gives the claimed estimate.

For a lift of the full cone, intersect with the box by using $O(2^n)$ additional scalar inequalities, and take $\epsilon=1/\sqrt n$. In the quotient first restore the affine summand with $O(n)$ pairs of nonnegative variables. The lower bound survives both changes. The linear lift in Theorem~\ref{Cut-Facets:facets} gives an upper bound $2^{2^{O(n)}}$.
\end{proof}

\clearpage
\endgroup
\begingroup
\def\theHsection{V.\arabic{section}}
\def\theHmaintheorem{V.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{V.\arabic{figure}}
\def\theHtable{V.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{V.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{V. Validity of holographic entropy inequalities is EXPTIME-complete}{chapterV}
\phantomsection\label{part-Cut-Validity}
\markboth{Eren Ercan}{Part V}
\begin{center}
{\scshape Part V}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Validity of holographic entropy inequalities is EXPTIME-complete\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Cut-Validity:#1]{Theorem~\ref*{Cut-Validity:#1}}}
\newcommand{\pglink}[1]{\hyperref[Cut-Validity:#1]{p.~\pageref*{Cut-Validity:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Cut-Validity:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{A single inequality}
Let $H_n$ be the graph model of the holographic entropy cone \cite{bao,avis}. Take $n+1$ terminals, one distinguished. For every nonempty subset of the other $n$ terminals record the minimum capacity of an undirected cut inducing just that subset on the first side. Allow any finite graph and arbitrary nonnegative real edge weights. Also let $\D_n$ consist of the functions on $n$ bits obtained by minimizing a submodular quadratic over any finite number of extra bits. Equivalently use directed cut costs with a source and a sink and an arbitrary additive constant. Affine functions form the lineality space of $\D_n$.

\begin{maintheorem}\label{Cut-Validity:valid}
Given the full list of integer coefficients $q$, deciding whether $q\cdot f\ge0$ for every $f\in H_n$ is $\mathrm{EXPTIME}$-complete under polynomial-time many-one reductions. The same holds for $\D_n$. In both cases hardness holds with coefficients in $\{-1,0,1\}$, with coefficient sum zero and with the sum over terms containing any given terminal equal to zero.
\end{maintheorem}

Avis and Hern\'andez-Cuenca \cite[Problem 2]{avis} ask for the complexities of membership and validity. Hippel\"ainen \cite[Theorem 4.8]{hip} proves $\mathrm{EXPTIME}$-completeness when the input lists the terms, even for three right-hand terms with equal coefficients. As he notes on pages 25 and 26, passing to a full coefficient vector can increase the input length exponentially. We encode the computation using only logarithmically many parties in its circuit description length, so the whole vector can be written in polynomial time. The membership result in \hyperref[part-Cut-Complexity]{Part~III} and Theorem~\ref{Cut-Validity:valid} give the same classification for both. For validity one must combine all constraints into \emph{one} inequality. Points arbitrarily close to the face must also satisfy the inequality in the rejecting case. We use an explicit error estimate and a circuit whose output has very small mass.

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Validity:valid]{Validity}&One balanced inequality with unit nonzero coefficients tests an exponential computation.&\pglink{pf:valid}\\
\hyperref[Cut-Validity:localgap]{Local extension}&Nonexpansion on every set of $2^{c m}$ points can coexist with a constant global gap.&\pglink{pf:localgap}\\
\hyperref[Cut-Validity:lip]{Lipschitz extension}&Data at $O(\log m)$ vertices suffice for EXPTIME-completeness in dimension $m$.&\pglink{pf:lip}\\
\hyperref[Cut-Validity:gap]{Sparse lists}&A fixed normalized gap in the violation is NP-hard to detect.&\pglink{pf:gap}\\
\hyperref[Cut-Validity:unitmargin]{Constant margin}&A balanced unit inequality can fail by a constant and still require $2^{n^D}$ vertices for any fixed $D$.&\pglink{pf:unitmargin}\\
\hyperref[Cut-Validity:witness]{Counterexamples}&The largest necessary order has the sharp double logarithm even for small coefficients.&\pglink{pf:witness}\\
\hyperref[Cut-Validity:faces]{Exposed faces}&Every homogenized rational polytope is a linear image of a face with logarithmically many terminals.&\pglink{pf:faces}\\
\hyperref[Cut-Validity:read]{Circuit laws}&One nonnegative functional controls all errors of a law read from a graph.&\pglink{pf:read}\\
\hyperref[Cut-Validity:near]{Near facets}&At every facet through a single ray, arbitrarily small perturbations force large treewidth.&\pglink{pf:near}\\
\hyperref[Cut-Validity:chainbound]{Small probability}&A doubling recurrence suppresses exponential error growth with a linear-size circuit.&\pglink{pf:chainbound}
\\\bottomrule\end{tabularx}\end{center}

Figure~\ref{Cut-Validity:tworates} explains the choice of the inequality. Here $T$ is the computation time, $E$ measures error in the laws and $a_t$ bounds the mass of a wrong symbol at one cell. A second law of masses $m_i$ controls how much a wrong computation could gain.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},x=1cm,y=1cm]
\fill[MidnightBlue!5,rounded corners] (0,0) rectangle (7.05,3.55);
\fill[BrickRed!5,rounded corners] (7.25,0) rectangle (14.35,3.55);
\node at (3.52,3.18) {A wrong update can use any predecessor};
\foreach \x/\lab in {1.25/{i-1},3.5/i,5.75/{i+1}}{
\node[draw=MidnightBlue,fill=white,rounded corners] at (\x,2.43) {$(t-1,\lab)$};
\draw[->,MidnightBlue] (\x,2.08)--(3.5,1.43);}
\node[draw=MidnightBlue,fill=white,rounded corners] at (3.5,1.17) {$(t,i)$};
\node at (3.5,.44) {$a_t\le 3a_{t-1}+4E$};
\node at (10.8,3.18) {A split divides the error from the next index};
\foreach \x/\k in {8.45/0,10.8/1,13.15/2}{
\node[draw=BrickRed,fill=white,rounded corners] (v\k) at (\x,1.95) {$m_{\k}$};}
\draw[->,BrickRed] (v2)--node[above] {$1/2$} (v1);
\draw[->,BrickRed] (v1)--node[above] {$1/2$} (v0);
\node at (10.8,.93) {$m_0\le 2^{1-L}c+4E$};
\node at (10.8,.44) {$L=16T$};
\end{tikzpicture}
\caption{The computation may amplify a local error for $T$ steps. The inequality rewards only the first index of a second process. Its mass decays faster than the computation can amplify errors.}\label{Cut-Validity:tworates}
\end{figure}

For an inequality failing somewhere on the cone, a counterexample is a graph witnessing strict failure. Measure integral size by total edge weight, or the sum of absolute quadratic coefficients in the directed model. Put $b_n=\binom n{\lfloor n/2\rfloor}$.

\begin{maintheorem}\label{Cut-Validity:witness}
For either cone there are false inequalities with $O(n)$ bits per coefficient for which every counterexample needs $2^{\Omega(b_n)}$ vertices and every integral counterexample needs total weight $2^{2^{\Omega(b_n)}}$. These orders are sharp, with $O$ in place of $\Omega$ for the upper bounds. Even the largest component outside the terminals and pins can be forced to have the stated order.
\end{maintheorem}

\begin{maintheorem}\label{Cut-Validity:faces}
Let $P$ be a nonempty bounded rational polytope given by inequalities of binary length $s$, or the convex hull of the satisfying assignments of a Boolean circuit of description length $s$ including its inputs. Then
\[
                 \{(\lambda,\lambda x):\lambda\ge0,\ x\in P\}
\]
is a linear image of an exposed face of each cone on $O(\log(s+2))$ bits. For directed cuts the map factors through the quotient by affine functions.
\end{maintheorem}

The face is exposed by a nonnegative sum of elementary submodularity slacks. Each slack on disjoint groups decomposes into elementary squares by telescoping. The construction differs from that of affine sections in \hyperref[part-Cut-Facets]{Part~IV}. It leaves most coordinates of a table free and uses only linear functionals on the observed entries.

\section{Exposing a family of laws}
Let $P(W)$ be a predicate on bit strings and prescribe a fixed number of relations
\[
                         u_j(W)\overset{\rm law}=v_j(W)
\]
on pairs of Boolean output tuples of equal lengths. Use bounded fan-in circuits. Mark any list of Boolean outputs. We allow a nonnegative measure of arbitrary total $c$, and compare output measures by their $\ell_1$ distance, without dividing by $c$.

\begin{theorem}\label{Cut-Validity:read}
For a description of length $s$ there are integer linear functionals $c,\Lambda$ and one functional $d_i$ per marked bit on a cut table with $O(\log(s+2))$ bits. They are computable in polynomial time, annihilate affine functions in the directed case and have polynomially bounded coefficients. On either cone $c,\Lambda\ge0$. Every satisfying measure of mass $c$ with the required equalities gives a table with this value of $c$, with $\Lambda=0$ and $d_i$ its mass on bit $i$ equal to one.

Conversely a table gives a measure $\mu$ of mass $c$ on input strings such that
\begin{equation}\label{Cut-Validity:robust}
 \mu(P=0),\quad \|(u_j)_*\mu-(v_j)_*\mu\|_1,\quad
 |d_i-\mu(\text{bit }i=1)|\quad\text{are each at most }K\Lambda ,
\end{equation}
for an explicit polynomially bounded positive integer $K$. The assertion also holds with $m+O(1)$ terminal bits for circuits local on the $d=\Theta(b_m)$ sites of \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1}, with description length polynomial in $d$.
\end{theorem}

\subsection{A fixed submodular table}
Use $a$ rows and $b$ columns, both positive constants. For each row take terminals $P_r,R_r$, for each column $S_j,Q_j$. Their set is $M$. For $H\subseteq M$ write $P,R,S,Q$ for the sets of indices selected in the four families. Put
\begin{equation}\label{Cut-Validity:template}
 h(H)=\min\{|P|+|S\setminus Q|,\ |P\setminus R|+b-|Q|\}.
\end{equation}
Then $r(H)=h(H)+|R|+|Q|$ is a connected matroid rank. Indeed it is the rank of the vectors $Q_j=S_j=e_j$, $R_i=f_i$, $P_i=f_i+\sum_j a_{ij} e_j$ over the rationals, where the $e_j,f_i$ are a basis and $(a_{ij})$ has every square minor nonzero. Such a rational choice exists since the product of the minors is a nonzero polynomial. After eliminating one pivot per selected row, the complete pairs contribute $\min(|P\cap R|,b-|S\cup Q|)$ independent directions modulo the selected $e_j$. Adding $|P\cup R|+|S\cup Q|$ gives \eqref{Cut-Validity:template} after subtracting $|R|+|Q|$. The circuits $\{Q_j,S_j\}$ and $\{P_i,R_i,Q_1,\ldots,Q_b\}$ connect the elements.

For a row add a switch which when selected replaces $H$ by $H\cup\{P_i\}$ in $h$. This adds a parallel copy in the rank. For a column a switch \emph{omitted} deletes $Q_j$ from $H$. On complementing all bits this is a parallel extension in the dual matroid, up to a modular function. The dual of a connected matroid is connected, so all these templates have the same property below.

\begin{lemma}\label{Cut-Validity:tight}
For a connected matroid rank $r$ on $m\ge2$ elements, sum the elementary submodularity slacks of a submodular $z$ over all squares tight for $r$. If the sum is $\ell$, then $z$ is within $20(m+1)^4\ell$ uniformly of a modular function plus $c r$, with $c\ge0$ the marginal drop of any one fixed element from the empty context to the full remaining context. The modular function can be chosen to match the empty and singleton values after subtraction of $c r$.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Validity:pf:tight}
For each element $i$ write $a_i$ for its empty marginal and $a_i-c_i$ for its last marginal in $z$. Where the rank increment is one, a path from the empty context preserves that increment at every step. Telescoping the tight squares gives a marginal within $\ell$ of $a_i$. For increment zero use the path to the full context. On a circuit containing $i,j$ the square based at the other circuit members has rank drop one for both. The two ways of computing its slack give $|c_i-c_j|\le4\ell$. Connectivity gives $|c_i-c|\le4m\ell$. Sum the marginal errors along any chain to the desired set. Connectedness excludes loops and coloops, giving the asserted interpolation. The same proof applies after complementing all bits, with the same drops.
\end{proof}

\subsection{The linear functionals}
\begin{proof}[Proof of Theorem~\ref{Cut-Validity:read}]\phantomsection\label{Cut-Validity:pf:read}
We first work with a represented table $f(A,X,Y,H)$ as in \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1}. Here $A$ is a set of selected address bits. Input tags $X$ are selected and output tags $Y$ are omitted. As usual $0$ means an empty set. Let $M_0$ consist of all $R,Q$ terminals. Write
\begin{align*}
 u_A(X)&= f(A,X,0,M)-f(A,0,0,M),\\
 v_A(Y)&= f(A,0,Y,0)-f(A,0,0,0),\\
 t_A(X,Y,H)&= f(A,X,Y,H)-f(A,0,0,H)-u_A(X)-v_A(Y).
\end{align*}
All $t$ are nonnegative by diminishing differences in the selected bits. A coordinate has a group of letter tags, a lower address $A_i$ in a row or an upper address $B_j$ in a column. Each specified comparison meets at $A_i\subseteq A\subseteq B_j$. Each coordinate has at least one comparison requiring equality of letters.

Take $c$ to be the drop of the $P_1$ marginal across all other ports at empty address and inactive tags. Build $\Lambda$ by summing the following nonnegative linear forms, counting repetitions.
\begin{enumerate}
\item At empty address with inactive tags take the tight squares of \eqref{Cut-Validity:template}. Add the separation slack
\[
      f(\mathrm{all},0,0,0)+f(0,0,0,M)
        -f(\mathrm{all},0,0,M)-f(0,0,0,0).
\]
\item At every lower address take the tight squares of the row switch template, grouping its whole set of letter tags as the switch. For each upper address use its column switch template with the selected switch meaning no omissions. Also take the corresponding switches at full address on a fixed set containing all tag groups of the row and at empty address for each column using a corresponding superset. Use every tag of the port in the constructions, including any constant profiles. In each case the other tags are inactive.
\item For each coordinate at its test address, include the deficits of additivity on its letter group at $H=M$ and $H=0$. The deficit is the sum of the individual changes minus the simultaneous change, with the other side inactive. On output groups use changes by omission.
\item For each forbidden pair of letters add $t_A(X_b,Y_e,M_0)$ at its meeting, with singleton tags $X_b,Y_e$. This includes the off-diagonals for all equality comparisons.
\end{enumerate}
Grouping disjoint selected bits preserves submodularity, and on a group changed by omission we complement the whole group of variables together. Thus the sum has the stated signs. A marked bit read at a row coordinate has $d_i=t_{A_i}(X_1,0,0)$.

Subtract a single modular function on ports so that at empty address the inactive table agrees with $c h$ up to a constant on empty and singleton masks. This does not change any functional. At any address and mask the inactive increment from the empty mask differs from that at empty address by at most $\Lambda$. Indeed the drop is between zero and the separation slack by diminishing differences. Put $m_0=|M|+1$ and $D=20(m_0+1)^4$. Lemma~\ref{Cut-Validity:tight} now gives inactive error at most $(D+1)\Lambda$ using $g(A)=f(A,0,0,0)$.

In a switch template the scalar from the lemma can be taken to be the drop of $P_1$ on the larger ground set. On the inactive slice the template still has drop one, and the observed drop there differs from $c$ by at most $2\Lambda$. Thus the new scalar differs from $c$ by at most $(4D+2)\Lambda$. Each template has absolute value at most $m_0$, so after replacing its scalar by $c$ the error is at most $[D+m_0(4D+2)]\Lambda$ from a modular translate. The inactive slice fixes that translate on ports for both switch values, and subtracting $u$ at $M$ or $v$ at $0$ cancels the switch coefficient. It follows that the normalized full test agrees with $c$ times the switched $h$ within $\delta=100(m_0+1)^2D\Lambda$. This includes the simultaneous tests. Submodularity bounds the additivity deficit of any subgroup by the full deficit, so the tag modularity error is at most $\Lambda$.

The template has the required four zero masks. Its cost is one at $\{P_r\}$ and $M\setminus\{Q_j\}$ and at least one on any of the separations in the quantitative theorem. Setting a row switch gives cost at least one whenever a $Q$ is missing. The output switch has the reverse property. Thus for $c>0$ the theorem gives port measures of mass $c$ and common pair couplings with each forbidden cell of mass at most $(L+1)\delta$, where $L=12\cdot10^6(q+1)^2$ for maximum alphabet size $q$. Each marked reading is bounded above by the corresponding mass plus $L\delta$. In fact the absolute difference is at most $(q+2)(L+1)\delta$. The sum of the readings over the group differs from the full reading by at most $2\Lambda$, by the two additivity tests, and the latter differs from $c$ by at most $\delta$. For $c=0$ this last argument and nonnegativity suffice with the zero measure. Thus the proof never divides by a marginal that could vanish.

\subsection{From letters to circuits}
Use two identical lists of coordinates, one per row. A list records each bit and the allowed local truth-table tuple at each gate. Binary comparisons enforce consistency of each tuple with its incident bits. For the predicate require acceptance. A checking column copies both rows by equalities, and comparisons between row zero and this column enforce all gate constraints. Restrict an alphabet by forbidding its unused diagonal entries in the copying comparison. We may thus use a common alphabet of size eight, since gates have at most two inputs. Marked bits are individual bit coordinates. For every requested equality of laws use a further column with one coordinate per tuple position. It copies the $u_j$ positions from row zero and the $v_j$ positions from row one. Add constant bits for empty lists if necessary.

For the general address construction take separate blocks of incomparable codes $E_i,F_j$ of logarithmic length. Use lower addresses $(E_i,0)$ and upper addresses $(\mathrm{all},F_j)$, meeting at $(E_i,F_j)$. For the sharper bound use the occurrence addresses and private copies of \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1}. Its address check uses only the locality of comparisons. Each wire across a tree edge can be copied at its other end. Each added occurrence agrees with its private copy apart from its own error, and two occurrences of a coordinate compare in the \emph{same} coupling to that copy. Their disagreement in the port marginal is therefore bounded by the sum of those errors. No condition excluding four-cycles is used here.

For precision let $R$ be one plus the number of coordinates, occurrences, comparisons, forbidden cells, circuit gates and output positions, counted together including all copies. In any pair coupling, the mass of a forbidden comparison is at most $R(L+1)\delta$ by summing the cells. Replacing occurrence coordinates by fixed representatives costs at most four such errors per comparison. In the coupling to the checking column, summing over its comparisons now bounds the mass of invalid assignments of row zero by $5R^2(L+1)\delta$. Away from these errors every gate has its correct value by induction. Project onto the input bits and recompute the circuits, charging all incorrect bits together to the invalid mass. The two row laws differ in $\ell_1$ by at most $20R^2(L+1)\delta$, by coupling each to the checking column and charging twice the disagreement. Passing through each tuple column in precisely the same manner compares the two output laws. These estimates and the reading bound give \eqref{Cut-Validity:robust}, for example with
\[
              K=10^6(m_0+1)^2 D (R+q+1)^4(L+1).
\]

Conversely use a satisfying measure on the two lists and the checking column. The common tuple distributions furnish the other columns, with pair couplings given by projection. Unspecified pairs may use any coupling. Use the word network of \hyperref[part-Approximate-Cuts]{Part~II, Section 4}, with one implication for each applicable trigger, omitting saturation. Use the specified lower and upper addresses. At a comparison only the desired coordinate is signalled at each tested port, including when several occurrences of that same coordinate fire. At fixed address each gate contributes a constant plus a linear function of its own tag. The inactive port value is $ch$ by paying forced masses and matching whole ports. Full groups, including the simultaneous ones, simply activate a whole port, giving the appropriate switch template. At empty mask a single input letter pays its mass because $R_r$ is absent, so additivity holds there as well as at full mask. The reverse calculation applies to the output. Forbidden comparisons give zero by support of their couplings. Hence $\Lambda=0$ and all readings have the required values. For $c=0$ take the zero table.

Finally evaluate all functionals on a slice with two additional terminals pinned on opposite sides. Every undirected realization restricts to a directed table. Conversely replacing each directed arc by the three undirected edges of \hyperref[part-Approximate-Cuts]{Part~II, Section 4} gives twice the table plus a constant on this slice, which we divide by two. The forms annihilate constants, so their values can be matched exactly. All terms are integer combinations of a polynomial number of entries with fixed-size port blocks. Writing out every coefficient takes polynomial time.
\end{proof}

\section{Linear images of exposed faces}
\begin{proof}[Proof of Theorem~\ref{Cut-Validity:faces}]\phantomsection\label{Cut-Validity:pf:faces}
For a circuit take the face $\Lambda=0$ and read $c$ together with the masses of the input bits. Theorem~\ref{Cut-Validity:read} gives exactly the required cone. For a rational polytope introduce the homogenizing variable $\lambda$. Translate and rescale coordinates so that the polytope lies in the unit cube, using the determinant bound for the vertices to choose a box of polynomial bit length. In homogeneous coordinates the change is linear. Require nonnegative variables $x_i\le\lambda$ for the new coordinates, clear denominators, introduce slacks and implement integer coefficients by successive doublings and additions. This gives polynomially many homogeneous equalities between sums of nonnegative variables.

Use one state for each occurrence of a variable, including both occurrences in a doubling. Add tautological equations for any unrepresented observed variable. Restrict the state by a circuit to this finite list. Impose invariance under the permutation cycling all occurrences of each variable. Equate two further output distributions, one giving the equation index on left occurrences and a dummy elsewhere, the other giving the index on right occurrences and the same dummy elsewhere. Each variable thus has a common mass per occurrence, and these masses satisfy precisely the equations. Conversely every nonnegative solution gives such a finite measure, with total the sum over occurrences. There is no normalization on this total. Observe one occurrence of each $x_i$ and of $\lambda$ by its indicator and invert the coordinate change. At $\lambda=0$ all observed coordinates vanish. This proves the assertion.
\end{proof}

\section{An inequality testing an exponential computation}
\subsection{Two equalities for a small probability}
\begin{lemma}\label{Cut-Validity:chainbound}
Let $L$ be a power of two. There is a predicate on $(i,b)$ with $0\le i<L$ and $b\in\{0,1\}$, and two equalities of laws, such that the exact mass of the event $i=0$ is $c/(2^L-1)$ for total mass $c$. Such a measure exists for every $c\ge0$. If the $\ell_1$ error in each equality is at most $E$, the event has mass at most $2^{1-L}c+4E$. The circuits have size $O(\log L)$ for $L\ge2$.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Validity:pf:chainbound}
Forbid $(0,1)$. Require invariance under switching $b$ at positive $i$. Equate the law giving $i$ on $(i,0)$ with $i>0$ to that giving $i+1$ on both states for $i<L-1$, using a common dummy in all other cases. Write $m_i$ for the mass at index $i$. Exactly, $m_i=2m_{i-1}$ for $i>0$, with an equal split there. With errors the split differs from half by at most $E$ and the comparison loses at most $E$, so $m_{i-1}\le m_i/2+2E$. Iterating backwards proves the estimate, even if the predicate sometimes fails. In detail, the accumulated error is at most $2E\sum_{j\ge0}2^{-j}=4E$. Binary increment and endpoint tests suffice.
\end{proof}

\subsection{The reduction}
\begin{proof}[Proof of Theorem~\ref{Cut-Validity:valid}]\phantomsection\label{Cut-Validity:pf:valid}
For the upper bound, if there are $N$ masks assign one vertex to every binary column of length $N$, in addition to terminals and pins. In any realization one may choose one minimizing cut per mask and merge vertices with identical columns. Every new cut lifts, so the chosen cuts remain optimal. Introduce nonnegative capacities and prescribe the cost of the indicated shore for every mask, certifying its optimality by a flow of the same value between the identified sides. Use a common free additive constant in the pinned case. In the undirected case use both orientations with the edge capacity as bound. Omit trivial masks of known cost zero. Add $q\cdot f\le-1$, equivalent to strict violation by scaling. This linear program has size singly exponential in the explicit input length and can be solved deterministically in exponential time.

For hardness take a deterministic single-tape machine running in exponential time. Pad so that it finishes by returning to a marked origin and staying there in an absorbing accepting or rejecting state. Use $T=2^{p(n)}\ge 4$ times for a polynomial $p$ large enough that the machine is stationary before time $T-1$. Use a circular tape of length $B=4T$ and keep the head in the one-sided region by the marked boundary. Symbols store the tape letter, mark and any head state. A fixed deterministic function of three adjacent symbols gives the central symbol one step later, extended arbitrarily on illegal triples. Padding and a single tape cost at most a polynomial in the original time.

The two estimates in Figure~\ref{Cut-Validity:tworates} now enter the same inequality. The input to the circuits of Theorem~\ref{Cut-Validity:read} contains a cell $(t,i)$ in $\ZZ/T\ZZ\times\ZZ/B\ZZ$, its symbol $z$ and the three symbols $z_b$ of its proposed predecessors. Check the initial condition at time zero, the deterministic update otherwise and the accepting head at the final origin. Check symbol legality. The input word of the machine is hardwired into the initial condition. Impose
\[
             (t,i,z)\overset{\rm law}=(t-1,i+b,z_b)
                       \qquad(b=-1,0,1).
\]
At time zero take predecessors cyclically but impose no update. Also include the index and bit of Lemma~\ref{Cut-Validity:chainbound} with $L=16T$, its predicate and its two equalities. Mark the output testing index zero, with reading $d_0$. All circuits have polynomial size. Output the single inequality
\begin{equation}\label{Cut-Validity:distinguish}
                          10K\Lambda-d_0\ \ge\ 0 .
\end{equation}
If the computation accepts, use its uniform cell measure times an independent exact index measure of total one. This gives $\Lambda=0$, $d_0=1/(2^L-1)>0$.

Suppose the computation rejects. For an arbitrary table in the cone apply \eqref{Cut-Validity:robust} with $E=K\Lambda$. The address marginal differs in $\ell_1$ by at most $E$ from each of its translates by $(-1,0),(-1,1)$. Every translation uses at most $T+2B$ such steps and inverses. Averaging gives each address mass at least $c/(TB)-(T+2B)E$.

Let $a_t$ be the largest mass at any one cell of time $t$ bearing a symbol different from the true symbol. Then $a_0\le E$. At positive time a wrong symbol entails either a predicate failure or some wrong predecessor. At a fixed cell the mass of one wrong predecessor is at most $a_{t-1}+E$, by the appropriate joint-law comparison. Thus $a_t\le3a_{t-1}+4E$, so $a_t\le 3^{t+1}E$. At the final origin even a correct symbol violates the predicate. It follows that
\[
                  c\le TB(3^T+1+T+2B)E .
\]
For $B=4T$, $T\ge4$ the factor multiplying $E$ is at most $2^{16T-1}$. Lemma~\ref{Cut-Validity:chainbound} and the reading error therefore give $d_0\le6E$. This proves validity in the rejecting case.

Deterministic exponential time is closed under complementation. The construction is a many-one reduction, with enough address bits retained that the number of entries dominates the circuit size. The coefficients of \eqref{Cut-Validity:distinguish} are polynomial in this size. All forms annihilate affine functions on the pinned slice. This already gives the polynomial coefficient bound.

\smallskip\noindent\textit{Removing every multiplicity.}
We now give a general reduction for any integer functional with coefficient sum zero on the directed cone. Write it as a sum of $s'$ differences $f(X_i)-f(Y_i)$, with repetitions. Denote the original bit set by $V$. Add two disjoint sets of $\lceil\log_2(s'+1)\rceil$ new bits and one further bit $z$. Let $A$ be the whole first set. Choose distinct proper subsets $L_i$ of $A$ and distinct nonempty subsets $B_i$ of the second set. Put $H_i=A\cup B_i$ and $U_i=H_i\cup\{z\}$. Thus
\[
                      L_i\subsetneq A\subsetneq H_i\subsetneq U_i .
\]
For a table $F$ on the enlarged set write $r(J)=F(V,J)-F(0,J)$. Replace the functional by
\begin{equation}\label{Cut-Validity:units}
             \sum_i\big[F(X_i,H_i)-F(Y_i,H_i)+r(L_i)-r(U_i)\big].
\end{equation}
The $3s'$ marker sets are all distinct. Cancel any zero differences. Every remaining coefficient is $1$ or $-1$. For any submodular $F$ the increment $F(X,H_i)-F(X,A)$ lies between its values at $V$ and $0$. Hence the loss in the $i$th difference from using $H_i$ instead of $A$ is at most $r(A)-r(H_i)\le r(L_i)-r(U_i)$. The functional in \eqref{Cut-Validity:units} dominates the original functional on the single restriction to $A$. That restriction still has a cut representation. Conversely a witness to failure extends by ignoring the new bits, giving the identical violation. Its $\ell_1$ coefficient norm increases by a factor of at most three, since each pair of signed units gives at most six units. This proves equivalence.

The new form still annihilates affine functions if the original one did. Use \eqref{Cut-Validity:units} on the directed form of \eqref{Cut-Validity:distinguish} before passing to the undirected split slice. Take the excluded pin as the purifier. The included pin occurs in every term, so its balance follows from coefficient sum zero, and distinct masks remain distinct. Since $s'$ is polynomial, writing the full enlarged list still takes polynomial time. This proves Theorem~\ref{Cut-Validity:valid}.
\end{proof}

\section{Small coefficients and large counterexamples}
\begin{proof}[Proof of Theorem~\ref{Cut-Validity:witness}]\phantomsection\label{Cut-Validity:pf:witness}
Use only Lemma~\ref{Cut-Validity:chainbound}, now with $L=2^d$ for $d=\Theta(b_m)$, and use \eqref{Cut-Validity:distinguish} with the corresponding $K$. The index increment is local on the bounded-degree tree of \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1}. In preorder, collect an all-ones flag from each subtree and send carries back down, each child receiving the incoming carry times the parent's bit and the flags of preceding siblings. Endpoint tests and the constant number of control bits use the same tree. Thus the number of bits is $m+O(1)$, and every coefficient has $O(m)$ bits. As before the exact law violates the inequality. For any violation write $v=d_0-10K\Lambda$. Then
\[
                  0<v\le 2^{1-L}c-5K\Lambda\le2^{1-L}c .
\]
At integral weights $v$ is a positive integer. As $c$ is a difference of two marginal values, the total weight is at least $2^{L-1}/4$.

For real weights on a graph with $N$ total vertices choose one minimizing shore per mask and require its optimality against every other shore. Impose $v\ge1$ and nonnegative capacities. In the directed case split signed unary and constant coefficients. There are $O(N^2)$ variables after combining parallel edges. All constraint coefficients have $O(m)$ bits, including those of $v$ obtained by summing over the $2^{O(m)}$ masks. A feasible system has a basic feasible solution since it lies in the nonnegative orthant. By Cramer's rule its total weight is at most
\[
                         2^{O(N^2(m+\log(N+1)))} .
\]
The same lower bound from $v\ge1$ forces $N\ge2^{\Omega(d)}$. If the graph has several components off the terminals, its table is the sum of their tables with incident terminal edges, and a terminal-only term. The pinned case also allows the constant to be separated. At least one summand violates the inequality, so the bound holds for a single component. Take $m=n-O(1)$, padding by ignoring extra directed variables or fixing extra terminals with the purifier in the tested masks. Those terminals can be merged into the purifier on restriction.

For the upper bounds use least optimal shores. Their monotone Boolean columns number $2^{O(b_n)}$ by \hyperref[part-Mimicking]{Part~I}. Repeat the fixed-shore argument with this number of vertices and clear the common determinant denominator. For inequalities with the stated coefficient bound this produces an integral violation of total weight $2^{2^{O(b_n)}}$. This proves sharpness. The conversion \eqref{Cut-Validity:units} preserves a lower bound on order, since a violation on the enlarged set restricts to a violation at $A$ with the same hidden vertices. It adds $O(n)$ bits here, so even balanced unit coefficients force doubly exponential order and triply exponential integral weight, with a possibly smaller constant in the innermost exponent.
\end{proof}

\subsection{Violation with a visible margin}
The preceding example forces high order by making a violation extremely small. High order alone persists at a substantially larger separation.

\begin{corollary}\label{Cut-Validity:margin}
There are integer inequalities on either cone with $O(n)$ bits per coefficient and a table $f$ such that
\[
            -q\cdot f \ \ge\ 2^{-O(n)}\|q\|_1\|f\|_\infty>0 ,
\]
yet every violation needs treewidth $2^{\Omega(b_n)}$ outside the terminals and pins.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Validity:pf:margin}
Use the undirected construction in the proof of \hyperref[Approximate-Cuts:approx]{Part~II, Theorem B}. Its error argument works with uniform \emph{additive} error $2^{-C n}$ on the original table, since only that error on the pinned slice enters the proof. The same is true of the directed example before pinning. These tables have norm at most $2^{O(n)}$ and are nonzero. Normalize the chosen table $f$ to norm one. Its distance in maximum norm to the closure of the cone generated by tables of hidden treewidth below $2^{c b_n}$ is at least $\gamma=2^{-C'n}$ for suitable fixed $c,C'>0$. Indeed each finite sum still has treewidth below that bound after deleting the terminals and pins, so \hyperref[Approximate-Cuts:width]{Part~II, Theorem D} gives the distance bound before taking closure. Distance is unchanged on taking closure.

Separate this closed cone from the open box of radius $\gamma$ about $f$. There is a valid functional $q_0$ on the smaller cone with $\|q_0\|_1=1$ and $q_0\cdot f\le-\gamma$. For undirected cuts, round each entry upwards to the nearest multiple of $\gamma/(2N)$, where $N$ counts the entries and $\gamma$ may be taken dyadic. Nonnegative tables preserve validity. For directed cuts first use the coordinates
\[
          g(X)=\sum_{i\in X} f(\{i\})-(|X|-1)f(0)-f(X),
                 \qquad |X|\ge2.
\]
They are nonnegative by submodularity. The functional annihilates affine functions since the smaller cone contains them with both signs. Thus its coefficients in $g$ coordinates are just the negatives of its nonsingleton, nonempty coefficients. Round upwards there at mesh $\gamma/(8(n+1)N)$, so converting back changes the original $\ell_1$ norm by at most $\gamma/2$. Clearing the common denominator gives the asserted bit length and margin in either case. Any violating graph of smaller hidden treewidth would give a point in the smaller cone.
\end{proof}

\section{Balanced inequalities with a constant gap}
Write the terms of a sparse inequality as a list of masks and signs. This section uses the same balance and unit coefficients as Theorem~\ref{Cut-Validity:valid}. For a nonzero functional $q$ we measure violation at $f\ne0$ by
\[
                 \frac{-q\cdot f}{\|q\|_1\|f\|_\infty}.
\]
In the directed case the norm is taken on the given representative. For undirected cuts the empty entry is zero.

\begin{maintheorem}\label{Cut-Validity:gap}
There is a constant $\gamma>0$ for which it is NP-hard to distinguish an inequality having a violation of at least $\gamma$ from one valid on the whole cone, with the violating case designated positive. This holds on either cone for sparse balanced inequalities with coefficients in $\{-1,0,1\}$. For any fixed $\alpha>0$ the reduction from binary constraint graphs with $N$ vertices and edges can use $O(N^\alpha)$ bits, allowing $\gamma$ to depend on $\alpha$.
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Validity:pf:gap}
By the PCP theorem in its constraint graph form \cite{dinur}, for fixed alphabet and some $\rho>0$ it is NP-hard to distinguish satisfiable binary constraint graphs from graphs on which every assignment violates at least a fraction $\rho$ of the edges. Orient edges to specify the order of arguments, and assume there is at least one edge.

Use one row and one column, each with one coordinate per vertex. Copy by equality. At every edge $ij$ forbid the disallowed pairs at row $i$ and column $j$. Use the disjoint letter sets at each coordinate from \hyperref[part-Approximate-Cuts]{Part~II, Section 6}, with no address. They are computable without a satisfying assignment. Take the following parts of the nonnegative functional in the proof of Theorem~\ref{Cut-Validity:read}.
\begin{itemize}
\item $s_0$ consists of the inactive tight squares and the two simultaneous switch tests, using all tags at the respective port.
\item $s_i$ consists of the two switch tests at vertex $i$, their additivity tests at both masks and the off-diagonal copy entries there.
\item $s_{ij}$ is the sum of forbidden cells for that edge, independent of the copy test.
\end{itemize}
Each switch test here means the sum over its tight squares. Let $c$ again be the drop of the row port marginal on the inactive slice. Write
\[
             J=s_0+\mathbb E_{ij}(s_i+s_j+s_{ij}),
\]
with a uniform edge, counting multiplicities. The coefficient norms of $J,c$ are bounded by absolute constants.

We claim $c\le A J$ in the unsatisfiable case of the promise, for a fixed integer $A$. Suppose $c> A J$. Discard every edge with $s_i+s_j+s_{ij}>\lambda c$. At most a fraction $1/(A\lambda)$ is discarded. Keep only the incident coordinates of retained edges, on both sides. For $A\lambda>2/\rho$ some edge remains. The inactive tests and simultaneous switches have error sum at most $\lambda c$. Every retained coordinate and every retained edge has its own error sum at most $\lambda c$.

The normalization preceding \eqref{Cut-Validity:robust} uses only the inactive, simultaneous and individual switch and additivity bounds for each tested group. Thus after one common modular correction the hypotheses of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} hold with $\delta=O(\lambda c)$ and $p=1$. The simultaneous switches may contain tags of discarded coordinates. They still contain all retained groups. In the common coupling of mass $c$, divide by $c$ to get a probability law. Each retained edge fails on the row word with probability $O(\lambda)$, since either its own test fails or its second endpoint disagrees with the copy. Extend a sampled row word arbitrarily on the other vertices. First take $\lambda$ small enough that this probability is less than $\rho/2$, then $A$ large enough that the discarded fraction is less than $\rho/2$. The expected violation fraction contradicts the promise. This proves the claim including $c=0$.

If an assignment satisfies all edges, use the law concentrated on it and its copy. By the construction and full switch estimates of \hyperref[part-Approximate-Cuts]{Part~II, Section 6} each summand of $J$ is as small as desired, with $c$ arbitrarily close to one. Indeed every switch table is within a fixed small tolerance of its template plus a modular translation, every additivity deficit is small at both masks, and forbidden cells are small. The graph has bounded maximum cut-table value for fixed $\alpha$ and fixed tolerances. Thus $AJ-c$ has value at most $-1/2$ on a bounded table.

Clear denominators by multiplying by the edge count. If desired add an elementary submodularity square on two fresh bits to ensure a nonzero functional in every instance. It is zero on the intended witness extended by ignoring those bits. The coefficient norm is $O(N)$ and in fact $O(|E|)$. Apply \eqref{Cut-Validity:units} on the directed slice. The norm grows by at most a factor three, and ignoring all marker bits preserves the entire violation and the table norm. The marker cost is $O(\log N)$. For the undirected case keep the split pins as terminals in the very graph constructed in \hyperref[part-Approximate-Cuts]{Part~II}, with all new bits isolated. Its bound holds on unsplit assignments too. This proves the constant gap. The construction outputs only the mask list, so no weight computation or enumeration of a dense table is needed.
\end{proof}

\begin{maintheorem}\label{Cut-Validity:unitmargin}
For every $D>0$ there are $\gamma_D>0$ and balanced unit-coefficient inequalities on either cone for all sufficiently large $n$ having a violation at least $\gamma_D$, although every violating graph has treewidth at least $2^{n^D}$ after deleting terminals and pins. With violation at least $c/\sqrt n$ the treewidth can be $2^{2^{\Omega(n)}}$.
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Validity:pf:unitmargin}
Use the hard tests of \hyperref[Approximate-Cuts:gauss]{Part~II, Theorem A and Section 6} with parameters $r,l$, $m=rl$ and $d=\lfloor 2^{am/2}\rfloor$. There are $O(d\log^{O(1)}d)$ tested masks. The tests are on a split slice with $p\le r C^l$ free bits, and the entire undirected table has norm at most $B=C\sqrt r$. Denote its restriction by $f$. Every represented directed table agreeing with $f$ within $\kappa$ on the listed masks needs hidden treewidth at least $2^d$ by \hyperref[part-Approximate-Cuts]{Part~II, Section 8}. These constants are fixed.

Project the cone generated by directed representations with hidden treewidth below $2^d$ onto the tested entries and take the closure. A finite sum still has hidden treewidth below the bound. The projected $f$ therefore has maximum-norm distance at least $\kappa$ from this cone. Separation gives a coefficient vector of norm one in $\ell_1$, supported on the list, nonnegative on the small cone and of value at most $-\kappa/2$ on $f$. It annihilates affine functions, which the small cone contains with both signs.

Use the upward rounding in the proof of Corollary~\ref{Cut-Validity:margin}, now only on its nonzero nonsingleton entries in the nonnegative $g$ coordinates. If the list has length $M$, take reciprocal integer mesh at most $\kappa/(16(p+1)MB)$ and at least half this amount, decreasing $\kappa$ if necessary. Returning to table coordinates adds only empty and singleton masks. It changes the norm by at most $\kappa/(4B)$, so the form still violates by at least $\kappa/4$ in absolute value. Clearing the mesh and applying \eqref{Cut-Validity:units} takes $O(\log(p+2)+m)$ additional bits. By the domination property any violation restricts to one of the original inequality with the same hidden vertices, and that inequality is valid at smaller hidden treewidth. Ignoring the marker bits gives a violation of normalized size $\Omega(1/B)$ in either model, using the original undirected graph for the split slice.

For the first assertion, fix $r$ large depending on $D$ and take $l=\lfloor\log_C(n/(3r))\rfloor$. Then $d\ge n^D$ for all large $n$ and the markers take $O_D(\log n)$ bits. For the second take $l=1$ and $r$ a sufficiently small fixed fraction of $n$ so that all markers and pins fit. Pad by ignoring any leftover bits, fixing them on the tested slice. The lower bound survives restriction.
\end{proof}

\subsection{False inequalities arbitrarily close to facets}
Hippel\"ainen \cite[pp.~25--26]{hip} asks about the size of counterexamples near facet inequalities. Use unit $\ell_1$ norm for their inward normals. The following gives a common direction of perturbation at all the facets through one ray.

\begin{theorem}\label{Cut-Validity:near}
For all large $n$ there is an extreme ray $x$ of $H_n$, normalized by $\|x\|_\infty=1$, and a unit vector $q$ such that the following holds for every unit supporting normal $p$ annihilating $x$, in particular every incident facet normal. For every $0<\theta\le1/2$ the normalized inequality with normal
\[
                 p_\theta=(p+\theta q)/\|p+\theta q\|_1
\]
lies within $2\theta$ of $p$, has $p_\theta\cdot x\le-\gamma\theta$ and holds on every graph of hidden treewidth less than $W$. One may take any of the following regimes, choosing $x,q$ separately.
\begin{center}
\begin{tabular}{ll}
\toprule
$W$&$\gamma$\\
\midrule
$2^{n^D}$ for any fixed $D>0$&a constant depending on $D$\\
$2^{2^{\Omega(n)}}$&$c/\sqrt n$\\
$2^{\Omega(b_n)}$&$2^{-O(n)}$\\
\bottomrule
\end{tabular}
\end{center}
One may also require that only $x$ among the extreme rays violates the perturbed inequality, for all sufficiently small $\theta$ if an additional perturbation of order $\theta$ is allowed.
\end{theorem}
\begin{proof}\phantomsection\label{Cut-Validity:pf:near}
Take $q$ from Theorem~\ref{Cut-Validity:unitmargin} or Corollary~\ref{Cut-Validity:margin}, normalized to unit norm. Write its witness of maximum value one as $f=\sum_i a_i x_i$ with $a_i>0$ and $\|x_i\|_\infty=1$ on extreme rays. For any terminal masks $A,Y$ the symmetric difference of optimal shores gives $x_i(A)\le x_i(Y)+x_i(Y\triangle A)$. Choose a maximizing $A$ separately for each $i$ and average over uniform $Y$. Thus $\mathbb E x_i(Y)\ge1/2$ and $\sum_i a_i\le2$. Some $x_i$ has at least half the normalized violation. Use this ray as $x$. Adding $p$ preserves validity at smaller treewidth, and the normalizing factor lies between $1-\theta$ and $1+\theta$. This proves the bounds, decreasing $\gamma$ by a constant factor. The distance estimate follows by first removing the normalization and then subtracting $\theta q$.

For the last assertion add $\theta L u$ before normalization, where $u$ is the sum of all incident facet normals. This functional vanishes on $x$ and is positive on every other extreme ray since their common face is $x$. The number of rays is finite, so some $L$ makes $q+Lu$ positive on all other rays. The distance constant in this version can depend on $n$. All perturbations of rational normals can be chosen rational at rational parameters.
\end{proof}

\section{Extending a map from logarithmically many vertices}
Give both $\{0,1\}^m$ and $[0,1]^m$ their $\ell_1$ metrics. The input consists of pairs of binary vectors prescribing a map on some vertices of the cube. The prescribed map is nonexpansive, fixes the two constant vertices and preserves Hamming weight.

\begin{maintheorem}\label{Cut-Validity:lip}
It is $\mathrm{EXPTIME}$-complete to decide whether the prescribed map extends to a nonexpansive map from all the vertices into $[0,1]^m$, even with only $O(\log m)$ prescribed vertices. Equivalently one may ask for a coordinatewise increasing extension whose coordinates sum to the input weight. With polynomially many prescribed vertices, distinguishing extension constant one from constant at least $1+\sigma$ is NP-hard for some absolute $\sigma>0$, with the larger constant designated positive.
\end{maintheorem}
\begin{proof}\phantomsection\label{Cut-Validity:pf:lip}
The upper bound uses a linear program on the $2^m$ vertices with absolute differences linearized on each edge. An extension fixing both ends has sum $|x|$ at $x$, by its two distances to the ends. On an increasing edge the sum goes up by one, and nonexpansion forces all coordinate increments to be nonnegative. The converse follows along shortest paths.

For a balanced unit inequality with zero coefficient sum write the positive and negative lists as $I_1,\ldots,I_m$ and $J_1,\ldots,J_m$. Include the one pin in every term and the purifier in none, as in our reductions. Prescribe
\[
       (\ind_{\{i\in I_j\}})_{j=1}^m
            \longmapsto (\ind_{\{i\in J_j\}})_{j=1}^m
\]
for every terminal $i$. This includes both ends, and balance preserves weights. By the real contraction theorem of Grimaldi, Headrick, Hubeny and Shteyner \cite[Theorem 3]{real} and the threshold argument below, extension is equivalent to validity. More generally an extension of constant $L$ implies
\[
                    \sum_j f(J_j)\ \le\ L\sum_j f(I_j)
\]
for every graph. Label its vertices by their memberships in chosen minimizing $I_j$ cuts. Threshold each output coordinate uniformly in $[0,1]$ to obtain a candidate cut for $J_j$. The expected total charge per edge is bounded by $L$ times the original charge.

A failure of nonexpansion on the prescribed list, including inconsistent duplicate inputs, certifies invalidity by a single terminal edge. Replace any such instance by the fixed partial map
\[
          0000,\ 1001,\ 0101,\ 0011,\ 1111
               \ \mapsto\ 0000,\ 1100,\ 1010,\ 0110,\ 1111
\]
in the indicated order. This is an isometry on its domain. The point $0001$ is within distance one of the first four inputs, whereas every point of the target box has total distance at least six from their four outputs. Hence the extension constant is at least $3/2$. Otherwise merge duplicate inputs.

Apply Theorem~\ref{Cut-Validity:valid}. Before \eqref{Cut-Validity:units} we can repeat the whole directed functional as many times as the circuit description length $s$, leaving only $O(\log s)$ visible bits after the conversion. Any nonzero functional then gives $m\ge s$, as differences can be paired between disjoint positive and negative supports. A zero functional can be replaced by a fixed identity instance. This gives the logarithmic bound. Finally Theorem~\ref{Cut-Validity:gap} gives the gap assertion since a violation of size $\gamma$ forces
$\sum_j f(J_j)-\sum_j f(I_j)\ge 2\gamma m\|f\|_\infty$.
Take $\sigma=\min(1/2,2\gamma)$. Repetition can again ensure $m\ge s$ if necessary, so the number of prescriptions is polynomial in $m$.
\end{proof}

\subsection{Expanding permutations with linearly many checks}
The next lemma accounts for the exponent in the local extension bound. We need expanding permutations on exponentially many messages whose graphs can be checked with linear total length. The expansion need only hold for small sets.

\begin{lemma}\label{Cut-Validity:lin}
For a sequence of integers $d$ tending to infinity with bounded consecutive ratios there are the following objects over fixed finite alphabets.
\begin{enumerate}
\item A code $\Omega$ of length $n_0=\Theta(d)$ and relative distance at least $\Delta>0$, and a fixed number of permutations $s\in S$ of $\Omega$. For $B\subseteq\Omega$ of size at most $2^d$,
\[
                       \sum_{s\in S}|sB\setminus B|\ge a|B|
\]
for an absolute $a>0$.
\item A system of $O(d)$ binary constraints on $O(d)$ variables, including blocks $x_0,(x_s)_{s\in S}$ of length $n_0$. Every tuple $(x,(sx)_s)$ with $x\in\Omega$ extends to a solution. If a fraction $\beta$ of constraints fails, the blocks differ from such a tuple in at most $O(\beta d)$ positions in total.
\end{enumerate}
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Validity:pf:lin}
Use Gay and Granha Jeronimo \cite[Theorem 12.1]{gj}. For $G=\mathrm{SL}_2(\mathbb F_{2^r})$ and $r$ running through all sufficiently large multiples of a fixed integer, put $d=|G|=2^r(2^{2r}-1)$. They give a linear code $C\subseteq K^{[b]\times G}$ over a fixed finite field of characteristic two, with $b$ fixed. This code has constant positive relative distance and is invariant under the regular translations on each fibre. It contains $\eta$ restricting to the point mass at the identity on the first fibre. A list of $O(d)$ bounded-width checks, counting all translates, has rejection fraction at least a fixed positive multiple of the relative distance to $C$. We use only their first code.

The group $G$ has three generators. Take the upper unit shear, the coordinate interchange, and the diagonal matrix with entries $t,t^{-1}$ for a primitive field element $t$. Conjugation gives all upper shears since squaring permutes the multiplicative group. Interchange then gives all lower shears, which together generate by elimination. Let $R=\ZZ\langle X_1,X_2,X_3\rangle$ be the free associative ring acting on $C$ by the three translations. The submodule $R\eta$ has at least $2^d$ words since their restrictions include all binary functions on $G$.

Take $\Omega=C^2$, writing each pair as one word of length $n_0=bd$ over $K^2$. The group $\mathrm{EL}_2(R)\ltimes R^2$ acts by
\[
                       (A,u)x=Ax+u\eta .
\]
Here $\mathrm{EL}_2$ is generated by elementary shears. Take for $S$ the upper and lower shears with entries $\pm1,\pm X_j$ and translations by the signed basis vectors, retaining multiplicity. Each map on the full word space reads a bounded number of symbols per output and uses each input a bounded number of times.

Let $P$ be averaging over the translation orbits. They are cosets of $(R\eta)^2$ and have size at least $2^{2d}$. The subspace perpendicular to the range of $P$ in $\ell_2(\Omega)$ is invariant, since translations form a normal subgroup. By Kassabov's relative property~$(T)$ theorem \cite[Theorem 2.2]{kas}, every vector $v$ in this subspace satisfies $\max_{s\in S}\|sv-v\|_2\ge \delta\|v\|_2$ for a fixed $\delta>0$. Use $v=(1-P)\ind_B$. By averaging on each orbit,
\[
 \|v\|_2^2\ge(1-2^{-d})|B|,\qquad
 2|sB\setminus B|=\|s\ind_B-\ind_B\|_2^2\ge\|sv-v\|_2^2 .
\]
This proves the required boundary inequality without requiring transitivity on the whole code.

Check both coordinates of $x_0$ for membership in $C$, and check $x_s=sx_0$ at each position. Replace each bounded-width predicate by a variable ranging over its allowed tuples and a binary equality on every incident symbol. A failed predicate entails at least one failed equality. Thus $O(\beta d)$ changes correct $x_0$ to a codeword. These changes affect only $O(\beta d)$ outputs, and only $O(\beta d)$ output checks had failed beforehand. The resulting tuple has the required distance. Legal tuples can use their own local views.
\end{proof}

\subsection{How many points must detect a failure?}
We give $\RR^m$ the $\ell_1$ norm. The following conclusion holds even when the test sets contain arbitrary real points.

\begin{maintheorem}\label{Cut-Validity:localgap}
For every $0<\alpha<1$ there are constants $\sigma,c_*>0$ such that for all large $m$ there is a weight-preserving nonexpansive prescription on $O(m^\alpha)$ vertices of $\{0,1\}^m$, with binary images and both ends fixed, satisfying the following properties.
\begin{enumerate}
\item It extends nonexpansively into $[0,1]^m$ on every subset of $\RR^m$ of at most $2^{c_*m}$ points containing its domain. On any number of points an extension satisfying the nonexpansion inequalities for given pairs exists whenever these pairs induce a graph of treewidth at most $2^{c_*m}$ on the unprescribed points.
\item Every extension even just to $\{0,1\}^m$ into $\RR^m$ has Lipschitz constant at least $1+\sigma$.
\end{enumerate}
With $O(\log m)$ prescribed vertices one can take the same exponential order of test size and a global lower bound $1+\sigma/\sqrt{\log m}$.
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Validity:pf:localgap}
Apply Lemma~\ref{Cut-Validity:lin}. Take two rows carrying full assignments. Use a checking column to copy them and test the binary constraints of row zero. For each $s$ use a column of length $n_0$ copying block zero from row zero and block $s$ from row one. Uniform $x\in\Omega$ gives a solution. Use a fixed legal extension of its tuple on both rows and the checking column. Each other column has the uniform word law from either side, since $s$ permutes $\Omega$.

Let $N=\Theta(d)$ count the coordinates and tests. The construction of \hyperref[part-Approximate-Cuts]{Part~II, Section 6} gives either $O(N^\alpha)$ terminals with bounded cost or $O(\log N)$ terminals with cost $O(\sqrt{\log N})$. For the latter choose block length one and $r=O(\log N)$ in that construction. The absolute tolerances can be fixed in both cases.

Group the coordinates at each position of the code into one class. It contains that position in all blocks in both rows and their checking copy, and in all the permutation columns. For each additional tester variable group its two rows and checking copy together. Thus every class has bounded size and all copying comparisons stay in a class. As in Theorem~\ref{Cut-Validity:gap} let $s_0$ include the inactive and simultaneous tests, and let $s_U$ sum all switch, additivity and copying slacks in a class $U$. Let $e_F$ be the forbidden-cell sum for the tester constraint $F$ comparing row zero to the checking column. Use nonnegative integer weights as follows. With $M$ constraints give each weight $w=\lceil N/M\rceil$. Give each class $U$ weight $w_U$ equal to one plus $w$ per incident constraint and, for each code class, a further $\lceil N/n_0\rceil$. Thus the sum of weights is $O(N)$. Put
\[
                   J=N s_0+\sum_U w_U s_U+w\sum_F e_F.
\]
For a sufficiently large fixed integer $A$, consider $AJ-Nc\ge0$, using the same inactive drop $c$ as before.

Suppose this inequality fails. Then $c>0$. Omit classes with $s_U>\lambda c$ and ignore constraints incident to those classes or having $e_F>\lambda c$. At most $1/(A\lambda)$ of code positions and at most $2/(A\lambda)$ of constraints are lost. Here the weights account even for vertices of unbounded degree. All copying comparisons of each surviving class remain. At least one code position survives, so every port is present. The common modular correction and simultaneous tests apply as in Theorem~\ref{Cut-Validity:gap}, with the number of ports still fixed. After normalization by $c$, each remaining forbidden cell and each loss of component agreement costs $O(\lambda)$.

Fill omitted coordinates arbitrarily at each vertex in their respective alphabets. In the first row the expected fraction of violated constraints is $O(\lambda+1/(A\lambda))$. The same bound holds for expected relative Hamming loss along each copied block, since the omitted positions contribute at most their fraction and every other position is subject to a bounded number of comparisons. Put $e=\lambda+1/(A\lambda)$. By Lemma~\ref{Cut-Validity:lin}, with probability $1-O(e)$ the first row is within $\Delta n_0/4$ of a legal block tuple. Decode each block to its nearest codeword, breaking ties consistently. Glue the row and column couplings along the path from row zero through the checking column, row one and column $s$ back to row zero, conditioning on each full intermediate vertex. Starting from block $s$ and ending at block zero, the expected Hamming loss is $O(en_0)$ and the component changes with probability $O(e)$. With probability $1-O(e)$ the Hamming loss is strictly less than $\Delta n_0/4$. The decoded end message is therefore the prescribed permutation of the initial one except on mass $O(e)$.

We claim hidden treewidth at least $2^d$. Use the two walk lemmas of \hyperref[part-Approximate-Cuts]{Part~II, Section 8}. For each permutation glue the same four couplings as above, now keeping their paths. At every copied position in a retained class the reading along the entire path fails with probability $O(\lambda)$ by the path argument there. Fill omitted positions arbitrarily. The expected number of failed positions over the four segments is $O(en_0)$. Discard paths with at least $\Delta n_0/4$ failures or a bad initial tuple, and those using a completed coupling entry. This loses $O(e)$ mass. Along every remaining path, nearest-word decoding gives the transformed label, so a constant list at each vertex suffices to recover the starting label. Symmetrization and holding as in that proof give $\zeta=O(e)$.

For the lazy symmetric permutation walk $P$ of Lemma~\ref{Cut-Validity:lin}, its restriction perpendicular to the translation-invariant functions has operator norm at most $1-\delta'$ with $\delta'>0$. Indeed its Dirichlet form is a fixed multiple of the sum of squared generator differences and the lazy operator is positive semidefinite. It commutes with projection onto translation invariants by normality. The projected point mass stays a convex combination of uniform measures on translation orbits. Consequently
\[
                P^j(x,U)\le |U|2^{-2d}+\sqrt{|U|}(1-\delta')^j.
\]
For bags of size at most $2^d$, the late-visit bound of \hyperref[part-Approximate-Cuts]{Part~II, Section 8} is contradicted on taking $t=\lceil C_2 d\rceil$ with $C_2$ sufficiently large, then $e$ sufficiently small. This proves the treewidth assertion.

Conversely the uniform solution of the coded tests has $c$ close to one and each slack sum per class, per constraint and at the simultaneous tests arbitrarily small by the full switch estimate of \hyperref[part-Approximate-Cuts]{Part~II, Section 6}. Choose the graph tolerances after $A$. Thus $AJ-Nc$ has value at most $-N/2$ on a graph of the stated maximum cut value. Its coefficient norm is $O(N)$. Add $N$ copies of an elementary square on fresh bits at a fresh nonempty base mask disjoint from the old support, so the positive coefficient sum is also at least $N$. This preserves validity on small components and the witness can ignore the extra bits. Use \eqref{Cut-Validity:units} and the two pins. The number of positive terms $m'$ is now between $N$ and $C_1N$, and the normalized violation is at least a positive constant in the first case and at least a constant times $1/\sqrt{\log N}$ in the second. Every graph with hidden treewidth below $2^d$ satisfies the inequality by restriction to the common marker slice.

Take the prescription of Theorem~\ref{Cut-Validity:lip}. A single terminal edge tests nonexpansion, so the given data are nonexpansive. The threshold bound gives the asserted global gap, up to a fixed factor. Consider a graph on finitely many points $W$ in $\RR^{m'}$ including the prescribed inputs, whose unprescribed subgraph has treewidth below $2^d$. If no extension satisfies the edge bounds, separating the distance vector from the closed convex upper set of achievable bounds gives nonnegative weights on these edges with
\[
 \min_y\sum_{uv}w_{uv}\|y(u)-y(v)\|_1
             >\sum_{uv}w_{uv}\|u-v\|_1 .
\]
Here $y$ ranges over extensions into the box. The upper set is closed by compactness and convex by the triangle inequality. On the left each coordinate minimizes independently, giving precisely the corresponding right-hand cut value by uniform thresholding. On the right clip input coordinates to $[0,1]$ and threshold each at a uniform level. This gives candidate cuts for the left-hand terms whose expected total cost is at most the displayed right side. We obtain a violating graph with smaller hidden treewidth. Repeated prescribed inputs have identical outputs and can be restored as terminal copies joined by edges heavier than the whole graph, with no new hidden vertices. This contradiction proves the edge assertion. Arbitrary sets follow by compactness of a product of boxes. In particular use the complete graph on any set of at most $2^d$ points. Clipping outputs also shows that allowing arbitrary real images cannot reduce the global lower bound.

For each large $m$ choose the largest eligible $d$ with $C_1N\le m$, so $d=\Theta(m)$ by the bounded ratios. Append zeros to the prescribed inputs and outputs and fix the new all-ones vertex. To extend on any tested graph, use the first $m'$ coordinates of its points in the argument above, keeping vertices distinct even if projections coincide. The new all-ones point has the old all-ones prescription on this projection. Use the clipped identity on the remaining coordinates. Restricting a global extension to the zero slice and projecting its output preserves the lower bound. Take $c_*$ small enough that $2^{c_*m}<2^d$.
\end{proof}

\begin{corollary}\label{Cut-Validity:short}
For each $0<\alpha<1$, on $O(m^\alpha)$ terminals a list of at most $m$ cut values can require hidden treewidth $2^{\Omega(m)}$ for any fixed sufficiently small relative error. The same order is necessary for a counterexample to a balanced unit inequality with at most $m$ terms and constant normalized violation on some graph. Both conclusions hold on $O(\log m)$ terminals at error or normalized violation of order $1/\sqrt{\log m}$. Both orders are sharp in the list length.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Validity:pf:short}
Use the positive and negative lists above, before padding the cube. Their total length is at most a fixed multiple of $d$, so take $d=\Theta(m)$ within this budget. The separating sum remains negative under perturbations of each tested entry by less than half the normalized gap times the largest cut value. In particular this holds at the stated relative errors. Every violating graph has large hidden treewidth by the proof above. Conversely, merging hidden vertices according to one minimizing shore per listed term leaves at most $2^m$ hidden vertices and preserves every listed value.
\end{proof}

\begin{research}\label{question-1}
Can a false inequality on $H_n$ with coefficients in $\{-1,0,1\}$ force every counterexample to have at least $2^{c b_n}$ vertices for an absolute $c>0$ and all large $n$?
\end{research}
\clearpage
\endgroup
\begingroup
\def\theHsection{VI.\arabic{section}}
\def\theHmaintheorem{VI.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{VI.\arabic{figure}}
\def\theHtable{VI.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{VI.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{VI. The size of cut sparsifiers and the information in terminal cuts}{chapterVI}
\phantomsection\label{part-Cut-Sketches}
\markboth{Eren Ercan}{Part VI}
\begin{center}
{\scshape Part VI}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries The size of cut sparsifiers and the information in terminal cuts\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Cut-Sketches:#1]{Theorem~\ref*{Cut-Sketches:#1}}}
\newcommand{\pglink}[1]{\hyperref[Cut-Sketches:#1]{p.~\pageref*{Cut-Sketches:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Cut-Sketches:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\newcommand{\HH}{\mathcal H}
\section{One query and all cuts}
Fix $k$ labelled terminals in a finite undirected graph with nonnegative real capacities. Its table $f$ gives, for each mask $A\subseteq[k]$, the minimum capacity of a cut whose first shore contains precisely the terminals in $A$. Put
\[
        \HH_k=\{f:\ f\text{ is such a table},\ \|f\|_\infty\le1\}.
\]
This is the unit box section of the holographic entropy cone, with both orientations of each cut recorded. Omitting complementary duplicates and the constant masks is an isometry in maximum norm.

A sketch receives a graph whose table belongs to $\HH_k$. After seeing the message, the decoder receives a mask $A$ and must return a number within $\epsilon$ of $f(A)$. The success probability must be at least $2/3$ for each fixed input and query. We allow public randomness, private randomness and unlimited computation. Write $R_\epsilon(k)$ for the least worst-case bit length. For deterministic simultaneous answers the corresponding quantity is $\lceil B_\epsilon(k)\rceil$, where $B_\epsilon(k)$ is the base-two logarithm of the covering number of $\HH_k$ by closed maximum-norm balls of radius $\epsilon$ with arbitrary centres. We use fixed-length messages.

A sparsifier of quality $1+\epsilon$ has the same terminals and a table $\widehat f$ satisfying $f\le\widehat f\le(1+\epsilon)f$ on every mask. Write $M_\epsilon(k)$ for the worst minimum order over all input graphs, and $Q_\epsilon(k)$ for the same quantity when the output must be a quotient by one partition of the vertices. Terminals stay distinct. The parts may be disconnected. Parallel edges add and loops disappear.

\begin{maintheorem}\label{Cut-Sketches:equiv}
The following lower bounds are equivalent. In each line there must exist fixed $\epsilon,c>0$ for which the bound holds for all sufficiently large $k$.
\begin{enumerate}
\item $R_\epsilon(k)\ge 2^{ck}$, or equivalently $B_\epsilon(k)\ge 2^{ck}$.
\item $M_\epsilon(k)\ge 2^{2^{ck}}$, or equivalently $Q_\epsilon(k)\ge 2^{2^{ck}}$.
\item Some $f\in\HH_k$ requires hidden treewidth at least $2^{2^{ck}}$ for every graph approximating $f$ to additive error $\epsilon$ on all masks.
\item Every approximation of $\HH_k$ to Hausdorff error $\epsilon$ in maximum norm requires a semidefinite lift of size at least $2^{2^{ck}}$. Equivalently the same holds for linear lifts.
\end{enumerate}
The equivalences also hold throughout if the bounds need only hold for infinitely many $k$.
\end{maintheorem}

Hidden treewidth means treewidth after the terminals are deleted. The number of hidden vertices in assertion 3 is unrestricted. We count a positive semidefinite cone by its matrix order and an orthant by its dimension. A lift is an affine image of an affine section of the cone. Several blocks count by their sum.

\begin{center}\small\renewcommand{\arraystretch}{1.23}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Result}&\textbf{Quantitative conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Sketches:equiv]{Equivalence}&A single-query bit bound characterizes doubly exponential growth at fixed error.&\pglink{pf:equiv}\\
\hyperref[Cut-Sketches:gain]{Fixed error}&The leading coefficient of the double logarithm is strictly smaller than one.&\pglink{pf:gain}\\
\hyperref[Cut-Sketches:upper]{One partition}&A cover controls the logarithm of quotient order even for relative error.&\pglink{pf:upper}\\
\hyperref[Cut-Sketches:reverse]{Treewidth}&$n$ independent tests at margin $t$ force width exponential in $n$ at error $ct$.&\pglink{pf:reverse}\\
\hyperref[Cut-Sketches:sketch]{Bit complexity}&Two copies of a Gaussian construction give a random access code for terminal cuts.&\pglink{pf:sketch}\\
\hyperref[Cut-Sketches:linear]{Universal queries}&A fixed list and a linear map reconstruct the normalized table to additive error.&\pglink{pf:linear}\\
\hyperref[Cut-Sketches:union]{Joint laws}&One union of tags reads a union of events in the same recovered distribution.&\pglink{pf:union}\\
\hyperref[Cut-Sketches:lift]{Semidefinite lifts}&$n$ independent tests force size $2^{\Omega(n/\log^2 n)}$ for fixed accuracy at fixed margin.&\pglink{pf:lift}\\
\hyperref[Cut-Sketches:extension]{Extension}&One can equivalently ask for a fixed global gap on the cube with logarithmically many prescriptions.&\pglink{pf:extension}\\
\bottomrule\end{tabularx}\end{center}

\subsection{Quantitative bounds}
Write $d_t(k)$ for the largest number of masks $A_1,\ldots,A_n$ with thresholds $a_i$ such that for every $w\in\{0,1\}^n$ there exists $h_w\in\HH_k$ satisfying
\begin{equation}\label{Cut-Sketches:fat}
            (2w_i-1)(h_w(A_i)-a_i)\ge t\qquad(1\le i\le n).
\end{equation}
This is the fat-shattering dimension at scale $t$. Logarithms are binary unless specified. Constants $c,C$ below are absolute and may change. For additive approximation write $W_t(k)$ for the worst minimum hidden treewidth in assertion 3, and $Q^+_t(k)$ for the worst minimum quotient order for $f\in\HH_k$ with $\widehat f\le f+t$.

\begin{maintheorem}\label{Cut-Sketches:gain}
For $0<\epsilon\le1$ and $k\ge2$ the minimum order over single partitions satisfies
\[
            \log\log Q_\epsilon(k)
              \le \big(1-h_2(\epsilon/32)\big)k+O(\log k),
\]
where $h_2$ is binary entropy. More precisely,
\[
 \limsup_{k\to\infty}\frac{\log\log Q_\epsilon(k)}{k}
       \le 1-\big(\tfrac18-o(1)\big)\epsilon\log(1/\epsilon)
              \qquad(\epsilon\downarrow0).
\]
\end{maintheorem}
In particular the leading coefficient one in the double logarithm for exact mimicking networks \hyperref[part-Mimicking]{Part~I} drops strictly at every fixed positive relative error. At $\epsilon=c/\sqrt{k}$ the upper bound saves $\Omega(\sqrt k\log k)$ from $k$, while the double logarithm is still of order $k$ by \hyperref[Approximate-Cuts:gauss]{Part~II, Theorem A}. We use only cut operations and a covering of a weighted Hamming cube for this upper bound.

\begin{maintheorem}\label{Cut-Sketches:upper}
For $0<\epsilon\le1/4$, $k\ge2$ and $0<\alpha\le1/2$,
\begin{align}
 \log Q^+_\epsilon(k)&\le Ck\epsilon^{-2}(1+B_{c\epsilon}(k)),\label{Cut-Sketches:add}\\
 \log Q_\epsilon(k)&\le C k^3(1-\alpha)^{-k}
       \log(8k^2/\epsilon)\,(\epsilon\alpha)^{-2}
                       (1+B_{c\epsilon\alpha}(k)).\label{Cut-Sketches:rel}
\end{align}
\end{maintheorem}

Thus at fixed error in \eqref{Cut-Sketches:rel} the exponential loss can have arbitrarily small positive exponent. Taking $\alpha=1/k$ gives a polynomial loss with a change of scale. Capacities have no prescribed dynamic range.

If we allow unrestricted graphs, write $M^+_\epsilon$ for the additive version of $Q^+_\epsilon$. The fixed-error upper bound then has no multiplicative factor depending on the number of terminals outside the dimension term. We obtain
\begin{equation}\label{Cut-Sketches:sharper}
   \log M^+_\epsilon(k)\le k+C\epsilon^{-2}(1+d_{c\epsilon}(k)).
\end{equation}
Thus Theorem~\ref{Cut-Sketches:reverse} below gives the matching linear dependence on dimension up to changes of scale and terminal count. Theorem~\ref{Cut-Sketches:sketch} absorbs the $k$ term for sufficiently small fixed error.

\begin{maintheorem}\label{Cut-Sketches:reverse}
Let $0<t\le1/4$, $n=d_t(k)$ sufficiently large and $K=\lceil C(k+\log(1/t))\rceil$. Then
\[
                         W_{ct}(K)\ge 2^{cn}.
\]
The same conclusion holds on just $O(n)$ specified masks. The witness may be on an extreme ray. Alternatively it may be a simple unweighted graph with a common rescaling. On a slice with two terminals fixed, the lower bound holds even for approximants obtained by minimizing a submodular quadratic with arbitrary linear and constant terms over hidden bits.
\end{maintheorem}

\begin{maintheorem}\label{Cut-Sketches:sketch}
There are absolute $c,\epsilon_0>0$ such that, for all sufficiently large $k$ and $0<\epsilon\le\epsilon_0$,
\[
               \min\{d_{2\epsilon}(k),R_\epsilon(k)\}
                       \ge (1+k\epsilon^2)^{c/\epsilon^2}.
\]
For the bit bound one can restrict to simple unweighted graphs, giving the decoder a common scale for the family. The bound also holds for estimates of relative error $\epsilon$ on those graphs.
\end{maintheorem}

For each fixed $D$ the bit bound exceeds $k^D$ at a sufficiently small fixed error. At error $O(k^{-1/2})$ it is exponential in $k$. The double exponential lower bound of Eriksson \cite{erik} concerns graphs reproducing every value without error. The fixed-error graph bounds of \hyperref[part-Approximate-Cuts]{Part~II} use a family of correlated cuts. Here we use those cuts to encode arbitrary independent data. The converse construction starts with any such data, irrespective of how its graphs were found. The proof of the linear exponent in Theorem~\ref{Cut-Sketches:reverse} uses the coding input of \cite{gj} through \hyperref[Cut-Validity:lin]{Part~V, Lemma 7.1}. We give a separate route to the equivalence for graph size which avoids that input. The semidefinite lower bound uses \cite{kl}.

\section{Counting independent queries}
\begin{lemma}\label{Cut-Sketches:count}
For $0<t\le1/4$,
\[
 c d_{2t}(k)\le R_t(k)\le\lceil B_t(k)\rceil,\qquad
 B_t(k)\le C(1+d_{t/4}(k))(k+\log(1/t))^2 .
\]
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:count}
Take a uniform word in \eqref{Cut-Sketches:fat} at margin $2t$. Thresholding the answer recovers each bit with error probability at most $1/3$. Given the message and public coins, the optimal deterministic decision has error at most this large. By concavity of binary entropy the conditional entropy of each bit is at most $H_2(1/3)$. Subadditivity bounds the conditional entropy of the word by $d_{2t}(k)H_2(1/3)$. The missing information is at most the message length, since the public coins are independent of the word. A cover gives the upper bound by sending the index of a centre.

For the last bound take a maximal family at pairwise distances greater than $t$, of size $p$. Such a family is finite by boundedness in finite dimension, and $p\ge 2^{B_t(k)}$. Use all masks and a grid of thresholds of mesh $t/4$ in $[0,1]$. Each of the $L=O(2^k/t)$ tests has two sides, at least $t/4$ above or below its threshold. Every pair lies on opposite sides of some test. In a subfamily of size $r\ge2$ some test separates at least $r^2/(4L)$ pairs, so both sides have at least $r/(4L)$ members.

For a family count the sets of tests on which all sign choices occur with these margins. Count the empty set for every nonempty family. Splitting as above, the parent's count is at least the sum of the two child counts. Indeed it includes their union, and each set counted in both children can also take the splitting test as an additional member. Neither child can already vary that test. Splitting to depth $\lfloor\log_{4L}p\rfloor$ gives at least $2^{\lfloor\log_{4L}p\rfloor}$ sets. Each has size at most $d_{t/4}(k)$ because two thresholds on the same mask cannot be shattered together. Counting by $(1+L)^{d_{t/4}(k)}$ proves the claim.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\definecolor{ink}{HTML}{17446C}\definecolor{cor}{HTML}{A23D16}
\fill[ink!5,rounded corners] (0,0) rectangle (7.15,4.45);
\fill[cor!5,rounded corners] (7.33,0) rectangle (14.55,4.45);
\node[ink] at (3.57,4.08){\textbf{A single query on two copies}};
\node[cor] at (10.94,4.08){\textbf{A query controls a hidden bit}};
\foreach \x/\lab in {1.83/{w_i=0},5.23/{w_i=1}}{
\node at (\x,3.55){$\lab$};
\foreach \y/\s in {2.85/{+},1.74/{-}}{
\foreach \a in {-1,1}{\node[draw=ink,circle,inner sep=1.8pt,fill=white] at (\x+\a,\y){$\s$};}}}
\draw[ink,line width=1.5pt] (.99,2.74)--(2.67,1.85) (.99,1.85)--(2.67,2.74);
\draw[ink,line width=.6pt] (4.39,2.74)--(6.07,1.85) (4.39,1.85)--(6.07,2.74);
\draw[cor,line width=1.8pt] (4.46,2.85)--(6,2.85) (4.46,1.74)--(6,1.74);
\node at (1.83,1.07){$1$};
\node at (5.23,1.07){$1-2u$};
\node at (3.57,.46){mass on disagreeing signs};
\draw[->] (7.95,1.08)--(14.13,1.08) node[below left]{$h_w(A_i)$};
\draw[->] (8.15,.87)--(8.15,3.66);
\draw[thick,ink] (8.24,1.37)--(13.7,3.58) node[left=1pt,above left]{$z=0$};
\draw[thick,cor] (8.24,2.47)--(13.92,2.47) node[below left]{$z=1$};
\draw[densely dashed] (10.96,1.08) node[below]{$a_i$}--(10.96,2.47);
\foreach \x/\y in {9.35/1.82,12.57/3.12}{
\draw[<->,thick] (\x,\y)--(\x,2.47);}
\node[ink] at (9.34,3.1){$w_i=0$};
\node[cor] at (12.55,1.67){$w_i=1$};
\end{tikzpicture}
\caption{On the left each line groups pairs of vertices by their signs in the two designated cuts. Moving mass $u$ to each horizontal line lowers the cost by $2u$ while leaving both marginals fixed. On the right the two conditional costs of a bit cross at the threshold, drawn here without rounding. A gap in the cut values forces the bit throughout every minimizing shore.}\label{Cut-Sketches:mechanism}
\end{figure}

\section{Writing independent data into a graph}
\begin{proof}[Proof of Theorem~\ref{Cut-Sketches:sketch}]\phantomsection\label{Cut-Sketches:pf:sketch}
We use the undirected graph of \hyperref[Approximate-Cuts:bank]{Part~II, Lemma 6.1}. We recall the precise inputs. Fix $\xi=1/128$. For integers $r,l\ge1$ with $rl$ large and $N\le2^{arl}$, there are $rC^l$ or fewer terminals and vertices indexed by sign vectors on $N$ positions. For query $i$ the terminal signs are fixed. Writing $E_i(y)$ for the cut cost under internal signs $y(x)$, the designated signs $\pi_i(x)=x_i$ satisfy
\[
 E_i(y)-E_i(\pi_i)\ge h(\Pr[y(X)\ne X_i]-\xi).
\]
Here $h,a>0$ are constants. Given a standard Gaussian vector $g$, the signs of $X$ are independent with plus probabilities $p_j(g)$ satisfying $p_j(-g)=1-p_j(g)$ and
$u_j=\mathbb E\min(p_j(g),1-p_j(g))\ge1/4$.
For every terminal assignment some cut costs at most $C\sqrt r$.

Use two copies scaled by $2/h$. For a word $w\in\{0,1\}^N$ add edges between the copies of weights $\Pr[X=x,X'=x']$. Given $g$, sample the pairs of signs independently across positions. With $p=p_j(g)$ and $v=w_j\min(p,1-p)$, use probabilities
\[
\begin{array}{c|cccc}
  (X_j,X'_j)&++&+-&-+&--\\\hline
  &v&p-v&1-p-v&v .
\end{array}
\]
The second marginal is obtained using $-g$ and hence has the same unconditional law as the first. In particular the added degree measure on either copy is independent of $w$. Under the designated cuts for query $i$ in both copies, the new edges cost $1-2w_i u_i$ as in Figure~\ref{Cut-Sketches:mechanism}.

If the actual signs differ from the designated ones on masses $s,s'$, the saving on joining edges is at most $s+s'$, whereas the internal increase is at least $2(s+s')-4\xi$. Consequently the minimum lies in
\[
       [b_i+1-2w_i u_i-4\xi,\ b_i+1-2w_i u_i],
       \qquad b_i=4E_i(\pi_i)/h .
\]
Every other mask costs at most $B=C'\sqrt r$ by optimizing the copies separately and paying at most one on the new edges. Increase $C'$ to leave one unit of slack. Divide by $B$ and complement the stored bits. The intervals give \eqref{Cut-Sketches:fat} at margin $c_0/\sqrt r$ with common queries and thresholds. The finite family can be rounded to a common rational mesh before division, with total absolute change below $1/64$ per graph, decreasing $c_0$ if necessary. Take $B$ integral by rounding up. Clear the mesh and replace each edge of integer capacity $j$ by $j$ internally disjoint two-edge unit paths using fresh vertices. Minimizing over each path reproduces the edge cost. This gives simple unweighted graphs with a common scale. Isolated vertices can equalize their orders.

Choose $r=\lfloor\theta\min(k,\epsilon^{-2})\rfloor$ and $l=\lfloor\log_C(k/(2r))\rfloor$, with $C\ge2$ and $\theta$ sufficiently small. Then $2rC^l\le k$, $c_0/\sqrt r\ge2\epsilon$, and
\[
                     rl\ge c_1\epsilon^{-2}\log(1+k\epsilon^2).
\]
Indeed for $k\epsilon^2\le1$ the left side is of order $k$. Otherwise use $\log_C(k\epsilon^2/(2\theta))$ before flooring. Both floors lose at most a factor two for large $k$ and small $\epsilon_0$. Pad by isolated terminals. Take $N=\lfloor2^{arl}\rfloor$ and apply Lemma~\ref{Cut-Sketches:count} to this family. A relative estimate gives the additive estimate after division by the common scale.
\end{proof}

\section{From a cover to a partition}
The same finite set of sampled masks will estimate an expectation for every graph, including the quotient chosen after sampling. This order of quantifiers allows a partition with few parts.

\begin{lemma}\label{Cut-Sketches:sample}
Let $\lambda$ be a probability on masks and $0<u<1/2$. A probability $\mu$ supported on at most $C u^{-2}(1+B_{u/8}(k))$ masks in its support satisfies
\[
             |(\mu-\lambda)h|\le u\|h\|_\infty
\]
for every undirected graph table $h$. Here $\mu h$ denotes expectation. If every pair of terminal indicators under $\lambda$ is either identical almost surely or differs with probability at least $\alpha$, the same conclusion holds with right side $u\lambda h$ and with $u$ replaced by $u\alpha$ in the sample bound.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:sample}
For the first assertion clip the centres of a cover to $[0,1]$. The empirical average of independent samples is within $u/2$ on all centres with positive probability by Hoeffding's inequality and a union bound. The errors at the two measures cost another $u/4$. Apply this to $h/\|h\|_\infty$ when the norm is positive.

For the second assertion identify terminals with identical indicators. A mask in the support has the same value in the quotient because every feasible shore already respects these identifications. Pad by isolated terminals when using the cover. In the quotient every terminal cut value is at most $\lambda h/\alpha$. Indeed send a maximum flow between its two terminal sets and decompose it into paths. The endpoints of each path are separated with probability at least $\alpha$. On every sampled mask the path weights with separated endpoints sum to at most the cost of its minimum cut, by edge capacities. Taking expectations proves the bound. Use the first assertion at tolerance $u\alpha$ in the quotient. The quotient on terminals depends only on $\lambda$.
\end{proof}

\begin{lemma}\label{Cut-Sketches:relative}
For any probability $\lambda$ on masks and $0<\alpha\le1/2$, $0<u\le1/4$, a nonnegative measure $\mu$ supported on at most
\[
 C k^2(1-\alpha)^{-k}\log(8k^2/u)(u\alpha)^{-2}(1+B_{c u\alpha}(k))
\]
masks satisfies $|(\mu-\lambda)h|\le u\lambda h$ simultaneously for every undirected graph table $h$.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:relative}
Discard the constant masks, whose values vanish. Write $d_{ij}$ for the original probability of separating terminals $i,j$. Assign each remaining positive-probability mask $A$ to one separated pair minimizing $d_{ij}$, breaking ties consistently. In a class assigned to $i,j$, put $d=d_{ij}>0$. The mass of the class is at most $d$, and
\begin{equation}\label{Cut-Sketches:maxflow}
                    h(A)\le\lambda h/d
\end{equation}
for every member. Indeed every path in a maximum flow for $A$ has endpoints separated with probability at least $d$ under the original law.

Within one class take its current conditional law. While some pair has probability of separation strictly between $0$ and $\alpha$, condition on the two indicators agreeing. Every step identifies at least two previously distinct columns and preserves earlier identifications. In at most $k-1$ steps we obtain a part of mass at least $(1-\alpha)^k$ times the current mass. On this part apply the second assertion of Lemma~\ref{Cut-Sketches:sample} with $u/2$, multiplying the result by the mass of the part.

Remove the part and restart with the entire remainder of the class. After at most
\[
         \left\lceil(1-\alpha)^{-k}\ln(4k^2/u)\right\rceil
\]
rounds the leftover mass is at most $du/(4k^2)$. Discard it. By \eqref{Cut-Sketches:maxflow} its contribution is at most $u\lambda h/(4k^2)$ for every graph, however small $d$ was. The parts used within and across classes are disjoint, so their estimation errors sum to at most $u\lambda h/2$. Summing over classes proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cut-Sketches:upper}]\phantomsection\label{Cut-Sketches:pf:upper}
Fix a graph with table $f$ and a probability $\lambda$ on masks. Apply Lemma~\ref{Cut-Sketches:relative} with $u=\epsilon/16$. Choose one minimizing shore for every sampled mask and identify hidden vertices having the same membership vector in these shores. Leave each terminal separate. The resulting quotient has order at most $k+2^s$ for support size $s$. Its table $h$ satisfies $h\ge f$ everywhere and $\mu h=\mu f$. Hence
\[
                  (1-u)\lambda h\le\mu h=\mu f\le(1+u)\lambda f .
\]
In particular $\lambda(h-f)\le(\epsilon/4)\lambda f$.

Apply finite minimax to the masks and the partitions with at most $k+2^s$ parts, with payoff $h(A)-(1+\epsilon/4)f(A)$. There is a distribution on these partitions with $\mathbb E(h(A)-f(A))\le(\epsilon/4)f(A)$ for every $A$. The excess is nonnegative. On a zero cut it vanishes almost surely, and on any other mask the probability of exceeding $\epsilon f(A)$ is at most $1/4$. Take $k+1$ independent partitions. With positive probability every mask succeeds on at least one of them. Their common refinement has at most $k+2^{(k+1)s}$ parts when the partitions are chosen from the membership constructions above, as we may do in minimax. Refining can only decrease the quotient cost. This proves \eqref{Cut-Sketches:rel} with a single partition.

For \eqref{Cut-Sketches:add} take $f\in\HH_k$. Choose the sampled shores by the first part of Lemma~\ref{Cut-Sketches:sample} at $u=\epsilon/64$, for the equal mixture $\lambda'$ of $\lambda$ and the uniform law. Every graph table satisfies
\[
 h(A)\le h(Y)+h(Y\triangle A),\qquad
                     \|h\|_\infty\le2\mathbb E_{\rm unif}h.
\]
The symmetric difference of two minimizing shores proves the first inequality. Average and maximize for the second. Thus $\|h\|_\infty\le4\lambda' h$. Equality on sampled masks gives
\[
 \lambda'(h-f)\le u(4\lambda' h+1),\qquad
          \lambda(h-f)\le 2\lambda'(h-f)\le 10u/(1-4u).
\]
This is at most $\epsilon/4$. Apply the same minimax and refinement argument with additive excess.

To prove \eqref{Cut-Sketches:sharper} we improve the first sampling estimate to support
$C u^{-2}(1+d_{cu}(k))$. Write $D=1+d_{cu}(k)$. For any empirical law on $s$ observations the $L^2$ covering number at radius $v\ge u/16$, $v<1$, is at most $(C/v)^{CD}$ by Mendelson and Vershynin \cite[Theorem 1]{mv}, taking $c$ small. Their gap equals twice our margin. Given the observations, take nets at dyadic radii $2^{-j}$, starting with zero at radius one and ending at a radius in $[u/16,u/8]$. Differences between successive approximations have empirical norm at most $3\cdot2^{-j}$ and range over at most $2^{C(j+1)D}$ vectors. For independent uniform signs the expected maximum absolute signed average of these vectors is at most
$C2^{-j}\sqrt{(j+1)D/s}$ by the exponential moment bound for a signed sum. The final residual costs at most $u/8$ by Cauchy--Schwarz. Summing over $j$ bounds the expected supremum of absolute signed averages by $u/8+C\sqrt{D/s}$. An independent second sample and Jensen's inequality bound the expected supremum of the empirical error by twice this quantity, by swapping each pair independently and using the triangle inequality. This is at most $u$ for the stated $s$.

Now use the additive minimax argument with this support bound. By Carath\'eodory's theorem at most $2^k+1$ quotients realize the expected table. Scale these graphs by their probabilities and identify only their terminals. The resulting graph has at most $k+(2^k+1)2^s$ vertices, dominates $f$ and attains the additive bound. This proves \eqref{Cut-Sketches:sharper}.
\end{proof}

\section{Turning high and low values into forced bits}
The converse has to use a value from \eqref{Cut-Sketches:fat} inside a second graph. We need a bit which transmits the answer, and whose interaction with the rest of the graph cannot change it. The issue is the cost of copying $k$ terminal indicators. The next estimate keeps that cost bounded.

\begin{lemma}\label{Cut-Sketches:single}
For every graph table $h$, put $b_j=h(\{j\})$. Then
\[
      |h(A)-h(B)|\le\sum_{j\in A\triangle B}b_j,\qquad
                   \sum_j b_j\le4\mathbb E_{\rm unif}h .
\]
The constant four cannot be decreased uniformly in $k$.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:single}
Use the symmetric difference bound from Section~4 one terminal at a time. For a uniform mask choose one optimal shore and let $D(x,y)$ be the probability that vertices $x,y$ lie on opposite sides. This pseudometric gives distance $1/2$ between distinct terminals. For $0<s<1/4$ the balls of radius $s$ centred at terminals isolate those terminals. Integrate the sum of their cut costs. An edge $xy$ contributes for total length at most $D(x,y)$, counting multiplicity. For endpoints near the same terminal, or if only one endpoint is near a terminal, this follows from the triangle inequality for distances to the centre. If the endpoints are within $1/4$ of different terminals $i,j$, the two lengths sum to $1/2-D(i,x)-D(j,y)\le D(x,y)$. The integrated cost is at least $\sum b_j/4$ and at most $\sum c_{xy}D(x,y)=\mathbb E h$. A single edge between two terminals gives equality.
\end{proof}

\begin{lemma}\label{Cut-Sketches:gate}
Suppose \eqref{Cut-Sketches:fat} holds at $0<t\le1/4$. There are $2k+O(\log(1/t))$ common input bits with nonempty settings $D_i$ and, for each word $w$, a graph with a distinguished bit $z$. On a slice with two pins split, minimization conditional on $z$ favours $z=w_i$ by at least $t/2$ at $D_i$. With all inputs off it favours zero and with all inputs on it favours one by at least this much. The cost after minimization is bounded by an absolute constant on every mask, even with $z$ prescribed and the pins arbitrary.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:gate}
Use a private copy of $h_w$ with its original terminals now hidden bits $y_j$. Write $b_j=h_w(\{j\})$, $b(A)=\sum_{j\in A} b_j$ and $B=b([k])\le4$. Add two sets of input bits $x_j,x'_j$ and directed arcs
\[
  x_j\longrightarrow y_j\quad(2b_j),\qquad
  y_j\longrightarrow z\quad(b_j),\qquad
  x'_j\longrightarrow z\quad(b_j).
\]
An arc charges its capacity for tail one and head zero. With $z=0$ and $x$ supported on $A$, minimizing the first two families together with the private graph gives
\[
       \min_Y\bigl(h_w(Y)+b(Y)+2b(A\setminus Y)\bigr)
                      = h_w(A)+b(A)
\]
by Lemma~\ref{Cut-Sketches:single}. At $D_i$ set $x$ to $A_i$ and $x'$ to its complement. The third family raises this total to $h_w(A_i)+B$. At $z=1$ setting all $y_j$ to one makes these costs zero.

Include an input with arc of weight $4-B$ to $z$, on at every $D_i$. Use additional inputs with arcs to $z$ of weights $2^{-j}$, $1\le j\le\lceil\log(2/t)\rceil$, to write $1-a_i$ rounded down with error at most $t/2$. Put an arc of weight five from $z$ to the zero pin. The conditional costs are now $5+h_w(A_i)-a_i$ up to $t/2$ at zero, and five at one. A final input of weight seven into $z$ stays off in every $D_i$. It forces one in the all-on setting, and all inputs off force zero.

Replace each added arc $u\to v$ of weight $p$ by edges $uv,u0,1v$ of weight $p/2$, using the two pins $0,1$. On the split slice these contribute $p/2$ plus the directed cost. Loops have cost zero. The sum of added weights is bounded, and the private graph costs zero on a constant assignment. This proves the assertion for arbitrary pins.
\end{proof}

\subsection{Simultaneous tests}
We spell out how to use Lemma~\ref{Cut-Sketches:gate} with the quantitative coupling theorem of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1}. Use a bounded number of rows and columns, each with a probability law on words over bounded alphabets, and one coupling for each row and column. Each coordinate has an equality comparison to a coordinate on the opposite side. Other specified comparisons forbid individual pairs of letters that have probability zero in their coupling. Each port has at most $n$ coordinates. The constants below may depend on the port and alphabet bounds.

\begin{proposition}\label{Cut-Sketches:transmit}
There is one list of tests independent of the laws on $O(k+\log(1/t))$ terminals. Each solution has an undirected graph with maximum cut value at most $C/t$ satisfying the inactive, one-sided, simultaneous and forbidden-cell tests of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} with zero error, mass one, no address bits and simultaneous parameter $p=1$. Activating a whole group at any port mask has the same normalized effect as activating its port. The normalized input-letter value at the empty port mask is its probability. Thus an additive change of at most $\eta$ in each listed value gives, for every represented table, the coupling and path conclusions of \hyperref[part-Approximate-Cuts]{Part~II, Sections 2, 3 and 8} with error $O(\eta)$ per comparison. The test list uses boundedly many masks per coordinate and specified comparison.
\end{proposition}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:transmit}
Use the network of \hyperref[Approximate-Cuts:encode]{Part~II, Lemma 4.1}. For row $r$, column $s$ and their words $x,y$, its arcs are
\[
  P_r\to L_x\to U_x\to V_y\to B_y\to Q_s,\qquad
                        U_x\to R_r,\quad S_s\to V_y .
\]
Word nodes carry their port index. Use the coupling masses on $U_xV_y$ and the incident word masses on the remaining arcs. Use a separate input set from Lemma~\ref{Cut-Sketches:gate} for each port and letter. For each word $x$ of positive mass $m_x$ and letter $b$, take a private graph from that lemma for the binary word $(\ind_{x_i=b})_i$, padding unused positions arbitrarily. Only its inputs and pins are shared. Multiply its weights by $4m_x/t$. Add an arc from its $z$ to $L_x$ of capacity $m_x$. For columns reverse bits and arcs, including interchanging the pins, and attach $B_y\to z$ with weight $m_y$. Convert all remaining directed arcs by the same three edges.

At every intended setting the conditional gap is at least twice the attached capacity. Thus the distinguished bit always takes the prescribed value, even conditional on all the word nodes. Its minimized internal cost is independent of the port mask. To test one letter at $i$ turn on $D_i$ for that letter alone, or omit $D_i$ on the column side. For simultaneous tests use all inputs of that port. Inactive inputs use the opposite constant. The internal charges, including split constants, are a constant plus a sum of separate letter charges. They cancel in the normalized differences of \hyperref[part-Approximate-Cuts]{Part~II, Section 2}. This holds also for the separate simultaneous settings. Distinct letters at a coordinate use disjoint sets. No disjointness is needed across coordinates.

For clarity let $M$ denote all port terminals and let $M_0$ contain all $R_r,Q_s$ only. At $M$ input signals alone cost zero in the word network, and the reversed assertion holds at the empty mask. Thus the one-sided differences subtract precisely the internal charges. At the empty mask an input letter costs its mass by the edge-disjoint paths to $R_r$, matched by cutting the appropriate $L_xU_x$. At $M_0$ the only active sources and targets are the selected words. A forbidden pair costs zero there. A full group adds precisely the same word implications as $P_r$ or the omission of $Q_s$. The same holds for the simultaneous group. The inactive values now agree with the network in \hyperref[Approximate-Cuts:encode]{Part~II, Lemma 4.1} on every mask, since the couplings have the required marginals. These checks give the stated tests. Each uses a bounded number of values. The total added cost is $O(1/t)$ even away from the split slice, by summation over word masses and the last assertion of Lemma~\ref{Cut-Sketches:gate}.
\end{proof}

\section{A smaller exponent for every fixed positive error}
\begin{proof}[Proof of Theorem~\ref{Cut-Sketches:gain}]\phantomsection\label{Cut-Sketches:pf:gain}
Write $h_2$ for binary entropy, with $h_2(0)=0$. Fix $0<\alpha<1/2$, $0<\eta<1$ and put
\[
  \rho=\frac{(1-\eta)\alpha\epsilon}{4(1+\eta)},\qquad
  \beta=\max\{1-h_2(\rho),-\log(1-\alpha)\}.
\]
We prove the upper bound $\beta k+O(\log(k/\eta))$ for $\log\log Q_\epsilon(k)$, uniformly for $1/4\le\alpha<1/2$ and $0<\epsilon\le1$. The construction records minimizing shores and groups hidden vertices by their membership vectors. Recording $s$ shores uses at most $k+2^s$ vertices. Every recorded shore remains available, as do its Boolean combinations with the other recorded shores.

\smallskip\noindent\textit{The number of scales.}
Record the components of the positive-capacity graph which contain terminals. Their unions reproduce every zero-valued mask at cost zero. For a positive mask $A$ let $b$ be the largest pair minimum cut over its separated terminal pairs. Then $b\le f(A)\le k^2 b$. Indeed for each $i\in A$ intersect the optimal pair shores containing $i$ and excluding $j$ over all $j$ outside $A$. Union these intersections over $i$. Its boundary lies in the union of the pair boundaries. Thus $b>0$ and there are only $O(k^2\eta^{-1}\log(2k))$ classes needed to group the positive masks into ranges
\[
                         t\le f(A)\le(1+\eta)t .
\]
Use each possible pair value as a starting point and increase by factors $1+\eta$.

\smallskip\noindent\textit{Extracting a family.}
Start with one such class and give its remaining masks uniform mass. As in Lemma~\ref{Cut-Sketches:relative}, whenever two terminal indicators differ with probability strictly between zero and $\alpha$, restrict to their agreement. At the end let $q$ be the number of distinct terminal columns on the retained family. Its fraction in the current remainder is at least $(1-\alpha)^{k-q}$, since each restriction eliminates at least one column. Regard each column class $C_i$ as one terminal. We have
\begin{equation}\label{Cut-Sketches:balls}
                 \sum_{i=1}^q f(C_i)\le 2(1+\eta)t/\alpha .
\end{equation}
To see this, take a uniform retained mask and an optimal shore. Identify terminals in each $C_i$. The law of the shore defines a pseudometric as in Lemma~\ref{Cut-Sketches:single}, now separating different terminals by at least $\alpha$. Integrate the isolating balls to radius $\alpha/2$. The same edge charge proves \eqref{Cut-Sketches:balls}.

\smallskip\noindent\textit{Recording cheap changes of mask.}
Record an optimal shore for each $C_i$. On the $q$-cube put weight $f(C_i)$ on changing bit $i$. A uniformly random set of $j=\lfloor\rho q\rfloor$ changes has expected cost at most $(1-\eta)\epsilon t/2$. By Markov's inequality a fraction at least $\eta$ of these sets costs at most $\epsilon t/2$. Each centre therefore covers at least $\eta\binom qj$ points to this weighted radius. Translating this ball covers the entire cube with at most
\[
  1+\frac{(q+1)2^q}{\eta\binom qj}
               \le (q+2)^{O(1)}\eta^{-1}2^{q(1-h_2(\rho))}
\]
centres. For example at each step take a translate covering at least the average number of uncovered points. The estimate uses $\binom qj\ge 2^{q h_2(j/q)}/(q+1)$ and $q|h_2(j/q)-h_2(\rho)|=O(\log(q+2))$.

For every centre $B$ record a minimizing shore, interpreting the centre as a union of column classes. For a covered mask $A$ take the symmetric difference of that shore with the recorded isolating shores of the changed columns. Its cost is at most
\[
        f(B)+\sum_{i\ {\rm changed}} f(C_i)
              \le f(A)+2\sum_{i\ {\rm changed}} f(C_i)
              \le (1+\epsilon)f(A).
\]
The second inequality follows by the same operation starting at $A$. This use of the isolating shores ensures that the approximation survives identification of vertices.

\smallskip\noindent\textit{The cost of repeated extraction.}
Remove this family and restart with all remaining masks in the class. If the successive removed fractions of the respective remainders are $p_j$, then $\sum_j p_j\le1+k\ln 2$, by taking logarithms up to the last removal. For the step with $q$ columns we have
\[
  2^{q(1-h_2(\rho))}\le 2^{\beta q}
                           \le p_j\,2^{\beta k}.
\]
The last inequality uses $p_j\ge(1-\alpha)^{k-q}$. Summing bounds the total number of recorded shores by $(k/\eta)^{O(1)}2^{\beta k}$. All choices, including the greedy covering, can be made by enumerating masks, using $2^{O(k)}$ operations times a polynomial in the graph size for fixed rational parameters.

Take $\alpha=1/4,\eta=1/3$ to get $\rho=\epsilon/32$, for which $1-h_2(\rho)>-\log(1-\alpha)$. For the small-error asymptotic take $\alpha=1/2-\sqrt\epsilon$ and $\eta=\sqrt\epsilon$. Then $-\log(1-\alpha)=1-\Theta(\sqrt\epsilon)$, while $\rho=(1-o(1))\epsilon/8$. This proves both estimates.
\end{proof}

\subsection{One list of masks for every graph}
The normalized additive problem admits a larger saving. The choice of which masks to read can be made independently of the graph.

\begin{corollary}\label{Cut-Sketches:linear}
For $0<\epsilon\le1$ there is a list of at most
\[
                 s=(k+2)^{O(1)}2^{(1-h_2(\epsilon/4))k}
\]
masks and a linear map from their values to the full table, with uniform error at most $\epsilon$ on $\HH_k$. Every row of the map is a probability vector. Consequently
\[
 \begin{split}
 B_\epsilon(k)&\le (k+2)^{O(1)}\log(2k/\epsilon)
                               2^{(1-h_2(\epsilon/4))k},\\
 \log Q^+_\epsilon(k)&\le(k+2)^{O(1)}
                               2^{(1-h_2(\epsilon/8))k}.
 \end{split}
\]
The list in the second bound, together with the singleton masks, suffices for the partition, regardless of which minimizing shores are chosen.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:linear}
Put $p=\epsilon/4$ and $j=\max(0,\lfloor pk\rfloor-1)$. Choose a covering of the $k$-cube by translates of the sphere of radius $j$, of size at most $1+(k+1)2^k/\binom kj$ by the averaging argument above. Take $Ck^3$ independent uniformly random translates and coordinate permutations of the entire covering. In each covering send the mask to a centre at distance $j$, using a fixed selection rule in the original coordinates. For a fixed mask, the pullback by a random translation is uniform independently of the permutation. Thus the $j$ changed positions after returning are a uniform $j$-subset. If $j>0$, each position changes with probability at most $p-1/k$. Hoeffding's inequality and a union bound over $k2^k$ pairs give a choice for which the empirical frequency never exceeds $p$. At $j=0$ use all masks directly. The size estimate follows from the same binomial bound, since $|pk-j|\le2$.

Average the centre values selected for a mask. By Lemma~\ref{Cut-Sketches:single} the error is bounded by $p\sum_i b_i\le\epsilon$. To get a finite cover reserve $\epsilon/k$ for rounding the sampled values and use the construction at $\epsilon(1-1/k)$. The exponent changes by at most $O(\log(k+2))$ since the relative change moves the Hamming radius by at most one. For the quotient apply the construction with $p=\epsilon/8$. Record optimal shores at these masks and at the singletons. For each mask some selected centre costs at most $\epsilon/2$ in weighted changes. Symmetric difference as above then realizes the mask within $\epsilon$.
\end{proof}

\section{Treewidth and semidefinite lifts}
\begin{proof}[Proof of Theorem~\ref{Cut-Sketches:reverse}]\phantomsection\label{Cut-Sketches:pf:reverse}
To track the dependence on $n$ in \hyperref[Cut-Validity:localgap]{Part~V, Theorem G}, take the system of \hyperref[Cut-Validity:lin]{Part~V, Lemma 7.1} at parameter $d=\Theta(n)$ sufficiently small that all ports have at most $n$ coordinates. Such a choice is possible because successive eligible parameters have bounded ratios. It has a code $\Omega$ of length $n_0=\Theta(d)$ and distance at least $\Delta n_0$, a fixed symmetric list of permutations $s$ and $O(d)$ binary constraints. An assignment contains blocks $x_0,(x_s)_s$. Each $(x,(sx)_s)$ for $x\in\Omega$ has a satisfying extension. Violating a fraction $\beta$ of constraints implies distance $O(\beta d)$ in the blocks to a legal tuple. The lazy permutation walk $P$ satisfies, by the translation-orbit estimate in the proof of \hyperref[Cut-Validity:localgap]{Part~V, Theorem G},
\[
             P^j(x,U)\le |U|2^{-2d}+\sqrt{|U|}(1-\delta)^j
\]
with fixed $\delta>0$. This estimate uses the particular permutations constructed there, for which translation orbits have size at least $2^{2d}$.

Two rows and a checking column copy a full assignment by equalities. Compare row zero with the checking column at each binary constraint. Column $s$ copies block zero from row zero and block $s$ from row one. Use a uniform word $x$, its tuple and a fixed legal extension in both rows and the checking column. Each other column has the prescribed marginal from either row by permutation invariance of the uniform law. Apply Proposition~\ref{Cut-Sketches:transmit}.

Suppose a represented table agrees within $\eta$ on the tests before normalization. At a vertex of row zero the expected failed fraction is $O(\eta)$, since a failed constraint requires a forbidden comparison or a copying failure in the same coupling. Except on mass $O(\eta)$ the tuple is within $\Delta n_0/4$ of a legal one. For each $s$ glue the couplings along
\[
    \text{row zero}\to\text{checking column}\to
    \text{row one}\to\text{column }s\to\text{row zero},
\]
conditioning on the full intermediate vertex each time. This carries block $s$ to block zero. By the path readings of \hyperref[part-Approximate-Cuts]{Part~II, Section 8}, for each copied position on each segment, the probability of a failed reading anywhere on that segment is $O(\eta)$, counting a completed coupling entry as a failure. Discard bad initial tuples, completed entries, and transitions with at least $\Delta n_0/4$ failed positions over the four segments. The expected failure count is $O(\eta n_0)$, so only $O(\eta)$ mass is discarded. Along a retained path nearest-word decoding gives the transformed label throughout. Each hidden vertex needs only a bounded list of possible initial labels, allowing every segment, generator and direction.

For precision, averaging these transitions with their reversals and adding half holding gives the reversible substochastic walk of \hyperref[Approximate-Cuts:spread]{Part~II, Lemma 8.2}. Both original marginals are the same row law. Reversal uses the inverse generator, and at each state the retained mass for a generator is bounded by its original mass. Thus the transition on decoded labels is dominated by $P$ with total loss $\zeta=O(\eta)$. Delete the dummy and normalize real mass before adding holding. For bags of size at most $2^d$ and a constant list bound $b$, the lemma gives
\[
 \frac{1}{200}\le(2j+1)(1-\zeta)^{-3j}
        \sqrt{ b2^{-d}+\sqrt{b2^d}(1-\delta)^j } .
\]
Take $j=\lceil C_0d\rceil$ sufficiently large in proportion to $d$, then $\eta$ sufficiently small. The right side tends to zero. Scaling the constructed graph by $t/C$ and padding terminals proves the claim. Restricting any approximant to the split slice preserves its hidden graph.

Rational perturbation and subdivision as in Section~3 preserve half the margin. For the extreme-ray assertion write the normalized table as $\sum a_i f_i$ on extreme rays with $\|f_i\|_\infty=1$ and $a_i>0$. Such a decomposition exists since one minimizing shore per mask gives a finite order bound by identification, and fixing minimizing shores at that order gives finitely many polyhedral cones whose union is convex. The uniform average argument of Section~4 gives $\sum a_i\le2$. If every summand admitted half the tolerance on the same list with smaller hidden treewidth, adding those approximants with disjoint hidden vertices would contradict the bound.
\end{proof}

Using instead the expander and assignment tester of \hyperref[part-Approximate-Cuts]{Part~II, Sections 5 and 8} takes $O(d\log^{O(1)}d)$ coordinates and comparisons. Proposition~\ref{Cut-Sketches:transmit} supplies the same hypotheses on every comparison and path. Taking $d$ of order $n/\log^{O(1)} n$ with a sufficiently large power gives $W_{ct}(K)\ge 2^{n/\log^{O(1)}n}$, sufficient for Theorem~\ref{Cut-Sketches:equiv}. The linear exponent above uses the invariant code of Gay and Granha Jeronimo \cite[Theorem 12.1]{gj} and relative property $(T)$ of Kassabov \cite[Theorem 2.2]{kas}.

\subsection{Reading joint laws with a linear number of coordinates}
Restrict the input tests of the quantitative coupling theorem to one row at a fixed address. For a set $X$ of input tags put
\[
  T(X)=f(X,0,\varnothing)-f(0,0,\varnothing)
              -f(X,0,M)+f(0,0,M),
\]
in input, omitted output and port notation.

\begin{lemma}\label{Cut-Sketches:union}
Under the hypotheses of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} at mass one and $p=1$, let $X_j$ test a letter event $E_j$ in the recovered law of the same row, for $1\le j\le b$. Then
\[
                  \Pr\left(\bigcup_j E_j\right)
                         \le T\left(\bigcup_j X_j\right)+O_b(\delta).
\]
If the sets $X_j$ are disjoint and the input increments at $M$ are additive to within $\delta$ on their subunions, the reverse inequality also holds with error $O_b(\delta)$. Constants may depend on the alphabet bound. Both statements hold simultaneously in the original law.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:union}
Use the notation and estimates in \hyperref[part-Approximate-Cuts]{Part~II, Section 3}. The row has an exit shore $C$ and the common shore $B$ of small outgoing cost. Put $L_1=C\setminus B$. Let $G_{L_1}$ count only the arcs of the common cut $G$ internal to $L_1$, and put $H(X,Z)=G_{L_1}(Z)+D_X(Z)$, with $D_X$ the normalized input penalty. We recall the three estimates needed from the proof.
\begin{itemize}
\item $H\ge-O(\delta)$. For nested tags $X'\subseteq X$ one has
\[
 H(X,Z)+H(X',Z')\ge
                  H(X,Z\cup Z')+H(X',Z\cap Z') .
\]
Indeed subtracting $G$ before minimizing removes the internal quadratic terms, and adding back the internal arcs of $L_1$ preserves submodularity. The input normalization cancels for nested tags.
\item For each letter there is a shore $T_j$ of trace $M_0$ with $G(T_j),D_{X_j}(T_j)\le O(\delta)$. Membership of a first exit tail in $T_j$ records $E_j$ except on mass $O(\delta)$.
\item At any shore $Z$ the mass of first tails reading $E_j$ outside $Z$ is at most $H(X_j,Z)+O(\delta)$. This is the first-tail estimate in the numerical part of that proof. Its use of internal arcs alone is essential here.
\end{itemize}
Let $X=\bigcup X_j$ and take the minimizing trace $Z_0$ for this input at the empty port mask. Thus $H(X,Z_0)\le T(X)+O(\delta)$. Put $Z_j=Z_{j-1}\cup T_j$. By the nested inequality,
\[
 H(X_j,Z_{j-1}\cap T_j)\le H(X,Z_{j-1})-H(X,Z_j)+O(\delta).
\]
The left side, up to $O_b(\delta)$, pays for tails outside $Z_0$ in event $E_j$ but in no earlier event. Indeed those tails were outside $Z_{j-1}$ except on the reading errors. Summing telescopes.

Write $A(Z)=G(Z)-G_{L_1}(Z)$. To account for the tails inside $Z_0$, use the private $P_r,R_r$ flow. In this flow the first exits are saturated up to $O(\delta)$, and a path starting its exit inside $Z_0$ must later leave $Z_0$, since $R_r$ is absent. Except for return paths of mass $O(\delta)$, it does so on that exit or outside $C$. Neither arc is internal to $L_1$. Thus the mass of tails inside $Z_0$ is at most $A(Z_0)+O(\delta)$. Adding to the telescoping estimate costs at most $G(Z_0)+D_X(Z_0)+O_b(\delta)=T(X)+O_b(\delta)$.

For the upper bound put $U=\bigcup T_j$. Then $G(U)\le O_b(\delta)$ and joint submodularity with the assumed modular correction gives $D_X(U)\le O_b(\delta)$. The simultaneous test gives $D_X(C)\le O(\delta)$, hence $D_X(C\cap U)\le O_b(\delta)$. This trace has empty port mask. Its cost in $G$ is at most $G(U)$ plus the exit capacity of $C$ with tail in $U$, which is the union probability up to $O_b(\delta)$. Testing it proves the other direction.
\end{proof}

\begin{maintheorem}\label{Cut-Sketches:lift}
With $n,t,K$ as in Theorem~\ref{Cut-Sketches:reverse}, every semidefinite lift approximating $\HH_K$ within $ct$ in Hausdorff distance has size at least
\[
                              2^{c n/\log^2 n}.
\]
The lower bound holds also for the box section of the cone of tables obtained by minimizing submodular quadratics with arbitrary linear and constant terms.
\end{maintheorem}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:lift}
Take $d=\lfloor n/3\rfloor$. One row has three copies of $d$ bits and one column copies them. Require also that each copy in the row agrees with the first copy in the column. For each of the three lists use separate tag sets in Proposition~\ref{Cut-Sketches:transmit}, including them all in the simultaneous test. This costs a constant factor in terminals. Each assignment on $d$ bits gives a point-mass solution. Its table has norm at most $B=C/t$.

Use the linear tests of Proposition~\ref{Cut-Sketches:transmit} with tolerance $\eta$, including the forbidden cells and simultaneous tests. Fix the inactive template and mass one. These tests have bounded coefficient norms, using the inactive empty-port value as baseline and singleton changes for modularity. For every ordered triple $I$ of positions and every triple $a$ of bit values, select the tags for disagreement with $a$, one from each list on the appropriate position. Denote their union by $X(I,a)$. Introduce $0\le z_{I,a}\le1$ with
\[
                  z_{I,a}\le 1-T(X(I,a))+\eta .
\]
For a point-mass solution the word network pays precisely the union of the three disagreements at the empty mask, since all three signals point to the same word. At $M$ the word cost is zero. Thus all true triple indicators are feasible. Conversely a represented table passing at tolerance $2\eta$ yields one law on row words. By Lemma~\ref{Cut-Sketches:union} and the copying comparisons,
\[
            z_{I,a}\le\Pr[\text{first-list bits on } I\text{ equal }a]+O(\eta).
\]
This uses just the first inequality of the lemma. It holds separately for each triple in the same distribution.

Apply these tests to $B$ times the proposed approximation. Choose $c$ so that movement by $2Bct$ changes each test by less than $\eta/2$. Hausdorff approximation gives feasible lifts of all assignment indicators and the converse bound for every feasible point. For the directed version use the split tables themselves, padding free bits as needed. Summing the satisfying indicators and averaging over the constraints of any Max 3-XOR instance gives its true score at every assignment point and a supremum at most its optimum plus $O(\eta)$. Fix $\eta$ so an optimum at most $5/8$ gives supremum at most $3/4$. This is the relaxation in \cite[Theorem 2.1]{kl}, since a parity class supports a pairwise uniform law. The bound in their proof is $2^{\Omega(d/\log^2 d)}$. The additional slacks, variables and constant entry cost $O(d^3)$ diagonal entries. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cut-Sketches:equiv}]\phantomsection\label{Cut-Sketches:pf:equiv}
Lemma~\ref{Cut-Sketches:count} gives equivalence of the exponential lower bounds on $B$, $R$ and $d$ after fixed changes of error. Theorems~\ref{Cut-Sketches:reverse} and \ref{Cut-Sketches:lift} give assertions 3 and 4 from these bounds. Conversely the convex hull of a cover's centres approximates $\HH_k$ to the same Hausdorff tolerance by convexity. It has a simplex lift of size at most $2^{B_\epsilon(k)}$. A linear lift gives a diagonal semidefinite lift, proving the converse for both lift models.

A relative approximation on the unit box has additive error at most its relative error. Thus $W_\epsilon(k)\le M_\epsilon(k)\le Q_\epsilon(k)$. If $\log Q_\epsilon(k)\ge2^{ck}$, choose fixed $\alpha$ with $-\log(1-\alpha)<c/2$ in \eqref{Cut-Sketches:rel}. This forces an exponential bound on $B$ at fixed positive error. All changes of terminal number are by at most constant factors at fixed error. For all large target sizes take a proportionally smaller source size and pad by isolated terminals. Restriction to the old masks gives back the lower bound. The same reasoning on a subsequence proves the remaining assertion.
\end{proof}

\section{How many points detect a failure of extension?}
Use the $\ell_1$ metric on the cube and in the range. A prescription assigns binary images to some binary vertices, including both constant vertices which it fixes. Require it to preserve Hamming weight and to be nonexpansive.

\begin{maintheorem}\label{Cut-Sketches:extension}
The assertions of Theorem~\ref{Cut-Sketches:equiv} are also equivalent to the following one. For some fixed $\sigma,c>0$ and every sufficiently large $m$ there is a prescription on $O(\log m)$ vertices of $\{0,1\}^m$ with these properties.
\begin{enumerate}
\item It extends nonexpansively into $[0,1]^m$ on every set of at most $2^{cm}$ points of $\RR^m$ containing its domain.
\item Every extension to the vertices of the whole cube into $\RR^m$ has Lipschitz constant at least $1+\sigma$.
\end{enumerate}
One may strengthen the first assertion to require just the edge inequalities of any graph whose subgraph on unprescribed points has treewidth at most $2^{cm}$. One may instead restrict the tested sets to cube vertices. The equivalence holds also along subsequences.
\end{maintheorem}
\begin{proof}\phantomsection\label{Cut-Sketches:pf:extension}
Suppose first that $d_t(k)\ge2^{ak}$ for a fixed $t,a>0$. We explain the modification of \hyperref[Cut-Validity:localgap]{Part~V, Theorem G}. Use the linear size system in the proof of Theorem~\ref{Cut-Sketches:reverse} with parameter $d$ and $N=\Theta(d)$ coordinates and comparisons. Provided each port has length at most $d_t(k)$, Proposition~\ref{Cut-Sketches:transmit} gives the required full switch tests, now with zero loss and maximum cost $C/t$.

We recall how the integer coefficients are kept linear in total weight. Group the copies of a code position across all blocks into one class and the copies of each extra variable into another. Each class has bounded size. Let $s_0$ sum the inactive and simultaneous tight submodularity slacks, $s_U$ the switch, additivity and copy slacks in class $U$, and $e_F$ the forbidden entries of a constraint $F$. These are the nonnegative forms of \hyperref[part-Cut-Validity]{Part~V, Sections 2 and 7}. Write $c_0$ for the inactive row marginal drop. With $M$ constraints take $w=\lceil N/M\rceil$ and give each class weight $w_U$ equal to one plus $w$ for each incident constraint, with an additional $\lceil N/n_0\rceil$ for a code class. Put
\[
                    J=Ns_0+\sum_U w_U s_U+w\sum_F e_F .
\]
For a sufficiently large absolute integer $A$, the form $AJ-Nc_0$ is nonnegative on representations of hidden treewidth below $2^d$. Indeed a violation has $c_0>0$. Discard classes and constraints with slack exceeding $\lambda c_0$ and constraints incident to discarded classes. Their fractions among code positions and constraints are bounded by $1/(A\lambda)$ and $2/(A\lambda)$ respectively. On the retained classes the common modular correction of \hyperref[part-Cut-Validity]{Part~V, Section 2} gives the coupling tests at tolerance $O(\lambda)$ after division by $c_0$. Filling the other symbols arbitrarily in the recovered laws now costs $O(\lambda+1/(A\lambda))$ in expected relative Hamming error and failed fraction. The path proof above applies upon choosing $\lambda$ small and then $A$ large. This argument uses only the set inclusions and disjointness in the tests, so applies to the input sets of Lemma~\ref{Cut-Sketches:gate}.

On the graph constructed here $J=0$ and $c_0=1$. The coefficient norm is $O(N)$, since the total class weight is $O(N)$. The form annihilates affine functions. Add $N$ copies of one elementary submodularity square on fresh bits at a new base mask to ensure positive mass at least $N$ without changing the witness. To recall the marker construction of \hyperref[part-Cut-Validity]{Part~V, Section 4}, pair the positive and negative units as differences $f(X_i)-f(Y_i)$. With $V$ the old variables and $r(L)=F(V,L)-F(\varnothing,L)$ use
\[
                  F(X_i,H_i)-F(Y_i,H_i)+r(L_i)-r(U_i)
\]
on the enlarged set. Take $L_i$ distinct proper subsets of a common new block $D$, $H_i$ the union of $D$ and distinct nonempty subsets of a second new block, and $U_i=H_i\cup\{z\}$ with $z$ new. This takes $O(\log N)$ bits. Diminishing differences bound the possible loss from moving the first difference from $D$ to $H_i$ by $r(D)-r(H_i)\le r(L_i)-r(U_i)$. Thus the form still holds at smaller treewidth. Ignoring markers preserves the violation. Balance is preserved, and all remaining coefficients are units by distinctness.

On the split slice write the two lists as $(I_j),(J_j)$ of length $m'=\Theta(d)$, with the positive list first. Use their incidence rows as the prescribed inputs and outputs respectively. The pins give both ends and balance gives weight preservation. Single terminal edges prove nonexpansion, including agreement of duplicate prescriptions. The inequality holds for graphs of hidden treewidth below $2^d$. Our witness has
\[
       \sum_j f(J_j)-\sum_j f(I_j)=N,\qquad
                       \sum_j f(I_j)\le C m'/t .
\]
An extension of constant $L$ gives $\sum_j f(J_j)\le L\sum_j f(I_j)$ by labelling graph vertices by memberships in optimal $I_j$ shores, clipping outputs and thresholding each coordinate uniformly. This gives a gap of order $t$.

For the local assertion a failure of the edge inequalities on finitely many points gives, by separating the convex closed upper set of achievable edge lengths, nonnegative edge weights for which the minimum weighted output length exceeds the weighted input length. Closedness follows from compactness of the box. The former minimum equals $\sum_j f(J_j)$ by coordinatewise thresholding. Clipping and thresholding the input bounds $\sum_j f(I_j)$ by the latter length. This contradicts validity at smaller hidden treewidth. Duplicate prescriptions may be restored by terminal edges heavier than the total weight, and arbitrary sets follow by compactness.

Take $k=\lceil C_1\log m\rceil$ with $C_1$ sufficiently large and $d$ an eligible parameter proportional to $m$ small enough for $m'\le m$. Pad both sides by zeros and fix the new all-ones point. On local tests use the first $m'$ coordinates, retaining distinct points as distinct vertices, and the clipped identity on the remaining coordinates. The new endpoint projects to the old endpoint. Restricting to the zero slice preserves the global lower bound. For a subsequence take $d$ proportional to $2^{ak}$ and $m=m'$.

Conversely choose $1<L<1+\sigma$. Separate the edge inequalities for an $L$-extension on the whole cube as above. This gives a graph on cube vertices with the prescribed points as terminals and
\[
                            \sum_j f(J_j)>L\sum_j f(I_j).
\]
Here the denominator on the right is bounded by the weighted input length, and the numerator exceeds $L$ times that length. Any sparsifier of quality $L$ still violates the unit inequality with constant one. On a graph of order at most $2^{cm}$ the memberships in optimal $I_j$ shores use at most that many cube vertices, including the prescribed inputs. The local extension and threshold argument forbid this violation. Thus $M_{L-1}(k)>2^{cm}$ at $k=\lceil C_2\log m\rceil$, padding terminals if needed. This implies Theorem~\ref{Cut-Sketches:equiv}, since these indices cover all large $k$ as $m$ increases. The subsequence implication uses the same bound.
\end{proof}

\clearpage
\endgroup
\begingroup
\def\theHsection{VII.\arabic{section}}
\def\theHmaintheorem{VII.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{VII.\arabic{figure}}
\def\theHtable{VII.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{VII.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{VII. Every additive set of integral multipliers occurs for a matroid rank}{chapterVII}
\phantomsection\label{part-Cut-Denominators}
\markboth{Eren Ercan}{Part VII}
\begin{center}
{\scshape Part VII}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Every additive set of integral multipliers occurs for a matroid rank\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Cut-Denominators:#1]{Theorem~\ref*{Cut-Denominators:#1}}}
\newcommand{\pglink}[1]{\hyperref[Cut-Denominators:#1]{p.~\pageref*{Cut-Denominators:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Cut-Denominators:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{Integral multiples}
An integer table can be the minimum of real cut costs without being the minimum of integral ones. The obstruction can persist after scaling, and its arithmetic can differ even for tables with the same smallest successful scale.

In the directed model a cut table has the form
\begin{equation}\label{Cut-Denominators:dir}
 f(x)=\min_y\left(a+\sum_i b_i z_i-\sum_{i<j}w_{ij}z_i z_j\right),
 \quad z=(x,y)\text{ Boolean},\quad w_{ij}\ge0 .
\end{equation}
Integral means integral coefficients, or equivalently integral directed capacities with two pins and an integral constant. In the undirected model the entries are the minimum cut capacities for every bipartition of the terminals. Write $D(f)$ for the set of $l\ge1$ for which $lf$ has an integral representation in the indicated model. For a matroid write $D(M)=D(r_M)$ in the directed model.

\begin{maintheorem}\label{Cut-Denominators:semigroup}
The multiplier sets of real cut ranks are precisely the nonempty subsets of $\ZZ_{>0}$ closed under addition. Each can be realized with cyclic flats exactly the unions of blocks of a partition. Alternatively one may require arbitrarily high connectivity. The same classification holds for integer real cut tables in each graph model.
\end{maintheorem}

In particular there is no universal positive multiplier for matroid cut ranks, answering the final question of \cite{fan}. For each integer $m\ge 1$ one can require the admissible scales to be precisely the multiples of $m$. This also holds under an arbitrarily high prescribed connectivity requirement.

\begin{maintheorem}\label{Cut-Denominators:growth}
For $b_n=\binom n{\lfloor n/2\rfloor}$, in either graph model,
\[
   \max\{\min D(f): f\text{ an integer real cut table on }n\text{ bits}\}
                  = 2^{2^{\Theta(b_n)}} .
\]
The lower bound holds with $O(n)$ bits per entry. For all large $N$ there is an $N$-element real cut rank with
$\min D(M)\ge 2^{2^{\Omega(N)}}$.
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Subject}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Denominators:semigroup]{All possible scales}&Every additive set occurs, with either Boolean cyclic flats or high connectivity.&\pglink{pf:semigroup}\\
\hyperref[Cut-Denominators:gamrec]{Recognition}&With all block unions and ranks listed, deciding whether the matroid is a gammoid is NP-complete.&\pglink{pf:gamrec}\\
\hyperref[Cut-Denominators:growth]{Size of a multiplier}&Triple exponential growth in arity and a doubly exponential lower bound in ground-set size.&\pglink{pf:growth}\\
\hyperref[Cut-Denominators:rankwidth]{Approximation}&Fixed additive error can force exponential treewidth even for a Boolean lattice of cyclic flats.&\pglink{pf:rankwidth}\\
\hyperref[Cut-Denominators:large]{Matroid rays}&Linear connectivity and a large first multiplier coexist with exponential treewidth.&\pglink{pf:large}\\
\hyperref[Cut-Denominators:gammoid]{Gammoids}&The block expansions that are gammoids can follow any prescribed additive set.&\pglink{pf:gammoid}\\
\hyperref[Cut-Denominators:hide]{Complete comparisons}&A linear number of coordinates suffices when all cross probabilities must be specified.&\pglink{pf:hide}\\
\hyperref[Cut-Denominators:chain]{Prescribed masses}&The least empirical size for a chain on $2^d$ indices is $2^{2^d}-1$.&\pglink{pf:chain}
\\\bottomrule\end{tabularx}\end{center}\smallskip

To illustrate the possible initial gaps, take a permutation with one cycle of length four and another of length six. The sizes of its nonempty invariant multisets are $4,6,8,10,\ldots$ Theorem~\ref{Cut-Denominators:semigroup} transfers even the missing initial multiple of the greatest common divisor.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},x=1cm,y=1cm]
\fill[MidnightBlue!5,rounded corners] (0,0) rectangle (6.9,4.15);
\fill[BrickRed!5,rounded corners] (7.2,0) rectangle (14.5,4.15);
\node at (3.45,3.74) {Invariant multisets};
\foreach \n/\h/\l in {4/1.72/a,6/5.05/b}{
\foreach \i in {1,...,\n}{
\node[draw=MidnightBlue,fill=white,circle,inner sep=2.5pt] (P\n-\i) at ({\h+1.07*cos(360*\i/\n+45)},{2.1+1.07*sin(360*\i/\n+45)}) {$\l$};}
\foreach \i in {1,...,\n}{
\pgfmathtruncatemacro{\j}{mod(\i,\n)+1}
\draw[->,MidnightBlue] (P\n-\i) to[bend right=12] (P\n-\j);}}
\node at (3.45,.39) {$l=4a+6b$};
\node at (10.85,3.74) {Equal masses at each split};
\node[draw,fill=white,circle] (a) at (8.1,2.1) {$1$};
\foreach \i/\x/\n in {1/9.55/1,2/11.34/2,3/13.13/4}{
\node[draw=BrickRed,fill=white,circle] (t\i) at (\x,2.76) {$\n$};
\node[draw=BrickRed,fill=white,circle] (b\i) at (\x,1.44) {$\n$};
\draw[BrickRed,dashed] (t\i)--(b\i);}
\draw[->] (a)--(t1);\draw[->] (a)--(b1);
\foreach \i/\j in {1/2,2/3}{\foreach \p in {t,b}{\foreach \q in {t,b}{\draw[->,BrickRed!80!black] (\p\i)--(\q\j);}}}
\node at (10.85,.39) {$l_{\min}=1+2+4+8=15$};
\end{tikzpicture}
\caption{Left, equality along each cycle permits arbitrary nonnegative integer counts $a,b$. Right, each new entry equals the \emph{sum} in the preceding column. Arrows indicate terms of equations, so the total doubles at each step.}\label{Cut-Denominators:ex}
\end{figure}

\section{Transferring the arithmetic}
We use the following law representation from \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B}. For a Boolean circuit predicate on strings $W$ and a fixed number of equalities in distribution
\[
                        u_i(W)\ \overset{\rm law}=\ v_i(W)
\]
between circuit outputs, it gives integer tables in both models. Real representation is equivalent to a probability measure satisfying the predicate almost surely and all equalities. At each scale $l$, integral representation is equivalent to a multiset of $l$ satisfying strings with identical histograms for every required pair. The equivalence is simultaneous in $l$. In particular there is no extra divisibility factor from the three-colouring in that result. The tables there already include six copies, and palette invariance makes all decoded counts divisible by six.

\begin{lemma}\label{Cut-Denominators:ranklift}
Every integer directed table $f$ with a real representation gives a matroid with the same multipliers and Boolean lattice of cyclic flats. If $|f(X+i)-f(X)|\le B_i$ with integral bounds, one can use $\sum_i(2B_i+3)$ elements.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Denominators:pf:ranklift}
Use the block construction of \cite{fan}. The function
$\rho(X)=f(X)-f(\varnothing)+\sum_{i\in X}(B_i+1)$
is integral, strictly increasing and submodular. With disjoint blocks $P_i$ of sizes $2B_i+3$, put $P(J)=\bigcup_{i\in J}P_i$ and
\begin{equation}\label{Cut-Denominators:block}
     R(Y)=\min_J\{\rho(J)+|Y\setminus P(J)|\}.
\end{equation}
The minimized expression is jointly submodular, so $R$ is submodular. It is integral, increasing, normalized and bounded by cardinality, hence a matroid rank. On a union of blocks the unique optimum is its index set because a missing block costs more than the greatest possible gain from omitting it. Deleting one point still leaves that inequality strict. Adding a point outside increases the rank. Thus every union is cyclic and closed. At any cyclic flat with optimizer $J$, a point outside $P(J)$ would be a coloop there, and a missing point of $P(J)$ would be in its closure. This proves the reverse inclusion. At every scale the joint expression extends a representation of $\rho$ using arcs of that scale. Identifying each block recovers $\rho$. Integer affine changes are reversible at all integral scales.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cut-Denominators:semigroup}]\phantomsection\label{Cut-Denominators:pf:semigroup}
Disjoint union over the terminals adds scales. For a fixed real representation choose minimizing shores and impose their costs and their optimality by rational linear constraints on all coefficients. A feasible rational system admits a rational point. Clearing denominators gives a positive multiplier.

Conversely any nonempty additive set $S$ is generated by its least element and the least representative in each residue class which occurs modulo that element. Indeed one reaches any larger member of the same class by adding copies of the least element. Choose a permutation $\sigma$ with one cycle of each generating length. Encode its points as binary strings, disallow unused codes and impose $W\overset{\rm law}=\sigma W$. A uniform law always exists. An invariant multiset is constant on each cycle, so its possible positive sizes form precisely $S$. Apply the law representation and Lemma~\ref{Cut-Denominators:ranklift}.

For connectivity start with the resulting matroid $M$ on $E$ of rank $r$. A free extension retains the scales. Deletion recovers the original rank, and in the other direction add the new bit at cost $l$ and cap the total at $lr$. For a directed monotone rank the cap is implemented with a new sink, as explained below. Duality preserves scales since $r^*(X)=|X|-r(E)+r(E\setminus X)$ and complementing all bits preserves \eqref{Cut-Denominators:dir}. Thus free coextensions also work.

For the cap, use a network with only a sink pinned outside and requested terminals forced inside, allowing the other terminals to choose their side. To obtain it from \eqref{Cut-Denominators:dir}, first take a maximum flow between the two pins and use its residual graph. The offset becomes zero since the minimum over all masks is zero. Clamp shores above a zero-cost minimizing shore with all terminals out by union. This permits contracting that shore to the source and then discarding the source, which has zero outgoing capacity. Freeing unrequested terminals preserves the cost by monotonicity. A new sink joined from the old sink by an arc of capacity $lr$ implements the cap. All these operations retain integrality.

After $t$ free coextensions and then $t$ free extensions on $K$, dualizing the cap formula gives the rank
\[
             \min\{|X|,\ t+r_M(X\cap E)+|X\cap K|,\ t+r\}.
\]
If both sides have size at least $t$ they have rank at least $t$. A side of size $b<t$ has rank $b$ and the other has rank at least $\min(t+r,2t-b)$. Hence the connectivity function is at least $\min(|X|,|X^c|,t-r)$, as desired.
\end{proof}

\begin{corollary}\label{Cut-Denominators:gammoid}
For every nonempty additive $S\subseteq\ZZ_{>0}$ there is a matroid $M$ such that replacing each point by $l$ copies in \eqref{Cut-Denominators:block} with $\rho=l r_M$ gives a gammoid precisely when $l\in S$.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Denominators:pf:gammoid}
At scale one an integral cut rank is a gammoid. Indeed attach a unit input arc to each point in the source-free representation, which preserves the minimum by the rank increment bound. Split capacities into unit arcs and pass to the line digraph with sink arcs as targets. Edge-disjoint paths from the input arcs become vertex-disjoint linkages. Conversely vertex splitting gives a unit-capacity flow representation from any gammoid presentation. For the $l$-copy rank, identification still recovers $l r_M$ by the increment bound, and the unit terms in \eqref{Cut-Denominators:block} extend any integral representation of $l r_M$.
\end{proof}

\section{How large can the first scale be?}
\begin{lemma}\label{Cut-Denominators:chain}
Put $L=2^d$. There is a law system on a $d$-bit index with a bounded number of additional bits whose empirical sizes are the positive multiples of $2^L-1$. It uses bounded local work on any rooted tree of bounded degree with $d$ sites.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Denominators:pf:chain}
Use states $(i,b)$ for $0\le i<L$, $b\in\{0,1\}$, forbidding $(0,1)$. Require invariance under the involution exchanging the two entries at each positive index. Equate the law of the map outputting $i$ on $(i,0)$ for $i>0$ with that of the map outputting $i+1$ on either entry for $i<L-1$, using a common dummy elsewhere. For each $i>0$ the mass at $(i,0)$ equals the total at $i-1$. Thus total masses are proportional to $1,2,4,\ldots,2^{L-1}$ and the integer solution with first mass one is feasible. See Figure~\ref{Cut-Denominators:ex}. Zero and last-index tests and increment are local by the subtree carry calculation in \hyperref[part-Cut-Facets]{Part~IV, Section 3}.
\end{proof}

\subsection{Prescribing every pair of readings}
A direct way to reduce the number of matroid elements is to give each coordinate its own address bit. This allows \emph{every} input coordinate and \emph{every} output coordinate to meet. To prescribe the resulting table we must know joint probabilities even for pairs unrelated in the circuit. The next construction makes these probabilities independent of the assignment.

\begin{lemma}\label{Cut-Denominators:hide}
Consider a Boolean circuit on input bits, with $s$ wires and gates, an acceptance predicate and a fixed number of pairs of output tuples whose laws must agree. Include the tuple positions in $s$. There are a fixed alphabet, an absolute integer $D_0$ and a system of $O(s)$ word coordinates on a fixed bipartite graph of ports without four-cycles as in \hyperref[part-Cut-Complexity]{Part~III, Section 3}, with the following properties.
\begin{enumerate}
\item Every coordinate pair on every constrained port pair has prescribed joint probabilities in $D_0^{-1}\ZZ$.
\item A satisfying law on inputs gives a solution of all the prescribed probabilities.
\item Every solution in $l$ samples gives a satisfying input law in $l$ samples.
\end{enumerate}
The port bound may depend on the number of tuple equalities.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Denominators:pf:hide}
Use addition and multiplication of bits modulo two, with constants. For every wire of value $x$ choose a uniform vector of five bits $x_1,\ldots,x_5$ of sum $x$, independently between wires conditional on the computation. A gate equation is now a sum of boundedly many terms equal to zero. For instance $z=xy$ gives
\[
                     \sum_i z_i+\sum_{i,j}x_i y_j=0 .
\]
The acceptance condition is also such an equation. Pad by zero terms so every equation has at least three terms. For each equation independently choose a uniform array with one row per term and three columns, having those terms as row sums and zero column sums, all modulo two. The row and column parities agree in total, which is the only condition for such an array to exist.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\foreach \off/\t in {0/{Two rows},4.85/{A row and a column},9.7/{Two columns}}{
\begin{scope}[xshift=\off cm]
\node at (2,3.39) {\t};
\fill[MidnightBlue!6] (.2,.36) rectangle (3.8,2.96);
\ifdim\off pt<8pt\fill[BrickRed!24] (.2,2.31) rectangle (3.8,2.96);\fi
\ifdim\off pt<1pt\fill[BrickRed!24] (.2,1.01) rectangle (3.8,1.66);\fi
\ifdim\off pt>1pt\fill[BrickRed!24] (1.4,.36) rectangle (2.6,2.96);\fi
\ifdim\off pt>8pt\fill[BrickRed!24] (.2,.36) rectangle (1.4,2.96);\fi
\foreach \i in {0,...,4}\draw[thin,MidnightBlue] (.2,{.36+.65*\i})--(3.8,{.36+.65*\i});
\foreach \i in {0,...,3}\draw[thin,MidnightBlue] ({.2+1.2*\i},.36)--({.2+1.2*\i},2.96);
\end{scope}}
\end{tikzpicture}
\caption{Two coordinates expose the shaded lines in an array with prescribed parities. The unobserved rows and columns always leave a nonempty rectangle. Its number of fillings depends only on its dimensions once the observed parity conditions hold.}\label{Cut-Denominators:array}
\end{figure}

The main word has a coordinate for each wire part, one for each row of each array and one for each column. A row coordinate lists the at most two input parts of its term and its three entries. A column coordinate lists its entries. Restrict the alphabets to the required local equations and require equality on overlaps, including equality to the recorded wire parts. Thus any consistent word reconstructs a satisfying computation by summing each five-bit group. Use a checking column copying the main row coordinate by coordinate. The joint matrices across this pair enforce all overlap equalities, since impossible entries have probability zero.

The matrices can be fixed before the computation. Two observed coordinates reveal at most four wire parts, whose law is independent of the wire values even when parts repeat. In each array they expose at most two entire lines, as in Figure~\ref{Cut-Denominators:array}. After those lines are fixed, the unobserved rectangle still has a row and a column. The remaining row and column sums agree in total exactly when the exposed lines have their own required sums and agree at intersections. In particular there is no restriction on the observed columns coming from a hidden row term, beyond their required column parities. The number of completions is $2^{(u-1)(v-1)}$ for a remaining $u$ by $v$ rectangle, by filling all but its last row and column freely. Thus the law of the lines depends only on exposed row terms, whose input parts are recorded. Arrays of different equations are conditionally independent. All pair probabilities have a common power-of-two denominator bounded absolutely, since only boundedly many parts and at most two bounded arrays enter this calculation.

For each tuple equality compare the two lists of wire parts, using all five positions of each output wire. Make separate output wires for repeated positions and for each tuple by copying gates. Conditional on the unencoded tuple, these vectors of parts are independent uniform splittings of its entries. Thus equal tuple laws give equal laws of the entire lists. Connect the two readings at the main row by a six-cycle of ports, copying the intervening lists as in \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B}. Prescribe also all cross-coordinate matrices along the cycle. They are the just-computed pair laws at the two ends, and the pair laws of the list internally. They depend on no satisfying assignment. The copying comparisons enforce the entire list, so summing the parts in any empirical solution gives the desired equalities of histograms. The checking column is a leaf and the cycles meet only at the main row. All coordinates have equality comparisons. This proves the assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cut-Denominators:growth}]\phantomsection\label{Cut-Denominators:pf:growth}
Choose $m=n-O(1)$ and the $d=\Theta(b_m)$ sites of \hyperref[Mimicking:swaps]{Part~I, Lemma 4.1}. The local representation \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1} and Lemma~\ref{Cut-Denominators:chain} give the lower bound, including the bit bound. Unused terminal bits preserve multipliers by pinning or isolation. For the upper bound the monotone-column linear formulation of \hyperref[part-Cut-Facets]{Part~IV, Section 5} uses $s=2^{O(b_n)}$ rows and variables with bounded integer coefficients. Include the prescribed integer table on the right hand side, without quotienting, and split free variables. A basic feasible solution uses one common denominator at most $s^{O(s)}$ by the determinant bound. This proves the upper estimate independently of the sizes of the prescribed integers.

For the ground-set estimate apply Lemma~\ref{Cut-Denominators:hide} to the chain. The circuit has $O(d)$ size. Give each original row coordinate its own address bit and let its lower address be that singleton. Give each column coordinate a different bit, and take as its upper address all address bits except that bit. A meeting takes just the named input bit in the input block and all except the named output bit in the output block. This uses $O(d)$ bits and every basic trigger uses just two pins, its address bit and the letter tag of its port, both selected on the input side and both omitted on the output side. In particular arbitrary pairs can signal together. The lemma provides every needed matrix, so the bounded comparison degree used for logarithmic addressing in \hyperref[part-Cut-Complexity]{Part~III} is unnecessary here.

The quadratic number of pair triggers for saturation can be avoided. Work at unit mass before multiplying by $D_0$. Put $C=a+b+1$ for $a$ row and $b$ column ports. Retain the basic triggers with local weight $3C$ and their implications to the words. On the input side, for each port and letter make a vertex for each coordinate, forced in if any basic trigger for this coordinate and letter fires. Use arcs of weight $3C$ for this implication. From all these vertices at the port for that letter put arcs of weight $C$ to a common gate with exit cost $C$ and implications forcing the entire row. Use the reversed construction on the output side.

For $j$ distinct available coordinates with this tag active the additional local cost is $C\min(j,1)$. At $j=1$ leave the common gate inactive at the tie. At $j\ge2$ a failure to activate costs at least $C$ extra, more than all priced arcs. The coordinate vertices can always be inactive unless forced, since activation adds requirements. Missing a required basic activation or coordinate implication can save at most $C$ in that group and less than $C$ on priced arcs, so the weight $3C$ suffices, also for simultaneous omissions by summing the group bounds. For different ports on the same side force the whole side whenever two tags in different ports are active, even with no available coordinates, by a constant number of pair triggers. At a single tested port all corrections remain additive over its tags. Since tags are shared across the coordinates at a port, two available coordinates with any one tag active fill that port. The neutral and single-port tests, the simultaneous comparison entries and the one-partial-port property on each side therefore persist. This proves the same equivalence for this modified table by the two directions of \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1}.

Multiply the unit table by $D_0$. The rectangle probabilities, marginal sums, minima and gate costs then give integers. A real solution exists. If the scaled table has an integral realization at multiplier $l$, the common-cut theorem yields couplings with $lD_0$ samples, since each matrix is bounded cell by cell with equality of totals. Lemmas~\ref{Cut-Denominators:hide} and~\ref{Cut-Denominators:chain} give
\[
                        2^{2^d}-1\mid lD_0 .
\]
We may use a power of two for $D_0$, so in fact $2^{2^d}-1\mid l$. This argument needs only the stated direction of empirical transfer in Lemma~\ref{Cut-Denominators:hide}.

A single address bit occurs in a bounded number of basic gates. Its change alters the common gate charges by $O(1)$ and the remaining transport and private payments by $O(1)$, since the total port mass is bounded. Each of the constantly many tag bits alters at most $O(d)$ basic charges and all other costs by $O(1)$. Port terminals have bounded marginal changes. The fixed factor $D_0$ preserves these estimates. Hence $\sum_i B_i=O(d)$ and Lemma~\ref{Cut-Denominators:ranklift} uses $O(d)$ points. Choose $d$ a sufficiently small fixed fraction of $N$ and pad with loops. This proves the stated bound.
\end{proof}

\subsection{Treewidth at fixed additive error}
The multiplier bound gives a lower bound on the number of vertices by a determinant estimate. A different construction controls separators, even for approximate representations with real weights.

\begin{lemma}\label{Cut-Denominators:rankwidth}
There is an absolute $\epsilon_*>0$ such that for all large $N$ some $N$-element real cut rank with a Boolean lattice of cyclic flats requires hidden treewidth $2^{\Omega(N)}$ in every graph representing a table within $\epsilon_*$ in maximum norm.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Denominators:pf:rankwidth}
Use the code $\Omega=C^2$ and the permutations $s$ of \hyperref[Cut-Validity:lin]{Part~V, Lemma 7.1} with parameter $d$. We use three properties of that construction. Codewords have length $\Theta(d)$ over a fixed field alphabet, constant relative distance and $O(d)$ bounded-width linear checks whose violation fraction bounds relative distance up to a constant. Every permutation is affine, with a bounded number of inputs per output and uses per input. Finally, for the lazy symmetric walk $P$ on the code, the translation orbits and relative spectral gap in \hyperref[Cut-Validity:localgap]{Part~V, proof of Theorem G} give
\[
                  P^j(x,U)\le |U|2^{-2d}+\sqrt{|U|}(1-\delta)^j
\]
with $\delta>0$ independent of $d$.

Use a main row recording $x$ and all $sx$, together with a coordinate for the local tuple at each check and each output equation, as in that lemma. Take a checking column copying every coordinate. Each permutation has its own six-cycle from the main row back to itself, copying $x$ out and $sx$ back. Use disjoint intermediate ports, as in Lemma~\ref{Cut-Denominators:hide}. The constrained graph has no four-cycle.

Prescribe every joint matrix on each constrained pair by taking uniform $x\in\Omega$, the true views in the row and checking copy, and the corresponding projected couplings along the cycles. Each intermediate word has the same law from both ends. Every pair of observed symbols is an affine image of a uniform vector in a linear space, hence uniform on an affine space of bounded dimension. One integer $D_1$ therefore clears every probability, independently of $d$. This is why the array construction is unnecessary for this system.

Use the singleton and co-singleton addresses and the common gates of the proof of Theorem~\ref{Cut-Denominators:growth}, now multiplying by $D_1$. The resulting integral table has a real representation and sum of marginal bounds $O(d)$. On dividing by $D_1$ and removing the known local charges in the normalized differences, the tests of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} hold with zero error. In detail, inactive tags have the port template with unit mass plus an address charge. One full coordinate activates its port, with the local charge additive over the tags at its own address. Two letters at their meeting pay their prescribed rectangle after normalization. For the simultaneous test take all addresses and every tag at a single input port, or no addresses and omit all tags at a single output port. The port is fully active and all its local charges cancel against the same tags at the normalizing port mask. No pair of distinct ports on that side is invoked. Thus one may use $p=1$. These are tests on the observed values alone. Perturbing the table by at most $\epsilon_*$ perturbs each difference by $O(\epsilon_*)$.

The resulting couplings have error $O(\epsilon_*)$ per forbidden cell. The checking copy therefore enforces each local tuple with error probability $O(\epsilon_*)$, by comparing its entries to the corresponding variables across this pair. Thus the expected total distance of the row blocks from a legal tuple is $O(\epsilon_* d)$, by the check and bounded-use properties. If a local variable has a restricted alphabet, use that alphabet throughout its copies.

Glue the six successive path couplings on each cycle. Each position is read along each entire segment with error probability $O(\epsilon_*)$ by \hyperref[part-Approximate-Cuts]{Part~II, Section 8}. Discard completed entries and paths for which the starting distance or the total number of erroneous positions exceeds one fifth of the minimum code distance. This loses $O(\epsilon_*)$ probability. The endpoint message is the prescribed permutation or its inverse according to orientation. Indeed every intermediate reading decodes to the word transported from the initial block, and the end tuple is also required to be good, at the same error cost by equality of the end marginals. Decoding for all segment types and orientations thus puts the starting label on a constant list at each visited vertex. Symmetrizing and holding as in \hyperref[part-Approximate-Cuts]{Part~II, Section 8} gives a reversible substochastic kernel losing $O(\epsilon_*)$ mass. With $t$ a sufficiently large constant times $d$, the displayed mixing estimate contradicts \hyperref[Approximate-Cuts:spread]{Part~II, Lemma 8.2} for bags of size at most $2^d$, once $\epsilon_*$ is small enough.

Apply Lemma~\ref{Cut-Denominators:ranklift}. Identifying the visible bits of each block and subtracting the affine correction leaves the hidden graph unchanged and preserves the maximum error. Choose $d=\Theta(N)$ within the size budget using the bounded ratios. For padding with loops the lattice stays Boolean with the loops adjoined to every flat. Alternatively enlarge one block in \eqref{Cut-Denominators:block} to use every remaining point. The strict marginal inequalities continue to hold and every cyclic flat is then a union of whole blocks.
\end{proof}

\begin{corollary}\label{Cut-Denominators:large}
For every sufficiently large $N$ there is a real cut rank on $N$ elements whose connectivity function is at least
\[
           \min\{|X|,|E\setminus X|,\lfloor N/8\rfloor\}
\]
at every $X\subseteq E$. Its ray is extreme modulo affine functions even among all submodular functions. Its least integral multiplier is at least $2^{2^{\Omega(N)}}$ and even an approximation within $\epsilon_*$ in maximum norm requires auxiliary treewidth $2^{\Omega(N)}$.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Denominators:pf:large}
Choose $n$ within two of $N/5$ with $N-n$ even. Take a direct sum of the matroid of Theorem~\ref{Cut-Denominators:growth} on $\lfloor n/2\rfloor$ elements and the matroid of Lemma~\ref{Cut-Denominators:rankwidth} on the remaining elements. Its rank has a real cut representation by adding the graphs. Restriction recovers each summand and hence preserves both lower bounds. Use $t=(N-n)/2$ coextensions and as many extensions as in the proof of Theorem~\ref{Cut-Denominators:semigroup}. Then $t-r\ge N/8$ for large $N$, and the scales are unchanged. Deletion and contraction recover the two summands. For contraction subtract the known rank of the contracted set after fixing those bits to one. This preserves the approximation error and cannot increase hidden treewidth.

In a decomposition into submodular summands every square tight for the rank is tight for every summand. For each element the rank increments are one on a down-set and zero on its complement. Moving through the first from the empty set or through the second to the full remaining set shows that each summand has constant increments on each class. The drops between classes agree for elements in a common circuit by the square on the remaining circuit members. Connectedness thus makes every summand a nonnegative multiple of the rank plus an affine function. This proves extremality.

For comparison, the weaker component bound follows from arithmetic alone for every such extreme rank with this multiplier bound. Separate a representation by components after deleting terminals. Include each terminal pair term as a separate summand. A terminal pair cannot have positive multiple since its marginal drop is zero at every third element. Some component therefore gives a positive multiple. Rescale and correct its affine part to represent the rank itself. On $u$ auxiliary vertices and $N$ terminals, fix one optimal assignment per mask and impose all optimality inequalities and all prescribed integer costs. Combining parallel coefficients and splitting signs gives $O((u+N)^2)$ nonnegative variables and bounded integer matrix entries. A basic solution has common denominator at most $2^{O((u+N)^2\log(u+N))}$ by determinants. The multiplier bound forces $u\ge 2^{\Omega(N)}$.
\end{proof}

\section{Recognition from the cyclic flats}
A gammoid is a matroid whose independent sets can be linked by vertex-disjoint directed paths to a fixed set of targets. We consider representations of the input matroid by its entire list of cyclic flats with ranks. The ground set is written out. An additional promise below concerns the form of this list.

\begin{maintheorem}\label{Cut-Denominators:gamrec}
Gammoid recognition is $\mathrm{NP}$-complete when the cyclic flats are precisely the unions of blocks of a partition and the input lists all these flats and their ranks. Hardness persists with a given half-integral cut representation of the rank. In particular recognition is $\mathrm{NP}$-hard from general cyclic-flat lists and from half-integral cut representations. In the latter model hardness also holds for matroids with connectivity function at least $\min(|X|,|X^c|,\lfloor N/8\rfloor)$ on $N$ elements.
\end{maintheorem}

\begin{proof}\phantomsection\label{Cut-Denominators:pf:gamrec}
Let $\rho(J)=r_M(P(J))$ in the notation of Lemma~\ref{Cut-Denominators:ranklift}. On the promised inputs \eqref{Cut-Denominators:block} holds for this $\rho$. Indeed for any $Y$ take its closure and remove its coloops. The remaining set is a cyclic flat, since removing a coloop of a flat leaves a flat. All removed elements are in $Y$ because $Y$ spans its closure. Thus this flat attains the rank in \eqref{Cut-Denominators:block}, and the reverse bound holds for every flat by the unit increment bound.

Consequently $r_M$ has an integral representation if and only if $\rho$ does, by identifying each block in one direction and using the displayed minimum in the other. As in Corollary~\ref{Cut-Denominators:gammoid}, integral rank representation is equivalent to being a gammoid. The table of $\rho$ is fully listed and bounded by ground-set size. The marked-arc certificate of \hyperref[Cut-Complexity:bounded]{Part~III, Theorem C} has polynomial size here, proving membership in $\mathrm{NP}$. This also works when the partition is recovered as the minimal nonempty flats in the list.

For hardness use the directed one-sample reduction of \hyperref[Cut-Complexity:bounded]{Part~III, Theorem C} and apply Lemma~\ref{Cut-Denominators:ranklift}. Its marginal bounds can be computed from the full table. The new ground set and the entire list of block unions have polynomial length, and the given half-integral network extends by the integer affine correction and block arcs. The matroid is a gammoid precisely in the satisfiable case. For the last assertion use two free coextensions per original element followed by as many free extensions. The cap and dual constructions in Theorem~\ref{Cut-Denominators:semigroup} preserve the half-integral presentation in polynomial size. Indeed one may use one cap for all extensions in a batch, adding the cardinality of the new elements before truncation, and use duality for the coextensions. The stated connectivity follows from the same calculation with $N=5|E|$.
\end{proof}

\clearpage
\endgroup
\begingroup
\def\theHsection{VIII.\arabic{section}}
\def\theHmaintheorem{VIII.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{VIII.\arabic{figure}}
\def\theHtable{VIII.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{VIII.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{VIII. How many distinct values does a hard cut table need?}{chapterVIII}
\phantomsection\label{part-Cut-Levels}
\markboth{Eren Ercan}{Part VIII}
\begin{center}
{\scshape Part VIII}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries How many distinct values does a hard cut table need?\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Cut-Levels:#1]{Theorem~\ref*{Cut-Levels:#1}}}
\newcommand{\pglink}[1]{\hyperref[Cut-Levels:#1]{p.~\pageref*{Cut-Levels:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Cut-Levels:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\newcommand{\lev}{\ell}
\newcommand{\pin}{\rho}
\newcommand{\height}{\mathsf h}
\section{The range of a cut table}
For $f$ on $n$ bits let $\ell(f)$ be the number of distinct values it takes. We use two graph models. In the directed model
\[
      f(x)=\min_{y}\left(a+\sum_i b_i z_i-\sum_{i<j}w_{ij}z_iz_j\right),
        \qquad z=(x,y),\qquad w_{ij}\ge0 ,
\]
where the hidden bits $y$ form any finite list. This is the directed cut model with two pins and an additive constant. In the undirected model $f(X)$ is the minimum cut capacity with precisely $X$ on the first shore among $n$ labelled terminals. Both models allow nonnegative real capacities. Integral representation requires integral coefficients or integral edge capacities respectively. Visible bits, including pins when present, are removed before measuring treewidth. All logarithms are binary.

\begin{maintheorem}\label{Cut-Levels:threshold}
Fix any rational $\alpha>0$. On full lists of integer entries with $\ell(f)\le\alpha n$, in either model,
\begin{enumerate}
\item real recognition is $\mathrm{EXPTIME}$-complete,
\item integral recognition is $\mathrm{NEXPTIME}$-complete,
\item integral recognition with unary entries is $\mathrm{NP}$-complete.
\end{enumerate}
For any restriction $\ell(f)\le o(n)$, the first two hardness results are impossible under polynomial-time many-one reductions with outputs meeting the restriction. The third requires $\mathrm{coNP}\subseteq\mathrm{NP}/\mathrm{poly}$. With range $\max f-\min f\le2^{o(n)}$, even for binary entries, NP-hardness of integral recognition requires $\mathrm P=\mathrm{NP}$.
\end{maintheorem}

In particular no fixed finite integer alphabet yields an NP-hard integral recognition problem on full tables unless $\mathrm P=\mathrm{NP}$. This restriction bounds the differences between entries. A bound on the number of distinct entries alone has different consequences in the directed model, as \hyperref[Small-Cuts:time]{Part~IX, Theorem D} shows. In the undirected case we give a polynomial-time algorithm for every fixed number of values, allowing even binary integers of unbounded magnitude.

\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule\textbf{Result}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Levels:threshold]{Recognition}&The number of distinct values has a linear threshold.&\pglink{pf:threshold}\\
\hyperref[Cut-Levels:orders]{Graph size}&A bounded number of values already permits exponential hidden treewidth in the directed model.&\pglink{pf:orders}\\
\hyperref[Cut-Levels:multipliers]{Arithmetic}&The triple logarithm of the least multiplier has the same order as the double logarithm of treewidth.&\pglink{pf:multipliers}\\
\hyperref[Cut-Levels:profile]{Partial assignments}&A strict increase needs at most one additional terminal on each side.&\pglink{pf:profile}\\
\hyperref[Cut-Levels:active]{Undirected cuts}&At most $4(\ell-1)$ terminals can affect the table.&\pglink{pf:active}\\
\hyperref[Cut-Levels:symmetric]{Symmetry}&Auxiliary gates make the address charges constant on each layer without changing the readings.&\pglink{pf:symmetric}\\
\bottomrule\end{tabularx}\end{center}

Write $V(n,\ell)$ and $W(n,\ell)$ for the largest minimum number of hidden vertices and largest minimum hidden treewidth over representable tables with at most $\ell$ distinct values. For an integer representable table over the reals let $D(f)$ be the least positive integer $m$ for which $mf$ has an integral representation. Let $D(n,\ell)$ maximize $D(f)$ over these tables. Define
\[
 \Phi(n,\ell)=
 \begin{cases}
       \ell\log(1+n/\ell)&\text{in the directed model},\\
       \min(n,\ell)&\text{in the undirected model}.
 \end{cases}
\]

\begin{maintheorem}\label{Cut-Levels:orders}
For $n,\ell$ above absolute constants,
\[
             \log\log W(n,\ell)=\Theta(\Phi(n,\ell)),\qquad
             \log\log V(n,\ell)=\Theta(\Phi(n,\ell)).
\]
The lower bounds hold with integer entries of $O(n)$ bits.
\end{maintheorem}

\begin{maintheorem}\label{Cut-Levels:multipliers}
In the same ranges $\log\log\log D(n,\ell)=\Theta(\Phi(n,\ell))$. The lower bound holds with integer entries of $O(n)$ bits.
\end{maintheorem}

We prove a refinement at the linear scale. For an absolute $C$ and $\ell\ge Cn$, putting $b_n=\binom n{\lfloor n/2\rfloor}$, one has $\log W,\log V=\Theta(b_n)$ and $\log\log D=\Theta(b_n)$ in both models. This retains the sharp unrestricted bounds of \hyperref[part-Mimicking]{Part~I}, \hyperref[part-Approximate-Cuts]{Part~II} and \hyperref[part-Cut-Denominators]{Part~VII}.

\section{What partial assignments determine}
For disjoint $I,J\subseteq[n]$ put
\[
            \pin_f(I,J)=\min\{f(X): I\subseteq X\subseteq [n]\setminus J\}.
\]
A profile of order $r$ lists these numbers for $|I|,|J|\le r$. It has length at most
\[
          p(n,r)=\left(\sum_{j=0}^{\min(r,n)}\binom nj\right)^2
                =2^{O(r\log(1+n/r))}\qquad(r\ge1).
\]

\begin{lemma}\label{Cut-Levels:profile}
Suppose $f$ takes at most $\ell$ distinct values and is submodular. Its profile of order $\ell-1$ determines $f$ among such functions. Its profile of order $\ell$ determines $f$ among \emph{all} submodular functions, even those taking arbitrary real values. The reconstruction is the maximum profile entry consistent with the given mask.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Levels:pf:profile}
The minimizers on a subcube form a lattice under intersection and union. Suppose a mask $X$ belongs to the subcube and has value above its minimum. Some further fixing consistent with $X$, using at most one more one and one more zero, raises the minimum. Indeed, if all these fixings preserve it, for each $i\in X$ intersect minimizers containing $i$ and excluding $j$ as $j$ runs outside $X$. The result contains $i$ and lies in $X$. Union over $i$ gives $X$ itself as a minimizer. For $X=\varnothing$ intersect witnesses omitting each element, and for $X=[n]$ use the union of witnesses containing each element.

Starting with no coordinates fixed we may therefore reach $f(X)$ in at most $\ell-1$ strict increases. For a competing function with the same profile of order $\ell$, run the argument on that function. Every step through step $\ell$ is recorded in the profile. A chain of $\ell$ strict increases would require $\ell+1$ different listed values. Thus the competing function stops earlier as well.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,font=\small]
\fill[MidnightBlue!5,rounded corners] (0,0) rectangle (7.2,4.82);
\fill[BrickRed!5,rounded corners] (7.38,0) rectangle (14.58,4.82);
\node[MidnightBlue] at (3.6,4.39){\textbf{One step of reconstruction}};
\node[BrickRed] at (10.98,4.39){\textbf{An address with two active bits}};
\node at (3.6,3.84){$X=\{1,2\}$ on four free positions};
\foreach \i/\j/\x/\y in {1/3/1.95/3.1,1/4/1.95/2.3,2/3/5.22/3.1,2/4/5.22/2.3}{
\node[draw=MidnightBlue,fill=white,rounded corners,inner sep=4pt] at (\x,\y){$\i\in Y,\ \j\notin Y$};}
\foreach \x/\i in {1.95/1,5.22/2}{
\draw[->,MidnightBlue] (\x,2) -- node[right]{$\cap$} (\x,1.52);
\node at (\x,1.26){$\i\in Y_\i\subseteq X$};
\draw[->,MidnightBlue] (\x,1.03)--(3.58,.58);}
\node at (3.6,.34){$Y_1\cup Y_2=X$};
\foreach \x/\t in {8.68/{12},9.63/{13},10.58/{14},11.53/{23},12.48/{24},13.43/{34}}{
\node at (\x,3.78){$\t$};}
\foreach \x/\l/\a/\b in {8.68/12/2/0,9.63/13/1/1,10.58/14/1/1,11.53/23/1/1,12.48/24/1/1,13.43/34/0/2}{
\foreach \y/\v in {3.1/\a,2.15/\b}{
\ifnum\v=2
  \node[circle,fill=BrickRed,text=white,minimum size=6.7mm] at (\x,\y){$\v$};
\else
  \node[circle,draw=BrickRed,fill=white,minimum size=6.7mm] at (\x,\y){$\v$};
\fi}}
\node at (10.97,1.4){intersection sizes for $12$ and $34$};
\node at (10.97,.9){$\sum_{|I|=2}\min(|A\cap I|,1)=5$};
\node[BrickRed] at (10.97,.37){different triggers, equal total charge};
\end{tikzpicture}
\caption{Left, if every indicated pair of pins retains a minimizer, lattice operations give a minimizer at the requested mask. Otherwise some pair raises the minimum. Right, all pairs are charged, but only the designated pairs transmit a signal. The filled circle marks the fully met address in each row.}\label{Cut-Levels:picture}
\end{figure}

\begin{proposition}\label{Cut-Levels:columns}
Let $p=p(n,\ell)$ and let $L$ be the input bit length. For tables with $\ell$ values in either model,
\begin{enumerate}
\item $2^p$ hidden vertices suffice whenever the table is representable, also at each integral scale separately.
\item Real recognition takes deterministic time $2^{O(p)}L^{O(1)}$, and integral recognition takes nondeterministic time $2^{O(p)}L^{O(1)}$.
\item For integer tables with a real representation, $\log\log \max(4,D(f))=O(p)$.
\end{enumerate}
\end{proposition}
\begin{proof}\phantomsection\label{Cut-Levels:pf:columns}
Check submodularity first. Compute the profile and fix a minimizing full mask for every listed partial assignment by scanning the table. In a realization choose an optimal shore for each such mask. Merge hidden vertices with identical columns of membership in these shores. All profile values are preserved, since every new shore lifts and all selected shores remain available. Lemma~\ref{Cut-Levels:profile} implies equality of the full tables.

In the directed case send a maximum flow between the pins with all visible bits free. Passing to residual capacities subtracts the same flow value from every cut, leaving the table $g=f-\min f$ without a constant, also over the integers. In the undirected case put $g=f$. Use a universal graph with one vertex for every possible column, the visible vertices and any pins. Add nonnegative variables for all capacities. For every profile entry impose equality to $\pin_g(I,J)$ on the selected shore, using the fixed full mask on visible vertices. Certify minimality by a flow of this value between the two \emph{partial} prescribed sides, including the pins in the directed case. Thus unprescribed terminals are ordinary transit vertices in the flow. An empty side in the undirected case just requires value zero.

These constraints are necessary by the merging argument and sufficient by Lemma~\ref{Cut-Levels:profile}. One can use signed flows for undirected edges and net balance at the contracted terminal sets. The system has $2^{O(p)}$ variables and rows with bounded integer coefficients. Real feasibility follows by linear programming and the integral version by integral max-flow and the certificate bound for integer programming \cite{pap}. For integer right sides take a basic feasible solution in standard form. Its common denominator is at most $s^{O(s)}$ for $s=2^{O(p)}$, by the determinant bound. Clearing this denominator and restoring the constant proves the last assertion.
\end{proof}

\begin{lemma}\label{Cut-Levels:active}
An undirected table with $\ell$ distinct values depends on at most $4(\ell-1)$ terminals. Its inactive terminals can be deleted and then restored as isolated vertices, preserving integral feasibility at every scale.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Levels:pf:active}
By symmetric difference of minimizing shores, changing terminal $i$ changes a value by at most $b_i=f(\{i\})$. Discard zero singletons, which are immaterial. In a realizing graph simply remove their terminal designation, allowing the corresponding vertices to be free. Order the remaining $m$ positive values as $b_1\le\cdots\le b_m$. Set $F_0=0$ and $F_j=\max_{X\subseteq[j]}f(X)$. Then
\[
               F_j-F_{j-1}\le b_j,\qquad
                     4F_j\ge\sum_{i\le j} b_i .
\]
For the second bound use Lemma 5.1 of \hyperref[part-Cut-Sketches]{Part~VI} on the first $j$ terminals with the others identified into a single terminal. By complement symmetry the maximum is $F_j$. When there are no others use the graph itself. Summation by parts gives
\[
 \ell-1\ \ge\ \sum_{j=1}^m\frac{F_j-F_{j-1}}{b_j}
   = \frac{F_m}{b_m}+\sum_{j<m} F_j(1/b_j-1/b_{j+1})\ \ge\ m/4 .
\]
The first inequality holds because each positive rise uses a new value. Restore discarded terminals as isolated vertices.
\end{proof}

For an arbitrary input test that zero singletons are immaterial, and reject if the count of positive singletons exceeds the bound. When $\ell$ is fixed, Proposition~\ref{Cut-Levels:columns} on the remaining undirected terminals gives linear and integer programs of fixed dimension. Lenstra's theorem \cite{lenstra} gives polynomial time even for binary integer data. The argument also applies to real recognition with rational data.

\section{Recognition below the linear threshold}
\begin{lemma}\label{Cut-Levels:short}
For an integer input with $\ell$ values and range $B=\max f-\min f$, integral recognition reduces in time polynomial in the input length and $B$ to a problem in $\mathrm{NP}$ with input length polynomial in $p(n,\ell)+B$, after the directed constant has been removed.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Levels:pf:short}
Check submodularity and the zero constant entries in the undirected case. Write the profile of $g$ from Proposition~\ref{Cut-Levels:columns}, with $B$ in unary. Ask whether a graph has exactly these partial minima. The equivalence follows from Lemma~\ref{Cut-Levels:profile}. We give a polynomial certificate for this question.

In an integral graph mark each positive arc leaving any one of the chosen minimizing shores, or each positive edge crossing any such shore. The sum of marked capacities is at most $Bp(n,\ell)$. Retain the visible vertices, pins, and endpoints of marked arcs or edges. In the directed graph add arcs of capacity $B+1$ for unmarked positive-capacity reachability between retained vertices. In the undirected graph use the corresponding connectivity. Keep marked arcs with their original weights. The chosen shores respect all new implications. Conversely a minimizing shore for a listed partial assignment has cost at most $B$ and respects all new implications. Closing its first side forward in the old graph along unmarked positive arcs adds no retained vertex and preserves the marked cost. This extends the shore at the same cost. The undirected argument uses entire unmarked components. Thus at most $2Bp(n,\ell)$ extra vertices suffice. Checking the profile of this graph uses polynomially many maximum flows in the compressed length.
\end{proof}

Suppose now that $\ell=o(n)$. Then $p(n,\ell)=2^{o(n)}$ and $L\ge2^n$. The times in Proposition~\ref{Cut-Levels:columns} are at most $2^{L^{o(1)}}$, deterministically and nondeterministically respectively. This holds also for bounded $n$ as the bit length grows. A polynomial reduction from a complete exponential-time language would place the whole corresponding class in subexponential time, contradicting the deterministic or nondeterministic time hierarchy theorem \cite{hier}. It suffices to take the language from the hierarchy theorem with time bound $2^m$ and lower comparison bound $2^{\sqrt m}$ in source length $m$.

For unary entries of total encoding length $L$, each value is in $[-L,L]$. There are at most $2^{L^{o(1)}}$ possible yes inputs of length $L$ under the level bound. Indeed the profile determines each submodular table, and the list length $n$, number of levels and $2^{o(n)}$ profile entries each use $O(\log(L+2))$ bits. We use the ordinary canonical encoding with one entry per mask. The density theorem of Buhrman and Hitchcock \cite{bh} excludes NP-hardness unless $\mathrm{coNP}\subseteq\mathrm{NP}/\mathrm{poly}$.

If also $B\le2^{o(n)}$, Lemma~\ref{Cut-Levels:short} gives an unconditional implication. Suppose SAT reduces in polynomial time to such instances. On a formula of size $m$, $n=O(\log m)$, so the compressed problem in $\mathrm{NP}$ has input length $m^{o(1)}$. The normalization removes any large common directed offset. Reduce the compressed problem back to SAT. The new formula has size $m^{o(1)}$ and is equivalent in satisfiability. Above a fixed size this at least halves the input, so iteration followed by brute force below that size takes polynomial time. This proves the stronger exclusion in Theorem~\ref{Cut-Levels:threshold}.

\section{Making the gate cost depend only on cardinality}
We give the converse construction. We use the comparison networks of \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1}, \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1} and \hyperref[Mimicking:weights]{Part~I, Theorem B}. We first describe the precise properties used. A fixed number of ports carry laws on words in fixed alphabets, with comparisons between a coordinate of a row and one of a column. A lower address $A_i$ activates the input signal when the selected address $A$ contains $A_i$ and the appropriate letter tag is on. An upper address $B_j$ activates the output signal when $A\subseteq B_j$ and its letter tag is off. At a comparison a meeting address between the two isolates the indicated readings. There may be several occurrences of one coordinate.

Every basic trigger $I$ consists of address requirements and one tag, all selected for input and all omitted for output. With $j$ requirements met, the minimized gate charge before its implication is
\begin{equation}\label{Cut-Levels:charge}
               U\min(j,|I|-1)=U j-U\ind_{\{j=|I|\}},
\end{equation}
where the positive integer $U$ exceeds the total priced mass. The gate transmits only when all requirements hold. The realization uses arcs from required inputs to a gate bit of weight $U$ and an arc of weight $(|I|-1)U$ to the zero pin, or its reversal. At a tie one chooses the inactive state. An implication from a gate may be cut at the cost of paying the incident word arc instead. In the constructions cited above the remaining value is the minimum word cost subject to these implications.

When two distinct coordinates of one port signal, that whole port is activated. When two ports of the same side signal the entire side is activated. These rules use triggers on unions of two basic requirements. The number of ports, letters and nonaddress bits stays bounded. At a fixed address the tests of the common-cut theorem use the following features.
\begin{enumerate}
\item Inactive charges are independent of port masks. The charge for the tags of any one coordinate is modular in its letters.
\item Input and output charges add separately, so the normalized comparisons cancel them.
\item All activation rules depend on the transmitted implications alone.
\end{enumerate}
For the coloured circuits of \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B}, after multiplying by six, the remaining value is an integer in a fixed bounded interval. Indeed it is computed from masses of whole and partial ports and at most one prescribed rectangle, all in sixths before scaling. This formula defines the output also on no instances. For \hyperref[Mimicking:weights]{Part~I, Theorem B} the mass is 64 per port and the residual is again bounded and integral by the projection onto at most six positions there.

\begin{lemma}\label{Cut-Levels:symmetric}
In these constructions the gate charges can be replaced so that, for fixed tags, their total depends only on the size of the selected address. The replacement preserves all necessary comparison tests, the forward realization and the empirical equivalence at every integral scale. For $m$ address bits the resulting tables have $O(m+1)$ distinct values. The extra gates have total capacity $2^{O(m)}$ if the initial list and the initial capacities have that bound.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Levels:pf:symmetric}
First omit a redundant kind of saturation gate. For distinct coordinates of one port, if two different tags trigger them, either of those tags already triggers both coordinates. Availability is independent of the letter. Keep just the unions using the \emph{same} tag for such a pair, including every occurrence and letter. For two distinct ports keep all tag pairs. Thus every remaining gate uses at most one tag from each port. All alphabets within a port use the same list of tags, as in the two constructions.

Group the triggers by polarity, tag set and number of required address bits. In each group raise the multiplicity at every address subset of that size to the largest multiplicity in the group. An additional gate has the charge \eqref{Cut-Levels:charge} and no outgoing implication to words. It uses the reversed version on the output side. The sum is invariant under address permutations as in Figure~\ref{Cut-Levels:picture}. The inactive value changes only by an address function. At any one-port test every summand involves at most one of its letter tags and is therefore modular in those tags. Input and output charges remain separate at meetings. Consequently all the normalized values used for necessity are unchanged. For sufficiency the transmitted implications are unchanged and the new charges are realized by the same integral gates. The extra count is bounded by the original count times $2^m$. Combining the charge with the bounded set of remaining word costs and the bounded number of tag choices gives the asserted number of distinct values.
\end{proof}

For the undirected encoding apply \hyperref[Mimicking:pins]{Part~I, Lemma 6.1}. With pins split it adds one constant to the table in either orientation. With pins equal its value is $2B'$ times a Hamming weight, for a common integer $B'$ chosen from the coefficient bound. This adds at most $n+1$ levels. Because the choice of $B'$ scales with a multiplier, the converse by pinning preserves integral feasibility at every scale. It preserves lower bounds on hidden treewidth.

\begin{proof}[Proof of Theorem~\ref{Cut-Levels:threshold}]\phantomsection\label{Cut-Levels:pf:threshold}
The exclusions were proved in Section~3. For the hardness results apply Lemma~\ref{Cut-Levels:symmetric} to the coloured circuit construction. An instance of size $s$ with a fixed number of equalities of tuple laws uses $m=O(\log(s+2))$ address bits. The row and column palettes, ports and tags use boundedly many other bits. Include $\lceil\log(s+2)\rceil$ unused address bits if needed before symmetrization. The complete gate list, every entry and the entire table are computable in polynomial time. All unscaled entries are polynomially bounded. The empirical conversion of \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B} is unchanged. Six simultaneous permutations of the three-colour palette convert each sample into six, and equalities in law force equal counts in the six palettes, recovering the original sample count.

For clarity the three reductions use this conversion as follows.
\begin{itemize}
\item The exponential computation in \hyperref[part-Cut-Complexity]{Part~III, Section 5} uses a time and tape position on a cyclic rectangle, a current symbol and the three predecessor symbols. Equality in law with each shifted predecessor forces uniform address weights, since the three shifts generate the rectangle. For a deterministic machine, induction from the initial row determines each conditional symbol. The final test is feasible precisely for acceptance.
\item With one sample per cell, each predecessor is the symbol at that cell of the preceding row. For a nondeterministic machine the symbol of a head records its next instruction, so the three affected cells use a common choice. Prescribe the sample count equal to the area by multiplying the table by that integer. Its bit length is polynomial and multiplication does not increase the number of values.
\item For unary hardness take a state space of satisfying assignments and two special states. Require invariance in law under the permutation exchanging the two special states and fixing every assignment. One sample is possible precisely when the formula has a satisfying assignment.
\end{itemize}
These are the reductions of \hyperref[part-Cut-Complexity]{Part~III, Theorems A and C} with the modified charges. The ratio of the number of levels to the arity is bounded by an absolute constant for these fixed port systems. Padding with isolated bits gives the bound $\alpha n$ for every fixed $\alpha>0$ at polynomial cost. Pinning them back preserves membership. The upper bounds are those of the unrestricted problems in \hyperref[part-Cut-Complexity]{Part~III}.
\end{proof}

\section{Keeping only the small address layers}
The lower bounds with few values in the directed case require many different addresses but only a few address sizes. The next two lemmas provide these features independently.

\begin{lemma}\label{Cut-Levels:thin}
Fix a positive integer $\Delta$. For $1\le r\le c_\Delta m$ there are $p\ge2^{c_\Delta r\log(1+m/r)}$ distinct $r$-subsets of $[m]$ such that none is covered by the union of at most $\Delta$ others.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Levels:pf:thin}
Partition $qr$ positions into $r$ blocks of $q=\lfloor m/r\rfloor$ positions. Take transversals. A given transversal agrees in at least $\lceil r/\Delta\rceil$ places with at most $2^r q^{r-\lceil r/\Delta\rceil}$ transversals. Greedy deletion gives at least $q^{\lceil r/\Delta\rceil}/2^r$ choices. Choose $c_\Delta$ small. The union condition follows by counting agreements.
\end{proof}

In the general comparison construction each column coordinate $j$ has at most $\Delta$ row neighbours $N(j)$. Take $r$-sets $E_i$ from Lemma~\ref{Cut-Levels:thin} in a first address block, and distinct $r$-sets $F_j$ in a second block. Use
\begin{equation}\label{Cut-Levels:address}
       A_i=E_i,\qquad B_j=F_j\cup\bigcup_{i\in N(j)} E_i,
             \qquad A_{ij}=E_i\cup F_j .
\end{equation}
A lower address lies below an upper one precisely at a comparison. Equal cardinalities in the two blocks isolate both coordinates at the meeting $A_{ij}$. The upper addresses form an antichain by the second block. Every test address has size at most $(\Delta+1)r$. The table formula of \hyperref[Cut-Complexity:compiler]{Part~III, Theorem 3.1} applies at all addresses, since whenever a partial row and a partial column need a constrained rectangle, their lower and upper addresses are comparable.

\begin{lemma}\label{Cut-Levels:cap}
Suppose all lower, upper and meeting addresses in the exact comparison construction have size at most $h$. After Lemma~\ref{Cut-Levels:symmetric} the directed table may be changed to have $O(h+1)$ distinct values, without changing the equivalences of real and integral feasibility. All tested word costs and all normalized readings at the test addresses are preserved.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Levels:pf:cap}
Let $f(Y,T)$ denote the symmetrized table, where $T$ collects the nonaddress bits. Choose an integer $B$ larger than its range and $H>mB+\max f-\min f$ integral. For selected address $X$ minimize
\[
       f(Y,T)+B|Y|+2H|X|(1-z)+(2h+1)Hz
\]
over $Y\supseteq X$ and $z\in\{0,1\}$, requiring $Y=[m]$ if $z=1$. The implications $x_i\le y_i$, $z\le y_i$ use arcs more expensive than the full range of this objective. The remaining terms are directed unary or cut costs. At $z=0$ the unique best $Y$ is $X$. Changing $z$ changes the last two terms by at least $H$ in absolute value, so $z=1$ precisely when $|X|>h$. The resulting table equals
\[
 \begin{cases}
        f(X,T)+(B+2H)|X|,&|X|\le h,\\
        f([m],T)+Bm+(2h+1)H,&|X|>h .
 \end{cases}
\]
Thus the large layers have just a bounded number of values. At each retained address we added only a function of the address. The inactive template still holds everywhere, including the upper layers where the old all-on address is used. This matters because the common-cut theorem uses the inactive values between test addresses. The lower and upper tests and the comparisons remain unchanged after normalization, so necessity follows from the same theorem. The displayed minimization gives sufficiency and scales integrally. Only the ordinary exact tests are used here.
\end{proof}

For \eqref{Cut-Levels:address}, let $D_0=r\log(1+m/r)$ with the two blocks together of size $m$. The number of basic and saturation triggers is $2^{O(D_0)}$. After completion the same bound holds. Every required selected address subset has size at most $2r$, and on the omitted side its complement has size at most $(\Delta+1)r$. Thus the binomial sums counting the added triggers satisfy this bound as well. The charges in Lemma~\ref{Cut-Levels:cap} can be chosen with $O(D_0)$ bits since $\log m=O(D_0)$.

\section{Order, treewidth and integral scales}
\begin{proof}[Proof of Theorem~\ref{Cut-Levels:orders}]\phantomsection\label{Cut-Levels:pf:orders}
In the directed model the upper bound follows from Proposition~\ref{Cut-Levels:columns}. For the undirected bound first apply Lemma~\ref{Cut-Levels:active} and then use one minimizing cut per remaining mask. Removed terminals need not remain as hidden vertices in the final representation. Compress the table on the active terminals and then add isolated terminals.

For the lower bound use the two rows and the permutation columns of \hyperref[Mimicking:weights]{Part~I, Theorem B}. We recall which properties of its address family are needed. There are $d$ positions, a fixed number of induced matchings whose union connects the positions, and a code $E_i$ of equal-size subsets for the positions. For each edge $ij$ of a matching, among positions of a given endpoint role in that matching only the designated endpoint of that role lies under $E_i\cup E_j$. The two row words range over $\{0,1\}^d$. One column copies both, one copies after a flip at one position on one side, and each further column copies with one of the matching permutations on one side. Uniform words with the indicated bijections solve the tests.

Use the address and marker rules in \hyperref[part-Mimicking]{Part~I, Section 5}. An identity or flip test has site address $E_i$. A matching test has site address $E_i\cup E_j$ with markers specifying the two endpoint roles, using a fixed point for an unmatched position. Input occurrences use $E_i$ with the appropriate role marker and have additional copies read against the identity column. At the matching meeting the role condition isolates precisely the indicated input of each row. The output addresses in one column are incomparable by the same test, since inclusion would identify both endpoints. Copies of one input agree by comparisons with the very same identity coordinate. These checks include isolation at the meeting itself.

We use two choices of sites.
\begin{enumerate}
\item For $m$ site bits the connected middle-layer family of \hyperref[Mimicking:swaps]{Part~I, Lemma 4.1} has $d=\Theta(b_m)$ positions. Its matchings can be refined into a constant number of induced matchings by greedy colouring of pairs of edges within distance one. Roles are retained in the refinement.
\item For $r\le c m$ take the $d=2^{\Omega(r\log(1+m/r))}$ positions of Lemma~\ref{Cut-Levels:thin} with $\Delta=2$. Use a path through all positions, separating the edges by their index modulo three. These are induced matchings. The union of two address sets contains no third, which is stronger than the required role condition.
\end{enumerate}

In both cases the word cost with total mass 64 is integral. To recall the only case involving two bijections, when there are two surviving partial ports and equal positive full counts, at most two columns remain because there are two rows. Any two induced matchings have union consisting of isolated vertices, edges and two-edge paths. A three-edge path would have its outer edges in one matching joined by the middle edge. The orbits of the two tested positions therefore contain at most six positions in total. Projecting onto these positions preserves the transport optimum because each fibre bijection carries the uniform measure to the uniform measure on the partner fibre. The projected masses are integral. The other cases are the single comparison or whole-port cases of \hyperref[Mimicking:weights]{Part~I, Theorem B}.

Apply Lemma~\ref{Cut-Levels:symmetric}. In the second case also use Lemma~\ref{Cut-Levels:cap} with $h=2r$, treating the finitely many role markers as nonaddress bits for the symmetry and truncation. The total number of values is $O(m+1)$ in the first case and $O(r+1)$ in the second. The integer entries have $O(m)$ bits. Each table still imposes all the zero comparisons and equalities. The common-cut argument forces a uniform law since the matching permutations move any position to the flipped one, hence their conjugates give all bit flips.

For the width conclusion use the path argument of \hyperref[part-Approximate-Cuts]{Part~II, Section 8} at zero error. Explicitly, carry the word through the identity column to the other row and back through the chosen permutation column. The coupling paths retain every copied letter, since the error of each comparison is zero. Thus each vertex on a transition needs only a bounded list of initial words, one per generator, segment and direction. The induced lazy walk on labels is the walk generated by the matchings and the flip. It is irreducible and symmetric on $2^d$ words. Even qualitative mixing suffices if one controls the time. Every translation is a product of $O(d^2)$ generators by connectedness. Telescoping along this product, using Cauchy--Schwarz and averaging over uniform starting words and translations, bounds the variance by $O(d^4)$ times the Dirichlet form. Hence at polynomial time $j$ every point probability is at most $2^{1-d}$. With bags of size at most $2^{d/2}$ the late-visit bound of \hyperref[Approximate-Cuts:spread]{Part~II, Lemma 8.2} gives
\[
                   1/200\le (2j+1)\sqrt{O(2^{-d/2})},
\]
a contradiction. This argument is unchanged by the gate charges or the truncation, since it uses the normalized tests only.

In the directed model reserve a constant number of bits for markers, tags and ports, take $m=n-O(1)$ and use the second choice with $r$ a sufficiently small constant times $\min(\ell,n)$ rounded down. This gives $\log d=\Omega(\Phi(n,\ell))$. In the undirected model take the first choice with $m$ a sufficiently small constant times $\min(n,\ell)$, then use the two-pin encoding and pad by isolated terminals. The pin-equal slice uses the pre-padding size. For $\ell\ge Cn$ in either model use the first choice at $m=n-O(1)$. This gives $\log W\ge\Omega(b_n)$, matching the monotone-column upper bound of \hyperref[Mimicking:size]{Part~I, Theorem A}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cut-Levels:multipliers}]\phantomsection\label{Cut-Levels:pf:multipliers}
Use Proposition~\ref{Cut-Levels:columns} and, for undirected tables, Lemma~\ref{Cut-Levels:active} for the upper estimates. At $\ell\ge Cn$ use the unrestricted determinant bound of \hyperref[Cut-Denominators:growth]{Part~VII, Theorem B}.

For the lower bound use the $d$-bit chain of \hyperref[Cut-Denominators:chain]{Part~VII, Lemma 3.1}. Write $L=2^d$. On states $(i,b)$ with $0\le i<L$ and $b\in\{0,1\}$ exclude $(0,1)$. Require equal counts at the two states of each positive index by invariance under their simultaneous interchange. Require also equality in law between the map returning $i$ at $(i,0)$ for $i>0$ and the map returning $i+1$ for $i<L-1$ at either bit, both returning the same dummy elsewhere. Then the total at index $i$ is twice the total at $i-1$. The empirical sizes are precisely the positive multiples of
\[
                               2^{2^d}-1 .
\]
The law exists over the reals. The two maps and the interchange use circuits of size $O(d)$ by ripple carry.

For directed tables use the coloured circuit reduction of \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B} with the sparse addresses \eqref{Cut-Levels:address}. The comparison degree on the column side is bounded by an absolute constant after splitting incidences. The number of coordinates is $O(d)$, so we may take $d=2^{\Omega(r\log(1+m/r))}$ on $m$ address bits by reducing the exponent. Apply Lemmas~\ref{Cut-Levels:symmetric} and \ref{Cut-Levels:cap}. The six-palette conversion gives the displayed least multiplier on the integer table, with $O(r+1)$ levels. Choose $r$ as in Theorem~\ref{Cut-Levels:orders}.

For the sharper linear regime use instead the local occurrence construction of \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1} on the $d=\Theta(b_m)$ middle sites. The chain is local on a rooted spanning tree, using subtree flags for the extreme indices and one carry passed between consecutive subtrees. The private copies and occurrence markers take a fixed number of extra bits. Apply Lemma~\ref{Cut-Levels:symmetric} on the site bits, retaining the other markers as fixed parts of the trigger types. The construction again uses one tag set per port. Thus completion does not change any comparison with a private copy or any required joint matrix. All entries still have $O(m)$ bits. This gives the claim with $m=n-O(1)$ for $\ell\ge Cn$ and, by the two-pin encoding before padding, the undirected lower bound with $m$ of order $\min(n,\ell)$.
\end{proof}

\clearpage
\endgroup
\begingroup
\def\theHsection{IX.\arabic{section}}
\def\theHmaintheorem{IX.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{IX.\arabic{figure}}
\def\theHtable{IX.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{IX.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{IX. Cut sparsifiers and recognition on small terminal sets}{chapterIX}
\phantomsection\label{part-Small-Cuts}
\markboth{Eren Ercan}{Part IX}
\begin{center}
{\scshape Part IX}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Cut sparsifiers and recognition on small terminal sets\end{minipage}
\end{center}

\newcommand{\ind}{\mathbf 1}
\newcommand{\pow}{\mathcal P}
\newcommand{\cut}{\mathcal C}
\newcommand{\subm}{\mathcal S}
\newcommand{\thlink}[1]{\hyperref[Small-Cuts:#1]{Theorem~\ref*{Small-Cuts:#1}}}
\newcommand{\pglink}[1]{\hyperref[Small-Cuts:#1]{p.~\pageref*{Small-Cuts:#1}}}
\newcommand{\pf}[1]{\phantomsection\label{Small-Cuts:pf:#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\xc}{\operatorname{xc}}

\section{Which cuts must be preserved?}
In a finite undirected graph with nonnegative capacities and $k$ labelled terminals, let $f(S)$ be the minimum cost of a cut having precisely the terminals in $S$ on its first side. Fix $1\le d\le k$. We retain the entries with $|S|\le d$. Symmetry also gives the complementary entries. Write $\U_{k,d}$ for the cone of these lists. The parameter $d$ counts terminals on one side, independently of the capacity of the cut.

\begin{maintheorem}\label{Small-Cuts:size}
For $0<\epsilon\le1$ there is a quotient by one partition, with the terminals distinct, of order at most
\[
              k+1+k\,2^{d(1+4d^2/\epsilon)^{d-1}}
\]
whose values $g$ satisfy $f(S)\le g(S)\le(1+\epsilon)f(S)$ whenever $|S|\le d$. Exact preservation is possible with order $2^{O_d(k^{d-1})}$ for fixed $d\ge2$.

There is an absolute integer $C$ such that for each fixed $d>C$ and all sufficiently large $k$, some graph requires hidden treewidth
\[
                    2^{\Omega_d(k^{d-C})}
\]
in every graph meeting the same requirements at $\epsilon=k^{-Cd}$. The lower bound allows arbitrary nonnegative real capacities and any number of vertices.
\end{maintheorem}
The parts of a partition may be disconnected. Hidden treewidth means treewidth after deletion of the terminals. The first construction can be made without enumerating the requested sets (Theorem~\ref{Small-Cuts:oracle}). The lower bound holds also on a single extreme ray of the projected cone. At fixed $d$ and fixed positive error the linear order is optimal since the terminals stay distinct. For example the upper bound is $k^{1+o(1)}$ even for $d=o(\log\log k/\log\log\log k)$ at fixed error. For all terminal sets together, polynomial order fails at sufficiently small fixed error \hyperref[Approximate-Cuts:gauss]{Part~II, Theorem A}.

\needspace{49mm}
\begin{maintheorem}\label{Small-Cuts:complex}
For all sufficiently large fixed $d$ the following problems on lists indexed by all sets of size at most $d$ have the indicated complexities under polynomial-time many-one reductions.
\begin{center}\normalfont\small
\begin{tabularx}{\linewidth}{@{}Xl@{}}
\toprule
Problem & Complexity\\\midrule
Membership in $\U_{k,d}$, even with unary entries & EXPTIME-complete\\
Validity of a linear inequality on $\U_{k,d}$, even with unit signs & EXPTIME-complete\\
Integral membership with binary entries & NEXPTIME-complete\\
Integral membership with unary entries & NP-complete\\
\bottomrule
\end{tabularx}
\end{center}
Both integral lower bounds hold even with a polynomial-size half-integral realization given. The same conclusions hold when an extra terminal, the purifier, is excluded from every listed set. In either convention the three membership reductions need only a constant number of distinct values for each fixed $d$.
\end{maintheorem}

Here integral membership requires integer capacities and unit signs means coefficients in $\{-1,0,1\}$. The convention excluding the purifier gives the projection of the holographic entropy cone onto entropies of at most $d$ parties. This restricts both problems of Avis and Hern\'andez-Cuenca \cite[Problem 2]{avis}. In particular, the number of listed entries is polynomial in the number of parties. Hippel\"ainen \cite{hip} treats validity for unrestricted lists of terms. The full vector reductions in \hyperref[part-Cut-Complexity]{Part~III} and \hyperref[part-Cut-Validity]{Part~V} allow sets of unbounded size.

\begin{center}\small\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth} X r@{}}
\toprule
Result & Main step & Proof\\\midrule
\hyperref[Small-Cuts:size]{Linear order} & Count sets which admit no inexpensive split. & \pglink{pf:size}\\
\hyperref[Small-Cuts:oracle]{Construction} & Random permutations find all needed masks with nearly linear query count. & \pglink{pf:oracle}\\
\hyperref[Small-Cuts:pairs]{Two terminals} & One star suffices in addition to terminal edges. & \pglink{pf:pairs}\\
\hyperref[Small-Cuts:common]{Local comparisons} & A union of intersections replaces a largest address. & \pglink{pf:common}\\
\hyperref[Small-Cuts:width]{Treewidth} & Consecutive transversals differ in a single block. & \pglink{pf:width}\\
\hyperref[Small-Cuts:joint]{Joint bounds} & The order per terminal grows exponentially in a power of the inverse error until the exact bound intervenes. & \pglink{pf:joint}\\
\hyperref[Small-Cuts:complex]{Membership} & The tests survive after deleting all large masks. & \pglink{pf:complex}\\
\hyperref[Small-Cuts:units]{Unit signs} & Two marker sets give differences at opposite ends of the cube. & \pglink{pf:units}\\
\hyperref[Small-Cuts:faces]{Projected cones} & Double exponential facet and multiplier bounds persist. & \pglink{pf:faces}\\
\hyperref[Small-Cuts:time]{Full tables} & The number of levels gives a strict hierarchy in quasipolynomial time. & \pglink{pf:time}\\
\bottomrule
\end{tabularx}
\end{center}

\section{A linear quotient at every fixed positive error}
\begin{proof}[Proof of the upper bounds in Theorem~\ref{Small-Cuts:size}]\phantomsection\label{Small-Cuts:pf:size}
For disjoint sets put $I(A:B)=f(A)+f(B)-f(A\cup B)$. For $B_1,\ldots,B_m$ disjoint from one another and from $A$,
\begin{equation}\label{Small-Cuts:mono}
               \sum_{j=1}^m I(A:B_j)\le I(A:\textstyle\bigcup_j B_j)\le 2f(A).
\end{equation}
The first inequality is iterated monogamy of mutual information \cite{hhm,bao}. For completeness, take optimal cuts for $AB,AC,BC$, where juxtaposition denotes union and $A,B,C$ are disjoint. Map the three membership bits of each vertex to four bits by
\[
 000\mapsto0000,\quad110\mapsto1001,\quad101\mapsto0101,\quad
 011\mapsto0011,\quad\text{every odd word}\mapsto0001 .
\]
Every cube edge maps to an edge. Thus total cost does not increase and the new masks are $A,B,C,ABC$. This proves the first inequality for two sets. The second follows by symmetric difference of optimal shores for $A$ and $\bigcup_j B_j$.

Put $\delta=\epsilon/(2d)$. Record the least minimizing shore for each nonempty set $S$ of size at most $d$ for which
\begin{equation}\label{Small-Cuts:strong}
            I(U:S\setminus U)>\delta\,[f(U)+f(S\setminus U)]
          \qquad(\varnothing\ne U\subsetneq S).
\end{equation}
This includes every singleton. For any other set split at a failed test and continue on both pieces. Each split multiplies total cost by at most $(1-\delta)^{-1}$. There are at most $d-1$ splits and $(1-\delta)^{d-1}\ge1-\epsilon/2\ge1/(1+\epsilon)$. A union of the recorded shores at the leaves therefore works for $S$, including when $f(S)=0$.

Fix a terminal $i$. To enumerate possible recorded sets containing $i$, start with $A=\{i\}$. At a node $A$ consider all nonempty remainders $S\setminus A$ of recorded supersets. A disjoint subfamily has size at most $2/\delta$ by \eqref{Small-Cuts:mono} and \eqref{Small-Cuts:strong}. If $f(A)=0$ there are no such remainders. The union of a maximal disjoint subfamily has size at most $2d/\delta$ and meets every remainder. Branch by adjoining a single member of this union to $A$. All recorded supersets are reached, since any prescribed one can be followed at every step. Thus at most
\[
                          D=(1+2d/\delta)^{d-1}
\]
recorded sets contain a given terminal.

Group hidden vertices by membership in the recorded shores. Least shores for disjoint masks are disjoint. Indeed replacing them by their two differences cannot increase their total cost by posimodularity of undirected cuts, and leastness forces equality of the shores with their differences. All masks recorded at a vertex therefore meet any one of them. Choose the first such mask. There are at most $kD$ choices and at most $dD$ possible mask indices meeting a fixed choice. A sharper count uses a terminal of the first mask as index. For each $i$, sum over the possible first masks $S$ containing $i$ in their fixed order. The $j$th such mask excludes all $j-1$ earlier choices and is itself required. Its contribution is at most $2^{dD-j}$. Summing gives at most $k2^{dD}$ nonempty signatures. Keep the empty signature and each terminal separately. All recorded cuts and their unions survive. Every quotient cut lifts to the original graph. This proves the first bound. For the exact bound record all masks of size at most $d$ and use $D=\sum_{j=0}^{d-1}\binom{k-1}j$.
\end{proof}

The same proof gives a list of at most $kD$ values from which every requested value is recovered to relative error $\epsilon$. Minimize the sum over partitions into recorded sets. The indices suffice to specify which partitions to use.

\begin{theorem}\label{Small-Cuts:oracle}
For fixed $d,\epsilon$ and $0<\gamma<1$, one can construct the linear quotient of Theorem~\ref{Small-Cuts:size} with probability at least $1-\gamma$ using
\[
         O_{d,\epsilon}\big(k\log(2k)\log(2k/\gamma)\big)
\]
minimum cut queries with shores. With value queries alone the same bound constructs a list of $O_{d,\epsilon}(k)$ values and their indices giving simultaneous relative error $\epsilon$. All other operations take time polynomial in the input and $\log(1/\gamma)$ times a function of $d,\epsilon$.
\end{theorem}
\begin{proof}\phantomsection\label{Small-Cuts:pf:oracle}
Use $\delta$ from Section~2. At a current nonempty set $A$ with $f(A)>0$ call a disjoint set $B$ successful if $I(A:B)>\delta f(A)$. Success is increasing by submodularity. We seek a short list meeting every successful $B$ of size at most $d-1$.

Give the terminals outside $A$ independent uniform arrival times in $[0,1]$. In the resulting permutation find the terminal whose arrival first gives a successful prefix. Return a null symbol if there is none. Binary search costs $O(\log(2k))$ queries, since a test uses $f(A)$ and two other values. This procedure needs only a uniform permutation.

Fix a successful $B$ as above and put $q=\lceil4/\delta\rceil$. The probability that all of $B$ arrive by time $1/q$ is $q^{-|B|}$. Independently, the set of other arrivals by this time has probability at most $2/(q\delta)$ of being successful. Indeed partition the terminals outside $A\cup B$ uniformly and independently into $q$ bins. By \eqref{Small-Cuts:mono} at most $2/\delta$ bins can be successful and the first bin has the required distribution. If all of $B$ arrive and the other arrivals alone fail, the pivotal terminal belongs to $B$. Its probability of lying there is therefore at least
\[
                              p=\tfrac12 q^{1-d}.
\]
Use $m=\lceil 8p^{-1}\log_e((k+1)^{2d}/\gamma)\rceil$ independent permutations and retain the terminals occurring as pivots at least $mp/(2d)$ times. There are at most $2d/p$ of them. If fewer than $mp/2$ pivots lie in a particular successful $B$, the lower-tail Chernoff bound charges probability at most $\exp(-mp/8)$. Otherwise at least one member is retained. A union bound over all $A,B$ suffices. One may imagine sampling independently at every possible $A$ and generating these samples only when first needed.

Start at each singleton, branch on the retained terminals and stop at size $d$ or at zero value. Every proper nonempty subset of a set satisfying \eqref{Small-Cuts:strong} has positive value and a successful remainder. Hence all such sets are reached on the stated event. Check \eqref{Small-Cuts:strong} directly on visited sets, using at most $2^{d+1}+1$ values per set. There are at most $k(1+2d/p)^{d-1}$ visits. Least shores can be obtained by residual reachability in a maximum flow. The recorded list and quotient now have the claimed guarantees.
\end{proof}

\begin{proposition}\label{Small-Cuts:pairs}
For $k\ge2$, singleton and pair data $b_i,b_{ij}$ with empty entry zero are feasible over the reals if and only if
\[
  a_{ij}=(b_i+b_j-b_{ij})/2\ge0,\qquad
  r_i=b_i-\sum_{j\ne i}a_{ij}\ge0,\qquad
  2(r_i+r_j)\le\sum_l r_l\quad(i\ne j).
\]
One hidden vertex suffices. Twice any feasible integer list has an integral realization.
\end{proposition}
\begin{proof}\phantomsection\label{Small-Cuts:pf:pairs}
Subadditivity and \eqref{Small-Cuts:mono} give the first two tests. For any $T$, adjoining its members successively and applying \eqref{Small-Cuts:mono} gives
$f(T)\le\sum_{i\in T}b_i-2\sum_{\{i,j\}\subseteq T}a_{ij}$. Set $T$ equal to the complement of $\{i,j\}$ and subtract the weight crossing this pair in the terminal graph with edge weights $a_{ij}$. This gives the last test. Conversely use those terminal edges and a star with spokes $r_i$. Each required set cuts the minimum star weight on its own side. All weights are half-integral for integer data.
\end{proof}

\section{A common quadratic from local tests}
We give the change to the coupling theorem of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} which makes the restriction on set size possible. A directed table is the minimum over hidden binary variables of
\[
             F(z)=a+\sum_i b_i z_i-\sum_{i<j}w_{ij}z_iz_j,
                             \qquad w_{ij}\ge0.
\]
It is equivalently a directed cut with two pins and an additive constant. Integral data require integral coefficients. We identify assignments with sets of selected variables. Fix the tags at their inactive values. Write $f_A(H)$ for the minimum at address $A$ and port set $H\subseteq M$. Only the addresses in a finite family $\mathcal A$ containing $\varnothing$ will be used.

\begin{lemma}\label{Small-Cuts:common}
Put
\[
  s_A=f_A(\varnothing)+f_\varnothing(M)-f_A(M)-f_\varnothing(\varnothing),
                  \qquad S=\sum_{A\in\mathcal A}s_A.
\]
All $s_A$ are nonnegative. Suppose
$|f_A(H)-g(A)-h(H)|\le\delta$ on these addresses, where $h\ge0$ and $h(\varnothing)=h(M)=0$. There is a set $K$ consisting of the ports and some hidden vertices and a single outgoing capacity function $G$ on $K$ such that, when $Z\subseteq K$ is fixed inside $K$ and everything else hidden is minimized,
\begin{equation}\label{Small-Cuts:clamp}
            |F_A(Z)-g(A)-G(Z)|\le 20(\delta+S).
\end{equation}
The quadratic coefficients between members of $K$ are unchanged. Integral $F$ permits integral $G$. One can replace $S$ by the sum over the maximal members of $\mathcal A$.
\end{lemma}
\begin{proof}\phantomsection\label{Small-Cuts:pf:common}
Choose the least optimal lift $U_A$ at $(A,\varnothing)$, and $V$ at $(\varnothing,M)$. Least optima are nested on comparable inputs by uncrossing. Intersecting and uniting $U_A,V$ gives
\[
  s_A=\operatorname{excess}(U_A\cap V)+\operatorname{excess}(U_A\cup V)
                  +\sum_{i\in V\setminus U_A,\,j\in U_A\setminus V} w_{ij},
\]
where excess is cost minus optimum for the visible trace. In particular all terms are nonnegative. Put
\[
   J=\bigcup_{A\in\mathcal A}(U_A\cap V),\qquad K=V\setminus J,
       \qquad J_A=U_A\cup J.
\]
The union for $J$ uses only maximal addresses by nesting. Write $S_*$ for the sum over them. Each $s_A$ is at most $S_*$ by diminishing differences. The sets in the union all have the same visible trace. Their union has excess at most $S_*$ by repeated submodularity. The same bound holds for $J_A$ by uncrossing $J$ with $U_A$, and for $J_A\cup K=U_A\cup V$ by the displayed identity.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[MidnightBlue!7] (0,0) rectangle (8.25,3.4);
\fill[BurntOrange!16] (0,0) rectangle (3.4,3.4);
\draw[MidnightBlue,thick] (0,0) rectangle (8.25,3.4);
\draw[BurntOrange,thick] (3.4,0)--(3.4,3.4);
\draw[MidnightBlue,dashed,thick] (3.4,.6) rectangle (6.17,2.68);
\node at (4.78,1.65){$Z\subseteq K$};
\node at (7.12,1.65){$K\setminus Z$};
\node at (1.69,2.2){$J$};
\node at (1.69,1.52){$\bigcup_B(U_B\cap V)$};
\draw[<->,MidnightBlue] (0,3.67)--node[above]{$V$}(8.25,3.67);
\filldraw[fill=MidnightBlue!6,draw=MidnightBlue,thick] (10.53,0) rectangle (13.56,3.4);
\node at (12.04,1.7){$U_A\setminus V$};
\draw[<->,BurntOrange,thick] (8.26,1.67)--node[above]{$\le s_A$}(10.51,1.67);
\draw[<->,MidnightBlue] (3.4,-.27)--node[below]{$K$}(8.25,-.27);
\end{tikzpicture}
\caption{For each address the lower lift is enlarged to include the same $J$. Its part outside $V$ can change with the address. Its total interaction with the remaining set $K$ is bounded by the local slack.}\label{Small-Cuts:figcommon}
\end{figure}

Clamp a minimizing lift for $F_A(Z)$ by union with $J_A$ and intersection with $J_A\cup K$. Neither changes $Z$. The cost rises by at most $2S_*$, since the other side of each uncrossing costs at least the minimum on its trace. The result is $J_A\cup Z$. The increment from $J_A$ to $J_A\cup Z$ differs from
$G_0(Z)=F(J\cup Z)-F(J)$ by at most $s_A$, by Figure~\ref{Small-Cuts:figcommon}. Consequently $|F_A(Z)-g(A)-G_0(Z)|\le\delta+4S_*$.

Now $G_0(\varnothing)=0$, $G_0\ge-2\delta-S_*$ and $|G_0(K)|\le2\delta+S_*$. Express $G_0$ as a pinned cut plus a constant and send a maximum flow between the pins. The residual cost is $G_0-\min G_0$. Remove the pins. The discarded cost is bounded by the sum of residual costs at $\varnothing,K$, since these count all relevant pin arcs. Thus the outgoing capacity $G$ differs from $G_0$ by at most $4(2\delta+S_*)$. Residual reversal preserves the sum of opposite capacities on each internal pair. Integral maximum flow proves the last arithmetic assertion.
\end{proof}

\begin{corollary}\label{Small-Cuts:coupling}
In \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} use only the empty address, the one-sided test addresses and the meeting addresses, together with any simultaneous test addresses used. The same conclusions, including the path readings of \hyperref[part-Approximate-Cuts]{Part~II, Section 8}, hold with $\delta$ replaced by $\delta+S_*$. Without simultaneous tests take $p$ equal to the maximum number of coordinates at any port. In particular $S_*\le4|\mathcal A|\delta$ and there is no loss at zero error.
\end{corollary}
\begin{proof}\phantomsection\label{Small-Cuts:pf:coupling}
Dropping the largest address also removes the simultaneous row test. For inactive input and output tags write $F_A(Z)$ as above. Let $F_{A,X,Y}$ denote the corresponding cost with input tags $X$ selected and output tags $Y$ omitted. Write $f(A,X,Y,H)$ for its minimum over $Z\cap M=H$. Subtract the one-sided increments $u_A(X)$ at $M$ and $v_A(Y)$ at $\varnothing$, measured with the opposite tags inactive. The normalized meeting entry is
\[
 t_A(X,Y,H)=f(A,X,Y,H)-f_A(H)-u_A(X)-v_A(Y).
\]
By \eqref{Small-Cuts:clamp}, the inactive cost differs from $g(A)+G$ by at most $20(\delta+S_*)$ and the port minima of $G$ differ from $h$ by at most $21(\delta+S_*)$. Both are within the allowances $50,51$ in \hyperref[part-Approximate-Cuts]{Part~II, Section 3}.

For clarity, subtracting $G$ at a fixed trace removes precisely all internal products on $K$ before minimization. The residual on tags and trace is therefore submodular. The input penalty $F_{A,X,0}(Z)-g(A)-G(Z)-u_A(X)$ decreases with $Z$ up to the inactive error by comparing with $F_A(Z)$. Up to the same error bounds as in that proof it equals
$F_{A,X,0}(Z)-F_{A,X,0}(K)-G(Z)$, so increases with $A,X$ by submodularity. For output tags use the empty trace and reverse both orders. The joint bound follows by uncrossing the opposite changes. These comparisons use only the two addresses being compared. The one-sided tests and modularity hypotheses are unchanged.

The remaining proof constructs each row shore as the union of the at most $p$ minimizing traces for its full letter groups. It uses intersections in each column. Uncrossing charges at most $3p\eta$ above the port cost, with $\eta=10^3(\delta+S_*)$, since every intersection in the first union has the same port trace. Thus \hyperref[part-Approximate-Cuts]{Part~II, Sections 3 and 8} apply, in particular with the bound
$L=6\cdot10^6(p+1)(q+1)^2$ for alphabet size $q$. One word law per port and one fixed coupling per pair bound each tested cell by $t_A+L(\delta+S_*)$ at the meeting port mask. An equality test gives a consistent letter along each retained path outside mass $O(L(\delta+S_*))$. All these operations occur in $G$, which has the original hidden adjacencies. Exact integral tests give integral counts.
\end{proof}

\newpage\subsection{Connected address families}
The least address has served to identify the same hidden variables at every test. It can be dispensed with. In particular, two consecutive levels of the Boolean lattice suffice even when neither extreme address is observed.

\begin{theorem}[Coupling on a connected family]\label{Small-Cuts:treecommon}
Let the comparability graph of the nonempty family $\mathcal A$ be connected. Choose any spanning tree $T$ of this graph. For an edge with $i\subset j$ put
\[
 s_{ij}=f_j(\varnothing)+f_i(M)-f_i(\varnothing)-f_j(M),
 \qquad S_T=\sum_{ij\in T}s_{ij}.
\]
Under the template assumption of Lemma~\ref{Small-Cuts:common}, the conclusion of that lemma holds with $S_T$ in place of $S$, including integrality and preservation of all internal quadratic coefficients. In particular, one may minimize the sum over spanning trees.

If the one-sided and meeting tests of \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} are made in $\mathcal A$, all conclusions of Corollary~\ref{Small-Cuts:coupling} hold with $S_T$ in place of $S_*$. Simultaneous tests are optional, with the same convention for $p$. One has $0\le S_T\le4(|\mathcal A|-1)\delta$.
\end{theorem}
\begin{proof}\phantomsection\label{Small-Cuts:pf:treecommon}
For each $i$ take the least optimal lifts $U_i,V_i$ at empty and full port masks. They satisfy $U_i\subseteq V_i$. The common set of free coordinates will be
\[
                         K=\bigcap_i(V_i\setminus U_i).
\]
It contains every port and no other visible coordinate. The difficulty is to fix the coordinates outside $K$ without paying separately at each step for the same error.

Root the tree at $a$. Pass pairs of lifts from the leaves to the root. In moving a pair from $i$ to $j$, apply to both members the map
\[
 \phi_{ij}(D)=
 \begin{cases}
 D\cup U_j,&i\subset j,\\
 D\cap V_j,&j\subset i.
 \end{cases}
\]
The address becomes $j$ and the port mask is unchanged. Denote the excess above the minimum on the visible trace by $e(D)$. For an upward inclusion the bottom excess does not increase, by uncrossing with $U_j$. The top excess increases by at most $s_{ij}$, since the complementary intersection has trace $(i,\varnothing)$. For a downward inclusion the top excess does not increase and the bottom excess increases by at most $s_{ji}$. These slacks are nonnegative by submodularity, and the template bounds each by $4\delta$.

At $j$ form $L_j$ by uniting $U_j$ with all incoming bottoms, and $T_j$ by intersecting $V_j$ with all incoming tops. For a common visible trace, either operation costs at most the sum of the excesses. Thus $e(L_a)+e(T_a)\le S_T$. The lifts need not be nested. On $V_j\setminus U_j$ every incoming map preserves membership, whence
\[
        T_j\setminus L_j=
        (V_j\setminus U_j)\cap
        \bigcap_{i\text{ child of }j}(T_i\setminus L_i).
\]
In particular $T_a\setminus L_a=K$. Take $J=L_a\cap T_a$. Uncrossing once more gives $e(J)\le S_T$ and $e(J\cup K)\le S_T$.

To compare with a second address $b$, transport the nested pair $(J,J\cup K)$ along the path from $a$ to $b$ by the same maps, without any unions or intersections with other branches. Each pair has the form $(D,D\cup K)$ since every map fixes membership on $K$. Write
\[
   E(D)=e(D)+e(D\cup K),\qquad P_D(Z)=F(D\cup Z)-F(D)
                  \quad(Z\subseteq K).
\]
In a step $D\mapsto D'$ across an edge of slack $s$ we claim
\begin{equation}\label{Small-Cuts:pay}
              E(D')+\max_{Z\subseteq K}|P_{D'}(Z)-P_D(Z)|
                         \le E(D)+s .
\end{equation}
For an upward inclusion the change of the increment is the negative interaction between $Z$ and $U_j\setminus(D\cup K)$. Its magnitude is part of the crossing sum in the uncrossing of $D\cup K$ with $U_j$, since $K$ is disjoint from $U_j$. The complementary meet has at least its optimum cost. For a downward inclusion the change is the interaction between $Z$ and $D\setminus V_j$, charged by uncrossing $D$ with $V_j$ since $K\subseteq V_j\setminus D$. The excess bound for the other member of each pair proves \eqref{Small-Cuts:pay}.

At the final pair write $D=D_b$. Summing \eqref{Small-Cuts:pay} yields
\[
                E(D_b)+\|P_{D_b}-P_J\|_\infty\le3S_T.
\]
Clamping a minimizer for $F_b(Z)$ between $D_b$ and $D_b\cup K$ loses at most $E(D_b)$. Since $F(D_b)=f_b(\varnothing)+e(D_b)$, this gives
\[
                 |F_b(Z)-g(b)-P_J(Z)|\le\delta+3S_T .
\]
Finally $P_J(\varnothing)=0$, $P_J\ge-2\delta-S_T$ and $|P_J(K)|\le2\delta+S_T$. The residual-flow argument in Lemma~\ref{Small-Cuts:common} replaces $P_J$ by $G$ within $4(2\delta+S_T)$, retaining all internal coefficients and integrality. This proves \eqref{Small-Cuts:clamp} with room to spare. The one-sided comparisons in Corollary~\ref{Small-Cuts:coupling} now apply without change.
\end{proof}

\begin{corollary}[Two levels]\label{Small-Cuts:adjacent}
For any $0\le t<l$ one may restrict the $l$ site bits to weights $t,t+1$ and leave the other address bits arbitrary. This costs no error in the exact theorem. At positive error it is enough to pay for a tree of single-bit changes.
\end{corollary}
\begin{proof}\phantomsection\label{Small-Cuts:pf:adjacent}
Any exchange on level $t$ passes through the union of the two sets on level $t+1$. Every upper set has a lower neighbour. The remaining bits can be changed separately.
\end{proof}

\section{Many independent positions on small sets}
We use two address assignments. For an arbitrary bipartite comparison graph with column degree at most $\Delta$, give row coordinates $i$ and column coordinates $j$ separate address bits. Use lower addresses $\{i\}$, upper addresses $\{j\}\cup N(j)$ and meetings $\{i,j\}$ on edges. Lower containment in upper is precisely incidence. At the meeting only the requested row and column coordinates are available. In the next construction the number of coordinates is much larger than the number of address bits.

\begin{lemma}\label{Small-Cuts:snake}
For integers $r\ge1$, $b\ge2$, there is a path on $N=b^r$ distinct $r$-sets in $rb$ positions such that each consecutive union has size $r+1$ and contains no other set of the path.
\end{lemma}
\begin{proof}\phantomsection\label{Small-Cuts:pf:snake}
Use one position in each of $r$ blocks of length $b$. Enumerate the transversals of the first $r-1$ blocks forwards and backwards alternately for successive choices in the last block, starting with the ordinary ordering for one block. Only one block changes. Exactly two transversals lie under the union.
\end{proof}

\begin{proposition}\label{Small-Cuts:width}
There are absolute constants $a,B$ such that on $rb+a$ terminals some undirected graph requires hidden treewidth at least $2^{N/3}$ for relative error $N^{-B}$ on sets of size at most $r+a$, for all sufficiently large $N=b^r$.
\end{proposition}
\begin{proof}\phantomsection\label{Small-Cuts:pf:width}
Split the path edges by their indices modulo three. These are induced matchings in the path. Use two rows of $N$ bits and columns for the identity, a flip at the first position, and the three permutations interchanging the endpoints of each matching. Each column copies the first row and reads the second through its indicated bijection. Uniform words give these couplings.

Use the transversals $E_i$ of Lemma~\ref{Small-Cuts:snake} as sites in \hyperref[part-Mimicking]{Part~I, Section 5}. A comparison uses one site for identity, flip or a fixed point, and both partner sites for a nontrivial matching. Tag each occurrence by its type (row, column, endpoint role and fixed-point status). The three addresses are
\[
 \begin{array}{rl}
 \text{lower}&\text{row site and comparison type},\\
 \text{upper}&\text{union of sites, incoming types and column role},\\
 \text{meeting}&\text{lower site, comparison type and column role}.
 \end{array}
\]
Give each row occurrence a further comparison with its identity copy. That upper address carries all types at the position, and the meeting uses the occurrence type and the identity column bit. At a matching address the role and Lemma~\ref{Small-Cuts:snake} identify the designated endpoint. At an identity address every occurrence means the same bit. Thus each test isolates its coordinate and each meeting reads only its designated pair. The additional bits, including tags and ports, are bounded independently of $r,b$.

Use the weighted graph of \hyperref[part-Mimicking]{Part~I, Section 3}, with implications from the row tests to their indicated word classes and the reverse implications for the columns. At inactive tags it has port cost independent of the address up to an address charge. Whole letter groups switch the corresponding port. The off-diagonal comparisons vanish after the charges are subtracted. These statements follow by sending each word along its specified bijection, as in \hyperref[Mimicking:forward]{Part~I, Lemma 3.1}. Implications incident to a word can be priced at its mass, since instead one may cut its priced arc. The sum of capacities is polynomial in $N$, with absolute degree, since $rb\le 2N$, there are $O(N)$ position tests, and each word distribution has total one. Apply the two-pin construction of \hyperref[Mimicking:pins]{Part~I, Lemma 6.1}. On its split slice it adds a constant polynomial in $N$. Only the listed addresses, including the empty one, are needed by Corollary~\ref{Small-Cuts:coupling}. The selected pin and all nonaddress terminals cost a bounded number of places in a mask.

Consequently any graph within relative error $\epsilon$ on these masks gives, upon pinning and subtracting this constant, common couplings with total error at most $N^{O(1)}\epsilon$ over all letter readings and retained paths. Here $S_*$ costs at most the number of addresses times four times the inactive tolerance. The same estimate applies without any bound on the unobserved entries. Multiple readings at a position agree by comparison in one coupling to its identity copy.

We recall the width argument of \hyperref[part-Approximate-Cuts]{Part~II, Section 8}. Travel from row one through the identity column to row two and return through a uniformly chosen generator column. Glue the four couplings conditionally at their common marginals. Discard a transition if any required equality along a segment fails or any dummy is visited. The loss is at most $\zeta=N^{O(1)}\epsilon$. Symmetrize by reversal and mix equally with holding. The remaining kernel on the first row is reversible and substochastic. Its transitions by word are dominated by the lazy walk applying the chosen generator. Each generator is its own inverse, so reversal preserves that bound, by the end marginal of the unrestricted four-step law. There is a bounded list of starting words per hidden vertex visited. Indeed a fixed generator, segment and direction recovers all starting bits from the path readings at that vertex.

For this walk every translation of the word cube is a product of $O(N^2)$ generators. Move the first position along the path, conjugate its flip, and repeat for the requested positions. Telescoping and Cauchy--Schwarz give a bound $O(N^4)$ times the Dirichlet form for the mean squared change under a uniform translation, since each prefix preserves uniform measure. Thus the spectral gap is $\Omega(N^{-4})$ and at some $t=O(N^5)$ every point probability for steps $j\ge t$ is at most $2^{1-N}$. The reversible path estimate \hyperref[Approximate-Cuts:spread]{Part~II, Lemma 8.2} for bags of size $w$ gives
\[
           1/200\le(2t+1)(1-\zeta)^{-3t}\sqrt{O(w\,2^{-N})}.
\]
Take $B$ large enough that $t\zeta=o(1)$. This rules out $w\le 2^{N/2}$ and proves the assertion.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{Small-Cuts:size}]
Increase $C$ to dominate $a,B$, use $r=d-C$, $b=\lfloor(k-a)/r\rfloor$ and add isolated terminals. In a competing graph freeze extra terminals on the zero side and keep the two pins fixed, so hidden width cannot increase. We have $N=\Omega_d(k^{d-C})$ and $N^{-B}\ge k^{-Cd}$. Finally the projected cone is finitely generated by the linear system below. If each extreme ray admitted an approximation of smaller width, scaling and gluing their graphs at the terminals would give the same width bound for their sum.
\end{proof}

\begin{corollary}\label{Small-Cuts:joint}
Write $M_{d,\epsilon}(k)$ for the worst minimum order of any graph meeting the approximation requirement of Theorem~\ref{Small-Cuts:size} and $Q_{d,\epsilon}(k)$ for the version requiring one partition. With absolute positive constants $B,C$ and positive constants $c_d,C_d$ one has
\[
  2^{c_d\min\{k^{d-C},\,\epsilon^{-1/B}\}}
   \ \le\ \frac{M_{d,\epsilon}(k)}k
   \ \le\ \frac{Q_{d,\epsilon}(k)}k
   \ \le\ 2^{C_d\min\{k^{d-1},\,\epsilon^{1-d}\}}
\]
for every fixed $d>C$ when $k$ and $1/\epsilon$ are sufficiently large in terms of $d$. Thus the double logarithm of the order per terminal is $\Theta_d(\min\{\log k,\log(1/\epsilon)\})$ in both models.
\end{corollary}
\begin{proof}\phantomsection\label{Small-Cuts:pf:joint}
The two upper bounds follow from Theorem~\ref{Small-Cuts:size}. In Proposition~\ref{Small-Cuts:width} take $r=d-C$ and
\[
 b=\left\lfloor\min\{(k-a)/r,\epsilon^{-1/(Br)}\}\right\rfloor,\qquad
 N=b^r,\qquad k_0=rb+a .
\]
Use $\lfloor k/k_0\rfloor$ disjoint copies with the other terminals isolated. In an arbitrary approximant take, for each copy, the union of the least shores for all the requested nonempty sets contained in that copy. These unions are disjoint by posimodularity even though the approximant can connect different copies. Each contains all its own terminals. Freeze the outside of one union to zero, identifying it with the excluded pin for the split tests. The minima on these tests do not change since the chosen shores survive. The proof of Proposition~\ref{Small-Cuts:width} uses only these split tests. Thus each union contains at least $2^{N/3}$ hidden vertices. Dividing by $k$ costs at most a factor $2k_0$, which is absorbed by decreasing the constant in the exponent.
\end{proof}

\section{Membership on the listed sets}
\begin{proof}[Membership assertions and upper bounds of Theorem~\ref{Small-Cuts:complex}]\phantomsection\label{Small-Cuts:pf:complex}
For $m$ entries record one minimizing shore per entry. Merge hidden vertices of identical binary column. On the universal graph with $2^m$ possible hidden columns impose equality of the cost of each designated shore to the specified value. A flow of this value between the two prescribed sides certifies optimality. All constraints are linear, allowing unused columns with zero capacities. The listed projections therefore have linear descriptions with auxiliary variables of size $2^{O(m)}\operatorname{poly}(k)$. This gives the real upper bound and also validity by asking for a violation of size at least one. Integral capacities permit integral flows. The small solution bound for integer programming \cite{pap} gives the nondeterministic exponential upper bound. For unary data mark all positive edges crossing any designated cut. Their total capacity is bounded by the sum of the entries. Keep the terminals and marked endpoints and replace connectivity by unmarked positive edges between retained vertices by edges of capacity greater than the maximum entry. The chosen cuts survive and any cut of cost at most that maximum lifts by extending over unmarked components. This gives polynomial certificates.

For the reductions use the circuit construction of \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B}. Its input is a Boolean predicate and a fixed number of equalities in distribution of pairs of output tuples on satisfying inputs. Its two equivalences are existence of a probability measure for real representation and existence of an empirical measure of $m'$ samples for integral representation after multiplying the integer table by $m'$. We explain how to write only the desired entries and why no other values are needed in the converse.

Encode the circuit by three-colouring with a common palette. The row word records a colouring. A pendant copy checks each edge against prescribed joint probabilities, uniform on distinct colours, and checks copies by diagonal probabilities. Each equality of tuple laws uses a six-cycle in the bipartite port graph, relaying a tuple including the ordered palette. Two further cycles implement the generating transpositions of the palette while keeping the decoded input fixed. Equality in each coupling transports the whole tuple since there are finitely many zero disagreement events. Thus every input occurs equally often in the six palettes. The factor six in the table converts the resulting integral counts to counts of $m'$ inputs. Conversely all six recolourings give the required edge marginals. The colouring gadgets and occurrence splitting in \hyperref[part-Cut-Complexity]{Part~III, Section 4} give bounded column degree, a bounded alphabet and a fixed number of ports. All these bounds are independent of the circuit size.

Use the singleton addresses at the start of Section~4. Thus all tests use at most $\Delta+1$ address bits, including the comparisons, plus boundedly many other bits. Apply the charge completion of \hyperref[Cut-Levels:symmetric]{Part~VIII, Lemma 4.1}. In detail, at a port saturate on two distinct available coordinates using the same letter tag, which suffices since availability is independent of the letter. Across ports retain all tag pairs. Group triggers by polarity, tags and size of their address set and fill out all permutations of the address positions to equal multiplicity using gates without word implications. For omitted addresses the complements of the required sets have bounded size. The completed lists therefore still have polynomial size. For fixed tags their cost depends only on address weight. They are modular in each tested group with the other groups inactive and cancel in every normalized comparison.

To evaluate an entry use the formula of \hyperref[part-Cut-Complexity]{Part~III, Section 3}. After saturation and payment of words forced to send or receive privately, each side has full ports and at most one partial port. Use the smaller remaining mass unless there are just two partial ports on a constrained pair and no full ports, when the prescribed rectangle is used. Simultaneous availability on a constrained pair implies incidence by the address choice. Sufficiency of this formula uses the absence of four-cycles, unchanged by the new addresses. Necessity uses only the one-sided and meeting values and the inactive values there and at the empty address. By Corollary~\ref{Small-Cuts:coupling} each cell of the common coupling is at most the prescribed one. Both sums equal the port mass, hence all are equal. This proves both circuit equivalences on the partial list itself.

On the split slice the two-pin construction adds $B(n+1)$ to the directed table on $n$ bits. Choose $B$ at least a thousand times the bound on coefficient norm in the forward construction. Such a bound is polynomial before empirical scaling by the trigger count and total mass per port. With both pins zero the value is $2B$ times the weight, and complementation gives the other slices. Write this formula only for sets of size at most $d$, scaling the entire list when required. Pinning recovers every test just used. There are only constantly many address weights within $d$ of either end, finitely many tag and port masks, and boundedly many residual port costs before scaling. This proves the bound on distinct entries. For the convention excluding a purifier add one isolated purifier. In a putative realization it stays fixed at zero on every test and can be joined to the zero pin in the directed restriction.

For completeness we specify the problems encoded in the circuit.
\begin{itemize}
\item For a machine running in exponential time use the time and position of a cell on a cyclic rectangle, its symbol and the three preceding symbols. Compare the law of time, position and current symbol with the law at each predecessor using that predicted symbol. The shifts $(-1,0)$ and $(-1,1)$ force uniform addresses. Check the initial row, local transition and final acceptance at the marked origin, padding after halting. For deterministic computation induction fixes the symbol at every cell. This gives real hardness with polynomial magnitudes.
\item With one sample per cell the comparisons enforce literal equality with each neighbour. A nondeterministic choice is stored in the head symbol, so all three cells affected by an instruction see the same choice. Use odd time and tape lengths with enough space and time, and add two special states interchanged in law, distinguished as a separate kind. The odd sample count equal to the area forces a computation sample, and uniformity then uses every sample. The count has polynomial bit length.
\item For unary integral hardness use satisfying assignments fixed by a permutation interchanging two extra states, with a single sample. In both integral reductions the two extra states at equal mass solve the problem at twice the sample count. The two colourings in all six palettes and their projected words give a polynomial-size graph at double scale. Halving produces the stated half-integral input graph independently of acceptance.
\end{itemize}
These are the computations in \hyperref[part-Cut-Complexity]{Part~III, Sections 5 and 6}. Writing all sets through any fixed $d$ costs polynomial time.
\end{proof}

\section{Inequalities with small sets on both sides}
We first restrict the tests in the validity reduction, then remove multiplicities. The second step uses both ends of the cube before passing to undirected graphs.

\begin{lemma}\label{Small-Cuts:laws}
Consider a Boolean predicate $P$ and a bounded number of required equalities in law $u_j(W)\overset{\rm law}=v_j(W)$, specified by circuits, with designated output bits. There are integer linear forms $c,\Lambda,d_i$ on directed entries with set sizes bounded by a constant, computed in polynomial time with polynomially bounded coefficients. They vanish on affine functions. On directed tables $c,\Lambda\ge0$, and there is a nonnegative measure $\mu$ on inputs of mass $c$ with
\[
 \mu(P=0),\quad \|(u_j)_*\mu-(v_j)_*\mu\|_1,\quad
 |d_i-\mu(\text{output }i=1)|\quad\text{each at most } K\Lambda
\]
for a polynomially bounded computable integer $K$. Each satisfying measure gives a table with its prescribed mass, $\Lambda=0$ and the indicated readings.
\end{lemma}
\begin{proof}\phantomsection\label{Small-Cuts:pf:laws}
Use the two identical row lists and checking column of \hyperref[Cut-Validity:read]{Part~V, Theorem 2.1}. A list has one coordinate per bit and one for the allowed tuple at each gate of fan-in two. The column copies both rows by equality. Compare the row tuples to column bits on every incidence. Use a further column per tuple-law comparison copying its first tuple from row one and its second from row two. Restrict alphabets by forbidding the unwanted diagonal cells of a copying comparison. Split unbounded uses of wires into paths of bit copies with binary equality constraints. This keeps the comparison degree at the column bounded. Use the singleton addresses of Section~4 and bounded tag sets, one per port with one tag per letter.

Use the marginal drop $c$ of $P_1$ between the empty port context and all other ports at empty address, with inactive tags. At that address charge the tight submodularity squares of the port template
\[
    h(H)=\min\{|P|+|S\setminus Q|,\ |P\setminus R|+b-|Q|\},
\]
where $P,R$ are the selected row indices in the two row families and $S,Q$ the analogous column indices, with $b$ columns. Charge $s_A$ separately at each test address of Corollary~\ref{Small-Cuts:coupling}. At each one-sided address take the tight squares of the template with its letter group acting as one switch, together with the two deficits of tag additivity at empty and full ports. The row switch forces its $P$ bit on and the column switch forces its $Q$ bit off upon omission. Omit the simultaneous switches. Charge the normalized $t_A$ at $M_0$ (all $R,Q$ ports) on every forbidden cell, including the off-diagonals of copies. Sum these nonnegative quantities as $\Lambda$. Read a marked bit by the one-sided normalized input value at empty ports for its one tag. This uses only bounded sets. Every form cancels affine functions.

Put $m=|M|+1$, $D=20(m+1)^4$, $D'=100(m+1)^2D$. Each tested inactive increment differs from its value at empty address by at most $s_A$, by diminishing differences. The connected rank estimate of \hyperref[Cut-Validity:tight]{Part~V, Lemma 2.2 and Section 2} therefore applies verbatim at each switch. After subtraction of the same modular function on ports the inactive and one-sided templates have error at most $D'\Lambda$, and the tag modularity error is at most $\Lambda$. This estimate uses the tight squares only on the individual template. The inactive marginal drop fixes its scale. Now $S_*\le\Lambda$. Take $R$ larger by one than the total number of gates, bits, comparisons, tuple positions and forbidden cells including copies, $q=8$, and $L=6\cdot10^6(R+1)(q+1)^2$. Corollary~\ref{Small-Cuts:coupling} bounds every forbidden cell by $(L+1)(D'+1)\Lambda$. The one-sided reading is bounded above by the corresponding mass with this same error. The sum of all readings of that group differs from $c$ by at most $(D'+2)\Lambda$ by the two additivity tests. Thus each lower estimate loses at most a further factor $q+2$. This argument gives the zero measure directly when $c=0$.

Union bounds in the common coupling to the checking column now give a row assignment satisfying every gate except on mass at most $R^2(L+1)(D'+1)\Lambda$ times an absolute constant. The two rows agree in law within twice the disagreement obtained through that column. Passing through each tuple column and recomputing gates from the input bits changes a reading or an output law by at most twice the mass of each discarded event. For instance $K=10^6(R+q+1)^4(L+1)(D'+1)$ suffices. Conversely use the satisfying law on both rows, the copying column and its projections on all tuple columns. The word network of \hyperref[part-Cut-Validity]{Part~V, Section 2} has zero slack on each listed test. At every inactive address the same template applies, which gives all the separate $s_A=0$.
\end{proof}

\begin{corollary}\label{Small-Cuts:univ}
For some absolute $d$, every nonempty bounded rational polytope after homogenization, and the cone over the convex hull of the satisfying inputs of any Boolean circuit, are linear images of exposed faces of $\U_{k,d}$ with $k$ polynomial in the description length.
\end{corollary}
\begin{proof}\phantomsection\label{Small-Cuts:pf:univ}
For the circuit take $\Lambda=0$ and read $c$ and the input masses. For a polytope place it in a unit cube by rational translation and scaling. Write its homogeneous constraints as equalities of sums of nonnegative variables with polynomially many occurrences, using slacks and doublings for binary coefficients. Use a state per occurrence. Invariance under cycling each variable's occurrences equates their masses. Equate the laws returning the index of the equation on left and right occurrences respectively, with a common dummy elsewhere. Observe one mass per variable by its indicator. The nonnegative solutions correspond exactly to these measures, as in \hyperref[part-Cut-Validity]{Part~V, Section 3}. The two-pin slice adds only a constant and one selected terminal. All forms cancel this constant.
\end{proof}

\begin{lemma}\label{Small-Cuts:units}
A zero-sum integer functional on directed sets of size at most $a$, of coefficient norm $2s$, can be replaced for validity by a functional with unit signs on undirected sets of size at most $2a+3$, using $3s+2$ additional terminals. One specified additional purifier can be absent from all sets.
\end{lemma}
\begin{proof}\phantomsection\label{Small-Cuts:pf:units}
Write the functional as $s$ differences $f(X_i)-f(Y_i)$, omitting trivial pairs. Let $V$ be the old variables, $S_i=X_i\cup Y_i$. Use markers $a_i,b_i$ in a block $A$ and $e_i$ in a disjoint block $E$. Put
\[
 L_i=\{a_i\},\quad D_i=\{a_i,b_i\},\qquad
 H_i=(V\setminus S_i)\cup A\cup(E\setminus\{e_i\}).
\]
An additional purifier, if desired, is included in $A$ and in no $D_i$. For $J$ disjoint from $S_i$ put $r_i(J)=F(J\cup S_i)-F(J)$. Replace the difference by
\[
 F(D_i\cup X_i)-F(D_i\cup Y_i)+r_i(L_i)-r_i(H_i).
\]
For any $X\subseteq S_i$, moving the base from $D_i$ to $A$ reduces the increment of $X$ by a number in $[0,r_i(D_i)-r_i(A)]$. This follows by diminishing differences first on $X$ and then on $S_i\setminus X$. The added correction bounds this loss since $L_i\subset D_i\subseteq A\subseteq H_i$. The sum dominates the original functional restricted to the single base $A$. Conversely a witness extends by ignoring the markers.

Evaluate on the split slice with pins $p=1,q=0$. The low terms contain $p$, with distinct marker patterns $D_i,L_i$. Complement both high terms. They now contain $q$, marker $e_i$ and at most $S_i$ in old bits. Thus there are no collisions and the size bound holds. The purifier used above occurs in none of these terms. A directed witness passes to the split slice by \hyperref[Mimicking:pins]{Part~I, Lemma 6.1}, as the additive constant cancels. Conversely fixing the two pins and the common markers gives a directed table.
\end{proof}

\begin{proof}[Validity assertion of Theorem~\ref{Small-Cuts:complex}]
Use Lemma~\ref{Small-Cuts:laws} on the deterministic computation of Section~5, with $T$ times a power of two at least four and $4T$ positions. Include an independent index $0\le i<L=16T$ and bit $b$, forbidding $(0,1)$. Impose invariance under flipping $b$ at positive indices, and equality between the law returning $i$ at $(i,0)$ for $i>0$ and that returning $i+1$ for $i<L-1$, with a dummy otherwise. Read the mass at index zero as $d_0$. Test
\[
                            10K\Lambda-d_0\ge0 .
\]
For acceptance the uniform computation times the law with successive index masses doubling gives $d_0=1/(2^L-1)>0$ and zero slack. For rejection set $E=K\Lambda$. Each cell has mass at least $c/(4T^2)-9TE$, by averaging translates under the two generating shifts. The largest wrong-symbol mass at time zero in any cell is at most $E$ and at step $j$ is at most three times its predecessor plus $4E$, by the three law comparisons and the predicate. At the final origin even a correct symbol violates acceptance. Hence $c\le4T^2(3^T+1+9T)E\le 2^{L-1}E$. The two index comparisons give $m_{i-1}\le m_i/2+2E$ for index masses $m_i$. Thus $d_0\le 2^{1-L}c+5E\le6E$ as in \hyperref[part-Cut-Validity]{Part~V, Section 4}. Lemma~\ref{Small-Cuts:units} now applies with polynomial $s$. Closure of deterministic exponential time under complementation proves the result.
\end{proof}

\section{Faces, integral multiples and the cost of recognition}\label{Small-Cuts:cost}
For an integer list $f$ in $\U_{k,d}$ let $D(f)$ consist of the positive integers $l$ for which $lf$ is integrally realizable on the listed sets. Write $D_{k,d}$ for the maximum of $\min D(f)$. A real realization always implies a rational one, by the linear system of Section~5. Denote the numbers of facets and extreme rays by $F_{k,d},R_{k,d}$ and the linear extension complexity by $X_{k,d}$. Logarithms in the following bounds are binary.

\begin{maintheorem}\label{Small-Cuts:faces}
For an absolute integer $C$, every fixed $d>C$ and all sufficiently large $k$, each of
\[
  \log\log F_{k,d},\qquad\log\log R_{k,d},\qquad
  \log X_{k,d},\qquad\log\log D_{k,d}
\]
is between $\Omega_d(k^{d-C})$ and $O_d(k^{d-1})$. At some fixed $d$, as $k$ and $f$ vary, the sets $D(f)$ are precisely the nonempty additive subsets of the positive integers.
\end{maintheorem}

\begin{proof}\phantomsection\label{Small-Cuts:pf:faces}
The universal graph in Section~5 needs only the columns with intersecting support, because least shores can be used in any realization. The count in Section~2 bounds the number of such columns by $2^{O_d(k^{d-1})}$. Use one vertex for each, and a fixed designated cut per entry. Enumerate these columns by fixing a first nonempty mask and ranging over subfamilies of the masks meeting it, filtering for pairwise intersection and removing duplicates. Include the empty support. The resulting linear system has size $s=2^{O_d(k^{d-1})}$ and bounded integer matrix entries. Thus there are at most $2^{O(s)}$ faces, since each exposed face pulls back to a distinct face of an extension. At a basic feasible solution for fixed integer entries the common denominator is at most $s^{O(s)}$ by the determinant bound. This proves all upper bounds.

For the arithmetic assertion, additivity follows by gluing. Given a nonempty additive subset take its least member $m$ and the least member in each occupied residue class modulo $m$. They generate the subset. A permutation with those cycle lengths has exactly the desired sizes of nonempty invariant multisets. The predicate restricts the state to a cycle and a position in it, and one tuple-law comparison imposes invariance under successor. Apply Section~5. The address weight is bounded independently of the number and lengths of the cycles, by splitting the circuit incidences. The factor six in the palette construction is already in the integer list. Thus the assertion of \hyperref[Cut-Denominators:semigroup]{Part~VII, Theorem A} about the arithmetic of full ranks also holds for these projected undirected lists.

\smallskip\noindent\textit{Circuit size on the path.}
Take $r=d-C$ and the path of Lemma~\ref{Small-Cuts:snake} on $N=b^r$ positions, where $b=\lfloor(k-C)/r\rfloor$. Here and below enlarge the absolute overhead $C$ before choosing $r$. We recall why the local construction of \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1} uses only sets of size $r+O(1)$ on this path. Suppose gates and wires use boundedly many places per site, connections are at one site or between neighbours, and corresponding positions of the two tuples are placed together. Colouring, recoding and copying across a path edge use constantly many slots per site. Split each coordinate into its occurrences and add a private copying port for each original port on the opposite side. These leaves introduce no four-cycle. With $\alpha,\beta$ the two slots and $\tau$ the comparison type, use the following address blocks. The type records both slots and the oriented matching or equality of sites. A column slot includes the roles of its site in all three matchings. A star denotes a full block.
\[
\begin{array}{lcccc}
 &\text{sites}&\text{type}&\text{row slot}&\text{column slot}\\ \hline
 \text{row occurrence at }s&E_s&\tau&\alpha&\varnothing\\
 \text{column occurrence at }t&E_s\cup E_t&\tau&*&\beta\\
 \text{private column for the row}&E_s&*&\alpha&\varnothing\\
 \text{private row for the column}&E_t&\varnothing&\varnothing&\beta
\end{array}
\]
The original meeting uses $E_s,\tau,\alpha,\beta$. At a two-site union the specified role singles out its endpoint by Lemma~\ref{Small-Cuts:snake}. At a private address the slot and site therefore select precisely the occurrences of that coordinate. In particular every required rectangle is known. Saturation is on distinct coordinates. Copies agree by comparison with the same private coordinate in a single common coupling. All other blocks, tags and pins use constantly many bits. By Corollary~\ref{Small-Cuts:coupling} no largest site address has to be listed. This proves the stated local version of Section~5. It also applies to the two-row reading in Lemma~\ref{Small-Cuts:laws}, using the private copies and charging their disagreements in its union bound. The number of tests is polynomial in $N$. There is no need to complete the address charges here.

\smallskip\noindent\textit{Arithmetic lower bound.}
Use the two index equalities of Section~6 with $2^N$ indices, omitting the computation. Increment and endpoint tests use consecutive carries and endpoint flags on the path. Every count at positive index is split equally, and successive index counts double. Thus the first sample count is
\[
                                2^{2^N}-1 .
\]
The construction fits the listed sets, proving the lower bound on $D_{k,d}$.

\smallskip\noindent\textit{A plane section.}
The same argument permits prescribed probabilities of a bounded number of output bits. Compare the output colour with a copy of the true palette colour, assigning diagonal cells $p/3$ and off-diagonal cells $(1-p)/6$ for a prescribed probability $p$. The table entries are affine in these parameters. Indeed the one-letter marginals are fixed, and only the surviving rectangle payment uses a variable matrix. At a singleton meeting the normalized cell itself is recovered. Parameters outside the unit interval give a negative cell, which is impossible in a common coupling. Use a uniform pin constant for the entire parameter box.

For completeness take $L=2^N-1$ and the plane of \hyperref[Cut-Facets:polygon]{Part~IV, Theorem 4.1}. Its equations on nonnegative variables are
\[
 w_0=1,\quad z_0=x\le1,\quad y=x-\sum_{i=1}^Lz_i,\qquad
 4w_i=w_{i-1},\quad 2z_i\le z_{i-1},\quad 2z_i+z_{i-1}\le w_{i-1}.
\]
Each family of equalities after adding slacks compares the law of its equation index on the states for its left occurrences with the corresponding law on the right, returning a dummy elsewhere. Use four equal-mass copies per variable type at each index to allow repeated terms. Compare copies by equality of their index laws. An unused state absorbs remaining mass. Scale all variables by a common $B$ larger than the number of states, so the three prescribed probabilities are $1/B,x/B,(x-y)/B$ for $w_0,z_0$ and the sum of the positive-index $z_i$, using one copy per variable. All operations are type checks, increment and boundary tests on $N$ bits. Hence this is still a plane section after projection, since all readings used in necessity remain present and the two varying probabilities are recovered.

Maximizing $\sum_{i>0}z_i$ takes the largest permitted value at each step. Indeed the next upper bound has Lipschitz constant $1/2$ in the preceding value, so the optimal remaining sum for $j$ steps has Lipschitz constant at most $1-2^{-j}$ by induction. With $T(u)=2\min(u,1-u)$ the maximizing terms are $4^{-i}T^i(x)$. Subtracting each one from the preceding interpolation inserts the midpoint values of $x^2$, since the old chord at each new midpoint exceeds the parabola by $4^{-i}$. Thus the section has the $2^L+1$ vertices $(j/2^L,(j/2^L)^2)$ for $0\le j\le2^L$. Each edge requires a different facet. An extension needs at least $\log F_{k,d}$ inequalities. The cone is pointed and its dimension is at most $\sum_{i\le d}\binom ki$, so each facet is spanned by at most this many rays. Consequently $F_{k,d}\le(1+R_{k,d})^{\sum_{i\le d}\binom ki}$. Since $N=\Omega_d(k^{d-C})$, all lower estimates follow.
\end{proof}

\begin{proposition}\label{Small-Cuts:runtime}
For sufficiently large fixed $d$, real membership and validity have deterministic algorithms and integral membership has a nondeterministic algorithm of time $2^{O_d(k^{d-1})}\operatorname{poly}(L)$ in listing length $L$. For an absolute $C$ and some $c_d>0$ no algorithms of the respective types have time $2^{c_d k^{d-C}}\operatorname{poly}(L)$. Here validity allows general coefficients and integral membership uses binary entries.
\end{proposition}
\begin{proof}\phantomsection\label{Small-Cuts:pf:runtime}
Use the smaller linear system just proved for the upper bounds, including the integer certificate bound of Section~5. For the lower bounds take fixed deterministic and nondeterministic languages in time $2^s$ outside time $2^{s/2}$ of their respective types by the hierarchy theorems \cite{hier}. Here $s$ is the input length. The cell computation of Section~5 with powers of two for time and tape needs $O(s)$ digits after any fixed polynomial simulation overhead. In the integral case use the ordinary rectangle with one sample per cell and omit the two extra states.

We give details of locality for input lookup. Prepend $s$ tape cells to the cyclic list of $4T$ cells, with origin at the first prepended cell. The time length $T$ is a power of two with $T\ge\max(4,s)$ and $\log T=O(s)$. Encode the prepended part by a one-hot string of length $s$, setting the ordinary binary index to zero there. On the ordinary part use zero one-hot string. Validity of this code, cyclic predecessor and successor, and the initial symbol use boundedly many forward and backward passes with finite state. In particular on the one-hot part the selected input letter is read by a disjunction of the selected hardwired letters. A pass uses constantly many gates per site with adjacent wires. The same is true for the time shifts, head checks and the chain in Section~6. At tuple outputs the old and shifted digits occupy the same site. The shifts still generate the whole rectangle. For validity the bound $4T^2(3^T+1+9T)$ may now be replaced by $5T^2(3^T+1+11T)$, still at most $2^{16T-1}$.

Use $r=d-C$ and $b=\lceil (C_1s)^{1/r}\rceil$ in the local path construction with an absolute $C_1$ large enough for the circuits. Thus $k=O_d(s^{1/r})$ and $k^{d-C}=O_d(s)$. The path, all the tests and the entire list, including the coefficients for validity, are computable in polynomial time for fixed $d$. For the validity reduction interchange the two outcomes. Choosing $c_d$ small enough gives the forbidden time bound on the original language, even allowing the polynomial factor.
\end{proof}

\section{Time hierarchies with a constant number of values}
The same distinction between address length and address weight has a consequence for full directed inputs. Here we count distinct entries in the whole table. Write $L$ for the length of a standard explicit listing of integers and $n$ for the arity. There is no promise of small set size in this section.

\begin{maintheorem}\label{Small-Cuts:time}
For each integer $j\ge1$ there is a constant $\ell=O(j+1)$ such that, on directed tables with at most $\ell$ distinct values,
\begin{enumerate}
\item real recognition has no deterministic algorithm of time $2^{(\log_2 L)^j}$, even for unary integers of magnitude $n^{O(j+1)}$,
\item integral recognition with binary integers has no nondeterministic algorithm of that time, even on tables admitting half-integral realizations.
\end{enumerate}
For each fixed $\ell$ the two unrestricted recognition problems with this level bound have deterministic and nondeterministic upper bounds, respectively, of $2^{(\log L)^{O(\ell+1)}}$. Each family contains an infinite strictly increasing sequence of degrees under polynomial-time many-one reductions.
\end{maintheorem}
In particular sufficiently large fixed level bounds give directed problems outside $\mathrm P$ and $\mathrm{NP}$ respectively. The undirected full-table problems are both in $\mathrm P$ for each fixed level bound \hyperref[Cut-Levels:active]{Part~VIII, Lemma 2.3}. The input length in Theorem~\ref{Small-Cuts:time} includes all $2^n$ entries. The time lower bounds therefore require a reduction with a controlled cost for writing them.

\begin{proof}\phantomsection\label{Small-Cuts:pf:time}
The upper bounds follow from \hyperref[Cut-Levels:columns]{Part~VIII, Proposition 2.2}, using at most $(n+1)^{2\ell}$ partial minima and $n\le\log_2 L$. For the lower bounds fix a language decidable in time $2^s$ on $s$ input bits and outside time $2^{\sqrt s}$, using the corresponding deterministic or nondeterministic time hierarchy theorem \cite{hier}. Use the deterministic or odd-area computation in Section~5. Each uses at most $s^a$ coordinates for a fixed $a$ independent of $j$ and has constant comparison degree $\Delta$ on the column side. A fixed polynomial slowdown in the simulation still permits $O(s)$ address bits for the time and position in the circuit.

Take two address blocks each of length $m=\lceil s^{1/(3j)}\rceil$. For a fixed $r=\lceil C_0 j\rceil$ choose row codes $E_i$ of size $r$ such that no one lies in the union of $\Delta$ others. There are enough codes for large $s$. Indeed, in $r$ blocks of $q=\lfloor m/r\rfloor$ choices take transversals and greedily exclude any agreeing in $\lceil r/\Delta\rceil$ or more positions. Each choice excludes at most $2^r q^{r-\lceil r/\Delta\rceil}$ possibilities. Choose $C_0>6(a+1)\Delta$. In the second block take distinct transversals $F_l$ for column coordinates. Enumeration costs polynomial time in $s$ for each fixed $j$. Lower, upper and meeting addresses respectively are
\[
            E_i,\qquad F_l\cup\bigcup_{i\in N(l)} E_i,\qquad E_i\cup F_l.
\]
As in Section~5 the only permitted comparisons are incidences and each meeting isolates its two positions. Every test uses at most $h=(\Delta+1)r$ address bits. The total arity is $n=2m+O(1)$.

Complete the charges as in Section~5. The selected requirements have size at most $2r$ and the omitted requirements have complements of size at most $h$. Thus the completed gate costs and full range before empirical scaling are bounded by $n^{O(j+1)}$. To reduce the number of distinct values apply the following minimization from \hyperref[Cut-Levels:cap]{Part~VIII, Lemma 5.2} at address $X$ with other visible bits $T$:
\[
 \min_{\substack{Y\supseteq X,\ z\in\{0,1\}\\z=1\ \Rightarrow\ Y=[2m]}}
        \big\{ f(Y,T)+B|Y|+2H|X|(1-z)+(2h+1)Hz\big\}.
\]
Choose integral $B$ one above the range and $H>(2m+1)B$, also of size $n^{O(j+1)}$. The implications use arcs of capacity above the range of the objective. At $z=0$ the optimum is $Y=X$ and at $z=1$ it is forced to the full address. The latter wins precisely for $|X|>h$. Below that threshold only a common address charge was added. Hence every test used for necessity survives by Corollary~\ref{Small-Cuts:coupling}, while the displayed formula proves sufficiency at every integer scale and preserves the half-integral witness. Only $O(h+1)$ distinct values occur, by charge symmetry at each address weight and the bounded number of residual values. In the empirical reduction multiply by the odd area after the construction. This costs $O(s)$ additional bits per entry.

The full output takes time $2^{O(n)}s^{O(1)}$ to construct, including writing unary values in the real case. Its length has $\log_2 L=O(n+\log s)=O(s^{1/(3j)})$ for each fixed $j$. An algorithm of the asserted time would decide the chosen language within $2^{O(s^{1/3})}$, contradicting the hierarchy. Finitely many small inputs can be hardwired.

Finally take total languages rejecting malformed inputs and inputs exceeding the specified level bound. Increasing the bound gives a reduction by checking it first and mapping failures to a fixed negative instance. Start above a level count admitting a fixed nonsubmodular example. For any earlier bound take $j$ larger than the exponent in its upper bound by at least two. A polynomial reduction from the new bound back to the earlier one would preserve that upper exponent up to a constant in the exponent and polynomial preprocessing, contradicting the lower bound. Repeat in both families.
\end{proof}

\begin{research}\label{question-2}
What is the least $d$ for which membership in $\U_{k,d}$ is EXPTIME-complete? Proposition~\ref{Small-Cuts:pairs} and the deterministic time hierarchy give a lower bound of three. The constant in our construction includes the tags used to distinguish letters and ports.
\end{research}
\clearpage
\endgroup
\begingroup
\def\theHsection{X.\arabic{section}}
\def\theHmaintheorem{X.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{X.\arabic{figure}}
\def\theHtable{X.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{X.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{X. Simultaneous sensitivity of minimum terminal cuts}{chapterX}
\phantomsection\label{part-Cut-Sensitivity}
\markboth{Eren Ercan}{Part X}
\begin{center}
{\scshape Part X}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Simultaneous sensitivity of minimum terminal cuts\end{minipage}
\end{center}

\newcommand{\pglink}[1]{\hyperref[Cut-Sensitivity:#1]{p.~\pageref*{Cut-Sensitivity:#1}}}
\newcommand{\EE}{\mathbb E}
\newcommand{\FF}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\section{One bound for every change of weights}

Let $G$ be a finite undirected network with $k$ labelled terminals and positive edge weights $c_e$. Its remaining vertices are hidden. Write $h(A)$ for the minimum cost of a shore containing precisely the terminals of $A$. Given $z\in[0,1]^E$, let $h_z$ be the table obtained with weights $(1+z_e)c_e$. For $\epsilon\ge0$ define
\begin{equation}\label{Cut-Sensitivity:primal}
 J_\epsilon(G)=\min\left\{\sum_e p_e:\ p\ge0,\quad
     h_z(A)-h(A)\le\epsilon+\sum_e p_e z_e\quad\text{for all } A,z\right\}.
\end{equation}
The coefficients have the same units as the cut values. Bounding each cut separately is easy. The cut chosen at the original weights bounds the increase by the extra weight on its edges. The question is how much all the cuts can share.

Use the normalization $\max h\le1$ and put $J_\epsilon(k)=\sup_G J_\epsilon(G)$. Taking a separate minimum shore per complementary pair gives $J_\epsilon(k)\le 2^{k-1}-1$. Write $d_t(k)$ for the largest $n$ for which some masks $A_i$ and thresholds $a_i$ admit all $2^n$ choices of signs $w_i$ by normalized tables satisfying
\[
                          w_i(h(A_i)-a_i)\ge t \quad (1\le i\le n).
\]
This is the fat-shattering dimension at margin $t$. Use absolute constants $c,C$ that may change between statements. All logarithms are binary.

\begin{maintheorem}\label{Cut-Sensitivity:main}
For $0<t\le1/4$ one has
\begin{align}
                   J_t(k)&\le (C/t)d_{t/8}(k),\label{Cut-Sensitivity:up}\\
 J_{ct}(k)&\ge c t^3 d_t(k)
                  \quad\text{if } d_t(k)\ge Ck\log(2/t).\label{Cut-Sensitivity:down}
\end{align}
The second bound holds even if only changes to hidden edges must be covered. More precisely there is one normalized graph with $r\ge ct^2d_t(k)$ pairwise disjoint groups of hidden edges and $r$ masks. For each mask doubling its group increases its value by a common amount at least $ct$. Doubling any other groups leaves this value unchanged. Every graph so obtained remains normalized.
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Cut-Sensitivity:main]{Independent choices}&The same number of terminals suffices in both directions.&\pglink{pf:main}\\
\hyperref[Cut-Sensitivity:variational]{Duality}&Two descriptions use potentials on the vertices and a fractional packing of increases.&\pglink{pf:variational}\\
\hyperref[Cut-Sensitivity:extract]{Extraction}&Random superposition turns one graph of large sensitivity into independent queries.&\pglink{pf:extract}\\
\hyperref[Cut-Sensitivity:pin]{Two fixed terminals}&Common singleton values to small total error allow both pins to be chosen from the original inputs.&\pglink{pf:pin}\\
\hyperref[Cut-Sensitivity:sketch]{One message}&At fixed error exponential sensitivity and exponential bit complexity are equivalent.&\pglink{pf:sketch}\\
\hyperref[Cut-Sensitivity:cube]{The Hamming cube}&Can a map charging double for changes in the flipped coordinate approximately fix any logarithmic set of points?&\pglink{pf:cube}\\
\hyperref[Cut-Sensitivity:degree]{Polynomial maps}&One list forces displacement of order at least $1/d$ at every degree $d$.&\pglink{pf:degree}\\
\hyperref[Cut-Sensitivity:tree]{Small error}&A star with long subdivided arms attains the asymptotic maximum.&\pglink{pf:tree}\\
\bottomrule
\end{tabularx}\end{center}

For a potential $u:V\to[0,1]$ write $D_eu=|u(v)-u(w)|$ on $e=vw$. Say $u$ extends $A$ if it agrees with its indicator on the terminals.

\begin{maintheorem}\label{Cut-Sensitivity:variational}
For any graph and $\epsilon\ge0$, $J_\epsilon(G)$ is the minimum of $\sum_e p_e$ over $p\ge0$ for which every mask $A$ has an extension $u_A$ with
\begin{equation}\label{Cut-Sensitivity:tv}
       \sum_e c_e D_eu_A+\sum_e (c_e D_eu_A-p_e)_+\le h(A)+\epsilon .
\end{equation}
Equivalently it is the maximum of
\begin{equation}\label{Cut-Sensitivity:dual}
 \sum_A m_A\big(h_{z^A}(A)-h(A)-\epsilon\big)
   \quad\text{over }m_A\ge0,\quad z^A\in[0,1]^E,\quad
                         \sum_A m_A z^A_e\le1\quad(e\in E).
\end{equation}
At zero error it is the minimum of $\sum_e c_e\max_A D_eu_A$ over simultaneous choices of minimum total variation extensions.
\end{maintheorem}

The second term in \eqref{Cut-Sensitivity:tv} allows a separate error on each mask. Even a small increase in the first term uses some of that allowance. This yields a fixed-error question about ordinary real functions on the vertices of one graph, with no reference to a competing network.

\section{From perturbations to independent queries}
\begin{proof}[Proof of Theorem~\ref{Cut-Sensitivity:variational}]\phantomsection\label{Cut-Sensitivity:pf:variational}
Fix $A$ and $p$. The maximum over $z$ of $h_z(A)-p\cdot z$ is a finite zero-sum game. The shore player minimizes and the other player chooses an edge subset to double. A mixed choice of subsets gives precisely the cube of marginal probabilities $z$. For a random shore let $q_e$ be its probability of crossing $e$. Interchanging the players gives the minimum of
$\sum c_eq_e+\sum(c_eq_e-p_e)_+$. Taking vertex membership probabilities gives $D_eu\le q_e$. Conversely a uniform threshold of any potential gives crossing probabilities exactly $D_eu$. This proves \eqref{Cut-Sensitivity:tv}. The first term alone is at least $h(A)$ by thresholding, proving the formula at zero.

For \eqref{Cut-Sensitivity:dual}, each mask imposes the inequalities in \eqref{Cut-Sensitivity:primal} from the polytope of pairs $(z,b)$ satisfying $0\le z\le1$ and $0\le b\le h_z(A)$. The latter upper bound is the finite list of shore inequalities. Only vertices of this polytope are needed. Finite linear programming duality gives a nonnegative multiplier for each such constraint and an upper bound one per edge on the sum of multiplier times $z_e$. For a fixed mask combine multipliers by taking their sum $m_A$ and the corresponding weighted mean $z^A$. Concavity of $h_z(A)$ in $z$ shows that this cannot decrease the objective. Zero multipliers can be omitted. Conversely every feasible choice in \eqref{Cut-Sensitivity:dual} is a lower bound by summing \eqref{Cut-Sensitivity:primal}. This proves equality and attainment.
\end{proof}

\begin{lemma}\label{Cut-Sensitivity:extract}
For $0<t\le1/4$ and normalized $G$, its own weight increases followed by division by two give at least $ctJ_t(G)$ independent queries at margin $t/8$.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:extract}
Take an optimal packing in \eqref{Cut-Sensitivity:dual} and discard terms with gain at most $t$. Write $\Delta_A=h_{z^A}(A)-h(A)$ for the remaining gains and $M=\sum_A m_A$. Since $\Delta_A\le h(A)\le1$, $M\ge J_t(G)$. Assume $M>0$. Sample $r=\lceil tM/4\rceil$ masks independently with probabilities $m_A/M$. For each possible mask fix a minimizing shore $S_A$ at the original weights. For the $i$th sample consider
\[
       L_i=\sum_{j\ne i}\sum_{e\in\partial S_{A_i}}c_e z^{A_j}_e .
\]
Conditionally on $A_i$, its expectation is at most $(r-1)h(A_i)/M\le t/4$. There is a sample retaining at least half the indices with $L_i\le t/2$. Two retained copies of the same mask are impossible since the original shore pays at least $\Delta_A>t$ under its own increment.

For any selected subset of the retained indices take the sum of their increments, capped coordinatewise at one. Each selected mask gains at least $t$ by monotonicity, and each unselected mask gains at most $t/2$ by using its original shore. Division by two ensures normalization. Taking midpoint thresholds gives margin $t/8$.
\end{proof}

\section{A single graph with disjoint groups of edges}
For any normalized table set $b_i=h(i)$. Its singleton sum is at most four. To see this choose a minimizing shore for each mask and give vertices distance equal to the probability of separation by these shores for a uniform mask. Distinct terminals have distance $1/2$. Integrate the summed cost of open balls about them over radii from zero to $1/4$. Each ball isolates its terminal. Each edge contributes on total length at most its distance by the triangle inequality, also when its ends are close to different terminals. Thus $\sum b_i/4$ is at most the average cut value. Symmetric differences of minimizing shores also give
\[
     |h(A)-h(B)|\le b(A\triangle B),\qquad b(A)=\sum_{i\in A}b_i .
\]

\begin{lemma}\label{Cut-Sensitivity:pin}
If $n=d_t(k)\ge Ck\log(2/t)$, there are $r\ge ct^2n$ of the given masks and two original terminals, respectively off and on throughout them, with the following property. For each word $w\in\{-1,1\}^r$ an undirected graph on these $k$ terminals has a distinguished hidden sign $s$. Conditional on its sign, the minimum is at most $40$ at every terminal assignment. At mask $i$ the wrong sign $s\ne w_i$ costs at least $t$ more than the correct one.
\end{lemma}
\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:pin}
Choose a realizing graph for each labelling of the $n$ masks. Round its singleton vector down to multiples of $t/(16k)$. The number of outputs is at most
$\binom{k+\lfloor64k/t\rfloor}{k}\le(C_1/t)^k$ by the sum bound. A class with common rounded vector $b^*$ has at least $2^{0.95 n}$ labels for large enough $C$. It shatters at least $n/4$ positions. Indeed a family shattering fewer has size at most $\sum_{j\le n/4}\binom nj\le2^{0.82 n}$. For the counting inequality project away the last coordinate and count the union and intersection of the two projections. The intersection loses at least one in possible dimension because its shattered sets can be enlarged by that coordinate. Induction gives the binomial sum.

At each such position the upper choice has value at least $2t$, since the lower choice is nonnegative. Hence $b^*(A),b^*(\overline A)\ge 2t-t/16$. Draw two terminals independently in proportion to $b^*$. The chance of seeing off then on is at least $ct$, as the two probabilities sum to one and the smaller is at least $ct$. Fix a pair retaining at least this fraction of positions. Finally retain a largest class in which $b^*(A)$ lies in one interval $[u,u+t/16]$ from a partition of $[0,4]$. At least $ct^2n$ positions remain.

Use tables $h_+,h_-$ in the class realizing $w,-w$ on these positions. With $z=(1+s)/2$ make a private copy of $h_+$ with its terminals hidden, named $v_j$. From input $x_j$ to $v_j$ put an arc of weight $2b_{+,j}$, and from $v_j$ to $z$ one of weight $b_{+,j}$. An arc charges for tail one and head zero. At $z=0$ the conditional value is
\[
    \min_Y\{h_+(Y)+2b_+(A\setminus Y)+b_+(Y)\}=h_+(A)+b_+(A)
\]
by the symmetric difference bound, and at $z=1$ it is zero. Reverse the arcs in the analogous construction for $h_-$. By complement symmetry its value is zero at $z=0$ and $h_-(A)+b_-(\overline A)$ at $z=1$.

Replace an arc $v\to v'$ of weight $p$ by edges $vv',v0,1v'$ of weight $p/2$ using the two fixed terminals. On the chosen masks this adds a constant $p/2$. A single edge from $z$ to a fixed terminal can add $b^*([k])-2u$ to the difference of the costs at zero and one, by choosing the pin according to the sign and the weight equal to the magnitude. The resulting difference is within $t/4$ of $h_+(A)-h_-(A)$ by the rounding and the interval width. This gives the required preference. Even on other inputs a constant assignment in each private copy costs at most the total added weight, bounded by $(3/2)\cdot24+4=40$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[MidnightBlue!5] (0,0) rectangle (7.18,4.3);
\fill[BurntOrange!8] (7.36,0) rectangle (14.65,4.3);
\node[MidnightBlue] at (3.59,3.86){\textbf{Mask $i$ sets the first sign}};
\foreach \x/\a in {1.42/-,5.73/+}{
 \draw[gray] (\x,.97)--(\x,2.94);
 \foreach \y/\b in {.97/-,2.94/+}{
 \node[circle,draw=MidnightBlue,fill=white,inner sep=3pt] at (\x,\y){$\a\,\b$};}}
\foreach \y in {.97,2.94}{\draw[very thick,BrickRed] (1.88,\y)--(5.27,\y);}
\node at (3.59,1.95){$s(w)=w_i$};
\node at (3.59,.32){one red edge at each word};
\node[MidnightBlue] at (11,3.86){\textbf{Changing one word}};
\draw[fill=MidnightBlue!72,draw=none] (8.15,2.61) rectangle (13.77,3.15);
\draw[fill=BrickRed!85,draw=none] (8.15,1.04) rectangle (9.555,1.58);
\node[anchor=west] at (8.1,2.25){cost at least $t\,2^{-r}$};
\node[anchor=west] at (8.1,.67){saving at most $t\,2^{-r}/4$};
\end{tikzpicture}
\caption{Each word has its own conditional graph, sharing only the terminals with the other copies. At mask $i$ the only edges whose cost can be saved are in direction $i$. Charging each saved edge to a changed endpoint bounds the saving for an arbitrary set of changed words.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{Cut-Sensitivity:main}]\phantomsection\label{Cut-Sensitivity:pf:main}
Lemma~\ref{Cut-Sensitivity:extract} proves \eqref{Cut-Sensitivity:up}. Take the graphs of Lemma~\ref{Cut-Sensitivity:pin} for all $2^r$ words, scale by $2^{-r}$ and identify corresponding terminals. Join the distinguished vertices along cube edges of weight $(t/8)2^{-r}$. Permit each group of parallel cube edges in one direction to double.

At mask $i$ assign each word $w$ its sign $w_i$. Only direction $i$ pays. Every changed word costs at least $t2^{-r}$ and can save at most $(t/4)2^{-r}$ even after doubling, since just one paying edge is incident. The prescribed signs therefore minimize for all choices. On any mask a constant word assignment costs at most $40$. Divide by $40$. Direction $i$ now gives increment
$2^{r-1}(t/8)2^{-r}/40=t/640$
at mask $i$ alone among the designated masks. Applying \eqref{Cut-Sensitivity:primal} to the disjoint groups separately at error $t/1280$ proves the lower bound.
\end{proof}

\begin{corollary}\label{Cut-Sensitivity:sketch}
At some fixed positive additive error the following assertions are equivalent, allowing different errors.
\begin{enumerate}
\item $J_\epsilon(k)\ge2^{ck}$ for all sufficiently large $k$.
\item Some normalized graph on $k$ terminals has $2^{ck}$ disjoint groups as in Theorem~\ref{Cut-Sensitivity:main} with a common fixed positive increment, for all sufficiently large $k$.
\item A randomized message sent before one requested terminal mask is known needs $2^{ck}$ bits for worst-case success probability $2/3$ and additive error $\epsilon$ on normalized tables, for all sufficiently large $k$.
\end{enumerate}
Public randomness is allowed. The assertions are also equivalent with infinitely many indices throughout.
\end{corollary}
\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:sketch}
We include the dimension comparison. A uniform word on $n$ shattered masks at margin $2\epsilon$ can be read one bit at a time. Given the message and public coins each bit has conditional entropy at most the binary entropy of $1/3$. Subadditivity gives a lower bound of $\Omega(n)$ bits.

Conversely a maximal $\epsilon$-separated family of $p$ tables in maximum norm gives a deterministic message by a nearest member. Take $M\le C2^k/\epsilon$ tests consisting of all masks and a threshold grid of step $\epsilon/4$. In every subfamily of $b\ge2$ members some test separates $b^2/(4M)$ pairs or more with margin $\epsilon/4$. Both resulting children contain at least $b/(4M)$ members. The number of test sets shattered at that margin in the parent dominates the sum of the child counts. Sets in either child survive and sets common to both survive also with the splitting test adjoined. Counting the empty set and splitting to depth $\lfloor\log_{4M}p\rfloor$ gives
\[
     2^{\lfloor\log_{4M}p\rfloor}\le (1+M)^{d_{\epsilon/4}(k)}
\]
since one cannot shatter two thresholds at one mask. Thus exponential bit length and exponential dimension at fixed positive scales are equivalent. Apply Theorem~\ref{Cut-Sensitivity:main} and sum \eqref{Cut-Sensitivity:primal} over disjoint groups to conclude.
\end{proof}

\section{Approximate fixed points in the Hamming cube}

One can eliminate all edge weights and graphs from the question. Write $Q_n=\{0,1\}^n$, with unnormalized Hamming distance. Consider maps $F:Q_n\to[0,1]^n$ satisfying, whenever $v,w$ differ only at coordinate $j$,
\begin{equation}\label{Cut-Sensitivity:diag}
            \|F(v)-F(w)\|_1+|F_j(v)-F_j(w)|\le1 .
\end{equation}
Thus a change in the coordinate just flipped is counted twice. The same constraint on coordinate segments in the continuous cube follows by multilinear interpolation. Indeed the difference per unit length is a convex combination of differences along parallel edges.

Let $D(k,n)$ be the largest, over any $k$ points $x_1,\ldots,x_k$ in $Q_n$ with repetitions allowed, of
\[
                    \min_{F\text{ satisfying }\eqref{Cut-Sensitivity:diag}}
                          \max_{a\le k}\frac{\|F(x_a)-x_a\|_1}{n}.
\]
There are no prescribed images. The map $F(x)=x/2+\mathbf 1/4$ gives $D(k,n)\le1/4$.

\begin{maintheorem}\label{Cut-Sensitivity:cube}
For $0<t\le1/4$,
\begin{align}
 D(k,n)&\le 2t+\frac{d_t(k)}{n},\label{Cut-Sensitivity:cubebound}\\
 n\le d_t(k)&\quad\Longrightarrow\quad D(2k+2,n)\ge ct .\label{Cut-Sensitivity:cubedown}
\end{align}
Consequently exponential message length at some fixed positive error is equivalent to
\[
               D(\lceil C\log n\rceil,n)\ge c>0
\]
for some absolute $C,c$ and all sufficiently large $n$. The equivalence holds along subsequences as well.
\end{maintheorem}

In particular, to disprove exponential growth at every fixed error it suffices to construct maps satisfying \eqref{Cut-Sensitivity:diag} that move each of any $O(\log n)$ specified vertices by $o(n)$ in $\ell_1$. A single set of points with a positive lower bound on that fraction would give the reverse conclusion along its dimensions.

\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:cube}
Fix the points and put $A_i=\{a:x_{a,i}=1\}$. Make one pendant terminal $a$ at $x_a$ with edge weight $b_a$. Take $b_a\ge0$ summing to one. Put arbitrary nonnegative weights $c_e$ on cube edges. Write $C_i$ for the sum of weights in direction $i$ and $h^{(i)}$ for the table when just that direction doubles. For these fixed points the minimum defining the displacement is exactly
\begin{equation}\label{Cut-Sensitivity:pairing}
           \frac1n\max_{b,c}\sum_{i=1}^n\big(h^{(i)}(A_i)-C_i\big).
\end{equation}
Indeed minimize the maximum of the $k$ displacement sums over the box, with the constraints \eqref{Cut-Sensitivity:diag}. Give the maximum constraints multipliers $b_a$, necessarily summing to one, and the edge constraints multipliers $c_e$. This is a linear program after introducing epigraphs for the absolute values, so strong duality applies. For fixed multipliers, minimization over each coordinate $F_i$ gives
\[
 \min_{0\le f\le1}\left\{
   \sum_a b_a |f(x_a)-x_{a,i}|+
       \sum_{e\parallel j} (1+\ind_{\{i=j\}})c_e D_e f
                         \right\}-C_i .
\]
Here the edge sum runs over all edges with $j$ their respective directions. A common uniform threshold proves that the minimum inside braces is $h^{(i)}(A_i)$. This proves \eqref{Cut-Sensitivity:pairing}.

For any subset of directions double precisely those directions. Every such graph has maximum at most one by the pendant edges. When $i$ is absent the coordinate shore costs $C_i$, regardless of the other doublings. When $i$ is present monotonicity gives at least $h^{(i)}(A_i)$. Hence indices for which the summand in \eqref{Cut-Sensitivity:pairing} is at least $2t$ are independently readable at margin $t$. They number at most $d_t(k)$, and every summand is at most one. This proves \eqref{Cut-Sensitivity:cubebound}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[MidnightBlue!5] (0,0) rectangle (7.07,3.8);
\fill[BurntOrange!8] (7.25,0) rectangle (14.6,3.8);
\node[MidnightBlue] at (3.54,3.38){\textbf{One edge of weight $c$}};
\node[MidnightBlue] at (10.925,3.38){\textbf{Each step has weight $c$}};
\draw[thick] (1.36,1.82)--node[above]{$c$}(5.72,1.82);
\foreach \x/\lab in {1.36/001,5.72/110}{
\node[draw,fill=white,rounded corners] at (\x,1.82){$\lab$};}
\node at (3.54,.59){three shores use this edge};
\draw[thick,->] (8.2,1.82)--node[above]{$1$}(9.99,1.82);
\draw[thick,->] (9.99,1.82)--node[above]{$2$}(11.78,1.82);
\draw[thick,->] (11.78,1.82)--node[above]{$3$}(13.57,1.82);
\foreach \x/\lab in {8.2/001,9.99/101,11.78/111,13.57/110}{
\node[draw,fill=white,rounded corners] at (\x,1.82){$\lab$};}
\node at (10.89,.59){each coordinate shore pays once};
\end{tikzpicture}
\caption{Write a vertex's memberships in the chosen shores as a word. Subdivision along a shortest cube path preserves each designated cost. The edges that encode a choice already differ in just one coordinate, so each remains a single step.}
\end{figure}

For the converse we give the conditional construction with extra terminals, to retain every index. Use the $k$ original bits, their complements and two fixed pins. For a table $h$ use the first private copy from Lemma~\ref{Cut-Sensitivity:pin}, including the arcs $x_j\to v_j\to z$. Add an arc from the complementary bit $x'_j$ to $z$ of weight $b_j$ for each $j$ and an arc from $z$ to the off pin of weight $\sum b_j$. At $z=0,1$ its values on the chosen inputs are respectively $h(A)+\sum b_j$ and $\sum b_j$. Replacing the arcs by undirected edges as before changes both by a common constant. For a word $w$ take this construction for $h_w$ and a second one for $h_{-w}$ with the two lists and the pins interchanged. Complement symmetry reverses the preference of the second copy. Thus sign $w_i$ is preferred by at least $2t$ on query $i$. The combined cost is at most $60$ for all inputs at either sign.

Repeat the cube construction of Theorem~\ref{Cut-Sensitivity:main} with $r=n$, normalizing by $60$. There is one graph with chosen minimum shores for the $n$ queries. Each distinguished group doubles with gain at least $t/960$ in its own query. Every edge in that group crosses precisely that one chosen shore. To put this graph into \eqref{Cut-Sensitivity:pairing}, append a new pendant terminal at each old terminal and regard the old one as hidden. Give the pendant edge the singleton value in the graph with all groups doubled. Their sum is at most four. This operation preserves every table under consideration since each of its singleton values is bounded by the new weight. The symmetric difference estimate then shows that a change at the old terminals cannot pay for the penalty on the pendants.

Assign to each old vertex the word of memberships in the chosen baseline shores. Use the old terminal words as the points $x_a$. Identify equal words and replace every edge between different words by a shortest path on the cube with the old weight at every step. Add weights on coincident steps. Every coordinate shore pays exactly its old cost, so $C_i$ is the old minimum. A cube assignment always costs at least its restriction to old vertices, by the triangle inequality on every path. Moreover every distinguished edge in group $i$ is a single step in direction $i$. Doubling that direction therefore gives at least the old minimum with group $i$ doubled. Divide all weights by four and increase pendant weights if needed so they sum to one. This does not affect coordinate costs. Thus each summand in \eqref{Cut-Sensitivity:pairing} is at least $t/3840$, as claimed.

Finally an exponential dimension allows any smaller $n$ by restriction. Conversely a displacement bounded below gives dimension at least a fixed fraction of $n$ at fixed margin by \eqref{Cut-Sensitivity:cubebound}. Use Corollary~\ref{Cut-Sensitivity:sketch} and choose $k$ proportional to $\log n$ in each direction, padding terminals or repeating prescribed points if needed.
\end{proof}

\begin{proposition}\label{Cut-Sensitivity:parity}
For $n\ge3$ the set of all even words attains the universal bound $D(2^{n-1},n)=1/4$.
\end{proposition}
\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:parity}
Write $m=2^n$. Use pendant weights $2/m$ on the even words in \eqref{Cut-Sensitivity:pairing} and give every cube edge weight $1/(2m)$. Then $C_i=1/4$. After doubling direction $i$, send $1/m$ on each such edge from side one to side zero. On side one each even word sends another $1/m$ equally to its $n-1$ odd neighbours on that side. On side zero reverse these transfers. All odd words balance and every even word uses its full pendant capacity. This certifies a cut value of $1/2$ and proves the assertion.
\end{proof}

\subsection*{How many points and how much nonlinearity?}
For a prescribed list write its columns as sign words of length $k$, using the change of variables $x\mapsto 2x-1$. In sign coordinates the maps have range $[-1,1]^n$, the right side of \eqref{Cut-Sensitivity:diag} is two, and the displacement is divided by $2n$.

\begin{proposition}\label{Cut-Sensitivity:degree}
If $k\le(1+o(1))\log n$ then $D(k,n)=o(1)$, even using affine maps. In contrast, for every $\eta>0$ there are lists of at most $(2+\eta)\log n$ points for all large $n$ which force displacement at least $c_\eta/d$ for every admissible map of multilinear degree at most $d\ge1$. The same list works for every $d$.
\end{proposition}
\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:degree}
Ignore $s=\max(0,k-\lfloor\log n-\sqrt{\log n}\rfloor)$ randomly chosen rows and group the columns by equality on the other rows. In groups of size at least two, copy by a cyclic permutation. Send singletons to zero in sign coordinates. This affine map satisfies the edge constraints since no coordinate copies itself. There are at most $2^{k-s}$ singletons. Average these maps over the ignored rows. On each prescribed row the normalized error is at most $s/k+2^{k-s}/(2n)$, which tends to zero.

For the other direction take $m=\lceil(1+\eta/4)\log n\rceil$. Choose $n$ sign columns of length $m$ whose distinct normalized inner products have absolute value at most $1-\alpha$ with $\alpha=\alpha_\eta>0$. Greedy selection suffices since each forbidden pair of Hamming balls has size at most $2^{1+m h_2(\alpha/2)}$, with $h_2$ binary entropy. Choose $\alpha$ small. Use the rows $a_1,\ldots,a_m$ and their negatives.

Let $F$ denote the multilinear extension in sign coordinates. Each column of its Jacobian has absolute sum plus the absolute diagonal entry at most one, by interpolation. Put
\[
                Q(s)=\frac1{mn}\sum_{l=1}^m\langle a_l,F(sa_l)\rangle .
\]
Then $|Q'|\le1$ throughout $[-1,1]$. At zero the Jacobian is common to all rows. Pairing with the normalized column Gram matrix bounds each column's contribution before division by $n$ by $\max(1/2,1-\alpha)$. Thus $1-Q'(0)\ge\min(1/2,\alpha)$. For maximum normalized displacement $\delta$ on the list,
$\int_{-1}^1(1-Q'(s))\,ds\le4\delta$.
The nonnegative trigonometric polynomial $\sin^2\theta(1-Q'(\cos\theta))$ has degree at most $d+1$. Each Fourier coefficient is bounded by its mean, at most $4\delta/\pi$ by substitution. Evaluate at $\pi/2$ and sum the $2d+3$ bounds to conclude.
\end{proof}
The obstruction to bounded degree uses only the common derivative at the centre. The unrestricted question asks whether one can force a loss on an interval of fixed length, or by another argument independent of degree.

\section{A tree after the terminals are deleted}

\begin{maintheorem}\label{Cut-Sensitivity:tree}
If $\epsilon_k=o(1/(k2^k))$, including $\epsilon_k=0$, then
\[
                         J_{\epsilon_k}(k)=(1-o(1))\,2^{k-1}.
\]
The lower bound holds with a tree on the hidden vertices and with perturbations confined to that tree.
\end{maintheorem}
The idea is to give each mask its own edge on every arm whose ends disagree. Consecutive prescribed cuts along the arm must be compared using nonnegative weights. Ordering the masks by size permits a common positive shift in the weights, compensated by the change of the path edge.

\begin{proof}\phantomsection\label{Cut-Sensitivity:pf:tree}
Put $D=2^k$ and enumerate all masks $A_0,\ldots,A_{D-1}$ in nondecreasing order of size. Fix a small number $\rho>0$ and put $\lambda=\rho/(kD)$. Make one path from each terminal to a common hidden centre. The path vertices are $v_0,\ldots,v_D$ with $v_0$ the terminal and $v_D$ the centre. All intermediate vertices are private. Edge $v_tv_{t+1}$ has weight $c_t$, where
\[
       c_0=1,\qquad c_t-c_{t-1}=\lambda(2|A_t|-k)\quad(1\le t<D).
\]
Join $v_t$, $1\le t<D$, to terminal $j$ with additional weight
\[
          \lambda\big(1+\ind_{A_t}(j)-\ind_{A_{t-1}}(j)\big).
\]
These weights are nonnegative and sum on an arm to at most $2\rho$. Each path weight is within $\rho$ of one.

On any arm with unlike ends orient the signs so the terminal end is one. Write $A$ for the set of terminals on that side. If there is just one transition, after $v_t$, denote the arm cost by $F_t$. Moving the transition past $v_t$ adds the change in path weight and the signed sum of its additional weights, giving
\[
 F_t-F_{t-1}
 =\lambda\big(|A\triangle A_t|-|A\triangle A_{t-1}|
                                          +2(|A_t|-|A|)\big).
\]
The cumulative last term reaches a minimum on the whole block of size $|A|$. The unique cheapest transition is therefore at the index of $A$, with gap at least $\lambda$. Multiple transitions cost at least $2(1-\rho)$, while a single one costs at most $1+3\rho$. This also proves the gap against all assignments missing the designated edge for $\rho<1/10$.

For a nonconstant complementary pair $\{S,\overline S\}$ let $E_S$ collect one designated edge from each arm. Use the index of $S$ if the terminal belongs to $S$ and that of $\overline S$ otherwise. All these edges are hidden and the groups are pairwise disjoint. Whichever side contains the centre, at least $b_S=\min(|S|,k-|S|)$ arms have unlike ends. If a shore cuts $l$ designated edges, its cost is at least the minimum plus $\lambda(b_S-l)_+$. Indeed with the centre fixed, every unlike arm missing its designated edge can be improved independently.

Choosing the centre on a larger side bounds every minimum by $M=k/2+3k\rho$. Divide all weights by $M$. For the potential in \eqref{Cut-Sensitivity:tv}, choose a uniform threshold. Its expected excess is at most $\epsilon_k$, so the expected count of designated edges crossed is at least $b_S-M\epsilon_k/\lambda$. The second sum in \eqref{Cut-Sensitivity:tv} is also at most $\epsilon_k$. Hence
\[
      \sum_{e\in E_S}p_e\ge
             \frac{1-\rho}{M}\big(b_S-M\epsilon_k/\lambda\big)-\epsilon_k .
\]
When only hidden perturbations are allowed, the proof of \eqref{Cut-Sensitivity:tv} simply restricts the positive parts to hidden edges. Summing over the complementary pairs and using
$\EE\min(X,k-X)\ge k/2-\sqrt k/2$ for $X$ binomial with parameters $k,1/2$ gives the lower bound on taking $\rho\to0$ slowly enough that $kD\epsilon_k/\rho\to0$. The general upper bound follows from the separate minimum shores in Section 1.
\end{proof}

\clearpage
\endgroup
\begingroup
\def\theHsection{XI.\arabic{section}}
\def\theHmaintheorem{XI.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{XI.\arabic{figure}}
\def\theHtable{XI.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{XI.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{XI. Integral capacities in the interior of the terminal cut cone}{chapterXI}
\phantomsection\label{part-Integral-rounding}
\markboth{Eren Ercan}{Part XI}
\begin{center}
{\scshape Part XI}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Integral capacities in the interior of the terminal cut cone\end{minipage}
\end{center}

\definecolor{teal}{HTML}{006A68}
\definecolor{rust}{HTML}{9F411E}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\Tr}{\mathcal T}
\newcommand{\sign}{\operatorname{sgn}}
\newcommand{\pf}[1]{\hyperref[Integral-rounding:#1]{proof}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\N}{\mathbb N}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dep}{\operatorname{depth}}
\newcommand{\diam}{\operatorname{diam}}

\section{Integer tables at positive depth}
A finite undirected graph with $k$ labelled terminals and nonnegative real capacities gives one number for each nontrivial bipartition of its terminals, the minimum capacity separating its two sides. Let $\C\subset\R^N$ be the cone of these tables, $N=2^{k-1}-1$. With a terminal as purifier this is the holographic entropy cone on $k-1$ parties \cite{avis}. Write $\M$ for the additive monoid of tables of graphs with integral capacities. Addition uses disjoint nonterminal sets. Call $x\in(\C\cap\Z^N)\setminus\M$ a hole. Put
\[
 Q=[-1,1]^N,\qquad \dep(x)=\max\{r\ge0:x+rQ\subseteq\C\}\quad(x\in\C).
\]
All norms and distances on tables use the maximum norm. We study four quantities,
\begin{align*}
 H_k&=\sup\{\dep(x):x\text{ is a hole}\},\\
 R_k&=\sup_{x\in\C}\dist(x,\M),\\
 A_k&=\min\{\|a\|:a+(\C\cap\Z^N)\subseteq\M\},\\
 T_k&=\sup_{\substack{x\in\C\cap\Z^N\\ \dep(x)\ge1}}
         \min\{t\in\Z_{\ge1}:j x\in\M\text{ for every integer }j\ge t\}.
\end{align*}
A translate $a$ as in $A_k$ is called a conductor. It necessarily belongs to $\M$. The approximation in $R_k$ permits an arbitrary new graph. Depth measures absolute distance, without fixing the height of the table.

\begin{maintheorem}\label{Integral-rounding:th:main}
For each $L_k=H_k,R_k,A_k,T_k$, writing $b_k=\binom k{\lfloor k/2\rfloor}$, we have
\[
        L_k=2^{\Theta(b_k)},\qquad
        \log_2\log_2 L_k=k-\tfrac12\log_2 k+O(1).
\]
In fact there are integer $x_k$ of norm $2^{O(k)}$ with $x_k+2Q\subseteq\C$ such that
\begin{equation}\label{Integral-rounding:eq:thick}
           \dist(t y,\M)\ge t\qquad
   (y\in x_k+Q,\quad 1\le t\le 2^{c b_k})
\end{equation}
for an absolute $c>0$, all sufficiently large $k$ and all real $t$ in the indicated range.
\end{maintheorem}

Eriksson \cite{erik} obtained the first doubly exponential lower bound on exact mimicking network order. Our lower bound uses the error tolerance in the sharp order construction \hyperref[part-Mimicking]{Part~I} and \hyperref[part-Approximate-Cuts]{Part~II}. The depth condition separates two growth laws. On the entire cone the first successful multiplier of an integer table can have order $2^{2^{\Theta(b_k)}}$ and need not be followed by all larger multipliers \hyperref[part-Cut-Denominators]{Part~VII, Theorems A and B}. At depth one the entire tail begins by $2^{O(b_k)}$, and even the first success can take $2^{\Omega(b_k)}$.

\begin{maintheorem}\label{Integral-rounding:th:state}
In the undirected case there is a conductor of norm at most $C k^3\log^2(2k) R_k$ whose entire translate has the following additional property. For each table $f$ in it and each prime $p$, one pure stabilizer state on $k$ parties has exactly $p^{f(S)}$ equal nonzero reduced eigenvalues on each $S$. Party $i$ uses $f(\{i\})$ systems of dimension $p$. The same conclusions hold for every integer table in $\C$ of depth at least $C k^3\log^2(2k) R_k$.
\end{maintheorem}

The state may depend on the prime. Its local dimensions are minimal by the entropy bound. The assertion gives both representations. The lower bound in Theorem~\ref{Integral-rounding:th:main} concerns the graph requirement.

\begin{maintheorem}\label{Integral-rounding:th:dir}
Theorem~\ref{Integral-rounding:th:main} holds also for all $2^k$ entries of a function on $k$ bits of the form
\begin{equation}\label{Integral-rounding:eq:quad}
       f(x)=\min_{y}\left(a+\sum_i b_i z_i-\sum_{i<j}w_{ij}z_i z_j\right),
        \qquad z=(x,y),\quad w_{ij}\ge0
\end{equation}
with any finite list of hidden bits $y$. In this case $\M$ requires all coefficients integral. Constants and modular terms are included in the coordinates.
\end{maintheorem}

\setcounter{tocdepth}{1}
\begin{center}\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
Independent correction & Lemma~\ref{Integral-rounding:lem:star}. Two stars remove a unit in any specified entry.\\
Rounding and depth & Proposition~\ref{Integral-rounding:prop:radius}. A cube of corrections turns coarse approximation into exact representation.\\
Lower bounds & Lemmas~\ref{Integral-rounding:lem:size} and~\ref{Integral-rounding:lem:stable}. Low total integer cut values limit the order of a realizing graph.\\
All primes & Section~\ref{Integral-rounding:sec:states}. Two successive block lengths realize each residue class.\\
Fixed precision & Proposition~\ref{Integral-rounding:prop:error}. A bound on one common denominator is equivalent to an order bound up to polynomial factors in the indicated parameters.\\
\bottomrule
\end{tabularx}
\end{center}

\section{Changing one entry by one}\label{Integral-rounding:sec:star}
A star with positive integer spokes $b_i$ has table $h_b(U)=\min\{b(U),b(\bar U)\}$, with $b(U)=\sum_{i\in U}b_i$. A tie is useful if it occurs at exactly one bipartition.

\begin{lemma}\label{Integral-rounding:lem:star}
In either model there is an integral table $z$ of norm $O(k^2 2^k)$ with
\[
                           z+(Q\cap\Z^N)\subseteq\M .
\]
The same assertion holds after restriction to any list of distinct coordinates.
\end{lemma}
\begin{proof}\label{argument:Integral-rounding:lem:star}
Fix $S$ of size $s$ with $1\le s<k$, put $r=k-s$ and give all members of $S$ weight $r$. Give $r-1$ opposite terminals weight one and the last weight $sr-r+1$. Both sides weigh $sr$. A proper nonempty subset of the opposite side never has weight divisible by $r$, since the small weights sum to $r-1$ and one may take complements. Thus the only tie is $S\mid\bar S$, also for $r=1$. For a unit vector $e$ on any one spoke,
\begin{equation}\label{Integral-rounding:eq:star}
                  2h_b-h_{b+e}-h_{b-e}=\mathbf1_{S\mid\bar S}.
\end{equation}
Indeed the minimum is linear over the two steps at any integer imbalance of magnitude at least one, and drops by one in one direction at a tie. A zero spoke is allowed. The two tables on opposite sides of this difference are integral graph tables. Take their sum as the center for this coordinate. Two copies of either one give the two endpoints. Add the centers over the coordinates. The norm bound follows from $sr\le k^2/4$. The whole real cube lies in $\C$ by convexity.

For~\eqref{Integral-rounding:eq:quad} use $k+1$ terminals with the last pinned to zero. An edge $w|u-v|=w(u+v-2uv)$ uses integer coefficients. This accounts for the nonempty inputs. To vary the empty entry as well, subtract the corresponding constant from the desired changes in every other entry and use two copies of the preceding cube, then add that constant. Projection preserves the assertion.
\end{proof}

For large cubes we use a more economical construction proved in Section~\ref{Integral-rounding:sec:bigbox}. For each $k$ there is an integer $l_0\le2^{O(k^2)}$, $l_0\ge1$, and an integer center $z_0$ for which
\begin{equation}\label{Integral-rounding:eq:big}
       z_0+(l_0 Q\cap\Z^N)\subseteq\M,\qquad
       \|z_0\|\le C k^2\log^2(2k)\,l_0 .
\end{equation}
Indeed that construction gives a full integer interval independently on every edge group, with side at least $cD/(k^2\log^2(2k))$ and maximum value $D$ of $O(k^2)$ bits. Take a centered subcube, doubling the construction if needed. The preceding pin and constant argument gives~\eqref{Integral-rounding:eq:big} in the directed case. Thus for every integer $l\ge l_0$, adding $\lceil l/l_0\rceil$ copies gives a center $z_l$ of norm at most $2C k^2\log^2(2k)l$ with the same assertion at radius $l$. The coarser bound of Lemma~\ref{Integral-rounding:lem:star} alone suffices for the double logarithms.

\section{The rounding radius and the conductor}\label{Integral-rounding:sec:radius}
\begin{proposition}\label{Integral-rounding:prop:radius}
In both models $H_k\le A_k$, $T_k\le1+A_k$ and
\[
       R_k\le 2^{O(b_k)},\qquad
       A_k\le O(k^2 2^k)\lceil R_k\rceil .
\]
For $\lceil R_k\rceil\ge l_0$ the last factor $O(k^2 2^k)$ may be replaced by $O(k^2\log^2(2k))$.
\end{proposition}
\begin{proof}\label{argument:Integral-rounding:prop:radius}
Choose the least minimizing hidden set for each input. These sets are monotone under inclusion of the inputs, by uncrossing and leastness. Merge hidden vertices with identical membership columns. Each selected optimum survives and each new assignment lifts to an old one. The number of monotone Boolean functions is $2^{(1+o(1))b_k}$ by Kleitman \cite{kor}. Combining parallel weights and rounding all edge weights up therefore increases each minimum by at most $2^{O(b_k)}$. For~\eqref{Integral-rounding:eq:quad} combine like terms after identification, and round coefficients to integers preserving the signs of the quadratic terms. Each assignment changes in absolute value by at most the number of coefficients. This proves the bound on $R_k$.

Put $l=\lceil R_k\rceil$. For $x\in\C\cap\Z^N$ choose $g\in\M$ with $\|x-g\|\le l$, possible by discreteness. A cube of integer corrections of radius $l$ gives
\[
                 x+z_l=g+\big(z_l+x-g\big)\in\M.
\]
Use $l$ copies of Lemma~\ref{Integral-rounding:lem:star} or use~\eqref{Integral-rounding:eq:big}. Finally $x-a\in\C$ for every lattice point $x$ of depth at least $\|a\|$ and every conductor $a$ of that norm. Depth scales linearly. These facts give both remaining bounds.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\fill[teal!8] (0,0)--(5.3,.45)--(5.3,3.45)--cycle;
\draw[teal,thick] (5.3,.45)--(0,0)--(5.3,3.45);
\draw[MidnightBlue,thick,->] (0,0)--(4.05,1.47) node[midway,below=3pt] {$x$};
\fill[rust] (3.68,1.83) circle(2pt) node[above left] {$g$};
\draw[rust,->] (3.68,1.83)--(4.05,1.47);
\fill[MidnightBlue] (4.05,1.47) circle(2pt);
\begin{scope}[shift={(7.45,1.8)}]
\draw[step=.39,gray!50,very thin] (-1.17,-1.17) grid (1.17,1.17);
\draw[teal,thick] (-1.17,-1.17) rectangle (1.17,1.17);
\fill[rust] (0,0) circle(2pt) node[above left] {$z_l$};
\draw[rust,thick,->] (0,0)--(.39,-.39);
\fill[MidnightBlue] (.39,-.39) circle(2pt) node[below right] {$z_l+x-g$};
\end{scope}
\end{tikzpicture}
\caption{An approximation $g$ to $x$ leaves an integer error. The same displacement from the center of the correction cube ends at an integral graph table. Adding that table to $g$ translates $x$ by a fixed vector.}
\end{figure}

\section{Holes throughout a cube of directions}\label{Integral-rounding:sec:lower}
Let $U_k(B)$ be the greatest minimum number of vertices needed for a table in $\M$ of norm at most $B$. In the directed case we count the visible bits, the two pins and the hidden vertices.

\begin{lemma}\label{Integral-rounding:lem:size}
For $B\ge0$, $U_k(B)\le k+2+4NB$.
\end{lemma}
\begin{proof}\label{argument:Integral-rounding:lem:size}
For undirected graphs select a minimum shore at each bipartition. At most $NB$ positive edges in total cross these shores, counting a repeated edge just once. Contract all other positive edges and delete isolated hidden vertices. Distinct terminals cannot merge. Every selected shore survives, giving the bound.

For~\eqref{Integral-rounding:eq:quad} replace $-wuv$ by $wu(1-v)-wu$ and represent unary terms by pinned arcs and a constant. Send an integral maximum flow from the on pin to the off pin with all other vertices free. The residual cut capacity is the original cost minus the global minimum, so each chosen shore has residual capacity at most $2B$. Keep the pins, visible bits and endpoints of every positive arc paid by at least one chosen shore. This uses at most $k+2+4NB$ vertices. An unpaid positive arc is an implication. For every directed path of unpaid implications between kept vertices insert its implication once at cost $\lfloor2B\rfloor+1$. Keep the paid arcs with their residual capacities. The chosen shores survive. A competing assignment of no larger cost obeys every inserted implication, and extends by closing its ones under reachability along unpaid arcs. No kept zero is reached, so the extension has the same cost. Add back the integral minimum.
\end{proof}

\begin{lemma}\label{Integral-rounding:lem:stable}
For each model and all sufficiently large $k$ there are $h\in\C\cap\Z^N$, $\|h\|\le2^{C_0 k}$ and $\eta\ge2^{-C_0 k}$ such that every real representation of a table within $\eta$ of $h$ needs at least $2^{c_0 b_k}$ vertices. The constants are absolute.
\end{lemma}
\begin{proof}\label{argument:Integral-rounding:lem:stable}
We specify the input from the robust mimicking theorem since an exact order lower bound alone would not suffice. Use the middle-layer table of \hyperref[part-Mimicking]{Part~I, Sections 4--6} before rescaling to an unweighted input. It has $d=\Theta(b_k)$ positions, mass $64$ at a port and integral entries of $O(k)$ bits. The same assertions hold after the two-pin conversion there. A bounded change in $k$ changes $b_k$ by a bounded factor.

The proof of \hyperref[Approximate-Cuts:approx]{Part~II, Theorem B, Section 7} applies the quantitative common-cut theorem \hyperref[Approximate-Cuts:stable]{Part~II, Theorem 2.1} on the split slice. That theorem allows arbitrary submodular quadratics on the slice. To see the additive tolerance explicitly, each normalized test there uses differences of table entries and sums over at most polynomially many tags and sites, with division by the fixed mass. An additive perturbation $\eta$ thus changes the tests by $d^{O(1)}\eta$. The stability constant is polynomial in the number of positions and the alphabet is bounded. A union bound in each coupling gives a row law invariant within $d^{O(1)}\eta$ in total variation under the designated bit flip and each of a bounded set of matching permutations. The dummy mass is at most the same error. These are the estimates of the cited proof before converting from relative error.

For clarity, the matching graph is connected, so conjugating the flip by at most $d-1$ successive matchings moves it to any position. Each translation is a product of $O(d^2)$ generators. Average over all translations. For $\eta=2^{-C_0 k}$ with $C_0$ sufficiently large, the law is within $o(1)$ of the uniform law on the $2^d$ words. Each real vertex carries at most one word at the chosen port, so the support requires $(1-o(1))2^d$ real vertices. This uses only the tested slice and applies before the two-pin conversion to~\eqref{Integral-rounding:eq:quad} as well. Padding by unused terminals preserves the estimates by fixing them. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{Integral-rounding:th:main} and~\ref{Integral-rounding:th:dir}]\label{Integral-rounding:pf:main}\label{argument:Integral-rounding:th:dir}
Take $h,\eta$ from Lemma~\ref{Integral-rounding:lem:stable} with $\eta\le1$, and $z$ from Lemma~\ref{Integral-rounding:lem:star}. Set
\[
             D=\left\lceil\frac{2\|z\|+3}{\eta}\right\rceil,
             \qquad x_k=Dh+2z.
\]
Then $\|x_k\|\le2^{O(k)}$ and $x_k+2Q\subseteq\C$. If $\|g-ty\|<t$ for $g\in\M$, $y\in x_k+Q$ and $t\ge1$, then
\[
              \left\|\frac{g}{tD}-h\right\|
              \le\frac{2+2\|z\|}{D}<\eta .
\]
On the other hand $\|g\|\le t\,2^{O(k)}$. By Lemma~\ref{Integral-rounding:lem:size} the scaled graph can be chosen with at most $t\,2^{O(k)}$ vertices. This contradicts Lemma~\ref{Integral-rounding:lem:stable} when $t\le2^{c b_k}$ for sufficiently small absolute $c>0$. This proves~\eqref{Integral-rounding:eq:thick}.

At the largest integer $t$ in this range the point $t x_k$ has depth at least $2t$ and distance at least $t$ from $\M$. All earlier positive integer multiples of $x_k$ fail too. Proposition~\ref{Integral-rounding:prop:radius} supplies the upper bounds and $A_k\ge H_k$. Stirling's formula gives the double logarithm.
\end{proof}

\section{Exact states in every prime dimension}\label{Integral-rounding:sec:states}
\begin{proof}[Proof of Theorem~\ref{Integral-rounding:th:state}]\label{Integral-rounding:pf:state}
Choose the conductor $a$ from Proposition~\ref{Integral-rounding:prop:radius} using~\eqref{Integral-rounding:eq:big}. This is possible for all large $k$ by the lower bound for $R_k$. Use $z$ from Lemma~\ref{Integral-rounding:lem:star} to put
\[
                      a'=k a+2k(k+1)z.
\]
For $u\in\C\cap\Z^N$ choose an integer vector $v$ with $\|v\|\le k$ and $v\equiv u\bmod k$. Since $kz\pm v\in\M$ by addition of $k$ copies of the integer cube, we can write
\begin{align*}
         a'+u&=k g+(k+1)h,\qquad h=kz+v,\\
         g&=a+\frac{u+(k+1)(kz-v)}k .
\end{align*}
Indeed the fraction is integral by the congruence, and it is in $\C$ by $kz-v\in\M$. Thus both $g,h$ are integral graph tables. The extra term in $a'$ has norm $2^{O(k)}$, absorbed by $R_k$.

For an integral graph table $g$, the finite-field construction below gives a pure stabilizer state with flat reduced ranks $q^{g(S)}$ and local dimensions $q^{g(\{i\})}$ for each prime power $q>2^{k-1}$. Attach $g(\{i\})$ pendant unit edges at each terminal, treating its previous position as internal. Correcting a misplaced set of old terminals by symmetric difference with singleton minimum shores costs at most their pendant penalty. In the intersection graph of unit edges the cut values are therefore maximum numbers of vertex-disjoint paths between the two sets of pendant ports, by the edge version of Menger's theorem. Truncate any intermediate visits to ports.

Take a symmetric matrix supported on this intersection graph with loops, and eliminate its internal block by Schur complement. Each cross minor of the resulting port matrix, multiplied by the internal determinant, is a bordered minor. A determinant term gives disjoint paths between its two lists of distinct ports, giving the upper rank bound. For the reverse inequality choose a maximum path family per partition. The corresponding bordered determinant is nonzero as a polynomial, by assigning ones to the path edges and loops of unused internal vertices, zero elsewhere. Its term is forced along each path. The internal determinant has the identity witness. Parameterizing by the rank-one matrices $e_i e_i^\top$ and $(e_i+e_j)(e_i+e_j)^\top$ on edges spans all supported symmetric matrices. Every minor is affine in each parameter. The product of the chosen determinants is nonzero with degree in each parameter at most $2^{k-1}$. Thus it is nonzero somewhere over the indicated field.

The Schur complement $K$ gives the uniform superposition of port strings with phase $\chi(\sum_{i<j}K_{ij}x_i x_j)$ for a nontrivial additive character $\chi$. Translation changes the phase by a character times a scalar, giving a stabilizer state. Orthogonality of the characters shows that a cut of matrix rank $r$ gives $q^r$ equal nonzero reduced eigenvalues. Expanding field coordinates in a prime-field basis gives the corresponding prime-level systems.

Apply this with $q=p^k$ to $g$ and with $q=p^{k+1}$ to $h$. The tensor product has precisely the desired exponents, for every prime $p$, without scaling the requested table. Finally depth at least $\|a'\|$ implies membership in $a'+(\C\cap\Z^N)$.
\end{proof}

\section{The denominator at fixed accuracy}\label{Integral-rounding:sec:precision}
Use the undirected model. Write $V_\epsilon(k)$ for the worst minimum order at additive error $\epsilon$ on tables of norm at most one. Let $D_\epsilon(k)$ be the least positive integer $D$ such that every such table is within $\epsilon$ of $\M/D$. The same denominator must work for all the targets. Let $D_\epsilon^{\rm st}(k)$ require in addition that the numerator table admit the states of Theorem~\ref{Integral-rounding:th:state} at every prime.

\begin{proposition}\label{Integral-rounding:prop:error}
For $0<\epsilon\le1$,
\[
 \frac{V_\epsilon(k)-k-2}{8N}\ \le\ D_\epsilon(k)
 \ \le\ D_\epsilon^{\rm st}(k)
 \ \le\ k\left\lceil\frac{2 V_{\epsilon/2}(k)^2}{\epsilon}\right\rceil .
\]
At some fixed positive error the denominator is at least $2^{2^{c k}}$ for all large $k$ and some $c>0$ if and only if randomized sketches of a single requested terminal cut require $2^{\Omega(k)}$ bits at some fixed positive error and success probability $2/3$. The criterion is unchanged if the denominator may depend on the target, or if one requires the stated stabilizer realizations.
\end{proposition}
\begin{proof}\label{argument:Integral-rounding:prop:error}
Each numerator has norm at most $2D$, even when each target can use its own denominator at most $D$. Apply Lemma~\ref{Integral-rounding:lem:size} and divide the capacities back. Conversely take a real graph of order at most $V_{\epsilon/2}(k)$ within $\epsilon/2$ and combine parallel edges. Multiply by the integer inside the last bound, round up and divide back. The change per shore is at most $\epsilon/2$. Multiplying numerator and denominator by $k$ gives the state assertion by the field construction above. For the equivalence, the additive order is at least the additive hidden treewidth and at most the relative order on this unit section. Apply \hyperref[Cut-Sketches:equiv]{Part~VI, Theorem A}, which equates the respective lower bounds with the one-query lower bound, allowing changes of the fixed error.
\end{proof}

In particular the large absolute radius in Theorem~\ref{Integral-rounding:th:main} does not by itself settle this fixed-error condition. The ratio of the guaranteed error to the norm in~\eqref{Integral-rounding:eq:thick} can be exponentially small.

\section{One translation for every lattice point of a box}
Write $C$ for the unbounded undirected cut cone, $Q=[-1,1]^N$, $N=2^{k-1}-1$. Let $L_k$ be the largest side of a coordinate cube in $C\cap[0,1]^N$. Require each lattice point of a cube with an integral lower corner and integer side $s$ to have an integral network. We may additionally require for each prime $p$ one pure stabilizer state with flat reduced ranks $p^{f(S)}$ at all the cuts, using $f(\{i\})$ prime-level systems at party $i$. Realizations can vary with the lattice point. Denote the smallest possible maximum entry in the cube by $B_k(s)$, with either convention.

\begin{theorem}\label{Integral-rounding:boxes} If $a'$ is the joint conductor from Theorem~\ref{Integral-rounding:th:state}, then for every positive integer $s$,
\[
 \frac{s}{L_k}\ \le B_k(s)\ \le\
          \frac{s+1}{L_k}+\|a'\| .
\]
In particular the large-side limit of $B_k(s)/s$ is exactly $1/L_k$ in both models. The ratio to $s/L_k$ tends to one also for varying $k$ if $s\to\infty$ and $s/(L_k\|a'\|)\to\infty$.

\end{theorem}
\begin{proof}\phantomsection\label{Integral-rounding:pf:boxes} The lattice contains every corner, so the entire real cube belongs to $C$ by convexity. Rescale by its maximum. Conversely scale a maximizing real cube by $(s+1)/L_k$, round its lower corner up in each coordinate and retain a cube of side $s$ there. Translate by $a'$. The translate is coordinatewise nonnegative and works simultaneously for all lattice points. Compactness of the section gives the maximum. \end{proof}

The argument also works for unequal integer side lengths by expanding each requested side by one on the real side. Thus the unrestricted common-side problem survives even if the competitors have to carry exact qubit states at every lattice point. The same translation works at every lattice point. The realizing networks can vary. 

\section{Fixed error at every real scale in a long interval}
Let $\mathcal H_k=C\cap[0,1]^N$, and let $\mathcal M$ be the integral graph monoid. For $c,\gamma>0$ put $P_k=2^{2^{ck}}$. Consider the following family of integer inputs, given with a public common scale $B=B(k)$,
\[
 \begin{split}
 \mathcal P_k(B)=\{x\in C\cap\mathbb Z^N:\ 
 &\|x\|\le B,\quad x+Q\subset C,\\
 &\operatorname{dist}(t x,\mathcal M)\ge\gamma tB
                   \text{ for every real }1\le t\le P_k\}.
 \end{split}
\]
The normalized input is $x/B$. All claims below use positive absolute constants, allowed to change between lines, and all sufficiently large sizes. No efficient algorithm for choosing the hard tables is required.

\begin{theorem}\label{Integral-rounding:holes} The following are equivalent.
\begin{enumerate}

\item At some fixed positive error a single randomized query on $\mathcal H_k$ with success probability $2/3$ requires exponentially many bits.
\item For some $c,\gamma>0$ and integer $B(k)\le 2^{O(k)}$, the family $\mathcal P_k(B)$ is nonempty.
\item With the same size convention, for some constants the restricted one-query problem on $\mathcal P_k(B)$ itself requires exponentially many bits at a fixed positive error.
\item For some absolute $A,b>0$, $D(\lceil A\log_2 n\rceil,n)\ge b$ for the unrestricted displacement of \hyperref[Cut-Sensitivity:cube]{Part~X, Theorem~C}, at every sufficiently large $n$.

\end{enumerate}
The analogous equivalences hold along subsequences. The condition in line 2 excludes approximation over an interval of real scales, including all positive integer denominators in that interval.

\end{theorem}
\begin{proof}\phantomsection\label{Integral-rounding:pf:holes} The equivalence of (1) and (4) is \hyperref[Cut-Sensitivity:cube]{Part~X, Theorem~C}. Line 3 implies line 1. Given line 2, put $D=\lfloor P_k\rfloor$. For large $k$ we have $1\le D/B\le P_k$. Apply the defining inequality at $t=D/B$. This already obstructs that denominator. In fact for every integer $1\le d\le D$ there is a multiple $d'$ of $d$ in $[B,BP_k]$. Use $d'=d$ for $d\ge B$, and otherwise $d'=d\lceil B/d\rceil$. An approximation of $x/B$ by $g/d$ with error below $\gamma$ would give one with denominator $d'$ by addition, which is impossible at $t=d'/B$. Hence the least common denominator at error $\gamma/2$ exceeds $D$. Apply Proposition~\ref{Integral-rounding:prop:error}.

Suppose line 1 holds. By \hyperref[Cut-Sketches:equiv]{Part~VI, Theorem~A}, there are $h\in\mathcal H_k$ and constants $\alpha,\eta>0$ such that every graph approximating $h$ within $\eta$ needs at least $2^{2^{\alpha k}}$ vertices. Take $0<\eta<1$. Write $z$ for the integer center from Lemma~\ref{Integral-rounding:lem:star}. Choose a positive constant $\delta<\eta/16$ and an integer $D$ with
\[
            \frac{2\|z\|+1}{D}<\eta/16,\qquad
            k\le D\le 2^{O(k)}.
\]
For every $y\in\mathcal H_k$ form
\[
       x(y)=\lfloor D(h+\delta y)\rceil+2z,\qquad B=2D
\]
with coordinatewise nearest integer rounding. The rounding error belongs to $Q/2$ and $2z+2Q\subset C$. Hence $x(y)+Q\subset C$, $\|x(y)\|\le B$, and $\|x(y)/D-h\|<\eta/8$. For $c<\alpha$ and $t\le P_k$, an approximation to $t x(y)$ by $g\in\mathcal M$ of error below $(\eta/8)tB$ would imply
\[
             \|g/(tD)-h\|<3\eta/8,\qquad \|g\|\le 3tD.
\]
The order bound of Lemma~\ref{Integral-rounding:lem:size} gives at most $k+2+12NtD<2^{2^{\alpha k}}$ vertices for large $k$. This proves line 2 simultaneously for the entire family.

To recover a query on $y$ from one on $x(y)/B$, double the answer, subtract the known entry of $h$ and $2z/D$, and divide by $\delta$. An absolute error $e$ becomes at most $2e/\delta+1/(2D\delta)$. One may fix the rounded offset to any prescribed accuracy in the public description of the protocol. In the communication model the encoder can have a finite lookup rule on a sufficiently fine input net, or use rational approximations to $h$ within $1/(8D)$ before rounding. This changes the first rounding bound to $5/(8D)$ in normalized units at scale $D$ and still leaves depth at least one. At sufficiently small constant $e$, line 1 therefore yields line 3. \end{proof}

For sign coordinates the admissible maps in line 4 are $F:\{-1,1\}^n\to[-1,1]^n$ with $\|F(u)-F(v)\|_1+|F_i(u)-F_i(v)|\le2$ on direction-$i$ edges. The displacement divides the maximum listed $\ell_1$ error by $2n$, minimizes over these maps and maximizes over the list. The cube of holes in~\eqref{Integral-rounding:eq:thick} gives distance comparable to $t$, where line 2 asks for distance comparable to $tB$. This is the precise relative loss.

\section{The lattice cube used in rounding}\label{Integral-rounding:sec:bigbox}
We prove~\eqref{Integral-rounding:eq:big} directly for undirected cuts. The construction uses one edge group for each complementary pair. Scaling and forcing all optimal shores to be unique will give a full integer interval on each group.

Fix a pivot $p$. In $0<g_i<1$, $0<t<k$ put $b=g+t e_p$. For each nonconstant complementary pair choose one sign vector $x$ and cut the box by the plane $\phi_x=\langle b,x\rangle=0$. These planes are distinct. Make a vertex per full-dimensional chamber and join two for each common interior facet $F$. Take a nonnegative Lipschitz function $\psi$ vanishing on every lower face $g_i=0$ and an integrable $P\ge0$ satisfying
\[
       P b_i\ge \partial_{g_i}\psi\quad\text{a.e.},\qquad
       a_F=\frac1{\sqrt{k+1}}\int_F\psi\dd\sigma .
\]
Give the facet edge capacity $(k-\theta_F)a_F$ with $0\le\theta_F\le2$. Join terminal $i$ to chamber $C$ with capacity
\[
       \int_C(Pb_i-\partial_{g_i}\psi)\dd g\dd t+
               \int_{\partial C\cap\{g_i=1\}}\psi\dd\sigma .
\]
These weights are nonnegative and sum at $i$ to $\int P b_i$. Integrals without domains use the whole parameter box.

\begin{lemma}\label{Integral-rounding:lem:chamber}
For terminal signs $y$ the choice $s=\operatorname{sign}\phi_y$ of chamber signs minimizes throughout, and
\begin{equation}\label{Integral-rounding:eq:chamber}
 h(y)=\frac12\int P\left(\sum_i b_i-|\phi_y|\right)
                     -\sum_{F\subseteq\{\phi_y=0\}}\theta_Fa_F .
\end{equation}
\end{lemma}
\begin{proof}\label{argument:Integral-rounding:lem:chamber}
For arbitrary chamber signs $s$ write $\Delta_F s$ for the jump towards increasing $\phi_x$, where $x$ defines $F$. Integrating by parts chamber by chamber, the sum of the terminal edge capacities times their endpoint sign products equals
\[
                  \int P\phi_y s+\sum_F a_F\langle x,y\rangle\Delta_F s .
\]
The $g$ part of the unit normal is $x/\sqrt{k+1}$. Upper boundary terms cancel, lower terms vanish, and $t$ faces have zero $g$-normal. The terminal cost is half the total terminal weight minus half this expression. Add the hidden cost $\frac12\sum_F(k-\theta_F)a_F|\Delta_F s|$. The integral is at most $\int P|\phi_y|$. When $x\ne\pm y$ the hidden cost covers the jump term because $|\langle x,y\rangle|\le k-2$. On its own facets the designated pair can save at most $\theta_Fa_F$ each. The stated signs attain every bound at once.
\end{proof}

\subsection*{Choice of the density}
In the chamber count below $N=2^{k-1}-1$. Use one copy for each pivot, sharing just the terminals. Put
\[
 S=\sum_i g_i,\quad m_0=\min_i g_i,\quad d=\lceil\log(2k)\rceil+4,\quad
 f(g)=\prod_{i=1}^k d g_i^{d-1}.
\]
For the full cube take
\[
            \psi(g,t)=\frac{f(g)}{1+|t-S|},\qquad P=d\psi/m_0^2 .
\]
The derivative bound follows from $\partial_{g_i}\psi\le d\psi/g_i$. Under $f$, $\Pr(m_0<z)\le k z^d$. Integrating the bound $\min(1,ku^{-d/2})$ for $\Pr(m_0^{-2}>u)$ above one with the split at $k^{2/d}$ gives $\mathbb E m_0^{-2}=O(1)$. The $t$ integral of $(1+|t-S|)^{-1}$ is at most $2\log(1+k)$. Hence the total terminal weight over all copies is $O(k^2\log^2(2k))$.

For fixed $y$ let $s_+,s_-$ be the two sums of spokes $g_i$ by sign. Almost surely they differ. Each pivot on the smaller side gives one tie at $t=|s_+-s_-|$. The area element of this graph is $\sqrt{k+1}\dd g$, cancelling the normal factor. Other planes meet it in surface measure zero. If the smaller side contains $r$ sites, its weight is at most $r$. Summing over pivots therefore gives facet mass at least
\[
             \int\frac{r f(g)}{1+2\min(s_+,s_-)}\dd g\ge\frac13 .
\]
Varying $\theta_F$ from zero to at most one gives a common width $1/3$ before normalization, independently at each mask. Each edge retains at least $(k-1)/k$ of its upper weight. The top corner is symmetric by summation over pivots. There are at most $\sum_{i=0}^{k+1}\binom Ni$ chambers per copy, by adding planes one at a time and counting the chambers on the new plane. This proves the cube construction.

\subsection{Integer capacities}\label{Integral-rounding:sec:integer}
One can realize every lattice point of a cube with side at least $cD/(k^2\log^2(2k))$ before normalization with an integer divisor $D$ of $O(k^2)$ bits. Let $E,J$ count the possible edges and chambers. For each chamber choose an integer spoke vector $w$ with entries at most $W=k^k$ and signed margins at least one for every terminal pattern in its prescribed direction. Indeed rescale an interior point to make these inequalities feasible over nonnegative reals. Take a vertex of this pointed polyhedron and clear its determinant. Cramer's rule and the determinant bound for matrices with entries of modulus at most one suffice.

Multiply weights by $B=2^{k^2}(1+E+kJ(2E+1)W)$. Round terminal incidences up and allow integers from $\lceil B(k-1)a_F\rceil$ to $\lceil Bka_F\rceil$ on each facet edge. Any such graph differs from a scaled allowed graph by at most one per edge. The chosen shore can therefore lose at most $2E$ against a competitor. Add $(2E+1)w_i$ to each corresponding terminal incidence at each chamber. Every flipped chamber then costs at least $2E+1$ extra, making the chosen assignment unique. Each coordinate retains at least $B/3-E\ge B/4$ unit decreases for large $k$. The summed terminal weight is $O(Bk^2\log^2(2k))$. Sum over terminal permutations for a symmetric top and take $D$ to be the resulting total terminal weight. Integer intervals add without gaps and $\log D=O(k^2)$.

Take an integer center and radius $l_0$ inside the resulting cube, reducing the side by at most two. This gives~\eqref{Integral-rounding:eq:big} for all large $k$. For the finitely many smaller values increase the absolute constant and use Lemma~\ref{Integral-rounding:lem:star}. For the directed model apply the pinning and constant adjustment following that lemma.

\section{Exact linear ranks over every field without rescaling}

The field size needed for a single network and the field size needed well inside the cone are different questions. We now remove the field size restriction in the interior. In the directed model write $S=[k]$ and define
\[
   (\mathcal N f)(X)=f(X)-f(\varnothing)-
        \sum_{i\in X}\big(f(S)-f(S\setminus\{i\})\big).
\]
This is a linear operator on tables. Submodularity makes $\mathcal N f$ increasing, since the deleted increments are the smallest ones. A linear rank table over a field $K$ has the form $X\mapsto\dim_K\sum_{i\in X} V_i$ for subspaces in one finite-dimensional vector space.

\begin{theorem}\label{Integral-rounding:everyfield}
For all sufficiently large $k$ the directed cone has a conductor $a'$ with
\[
                 \|a'\|\le C k^3\log^2(2k) R_k
\]
such that $\mathcal N f$ is a linear rank table over every field for every $f\in a'+(\C\cap\Z^{2^k})$. Both conclusions, integral representation and simultaneous linear ranks, hold for every integer table in the cone of depth at least the displayed bound. If $f$ is increasing and $f(\varnothing)=0$ then $f$ itself is a linear rank table over every field.
\end{theorem}
\begin{proof}\phantomsection\label{Integral-rounding:pf:everyfield}
First let $g\in\M$. Write $h=\mathcal N g$ and $b_i=h(\{i\})$. Construct a network with two pins for $h$ using the integral coefficients and the integer affine correction. Since $h$ is increasing, fixing only the requested terminals to the source side preserves the minimum for each request. Take an integral maximum flow for the empty request. For any source shore the outgoing residual capacity equals its capacity minus the flow value. This removes the constant since $h(\varnothing)=0$. The vertices reachable from the source in the residual network form a zero-capacity shore avoiding the sink, so the source can be left free by adjoining this shore whenever needed.

Add $b_i$ unit input arcs from a new source terminal to each old terminal $i$. The new minimum for $X$ is still $h(X)$ since
\[
               h(X)=\min_J\left(h(J)+\sum_{i\in X\setminus J}b_i\right).
\]
The lower bound uses the singleton increment bound and equality follows at $J=X$. Expand the remaining integral arcs into unit arcs. In the directed line graph the maximum number of vertex-disjoint paths from the input blocks of $X$ to the set $T$ of arcs entering the sink is $h(X)$ by integral max-flow. Make the targets absorbing.

Put $B=I-H$ where $H$ has an independent variable for each permitted transition and zeros elsewhere, discarding loops. For starts $A$ and targets $D\subseteq T$ of equal size the minor of $B^{-1}$ on $A,D$ equals
$\pm\det B[D^c,A^c]/\det B$. A determinant term of the numerator supplies disjoint paths from $A$ to $D$, possibly also cycles, with trivial paths at common endpoints. Conversely a linkage, with all unused vertices fixed, contributes a monomial whose coefficient is $\pm1$ in every characteristic. The variables identify all the nondiagonal choices uniquely. Thus larger minors vanish identically. Choose one maximum linkage for each nonempty $X$ and multiply the corresponding numerators and $\det B$. The product is nonzero and has individual degrees at most $2^k$. Over every field with more than $2^k$ elements it admits a nonvanishing evaluation by univariate interpolation successively. Taking row spans for the input blocks of $B^{-1}[*,T]$ realizes $h$.

Now let $d=k+1$ and use Proposition~\ref{Integral-rounding:prop:radius} and the integer star cube of Lemma~\ref{Integral-rounding:lem:star} in the directed cone. With that conductor $a$ and cube center $z$ put
\[
                      a'=d a+2d(d+1)z .
\]
For $u\in\C\cap\Z^{2^k}$ choose $v\equiv u\bmod d$ with $\|v\|\le d$. Then $dz\pm v\in\M$ and
\[
     a'+u=d g+(d+1)h',\quad
     g=a+\frac{u+(d+1)(dz-v)}{d}\in\M,\quad h'=dz+v\in\M .
\]
Indeed the fraction is an integer point of the cone. For any finite field $K$ realize $\mathcal N g$ over its extension of degree $d$ and $\mathcal N h'$ over its extension of degree $d+1$. Restricting scalars to $K$ and taking direct sums gives $\mathcal N(a'+u)$ exactly. For infinite fields the large-field argument applies directly. The norm estimate follows as in Theorem~\ref{Integral-rounding:th:state}, using $\|z\|=2^{O(k)}$. The depth condition permits subtraction of $a'$. For increasing normalized $f$ the deleted increments are nonnegative integers. Add mutually independent private subspaces of those dimensions to recover $f$.
\end{proof}

\begin{corollary}\label{Integral-rounding:alphabet}
Fix any integer $m\ge2$. Every increasing normalized $f$ in the directed translate of Theorem~\ref{Integral-rounding:everyfield} is an exact classical entropy table in base $m$. Each marginal is uniform on $m^{f(X)}$ words. A purification on one extra party gives flat reduced spectra on all subsets and uses the smallest possible local dimensions. The undirected translate of Theorem~\ref{Integral-rounding:th:state} likewise gives a pure state with reduced ranks $m^{f(X)}$ and flat spectra on the original sites. The translates work for all $m$ at once.
\end{corollary}
\begin{proof}\phantomsection\label{Integral-rounding:pf:alphabet}
For prime $p$, evaluate a uniform linear functional on bases of the representing subspaces. Every marginal is uniform on its linear image, of cardinality $p^{f(X)}$. Take independent products for the prime factors of $m$, counted with multiplicity. For purification superpose all complete words with equal amplitudes and put a distinct orthogonal label for each word at the extra party. The traced law gives the required ranks, and complementary spectra agree. Each local dimension attains its entropy lower bound, including $m^{f(S)}$ at the extra party. For the undirected statement tensor the pure states of Theorem~\ref{Integral-rounding:th:state} over the prime factors.
\end{proof}
\begin{corollary}[Sharp onset of simultaneous realization]\label{Integral-rounding:jointtail}
In either model restrict the integer inputs to depth at least one. Require at scale $j$ an integral network and also the following realizations at that same scale.
\begin{itemize}
\item In the directed case require linear ranks over all fields and uniform classical marginal laws in every integer base for $j\mathcal N f$.
\item In the undirected case require flat pure-state spectra in every integer base for $jf$, with stabilizer states for primes.
\end{itemize}
The worst first such $j$ and the worst onset of an uninterrupted tail both have order $2^{\Theta(b_k)}$. At any depth $r>0$ the tail starts by
\[
            \max\{1,\lceil C k^3\log^2(2k)R_k/r\rceil\}.
\]
\end{corollary}
\begin{proof}\phantomsection\label{Integral-rounding:pf:jointtail}
Depth is homogeneous. Apply Theorems~\ref{Integral-rounding:th:state} and~\ref{Integral-rounding:everyfield}. The proof of Corollary~\ref{Integral-rounding:alphabet} applies directly to the subspaces representing $j\mathcal N f$. For the lower bounds take $x_k$ in~\eqref{Integral-rounding:eq:thick} and use the graph requirement alone. More precisely the lower bound holds throughout the lattice cube $x_k+Q$.
\end{proof}

\begin{research}\label{question-3}
Is there a fixed $\epsilon>0$ with $\log\log M_\epsilon(k)=\Omega(k)$? By the displacement and rounding criteria, one may instead seek $O(\log n)$ prescribed vertices forcing normalized displacement bounded away from zero, or holes of constant relative size throughout a doubly exponential interval of integral scales.
\end{research}

\clearpage
\endgroup
\begingroup
\def\theHsection{XII.\arabic{section}}
\def\theHmaintheorem{XII.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{XII.\arabic{figure}}
\def\theHtable{XII.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{XII.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{XII. Universality near a uniform star}{chapterXII}
\phantomsection\label{part-Star-faces}
\markboth{Eren Ercan}{Part XII}
\begin{center}
{\scshape Part XII}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Universality near a uniform star\end{minipage}
\end{center}

\noindent The numbers of facets through the uniform star and edges out of it have the same growth rates as the total numbers of facets and vertices of the normalized cone. Theorems~\ref{Star-faces:incident} and~\ref{Star-faces:directions} prove this with only a bounded number of middle layers free. We begin with a construction that recovers an entire smaller cone by restriction. Section~4 replaces that restriction by tests on two address levels. Section~5 considers the different problem of observing one layer and leaving the others unknown.

\section{An exposed face with almost every entry prescribed}

Write $U_k$ for the undirected cut cone on $k$ terminals including the purifier and $D_n$ for the directed cone on $n$ bits. A star with edge weights one gives
\[
                         s(S)=\min(|S|,k-|S|).
\]
With singleton values one, every undirected cut table is bounded above by $s$, by subadditivity and symmetry. We prescribe equality in almost every one of these bounds. The exceptions can be chosen independently of the problem to be encoded.

\begin{maintheorem}\label{Star-faces:main}
Fix $0<\alpha<1/2$ and $\delta>0$. For all sufficiently large even $k$ there is a set $\mathcal E$ of at most $2^{\delta k}$ masks, each with both shores larger than $\alpha k$, such that
\[
     F=\{h\in U_k:\ h(S)=c\,s(S)\text{ for } S\notin\mathcal E
                             \text{ and some }c\ge0\}
\]
is an exposed face of $U_k$. The following assertions hold.
\begin{enumerate}
\item A coordinate restriction followed by quotienting out affine functions maps $F$ onto $D_n$ modulo affine functions for $n=\Omega_{\alpha,\delta}(k)$. In particular $F$ has at least $2^{2^{2^{\Omega_{\alpha,\delta}(k)}}}$ extreme rays and the same lower bound holds for its number of facets. Its linear extension complexity is at least $2^{2^{\Omega_{\alpha,\delta}(k)}}$.
\item Every nonempty bounded rational polytope of description length $s_0$ is affinely isomorphic to an affine section of the base $c=1$ for some $k=O_{\alpha,\delta}(\log(s_0+2))$. The same holds for the convex hulls of satisfying assignments in \hyperref[Cut-Facets:universal]{Part~IV, Theorem~\ref*{Cut-Facets:universal}}.
\item On integer points of these faces every nonempty additive subset of the positive integers occurs as the set of scales admitting integral edge weights.
\end{enumerate}
In the first assertion the extreme rays are extreme in the full cone. Some such ray requires hidden treewidth at least $2^{2^{\Omega_{\alpha,\delta}(k)}}$.
\end{maintheorem}

\begin{maintheorem}\label{Star-faces:hard}
On fully listed symmetric submodular integer tables satisfying the prescribed equalities off $\mathcal E$, real recognition is EXPTIME-complete, integral recognition with binary entries is NEXPTIME-complete and integral recognition with unary entries is NP-complete. In the last two statements a polynomial-size half-integral network can be given. Validity on $F$ is EXPTIME-complete even for balanced unit signs. The hard inequalities are either valid on the whole cone or false already on $F$.
\end{maintheorem}

\section{Two sets of terminals}

Let $V$ have size $n$ and let $A,C$ be disjoint sets of $m$ terminals each, also disjoint from $V$. Put $k=n+2m$. Fix a positive integer $B$ and an even multiple $w$ of $B$ with $w\ge 2B$ and $mw\ge(n+2)B$. Write $X=S\cap V$, $J=S\setminus V$ and $d=|J\mathbin{\triangle} A|$. For $|f(X)|<B$ on $V$, define $G_f(S)$ as the minimum of the following four quantities.
\begin{align}
  2B|X|+w|J|,\qquad &2B(n-|X|)+w(2m-|J|),\nonumber\\
  mw-B+wd+f(X),\qquad &mw-B+w(2m-d)+f(V\setminus X).
  \label{Star-faces:four}
\end{align}
The minimum in the first line gives a weighted star. The second line can improve it only when the two sets $A,C$ are almost separated.

\begin{lemma}\label{Star-faces:transfer}
For $|S|\le m-1$ the first term is minimal. For $J=A$ the value is $mw-B+f(X)$. The map $f\mapsto G_f$ is affine on the indicated open cube. Submodularity of $f$ implies submodularity of $G_f$.

A representation of $G_f$ gives a directed one of $f$ with no increase of hidden treewidth or hidden component size. If $f$ has a directed representation of coefficient norm at most $B/1000$, then $G_f$ has an undirected one. The assertions preserve integrality and commute with common positive integer scaling of all data.
\end{lemma}
\begin{proof}\phantomsection\label{Star-faces:pf:transfer}
For a small set the first value is at most $(m-1)w$, whereas each value in the second line exceeds $mw-2B$. The second value on the first line is at least $(m+1)w$. At $J=A$ the third term is strictly below $mw$ and the other three are at least $mw$. Each comparison between the two lines is fixed because the first line uses even multiples of $B$, the second odd multiples perturbed by less than $B$. The last two entries have fixed order unless $d=m$. There they exceed $2mw-2B$, whereas the first line has minimum at most $mw+nB$. This proves affinity.

Use the table $F_B$ of \hyperref[Mimicking:pins]{Part~I, Lemma~6.1} on $V$ and two vertices $p,q$. Add an undirected edge of weight $mw-(n+2)B$ between $p,q$. Join each terminal of $A$ to $p$ and each of $C$ to $q$ with weight $w$. Minimize over $p,q$. Equal bits give the first line of \eqref{Star-faces:four}. Opposite bits give the second. The lemma cited gives the forward representation. Even without representability, $F_B$ is submodular when $f$ is. For two bits of $V$ this follows by restriction to each pin setting. For a bit and a pin the mixed difference is at most $-2B+2\|f\|_\infty<0$. For the pins it is $-2B-f(X)-f(V\setminus X)<0$. Addition and minimization preserve submodularity. Conversely fix $J=A$ and subtract the constant $mw-B$. An edge of integer weight $a$ contributes $a(x+y-2xy)$ before fixing bits. This proves the reverse statement, including integrality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Star-faces:main}]\phantomsection\label{Star-faces:pf:main}
Choose a small fixed rational $\eta>0$ and an even $n=\eta k+O(1)$, and put $m=(k-n)/2$. Take $w=2B$. Let $\mathcal E$ consist of the masks with both shores of size at least $m$ and with
\[
                       \min(d,2m-d)\le n/2+1 .
\]
Indeed a change from the first line of \eqref{Star-faces:four} requires this bound, since the smaller value in that line is at most $kB$. By the lemma $G_f=2B s$ off $\mathcal E$. Counting the two Hamming balls gives
\[
        |\mathcal E|\le 2^{n+1}\sum_{j\le n/2+1}\binom{2m}{j}
                        \le 2^{O(n\log(2k/n))}.
\]
Taking $\eta$ small ensures both requested restrictions as well as $2m\ge n+2$.

Impose equality in $h(S)\le\sum_{i\in S}h(\{i\})$ for all $S\notin\mathcal E$ of size at most $k/2$. These finitely many tight inequalities expose a face. At size $k/2$ the two sums on opposite shores are equal. For any distinct $i,j$, take a half-set containing $i$ and omitting $j$, selecting $n/2$ elements of $V$ and $\lfloor m/2\rfloor,\lceil m/2\rceil$ from $A,C$. There is room to enforce the two choices for large $k$. Both before and after exchanging $i,j$, the distance $d$ is within three of $m$. Both masks and their complements therefore lie outside $\mathcal E$. Subtracting the equalities gives $h(\{i\})=h(\{j\})$. This identifies the face with $F$. Its section $c=1$ is a compact base.

Restriction to $J=A$ always gives a directed table. Conversely choose $B$ large enough for any one representation of a directed table and apply the lemma. This proves surjectivity modulo affine functions. It transfers the extreme-ray and extension lower bounds of \hyperref[Cut-Facets:facets]{Part~IV, Theorem A}, since the pointed image is generated by images of the rays, and a linear image costs no new inequalities. For treewidth use the sharp linear-regime construction following \hyperref[Cut-Levels:orders]{Part~VIII, Theorem B}. In an extreme-ray decomposition of the lifted table, at least one summand must require the stated width. Otherwise gluing their realizations along the terminals and fixing $J=A$ violates the directed bound.

For the section assertion start with a bounded affine section $P=D_n\cap L$. Fix representations at its finitely many vertices. One choice of $B$ suffices throughout $P$ by convex combinations and disjoint union over the visible bits. The affine formula for $G_f/(2B)$ extends from the open cube to all of $L$. Its restriction to $J=A$ recovers $f$ after multiplication and subtraction of a fixed constant, identically on $L$. Consequently a point of this affine space in the base must come from $D_n\cap L$, even outside the cube. This proves the assertion by \hyperref[Cut-Facets:universal]{Part~IV}. Extra unused bits may be fixed to be immaterial. Choosing even $k$ with $n$ sufficiently large costs only a constant factor. Taking the plane section of \hyperref[Cut-Facets:polygon]{Part~IV, Theorem~\ref*{Cut-Facets:polygon}} on $n-O(1)$ bits proves the facet count, since each edge of a plane section requires a facet of the base.

Finally choose the integer directed table in the proof of \hyperref[Cut-Denominators:semigroup]{Part~VII, Theorem A} with the desired set of multipliers. Fix an integral representation at each of its finitely many generating scales. Take $B$ large enough to bound a real representation and all the integral ones after division by their scales, with the factor $1000$ of the lemma. The lifted table works at the generators and hence at every sum. The split restriction excludes all other scales.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Star-faces:hard}]\phantomsection\label{Star-faces:pf:hard}
Use the directed inputs of \hyperref[Cut-Complexity:complexity]{Part~III, Theorem A} and \hyperref[Cut-Complexity:bounded]{Part~III, Theorem C}. Replace nonsubmodular outputs of the real reduction by a fixed integer submodular nonmember padded with unused bits. The reductions to integral membership already supply submodular inputs. The coefficient bound at the end of the proof of \hyperref[Cut-Complexity:compiler]{Part~III, Theorem~3.1} applies to the forward realizations at every required scale, including the supplied half-integral graph. Increase $B$ to cover the entries and this bound with the required factor. It has polynomial bit length and polynomial magnitude for the unary reduction. Padding to the chosen $n$ and listing \eqref{Star-faces:four} cost polynomial time since $k=O_{\alpha,\delta}(n)$ and the old input lists all $2^n$ values before constant-factor padding. The lemma proves equivalence. The upper bounds follow directly from Part~III.

For validity take the directed unit form of \hyperref[Cut-Validity:valid]{Part~V, Theorem A}, which annihilates affine functions. Put every term on the slice $J=A$, taking one element of $C$ as purifier. Signs and balance are preserved. Validity transfers by restriction, while a violating directed table lifts into $F$ with the identical violation. For the upper bound add the tight equalities defining $F$ to the linear program in Part~V.
\end{proof}

\section{Sharp growth with all low orders additive}
\begin{corollary}\label{Star-faces:fixed}
For fixed $r\ge2$, impose only the equalities $h(S)=\sum_{i\in S}h(\{i\})$ through order $r$ in $U_k$. On this exposed face the facet count and the extreme-ray count are both $2^{2^{\Theta(b_k)}}$. Linear extension complexity and worst minimum hidden treewidth, even on its extreme rays, are $2^{\Theta(b_k)}$. The worst first integral scale among its integer tables is $2^{2^{\Theta(b_k)}}$.
\end{corollary}
\begin{proof}\phantomsection\label{Star-faces:pf:fixed}
Take $m=r+1$, $n=k-2m$ and $w=2B\lceil(n+2)/(2m)\rceil$. The first line of \eqref{Star-faces:four} gives all the required equalities by Lemma~\ref{Star-faces:transfer}. The quotient, plane section, treewidth and multiplier arguments above now lose only a fixed number of terminals, so $b_n=\Theta_r(b_k)$. For the last lower bound start with the directed tables of \hyperref[Cut-Denominators:growth]{Part~VII, Theorem B}. Upper bounds follow by restriction from the whole cone. In particular a facet of a face is cut out by a facet of the cone, and an extreme ray of a face is extreme in the cone.
\end{proof}

\section{Facets and edges at the uniform star}

For an even number $k$ of terminals let $P_k$ be the section of $U_k$ with all singletons one. Its point $s$ is a vertex, since every entry is maximal there. In fact $\mathbb R_+s$ is an extreme ray of $U_k$ by the half-set exchanges in Section~2. For a set of masks $\mathcal E$ closed under complementation put
\[
 P(\mathcal E)=\{h\in P_k:h(S)=s(S)\ (S\notin\mathcal E)\},\qquad
 T(\mathcal E)=\operatorname{cone}(P(\mathcal E)-s).
\]
The second cone describes the directions possible for all sufficiently short positive steps. It is pointed, since every coordinate is nonpositive. These definitions include the two complementary entries for a bipartition only once when computing dimension.

\begin{maintheorem}[The local geometry of the uniform star]\label{Star-faces:incident}
There is an absolute integer $a$ such that, for every sufficiently large even $k$, one can choose $\mathcal E$ in the layers
\[
                         \big||S|-k/2\big|\le a
\]
with the following properties. The cone over $P(\mathcal E)$ is an exposed face of $U_k$. The tangent cone $T(\mathcal E)$ has dimension $\Theta(b_k)$. Its numbers of facets and extreme rays are both $2^{2^{\Theta(b_k)}}$, and its linear extension complexity is $2^{\Theta(b_k)}$.

In particular the uniform star belongs to $2^{2^{\Theta(b_k)}}$ facets and to as many two-dimensional faces of $U_k$ in the same asymptotic sense. Among the extreme rays sharing a two-dimensional face with the star, some require hidden treewidth $2^{\Omega(b_k)}$. The counts and width lower bounds already hold within the exposed face. The width lower bound for some point of $P(\mathcal E)$ persists at relative error $2^{-Ck}$ for an absolute $C$.
\end{maintheorem}

\begin{maintheorem}[Sections, recognition and integer scales]\label{Star-faces:directions}
With the same choice of faces the following statements hold.
\begin{enumerate}
\item Both $T(\mathcal E)$ and $P(\mathcal E)$ contain every nonempty bounded rational polytope of description length $s_0$ as an affine section for some $k=O(\log(s_0+2))$. This holds also for the convex hull of the satisfying inputs of any Boolean circuit. The section in $P(\mathcal E)$ can be placed in any prescribed neighbourhood of $s$.
\item For an integer vector $v\in T(\mathcal E)$ put
\[
  D_s(v)=\{l\ge1:\ lv+ws\text{ admits integer capacities for some integer }w\ge0\},
\]
where $l$ is an integer. These sets are exactly the nonempty additive sets of positive integers. The worst first scale is $2^{2^{\Theta(b_k)}}$, even with $O(k)$ bits per entry of $v$. The same classification and bound hold for ordinary integral scales on the cone over $P(\mathcal E)$.
\item Real membership in $T(\mathcal E)$ and in the cone over $P(\mathcal E)$ is EXPTIME-complete for full integer inputs. In the latter cone the inputs can be symmetric submodular tables. Integral network recognition there is NEXPTIME-complete in binary and NP-complete in unary, even with a polynomial-size half-integral witness. Testing $1\in D_s(v)$ is NEXPTIME-complete in binary, even for $v\in T(\mathcal E)$ with $2\in D_s(v)$.
\item Validity on either cone is EXPTIME-complete for full vectors of balanced unit signs. All terms can be confined to the displayed layers, with the inequality tight on the star. In the hard instances the inequality is valid throughout $U_k$ or violated arbitrarily close to $s$ in $P(\mathcal E)$.
\end{enumerate}
For any fixed $\delta>0$ one can require $|\mathcal E|\le 2^{\delta k}$ in all these assertions, replacing $b_k$ in the lower bounds by $b_n$ for $n=\Omega_\delta(k)$ and allowing constants to depend on $\delta$.
\end{maintheorem}

The localization has two ingredients. A third internal vertex makes the split pin cost competitive only near the middle. The connected address theorem of \hyperref[Small-Cuts:treecommon]{Part~IX} then recovers the encoded comparisons without observing the extreme addresses.

\subsection{A split confined to a bounded number of layers}
Use $V,A,C,n,m,k,X,J,d$ as in Section~2, with $n$ even. Fix an odd $r=2a+1$ and $m\ge r+5$. Let $\mathcal E$ consist of all masks satisfying
\[
           \big||S|-k/2\big|\le a,\qquad \min(d,2m-d)\le a .
\]
For $n$ large, the exchange argument of Section~2 applies since $m-3>a$. Thus the cone over $P(\mathcal E)$ is exposed. With $m$ fixed, $|\mathcal E|=O_a(b_k)$, and in general
\[
                   |\mathcal E|\le 2^{n+1}\sum_{j=0}^a\binom{2m}{j}.
\]
We use $m=r+5$ for the sharp bounds, and even $n=\eta k+O(1)$ with $0<\eta<\min(1,\delta)$ for the sparse assertion. In the latter case $m=(k-n)/2$.

\begin{lemma}\label{Star-faces:band}
Take an integer $B\ge1$ and $\|f\|_\infty<B$ on $V$. There is a vector $v_f$ supported on $\mathcal E$, affine in $f$ on this cube, integral for integral $f$, such that for every $W\ge4(n+m+r+1)B$ the table $H_f=Ws+v_f$ is submodular if $f$ is. It has an undirected realization whenever $f$ has a directed one of coefficient norm at most $B/1000$. Integral data and integral $W$ preserve integral realizations. These statements commute with common scaling.

Conversely, a representation of $lv_f+ws$ for \emph{any} $w\ge0$ and $l>0$ supplies a directed table agreeing with $lf$ on
\[
                     0\le n-2|X|<r .
\]
No hidden vertices or hidden adjacencies are added. Integral representation gives integral coefficients for integer $w,l$.
\end{lemma}
\begin{proof}\phantomsection\label{Star-faces:pf:band}
Use $F_B$ of \hyperref[Mimicking:pins]{Part~I, Lemma 6.1}. Join the terminals in $A$ to $p$ and those in $C$ to $q$, each with weight $W$. Join a third vertex $z$ to each terminal of $V$ with weight $W-2B$ and to each of $p,q$ with weight $\lambda=mW-(r+1)B$. Minimize over $p,q,z$. Submodularity and the forward representation follow as in Lemma~\ref{Star-faces:transfer}.

Write $x=|X|$. Equal values of the three bits give the two linear costs of $Ws$. With $p=q=0,z=1$ the excess over the all-zero cost is
\[
                      (W-2B)(n-2x)+2\lambda .
\]
For $2x\le n+2m$ this is at least $(4m-2r-2)B$. Otherwise subtract the all-one cost instead. The difference is $2B(2x-n)+2\lambda+2W(|J|-m)$, again nonnegative. Complementation handles $p=q=1,z=0$.

For $p=1,q=0$, optimizing $z$ gives
\[
 W\big(m+\min(x,n-x)+d\big)+B(|n-2x|-r)+f(X).
\]
The other orientation replaces $d,f(X)$ by $2m-d,f(V\setminus X)$. The coefficient of $W$ is at least $s(S)$ by the triangle inequality for cardinalities. A strict excess of even one prevents improvement. At equality the split wins precisely if $|n-2x|<r$, since $n$ is even and $r$ odd. Equality itself gives
\[
               \big||S|-k/2\big|=|x-n/2|-d
\]
for the first orientation, and the corresponding identity for the second. Hence only masks in $\mathcal E$ change and at most one orientation can win. This proves the affine formula and independence of $v_f$ from $W$. In particular
\begin{equation}\label{Star-faces:recover}
        v_f(X\cup A)=B(n-2x-r)+f(X)\qquad(0\le n-2x<r).
\end{equation}
Fix $J=A$ in the putative realization and subtract the affine function $w(m+x)+lB(n-2x-r)$. This proves the converse, including the assertions on size and integrality.
\end{proof}

\subsection{Comparisons visible in the band}
Adding unused bits to a logarithmic encoding need not put comparable addresses on nearby levels. We first place the local tests and then route general circuits to them.

\begin{lemma}\label{Star-faces:placement}
The circuit equivalences of \hyperref[Cut-Complexity:circuit]{Part~III, Theorem B}, the affine sections of \hyperref[part-Cut-Facets]{Part~IV} and the linear forms of \hyperref[Cut-Validity:read]{Part~V, Theorem 2.1} can all be implemented with their converse tests confined to $0\le n-2|X|<r$ for one absolute odd $r$. The number of bits is $O(\log(s_0+2))$ for general descriptions of length $s_0$ with a fixed number of tuple laws. For the local constructions on $d_0=\Theta(b_u)$ sites of $u$ bits it is $u+O(1)$. The latter bound also applies to the word permutations in \hyperref[part-Mimicking]{Part~I, Section 5}. Constants may depend on the fixed port and alphabet bounds.
\end{lemma}
\begin{proof}\phantomsection\label{Star-faces:pf:placement}
In the local constructions the site block has weight $\lfloor u/2\rfloor$ or $\lfloor u/2\rfloor+1$. These are single sites and unions of neighbours. The remaining slots, roles, types, tags and ports use constantly many bits. Include all addresses on the two site levels with arbitrary address markers. Their comparability graph is connected by \hyperref[Small-Cuts:adjacent]{Part~IX, Corollary~\ref*{Small-Cuts:adjacent}}. Append a bounded number of unused bits tested at zero so that $n$ is even and the largest tested weight is at most $n/2$. A fixed $r$ covers the entire range. In the converse fix the unused bits first. Apply \hyperref[Small-Cuts:treecommon]{Part~IX, Theorem~\ref*{Small-Cuts:treecommon}} without simultaneous tests. All occurrences are identified by their private copies, or by the identity column for the word permutations. The joint cells have the prescribed upper bounds and the correct sum, so equality holds in each cell. This gives the exact and empirical converses, including the six-palette division of Part~III. At nonzero error the tree sum costs at most four times the number of addresses times the template error. This and the number of coordinates per port are polynomial in $d_0$.

For arbitrary circuits, first split fan-out by binary copying gates. Give each corresponding pair of tuple outputs a common receiving site, copying each bit there. Give distinct observations their own sites. The resulting list has bounded incidences and polynomial length. We describe an embedding in a binary cube with a bounded number of operations per site. Number the nodes and wires with separate binary blocks. In the row of node $i$ use the site $(i,0)$ for its gate. Run each incident wire in this row to $(i,e)$ by successive bit changes, with $e$ its nonzero wire index. For a wire $i\to j$ connect $(i,e)$ to $(j,e)$ by changing the node bits in turn, then use the path in row $j$ in reverse. Each site meets a bounded number of row paths and at most one path in a wire column. Distinct signals passing through it use distinct slots. Adjacent copies are equated. A spanning tree of the used adjacency graph, augmented by paths if necessary, can transmit a common palette. For this last operation use the union of the wire paths, joining different components first by an extra path of links between designated original nodes, with new wire indices. This keeps degree bounded. Local palette copies, recodings, gate tests and tuple relays now have bounded size at each site.

Encode every binary site bit by $01$ or $10$. Adjacent sites have equal size and their union is one larger, containing exactly the two site codes. Split the bounded-degree site graph into a constant number of matchings by greedy edge colouring. Orient the matchings and record the roles as in \hyperref[Cut-Facets:local]{Part~IV, Lemma 3.1}. The occurrence table there uses only the role uniqueness just verified. It therefore applies to this graph, including the private comparisons. The number of site bits is logarithmic, and the two-level placement above applies. A fresh observation uses its local true palette copy in the checking column. All capacity bounds of the compiler are polynomial because there are polynomially many triggers of logarithmic length and bounded total mass per port.

For the linear forms of Part~V take any one allowed reference address in place of the empty address for the inactive template and $c$. Replace the global separation slack in $\Lambda$ by the sum over a spanning tree of the allowed addresses, and omit the simultaneous switches. Each inactive port increment differs from its value at the reference by at most that sum, by telescoping along the path and diminishing differences. The modular correction and switch estimates in Part~V therefore hold with the same $\delta_0=100(m_0+1)^2D\Lambda$ in the notation of that proof. Subtracting a port modular function does not change the tree sum $S_T$, and $S_T\le\Lambda$. Use $\delta_0+\Lambda$ in the coupling and use the actual coordinate bound $p$ in $L$. Thus one may take twice the displayed $K$ of Part~V with this new $L$. The zero-mass argument is unchanged. The forward network gives zero slack on every tree edge. Every linear form used here has coefficient sum zero at each fixed address separately, since even the tree slack is a difference of port increments. This last property will permit unit coefficients.
\end{proof}

\subsection{Sections and incident faces}
\begin{proof}[Proof of Theorem~\ref{Star-faces:incident} and the section assertion of Theorem~\ref{Star-faces:directions}]\phantomsection\label{Star-faces:pf:incident}
Apply Lemma~\ref{Star-faces:placement} to the affine constructions in \hyperref[part-Cut-Facets]{Part~IV}. Let $f_y$ be the formal directed table at parameter $y$. Choose $B$ to cover the entries and coefficient norms on the desired polytope. This is possible by convex combination of the realizations at the finitely many vertices. The affine map $y\mapsto v_{f_y}$ extends to the entire parameter space by the fixed choices of terms in Lemma~\ref{Star-faces:band}. Identity~\eqref{Star-faces:recover} holds throughout this extension. The observed cells of \hyperref[Cut-Facets:prob]{Part~IV, equation~\ref*{Cut-Facets:prob}} recover the parameters by alternating sums, so the map is injective.

If the direction lies in $T(\mathcal E)$ then some addition of $ws$ is representable. By \eqref{Star-faces:recover} the directed tests are all present, with exactly the proposed probabilities. A negative cell is excluded by nonnegativity, and the coupling forces every specified joint matrix since the entries sum to the full mass. The law therefore gives a point of the original polytope. Conversely each feasible $y$ gives a direction by the forward map. This proves the section assertion for $T(\mathcal E)$. For $P(\mathcal E)$ use $s+v_{f_y}/W$ for any sufficiently large common $W$. The directions on the polytope are bounded, proving the neighbourhood assertion. The number of bits has the required order by Lemma~\ref{Star-faces:placement}.

For dimension take $f=0$ and the functions $f_I(X)=-\mathbf 1_{I\subseteq X}$ for $|I|=n/2$, using one common $B$. Each negative monomial is representable by the minimum of zero and $|I|-1-\sum_{i\in I}x_i$. On $|X|=n/2$ the differences $v_{f_I}-v_0$ give a signed identity matrix by \eqref{Star-faces:recover}. This gives dimension at least $b_n$, and the support bound gives the upper estimate.

Use the polygon of \hyperref[Cut-Facets:polygon]{Part~IV, Theorem~\ref*{Cut-Facets:polygon}}. It uses only the local circuits, so $u=n-O(1)$, $d_0=\Theta(b_n)$. The resulting plane section of the tangent cone has $2^{2^{d_0}-1}+1$ edges. Each requires a distinct facet. In dimension at most $2^k$ a pointed cone with $N$ rays has at most $(1+N)^{2^k}$ facets. This gives the ray count, and taking a logarithm of the facet count gives the extension lower bound.

The nonzero faces of the tangent cone are the cones on the faces of $P(\mathcal E)$ containing $s$, translated by $-s$. Indeed the supporting forms are precisely those tight there, after translation. Hence facets correspond to facets through $s$, and rays to edges out of $s$. Passing to the exposed cone turns such an edge into a two-dimensional face of $U_k$. Distinct facets of the exposed cone through the star require distinct ambient facets through it. For the extension upper bound write $T(\mathcal E)$ as the image $h\mapsto h-cs$ on the exposed cone with singleton $c$. The formulation of \hyperref[Cut-Facets:facets]{Part~IV, Theorem A} and its face count give all the matching upper bounds.

For width use the permutations of \hyperref[part-Mimicking]{Part~I, Section 5}. The identity and matching tests are in the band by Lemma~\ref{Star-faces:placement}. With mass $64$ the directed table has entries and a representation of coefficient norm bounded by $2^{O(n)}$. Use $B$ and then $W$ of size $2^{O(k)}$. For a relative approximation to $H_f$ the affine subtraction in \eqref{Star-faces:recover} gives additive error at most $kW$ times the relative error. The inactive, one-sided and meeting tests involve boundedly many entries at a time. The additional losses from the spanning tree, coordinates, repeated readings and path comparisons are polynomial in $d_0$. Thus at relative error $2^{-Ck}$ the four-segment walk of \hyperref[part-Approximate-Cuts]{Part~II, Section 8} has loss $o(1/t)$ at its polynomial mixing time $t$. Its path estimate excludes bags of size $2^{d_0/2}$. Rescaling gives the claim in $P(\mathcal E)$.

For exact representation this obstruction holds for $v_f+ws$ at every feasible $w$. Express $v_f$ as a nonnegative combination of the edge directions $h_i-s$ to the neighbouring vertices of $P(\mathcal E)$. Adding the sum of the coefficients times $s$ realizes this direction by the corresponding combination of $h_i$. Gluing graphs along the terminals takes the maximum hidden treewidth. Thus one of these neighbours already requires the stated width.
\end{proof}

\begin{corollary}\label{Star-faces:bits}
Even modulo permutations of the terminals, the orders of the two incidence counts in Theorem~\ref{Star-faces:incident} are unchanged. Among primitive ambient facet normals tight at the star, the largest bit length of an entry is $2^{\Theta(b_k)}$. The same holds for the primitive generators of neighbouring rays.
\end{corollary}
\begin{proof}\phantomsection\label{Star-faces:pf:bits}
Each orbit has at most $k!$ elements. There are at most $2^{(h+2)2^k}$ integer lists with $h$ bits per entry. Distinct edges out of the vertex have distinct other endpoints. The lower bounds follow by counting and the upper bounds by the minors in \hyperref[part-Cut-Facets]{Part~IV, Section 5}.
\end{proof}

\subsection{Scales and decision problems}
\begin{proof}[Proof of assertions 2 and 3 of Theorem~\ref{Star-faces:directions}]\phantomsection\label{Star-faces:pf:directions}
For a circuit law use the integer table $f$ of Part~III, with the placement of Lemma~\ref{Star-faces:placement}. For any $l$ samples the six permutations give a realization of $lf$ of coefficient norm at most $l$ times the polynomial bound for one unit of mass, including the factor six. Fix $B,W$ once using that bound and the listed entries. By Lemmas~\ref{Star-faces:band} and~\ref{Star-faces:placement}, for every integer $l\ge1$,
\begin{align*}
 &\text{there is a satisfying empirical law of size }l\\
 &\qquad\Longleftrightarrow\quad lH_f\text{ has an integral realization}\\
 &\qquad\Longleftrightarrow\quad lv_f+ws\text{ has one for some integer }w\ge0 .
\end{align*}
The reverse implication uses only the band, so the value of $w$ is immaterial. Over the reals the corresponding equivalence is with a probability law.

Take the permutation with one cycle for each generator of the desired additive set, as in \hyperref[Cut-Denominators:semigroup]{Part~VII, Theorem A}. For the sharp first scale take the doubling chain of \hyperref[Cut-Denominators:chain]{Part~VII, Lemma 3.1} on $d_0=\Theta(b_n)$ bits, giving precisely the positive multiples of $2^{2^{d_0}}-1$. All entries use $O(k)$ bits by the polynomial bound in $d_0$. Conversely, any integral direction $v$ in the tangent cone has $v+ws$ representable for some integer $w$, by rounding a feasible $w$ upwards and adding a star. The ordinary first-scale upper bound of Part~VII applies to this integer table. Addition proves closure of the directional scale set.

For recognition use the deterministic and nondeterministic computation laws and the one-sample formula law of Part~III. Scale both $v_f$ and $H_f$ by the prescribed sample count for the integral reductions. In the binary reduction the auxiliary two-cycle of Part~III supplies the doubled realization, and in the unary reduction the two special states do the same. The explicit small-support laws pass through the local copies and the pin construction with polynomial-size graphs. Dividing by two gives the promised witness. The numbers of bits are logarithmic in the original description lengths, the values have polynomial bit length, and in the unary reduction polynomial magnitude. One may pad the site block in complementary pairs to make the number of entries dominate any fixed polynomial required by these bounds.

For the real reduction check submodularity of the directed table first. On failure use the fixed integer submodular nonmember of \cite{zcj} on four bits and ignore all other bits. Fix enough of those other bits at one to put its whole four-dimensional subcube in the band, taking $a\ge4$. The band converse excludes representation, and the forward submodularity assertion supplies a symmetric submodular input. All yes instances pass the initial check. The upper bounds for ordinary tables are those of Part~III. For directions check the support and add the single variable $w\ge0$ to the linear system for representing $v+ws$, requiring it and the network and flow variables to be integers for the scale-one test. The same linear programming and integer certificate bounds apply.
\end{proof}

\subsection{Balanced unit signs in the middle layers}
The usual method of removing repeated terms by nested marker sets can spread the tests across many layers. We instead compare each term to the mean over a cube of constant-weight markers.

\begin{lemma}\label{Star-faces:units}
Let a linear form on directed tables be a sum of $N$ differences $f(A_i,X_i)-f(A_i,Y_i)$, where the first block is an address and the second has bounded size. On $2\lceil\log_2 N\rceil+4$ additional bits one can form an inequality with coefficients in $\{-1,0,1\}$ equivalent for validity. Every marker has weight within two of half the new length. The new inequality is balanced if the original one is. Ignoring the added bits preserves the original value, and any violation restricts to an original violation.
\end{lemma}
\begin{proof}\phantomsection\label{Star-faces:pf:units}
Pad to $2^b$ differences by zeros, $b=\lceil\log_2 N\rceil$, and index them by $i\in\{0,1\}^b$. Encode the index by complementary pairs, followed by two fixed ones and two fixed zeros. Denote its marker set by $H_i$. For the enlarged table write $D_i(H)$ for difference $i$ evaluated at marker $H$. Start with $\sum_iD_i(H_i)$.

For each address $A$ occurring in the list put $r_A(H)=F(A,\mathrm{all},H)-F(A,0,H)$. For every undirected cube edge $e=uv$ let $L_e=H_u\cap H_v$, $U_e=H_u\cup H_v$. The two increments from the empty second block to $X_i,Y_i$ decrease when markers are added. Each decreases by at most $r_{A_i}(L_e)-r_{A_i}(U_e)$ between the extremes, by submodularity. Thus
\[
     |D_i(H_u)-D_i(H_v)|\le 2\big(r_{A_i}(L_e)-r_{A_i}(U_e)\big).
\]
Pay for this difference by adding, for each address and edge,
\[
       \sum_{j=1}^2
       \big(r_A(L_e\setminus\{p_j\})-r_A(U_e\cup\{q_j\})\big),
\]
where $p_j$ are the fixed ones and $q_j$ the fixed zeros. Each summand dominates the unmodified drop. All lower markers are distinct since a missing pair identifies the direction, the other pairs identify the edge and the missing fixed one identifies $j$. Dually all upper markers are distinct. Their weights distinguish them from the original markers. Different addresses use disjoint entries. Hence after cancellations all coefficients are unit signs. Each correction annihilates modular functions, and fixing a marker does not alter the contribution of a difference on a modular function.

For each $i$ route one unit to a uniform random index by replacing its bits by the target bits in order. Summed over all initial indices, at each stage there is unit mass at every vertex, since the already replaced prefix is uniform. At that stage the two endpoints of an edge in the current direction send half a unit each across it. No other stage uses that edge. Thus the entire loss in replacing the original marked sum by the average over common markers is covered by the displayed corrections, even when all traversals on an edge have the same address. The new form dominates the average of the old form over common restrictions. Conversely, an extension ignoring the markers has zero corrections and unchanged value.
\end{proof}

\begin{proof}[Proof of assertion 4 of Theorem~\ref{Star-faces:directions}]\phantomsection\label{Star-faces:pf:unitsvalid}
Use the rejecting-computation inequality of \hyperref[part-Cut-Validity]{Part~V, Section 4}, with the forms and polynomial $K$ in Lemma~\ref{Star-faces:placement}. By the coefficient sum at each address it splits into polynomially many differences at individual addresses, involving only the bounded tag and port blocks. Apply Lemma~\ref{Star-faces:units} before fixing the final padding. The marker weights vary by at most four, so increasing $a$ by an absolute constant accommodates every new mask. The list including all corrections is polynomial in the computation description. The full vector still takes polynomial time to write.

Place the resulting form on $J=A$, choosing the purifier in $C$. Every mask has $x\le n/2$ and $s(X\cup A)=m+x$. Thus balance and zero coefficient sum give equality on the star. A valid directed inequality is valid on $U_k$ by restriction, hence also on the tangent cone. For a directed violation take a representation and choose $B$ to cover its norm. By \eqref{Star-faces:recover} the lifted direction has exactly the original violation, since the correction is affine. This gives violations at $s+v_f/W$ for arbitrarily large $W$. For upper bounds add the exposed equalities and the linear image $h\mapsto h-cs$ to the formulation of Part~IV. This proves the last assertion of Theorem~\ref{Star-faces:directions}.
\end{proof}

\subsection{Exposed images and the cost of a violation}
\begin{corollary}\label{Star-faces:images}
The cone over every polytope in assertion 1 of Theorem~\ref{Star-faces:directions} is a linear image of an exposed face of $T(\mathcal E)$, and of an exposed face of $U_k$ containing the uniform star. The same logarithmic bound on $k$ applies. In addition, there are balanced inequalities tight at the star and supported in the fixed band, with $O(k)$ bits per coefficient, violated arbitrarily close to $s$ in $P(\mathcal E)$, for which every violating graph has a hidden component of order $2^{\Omega(b_k)}$ and every integral violation requires total weight $2^{2^{\Omega(b_k)}}$.
\end{corollary}
\begin{proof}\phantomsection\label{Star-faces:pf:images}
Take the forms $c,\Lambda,d_i$ in the version of \hyperref[Cut-Validity:read]{Part~V, Theorem 2.1} given by Lemma~\ref{Star-faces:placement}. Evaluate them at $J=A$. They annihilate the star and all affine corrections in \eqref{Star-faces:recover}. They have the same converse on the tangent cone, since adding $ws$ and restricting gives an ordinary directed table. Each forward measure lifts by Lemma~\ref{Star-faces:band}, choosing $B$ separately for each representation. Thus $\Lambda=0$ gives precisely the linear images of \hyperref[Cut-Validity:faces]{Part~V, Theorem C} on either cone. On $U_k$ intersect this zero face with the exposed cone over $P(\mathcal E)$. The resulting face still contains $s$.

For the inequalities use the chain of \hyperref[Cut-Validity:witness]{Part~V, Theorem B} on $d_0=\Theta(b_n)$ bits with $n=k-O(1)$. We retain the polynomial coefficients, so no marker block is needed. With $L=2^{d_0}$ the same proof bounds the positive violation by $2^{1-L}c$. The modified $K$ is polynomial in $d_0$ and the reading $c$ is still a single marginal drop. The satisfying law lifts to violations arbitrarily close to $s$. Every ambient violation restricts on $J=A$ to a directed one. In particular at integral weights the violation is at least one. For real weights impose violation at least one and fix minimizing shores as in Part~V. The identical determinant bound and decomposition by components give the claimed order. With the sparse choice of exceptions the same proof uses $b_n$ in the lower bounds.
\end{proof}

\subsection{Exactly balanced cuts}
\begin{proposition}\label{Star-faces:orthant}
If $\mathcal E$ consists only of complementary pairs of half-sets, then $T(\mathcal E)$ is the full nonpositive orthant on those pairs. For $k\ge4$, every system of nonnegative integer deficits on these pairs is realizable with integer weights after adding a sufficiently large integer multiple of the star. In fact the sum of the deficits, counted once per pair, suffices as the singleton weight.
\end{proposition}
\begin{proof}\phantomsection\label{Star-faces:pf:orthant}
For a half-set $I$ use one hub on each side, join each terminal to its own hub with weight one and join the hubs with weight $k/2-1$. Putting the hubs together gives the star. Separating them costs $k/2-1$ plus the number of misplaced terminals for that orientation. A strict improvement occurs only on $I,I^c$, by exactly one. Add these graphs with the required coefficients. The reverse inclusion is subadditivity.
\end{proof}

Thus the tangent cone on the middle layer alone is simplicial, while a bounded number of adjacent layers suffices for the full growth rates. What is the least half-width of a band for which the incidence bounds of Theorem~\ref{Star-faces:incident} hold?

\section{Recognition from a single layer}

Proposition~\ref{Star-faces:orthant} holds when all other entries are fixed to the star. We now leave them free. Write $U_{t,d}$ for the image of $U_t$ on all sets of size $d$, with $t\ge2d$. At $t=2d$ take just one representative of each complementary pair.

\begin{maintheorem}[One observed cardinality]\label{Star-faces:onelayer}
For $t\ge2d$, the full cone $U_d$ is linearly isomorphic to a section of $U_{t,d}$, with a linear retraction from an exposed face containing the section. If $t>2d$ the copy is itself an exposed face. The embedding preserves the entire set of integral scales, the minimum number of hidden vertices, minimum largest hidden component and minimum hidden treewidth. The three size assertions also hold for relative approximation at every error.

For $t=2d$ or $t=2d+1$ the following consequences hold.
\begin{enumerate}
\item Recognition from the complete list of values on this one layer is EXPTIME-complete over the reals, NEXPTIME-complete for integral representation in binary and NP-complete in unary. The integral lower bounds allow an explicit polynomial-size half-integral realization. Every nonempty additive set occurs as the set of integral scales.
\item Inequality validity for the complete coefficient vector on this layer is EXPTIME-complete even with coefficients in $\{-1,0,1\}$. Every nonzero valid inequality on the layer has strictly positive coefficient sum.
\item There are at least $2^{2^{\Omega(b_d)}}$ facets and as many extreme rays in the same sense. Every bounded rational polytope of description length $s_0$ occurs as an affine section for some $t=O(\log(s_0+2))$. For each $D>0$ some fixed positive relative error requires hidden treewidth at least $2^{t^D}$ on a single extreme ray of the layer cone for all large $t$.
\end{enumerate}
\end{maintheorem}

\begin{proof}\phantomsection\label{Star-faces:pf:onelayer}
Partition the terminals into lists $V,V'$ of size $d$ and a remainder $Z$. Write $X'$ for the copy in $V'$ of $X\subseteq V$. Embed a symmetric table $f$ with $f(\varnothing)=0$ by
\[
              (If)(S)=f(S\cap V),\qquad |S|=d .
\]
Isolated terminals suffice. On the face $g(V)=g(V')=0$ put
\[
                     (Pg)(X)=g\big(X\cup(V\setminus X)'\big).
\]
Clearly $PI$ is the identity. In a realizing graph delete zero edges. The two zero cuts imply that no component meets two of the three blocks. The reading $Pg$ adds the cut table on $V$ to the complemented table on $V'$ and zero from $Z$. By symmetry this is realized by identifying corresponding terminals. This uses no new hidden adjacency. The argument applies at every integral scale and to every relative approximation of $If$, since the two entries at zero stay zero. It proves both the section and all the minimum claims. More generally, on an arbitrary input delete the edges in minimizing cuts for $V,V'$ of total cost at most $g(V)+g(V')$. The resulting reading is representable and falls coordinatewise by at most this amount.

For $t>2d$ impose zero on every $d$-set disjoint from $V$. Each outside terminal is separated from $V$ and from every other outside terminal by some such cut. Thus all outside terminals are immaterial and the image of $I$ is exactly this exposed face.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {1,...,6}{
 \draw[gray!55,dashed] (\i,1.45)--(\i,.25);
 \node[above] at (\i,1.65) {$\i$};
 \node[below] at (\i,.05) {$\i'$};
 \ifnum\i=2 \def\colA{MidnightBlue}\def\colB{white}\else
 \ifnum\i=3 \def\colA{MidnightBlue}\def\colB{white}\else
 \ifnum\i=6 \def\colA{MidnightBlue}\def\colB{white}\else
 \def\colA{white}\def\colB{MidnightBlue}\fi\fi\fi
 \draw[fill=\colA,MidnightBlue,thick] (\i,1.45) circle (.145);
 \draw[fill=\colB,MidnightBlue,thick] (\i,.25) circle (.145);
}
\node at (0,1.45) {$V$};
\node at (0,.25) {$V'$};
\draw[thick,BurntOrange] (.5,.85)--(6.5,.85);
\node[anchor=west] at (7,1.52) {$X=\{2,3,6\}$};
\node[anchor=west] at (7,.83) {$g(V)=0$};
\node[anchor=west] at (7,.14) {$Pg(X)=g(\{2,3,6,1',4',5'\})$};
\end{tikzpicture}
\caption{Every reading selects one terminal from each pair. The horizontal cut costs zero. The two blocks therefore contribute independent graphs on the same six labels after identification.}
\end{figure}

The full-table recognition reductions in Part~III write the new list in polynomial time since $\binom{2d+1}d\le 2^{2d+1}$. The upper bounds follow by the partial-list formulation in \hyperref[part-Small-Cuts]{Part~IX, Section 5}. Part~VII transfers the scale classification.

For validity we need a penalty for leaving the zero face. We show how to do this with one distinct term for each negative unit. Start with the directed inequality of \hyperref[Cut-Validity:valid]{Part~V, Theorem A} on $l$ bits, with $M$ negative terms. The coefficient sum is zero. Take $l+2$ terminals $B$ for the bits and two pins, and a copy $B'$. For $X\subseteq[l]$ let $X^+$ include the selected pin and omit the other. Add $2h$ fresh markers in a set $J$, with $\binom{2h}h\ge M$ and $h=O(\log(M+2))$. Set $d=l+2+h$, and add one unused terminal in the odd case. Use one fixed $h$-set $J_0$ and $M$ distinct $h$-sets $J_i$ among the markers. For a layer table $g$ use the form
\[
      \sum_X q_X\,g\big(X^+\cup(B\setminus X^+)'\cup J_0\big)
                         +\sum_{i=1}^M g(B\cup J_i).
\]
The terms are distinct even up to complementation. A reading separates the two pins of $B$ with fixed orientation, whereas every added term contains both. No two added terms are complementary.

For each $i$ delete a minimum cut of cost $c_i=g(B\cup J_i)$. In the remaining graph the readings give a directed table. The $B$ side has fixed pins and fixed marker values. The $B'$ side uses complementary bits, so complement all its assignments, including its fixed pins. No component sees both lists. The readings have fallen by between zero and $c_i$. If $q$ is valid, the first sum before deletion is consequently at least $-Mc_i$ for every $i$. Averaging proves validity. Conversely realize any directed violation on $B$ by the two-pin formula of Part~I and isolate all other terminals. The added terms are zero and the fixed split cost cancels. This proves the unit-sign reduction, with polynomial output length. The same linear formulation decides validity. Evaluation at the star forces nonnegative coefficient sum. At sum zero a positive coefficient would be contradicted by decreasing only its entry. Use the two hubs of Proposition~\ref{Star-faces:orthant}, with the chosen $d$-set on one hub and the other $t-d$ terminals on the other, and joining weight $d-1$. Hence only the zero inequality has sum zero.

The section transfers the facet count of Part~IV. The dimension is at most $2^t$ so the ray count follows as in Theorem~\ref{Star-faces:incident}. Composing sections gives the polytope assertion. Finally apply the relative-error bound of \hyperref[Approximate-Cuts:width]{Part~II, Theorem D} at exponent $D+1$ on $d$ terminals. If every ray in a decomposition of the embedded example admitted a smaller-width approximation, summing them along common terminals would give one for that example. The retraction rules this out.
\end{proof}

\endgroup

\clearpage

\clearpage
\begingroup
\def\theHsection{XIII.\arabic{section}}
\def\theHmaintheorem{XIII.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{XIII.\arabic{figure}}
\def\theHtable{XIII.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{XIII.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{XIII. Integral terminal cuts and triangle decompositions}{chapterXIII}
\phantomsection\label{part-Integral-Pairs}
\markboth{Eren Ercan}{Part XIII}
\begin{center}
{\scshape Part XIII}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Integral terminal cuts and triangle decompositions\end{minipage}
\end{center}

\newcommand{\EE}{\mathbb E}
\newcommand{\FF}{\mathbb F}
\newcommand{\pglink}[1]{\hyperref[Integral-Pairs:#1]{p.~\pageref*{Integral-Pairs:#1}}}

\section{Recognition from two levels}
In a finite undirected graph with nonnegative edge weights and $k$ labelled terminals let $f(A)$ be the minimum capacity of a cut with the terminals of $A$ on one side and the remaining terminals on the other. Hidden vertices are unrestricted. Put
\[
 b_i=f(\{i\}),\qquad b_{ij}=f(\{i,j\}),\qquad n_{ij}=b_i+b_j-b_{ij}.
\]
The numbers $n_{ij}$ are pairwise mutual informations. Integral realization means that all edge weights are nonnegative integers. A half-integral realization allows multiples of $1/2$.

\begin{maintheorem}\label{Integral-Pairs:hard}
For every fixed $d\ge2$ it is NP-complete to decide integral realization of a list on all terminal sets of size at most $d$ with integer values between $0$ and $6d$. This holds even with a half-integral terminal graph given, all $b_i=6$ and every $b_{ij}$ equal to $11$ or $12$. In this reduction an integral realization at scale three can also be given. In particular integral recognition with unary entries is NP-complete at every such $d$.

At $d=1$ the integral problem is polynomial-time solvable even in binary. Both conclusions hold also when there is an additional terminal excluded from all listed sets.
\end{maintheorem}

At $d=2$ real recognition admits explicit inequalities and one hidden vertex suffices, as shown in the proof of Theorem~\ref{Integral-Pairs:odd}. The arithmetic distinction already occurs on the face generated by single edges. The variant excluding an extra terminal corresponds to recording one-party and two-party entropies while omitting the purifier. It is an integral version of a projection of the membership question in \cite[Problem 2]{avis}.

\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\\midrule
\hyperref[Integral-Pairs:hard]{Recognition}&Fixed numerical range, even when the entire completion is determined.&\pglink{pf:hard}\\
\hyperref[Integral-Pairs:rigid]{Equality}&An equality in the mean cut value reduces every realization to edges and small stars.&\pglink{pf:rigid}\\
\hyperref[Integral-Pairs:packing]{Hidden vertices}&A parity condition and capacities on triangles give the minimum at each scale.&\pglink{pf:packing}\\
\hyperref[Integral-Pairs:odd]{Odd multiples}&A boundary test decides existence. A single shared edge can force linear growth.&\pglink{pf:odd}\\
\hyperref[Integral-Pairs:regular]{Bounded degree}&Triangle decomposition on simple $12$-regular graphs gives the fixed values.&\pglink{pf:regular}\\
\hyperref[Integral-Pairs:gap]{Approximation}&Even when a realization is given, the minimum can have a constant relative gap.&\pglink{pf:gap}\\
\bottomrule\end{tabularx}\end{center}

For every cut table one has $n_{ij}\ge0$ and
\begin{equation}\label{Integral-Pairs:ineq}
                          \sum_{j\ne i}n_{ij}\le2b_i .
\end{equation}
We call the data saturated when equality holds at every $i$. We will see that these equalities specify a face of the full cone and of the projection onto singletons and pairs. On that face a polynomial-length input can stand for an exponential number of cut values. The input length in Theorem~\ref{Integral-Pairs:hard} is for the listed sets only.

\begin{maintheorem}\label{Integral-Pairs:rigid}
For a graph cut table and a uniformly random mask $A$, the following properties are equivalent.
\begin{enumerate}
\item The singleton and pair data are saturated.
\item $f(S)=\frac12\sum_{i\in S,j\notin S} n_{ij}$ for every $S$.
\item $4\EE f(A)=\sum_i b_i$.
\end{enumerate}
In this case every realizing graph has a quotient preserving the entire table, with no edges between distinct hidden vertices and at most three terminal neighbours per hidden vertex. The quotient takes sums of original capacities. In particular integrality is preserved.
\end{maintheorem}

Here a quotient identifies parts of a partition, keeping terminals distinct, adding parallel edges and dropping loops. Edges of weight zero may be removed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\node[MidnightBlue] at (3.48,4.51){\textbf{Equality in the ball integral}};
\foreach \x/\y/\lab in {1.22/1.32/1,5.72/1.32/2,3.47/3.33/3}{
\filldraw[fill=MidnightBlue!6,draw=MidnightBlue,dashed] (\x,\y) ellipse (.98 and .75);
\node[draw=MidnightBlue,circle,fill=white,inner sep=2pt] at (\x,\y){$X_\lab$};}
\draw[BrickRed,thick] (1.5,1.39)--(3.47,1.72)--(5.44,1.39) (3.47,1.72)--(3.47,3.02);
\node[draw=BrickRed,circle,fill=white,inner sep=2pt] at (3.47,1.72){$Y$};
\node at (3.47,.15){$\Pr(Y\ne X_i)=1/4$ on each spoke};
\draw[gray!60] (7.2,0)--(7.2,4.81);
\node[BrickRed] at (11.06,4.51){\textbf{Five triangles, one shared edge}};
\foreach \j in {0,1,2,3,4}{
\draw[MidnightBlue] (8.85,2.25)--(11.06,{.75+.75*\j})--(13.27,2.25);
\fill[MidnightBlue] (11.06,{.75+.75*\j}) circle(2pt);}
\draw[BrickRed,line width=1.4pt] (8.85,2.25) to[bend left=68] (13.27,2.25);
\foreach \x in {8.85,13.27}{\fill[BrickRed] (\x,2.25) circle(2.4pt);}
\node at (11.06,.15){odd scales $1,3$ fail, scale $5$ works};
\end{tikzpicture}
\caption{On the left each dashed ball contracts to a terminal. A surviving vertex can correlate with at most three independent terminal signs at the indicated distance. On the right, with unit doubled weights, every private edge forces its triangle at odd scales. The shared edge must accommodate all five.}\label{Integral-Pairs:balls}
\end{figure}
\section{The equality case of two cut inequalities}
\begin{proof}[Proof of Theorem~\ref{Integral-Pairs:rigid}]\phantomsection\label{Integral-Pairs:pf:rigid}
For disjoint sets write $I(U:V)=f(U)+f(V)-f(U\cup V)$. Subadditivity gives $I\ge0$. By monogamy \cite{hhm}, for disjoint $U,V,W$,
\[
                   I(U:V\cup W)\ge I(U:V)+I(U:W).
\]
Indeed take minimizing shores of $UV,UW,VW$, with juxtaposition denoting union. Send vertex memberships $000,110,101,011$ to $0000,1001,0101,0011$ respectively and every odd word to $0001$. Every cube edge maps to an edge. The output shores give $U,V,W,UVW$, proving the inequality. For $i\notin S$ put $T=[k]\setminus(S\cup\{i\})$. Complement symmetry gives
\[
       2b_i=I(i:S)+I(i:T)\ \ge\ \sum_{j\ne i}n_{ij}.
\]
If all these inequalities are equalities, then $I(i:S)=\sum_{j\in S}n_{ij}$. Adding the elements of a set one by one gives assertion 2. Its expected value is $\sum_{i<j}n_{ij}/4$, proving assertion 3.

Choose a minimizing shore for every mask. Its membership signs are random variables $Y_v$ under the uniform mask. Terminal signs $X_i=Y_i$ are independent and uniform. Put $D(u,v)=\Pr(Y_u\ne Y_v)$. Then $D(i,j)=1/2$ for distinct terminals and
\[
                   \EE f(A)=\sum_{uv}c_{uv}D(u,v).
\]
For $0<s<1/4$ the balls $B_i(s)=\{v:D(v,i)<s\}$ are disjoint and isolate their terminals. The integrated number of times an edge $uv$ crosses their boundaries is at most $D(u,v)$. If only one centre is involved this follows from the triangle inequality, including truncation at $1/4$. For two different centres the total length is
$1/2-D(i,u)-D(j,v)\le D(u,v)$. Consequently
\begin{equation}\label{Integral-Pairs:sweep}
       \frac14\sum_i b_i\le
           \int_0^{1/4}\sum_i c(\partial B_i(s))\,ds
                  \le \EE f(A).
\end{equation}

Assume equality. Every positive edge attains its length bound. Each ball at a radius sufficiently close to $1/4$ from below has cost $b_i$, since the graph is finite. Contract $B_i=\{D(v,i)<1/4\}$ to $i$. Among outside vertices identify identical sign profiles. Every positive edge with both endpoints outside had zero integrated length and therefore identical endpoint profiles. The remaining outside vertices form an independent set. If such a vertex $v$ has a positive edge to a ball, say from $u\in B_i$, then equality gives
\[
          D(u,v)=1/4-D(i,u),\qquad D(i,v)=1/4 .
\]
The second equality uses $v\notin B_i$. Thus every terminal neighbour has $\EE X_iY_v=1/2$. Four neighbours would give
\[
            2=\EE Y_v(X_1+X_2+X_3+X_4)
                     \le\EE|X_1+X_2+X_3+X_4|=3/2
\]
after relabelling. There are at most three.

It remains to check that contraction preserved all the minima. Assign the old signs to the outside vertices and the terminal signs to the balls. A terminal edge pays in expectation half its weight and an edge to an outside vertex pays one quarter. The expected sum is exactly $\sum_i c(\partial B_i)/4=\EE f(A)$. This assignment lifts to a feasible shore for every original mask, so its pointwise excess is nonnegative. Full support makes the excess zero on every mask. The quotient therefore preserves every minimum.

A star on three terminals with spoke weights $a,b,c$ has singleton values $u=\min(a,b+c)$, $v=\min(b,a+c)$, $w=\min(c,a+b)$. On these terminals symmetry determines all values. The triangle with edge weights $(u+v-w)/2,(v+w-u)/2,(w+u-v)/2$ realizes them since the singleton values obey the triangle inequalities. With fewer than three neighbours the minimum is a single edge of weight the smaller spoke or zero. The quotient thus has a terminal-only real realization, which gives assertion 1 directly.
\end{proof}

The proof characterizes all completions of saturated data. Conversely any nonnegative symmetric integers $n_{ij}$ with even weighted degrees give integer saturated data by setting $b_i=\sum_{j\ne i}n_{ij}/2$ and using assertion 2. Every cut sum is even before division by two. In particular the whole table takes integer values.

\section{Parity and capacities on triangles}
Let $G$ now denote the simple support graph on the terminals with edges $e=ij$ for which $n_e=n_{ij}>0$. For a collection $\mathcal T$ of distinct triangles of $G$ let $m_e(\mathcal T)$ count the triangles containing $e$.

\begin{maintheorem}\label{Integral-Pairs:packing}
For saturated integer data and an integer scale $l\ge1$, the minimum number of hidden vertices in an integral realization at scale $l$ is
\[
   \min_{\mathcal T}|\mathcal T|\quad\text{subject to}\quad
        m_e(\mathcal T)\le l n_e,\qquad
        m_e(\mathcal T)\equiv l n_e\pmod2\quad(e\in G).
\]
The minimum of an empty feasible set is $+\infty$. The conclusion is the same for the pair list alone or for the whole table determined by it.
\end{maintheorem}
\begin{proof}\phantomsection\label{Integral-Pairs:pf:packing}
Reduce to stars and ordinary edges by Theorem~\ref{Integral-Pairs:rigid}. A star with weights $u,v,w$ contributes
\[
             (u+v-w,\ v+w-u,\ w+u-v)
             \equiv (u+v+w)(1,1,1)\pmod 2
\]
in doubled edge units. Subtract $(1,1,1)$ in the odd case. The remainder is even and nonnegative, so direct edges realize it. The subtracted triple is a single unit star. Two copies of that star can be replaced by the three ordinary edges of the triangle. Hence a realization with $h$ hidden vertices gives a set $\mathcal T$ of at most $h$ distinct triangles and
\[
                    l n_e=m_e(\mathcal T)+2c_e,\qquad c_e\in\mathbb Z_{\ge0}.
\]
Conversely these equations prescribe a network with $|\mathcal T|$ hidden vertices, using one star per triangle and direct capacities $c_e$.
\end{proof}

\begin{theorem}\label{Integral-Pairs:odd}
For saturated integer data every even multiplier is feasible with no hidden vertices. Some odd multiplier is feasible if and only if the odd edges form a boundary in the clique complex of $G$ over $\FF_2$. Existence of an odd multiplier is decidable in polynomial time. For $k\ge3$, if one exists, its least value is at most the largest odd integer at most $k-2$.

For $k\ge3$ every odd $t$ with $1\le t\le k-2$ occurs as the first odd multiplier on $k$ terminals. Among all real-feasible integer singleton and pair lists, the multiplier sets are precisely the positive evens, or the positive evens together with all odd integers starting at some odd $t$.
\end{theorem}
\begin{proof}\phantomsection\label{Integral-Pairs:pf:odd}
The odd edges form a cycle modulo two because every weighted degree is even. The boundary matrix from triangles to edges is the incidence matrix over $\FF_2$. Solving its linear system is necessary by Theorem~\ref{Integral-Pairs:packing}. An edge lies in at most $k-2$ triangles. For $n_e=1$ the load is odd, hence at most the largest odd integer $s\le k-2$. For $n_e\ge2$ use $2s\ge k-2$ when $k\ge3$. This proves sufficiency at every odd scale at least $s$. Even scales use only edges.

Take two vertices joined by an edge and $t$ further vertices each adjacent just to these two. Use $n_e=1$ on all edges. Since $t$ is odd the degrees are even. The two private edges of each triangle force its selection at odd scale. The common edge is therefore used $t$ times, proving the claim after padding by isolated terminals. The four-cycle with unit doubled weights gives the evens alone.

For general pair lists gluing adds realizable scales. Scale two always works. Indeed put $r_i=b_i-\frac12\sum_{j\ne i}n_{ij}\ge0$. A terminal graph of edge weights $n_{ij}/2$ and a star with spokes $r_i$ suffice. To check this, summing the monogamy lower bound for $I(i:S)$ as elements are added gives
\[
     f(T)\le\sum_{i\in T}b_i-\sum_{\{i,j\}\subseteq T}n_{ij}.
\]
Take $T$ complementary to a pair and subtract the terminal graph's contribution. This gives $r_i+r_j\le\sum_{l\ne i,j}r_l$, so on each pair and singleton the star cuts its own spokes. Doubling makes all capacities integral. The saturated examples realize every resulting possibility as $k$ varies.
\end{proof}

\begin{corollary}\label{Integral-Pairs:quadratic}
The maximum finite minimum number of hidden vertices for integral recognition of saturated lists is $\Theta(k^2)$.
\end{corollary}
\begin{proof}\phantomsection\label{Integral-Pairs:pf:quadratic}
In an optimal collection the edge incidence columns are independent over $\FF_2$. A dependence could be deleted and would preserve both conditions of Theorem~\ref{Integral-Pairs:packing}. Thus $\binom{k}{2}$ suffices. For a matching order take a complete tripartite graph with three sets of size $s=\lfloor k/3\rfloor$ and unit doubled weights. For each $i,j\in\mathbb Z/s\mathbb Z$ use the triangle $(i,j,i+j)$, in the order of the parts. These triangles partition the edges. Every feasible collection at scale one must cover each edge once and therefore has $s^2$ members.
\end{proof}

\section{A fixed numerical range}
Holyer proved NP-completeness of decomposing the edges of a graph into triangles \cite{holyer}. For the numerical restriction we give the needed regular version. We use the triangular torus of that construction, with disjoint triangular holes and an additional regularization.

\begin{lemma}\label{Integral-Pairs:regular}
It is NP-complete to decide whether the edges of a simple $12$-regular graph can be partitioned into triangles. Even with a collection of distinct triangles covering each edge once or three times given, it is NP-hard to distinguish a partition from the case where every such collection covers at least a fixed positive fraction of the edges three times.
\end{lemma}
\begin{proof}\phantomsection\label{Integral-Pairs:pf:regular}
We start with the bounded occurrence gap theorem for 3-SAT \cite[Section 2.1]{feige}. It is NP-hard to distinguish satisfiable formulas from formulas in which every assignment violates a fixed positive fraction of the clauses, with an absolute bound on occurrences. We reduce to positive triples requiring exactly one true variable, with at most three occurrences per variable.

Assign three selector variables to each clause and require exactly one to be true. For the selector $s$ at literal $L$ impose the same condition on $s,\neg L,z$ with fresh $z$. This is equivalent after projection to $s\le L$. For every negated variable $\neg x$ use a fresh $y$ constrained by the positive triple $(x,y,q)$ with $q$ forced false. To force it, add
\[
                (a,b,q),\quad(a,b,r),\quad(q,r,c)
\]
with fresh letters. The first two give $q=r$, hence both are false, and the constraints extend this choice. Each original clause now has its own constant number of constraints with private auxiliary variables. A false clause requires at least one failure.

Finally replace each variable by one copy per occurrence. For two or more copies enforce equality between successive copies cyclically by $(x_i,p,q),(x_{i+1},p,q)$ with fresh $p,q$ for each link. Each copy occurs at most three times. Variables within each triple are distinct. The number of copies per old variable was bounded by an absolute constant. If its copies disagree, some link fails. Making them agree arbitrarily can therefore spoil only a bounded number of old constraints per failed link. The number of triples is linear in the original size, and a fixed positive gap survives. In particular every system has the all-true assignment satisfying the parity of every triple, even when the required exact counts are impossible.

For each variable use a separate triangular torus on $(\mathbb Z/36\mathbb Z)^2$, with edge differences
$\pm(1,0),\pm(0,1),\pm(1,-1)$. Its only triangles are the unit faces. Indeed consecutive neighbours in the six-cycle around a vertex are the only adjacent pairs among its neighbours. The faces have two orientations, with opposite orientations across every edge.

At each occurrence remove the three edges joining the midpoints of a triangular patch of side two. The patch consists of four unit faces, all destroyed by this deletion. Use translates of the patch with vertices $(0,0),(2,0),(0,2)$ or its negative, at shifts $(0,0),(12,0),(24,0)$ for successive occurrences. Each hole is an induced six-cycle, and the outside faces incident to its six edges all have the same orientation. Reversing the patch interchanges the orientations. The three corners keep degree six and the three midpoints have degree four.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}[shift={(1.75,1.32)},scale=1.18]
\coordinate (a) at (0,0);\coordinate (b) at (1,0);\coordinate (c) at (2,0);
\coordinate (d) at (1.5,.866);\coordinate (e) at (1,1.732);\coordinate (f) at (.5,.866);
\foreach \i/\j/\x/\y in {a/b/.5/-.866,b/c/1.5/-.866,c/d/2.5/.866,d/e/2/1.732,e/f/0/1.732,f/a/-.5/.866}{
\filldraw[fill=MidnightBlue!12,draw=MidnightBlue] (\i)--(\x,\y)--(\j)--cycle;}
\draw[BrickRed,very thick] (a)--(b)--(c)--(d)--(e)--(f)--cycle;
\draw[BrickRed,dashed] (b)--(d)--(f)--cycle;
\foreach \u in {a,c,e}{\fill[MidnightBlue] (\u) circle(2.15pt);}
\foreach \u in {b,d,f}{\draw[thick,fill=white] (\u) circle(2.15pt);}
\end{scope}
\node[MidnightBlue] at (2.9,4.02){\textbf{One occurrence}};
\foreach \x/\ordinal/\parity in {7.17/{1}/0,10.02/{2}/1,12.87/{3}/0}{
\node at (\x,3.51){hole $\ordinal$};
\draw[BrickRed,thick] (\x,2.12) ++(90:1.02) \foreach \a in {150,210,270,330,390,450}{--++(0,0) -- ({\x+1.02*cos(\a)},{2.12+1.02*sin(\a)})};
\foreach \i in {0,...,5}{
\pgfmathtruncatemacro{\col}{mod(\i+\parity,2)}
\ifnum\col=0
\fill[MidnightBlue] ({\x+1.02*cos(90+60*\i)},{2.12+1.02*sin(90+60*\i)}) circle(2.55pt);
\else
\draw[thick,fill=white] ({\x+1.02*cos(90+60*\i)},{2.12+1.02*sin(90+60*\i)}) circle(2.55pt);
\fi}}
\node[MidnightBlue] at (10.02,4.02){\textbf{One constraint}};
\node at (10.02,.56){degree at the top vertex $=2+4+2+4$};
\end{tikzpicture}
\caption{Deleting the dashed triangle on the left leaves six boundary edges. Each outside face has the same orientation. To identify three holes on the right, match corresponding vertices after shifting the corner positions of the middle hole by one step. Filled vertices are corners and open vertices are midpoints.}\label{Integral-Pairs:holes}
\end{figure}

The remaining faces of one variable are connected by adjacency across nonboundary edges. For instance, join interior points in the torus minus the disjoint closed triangular patches. A path avoiding vertices and crossing edges transversely gives the required sequence. Every nonboundary edge belongs to precisely two remaining faces. Hence a decomposition must use precisely one orientation throughout that variable. Use the same patch orientation throughout. Declare the orientation facing the hole true. Its selection covers all six boundary edges.

Identify the boundary cycles for each constraint, taking one copy of each identified edge. For three holes offset one cycle by one step so that no vertex is a corner in all three. There is no new triangle. Indeed different boundary cycles in a variable have no edge between them, each cycle is induced, and every nonboundary vertex belongs to only one variable. A triangle using a nonboundary vertex must already have belonged to that variable. The graph is simple. Each identified vertex has two boundary neighbours and contributes two or four additional neighbours from each variable, at most $2+4+4+2=12$ altogether. All degrees are even. Each boundary edge is covered once precisely when its constraint holds.

More generally suppose every edge is covered once or three times by distinct triangles. Every nonboundary edge is covered once because it lies in just two faces. Hence the same propagation forces one orientation per variable. A failed triple now covers its six edges three times. These edges are distinct across triples. There are only a constant times as many edges as triples since each variable has at least one occurrence. Consequently in the negative case at least a fixed positive fraction of edges have load three. Conversely the all-true assignment gives an explicit collection with loads one and three.

Finally take $21$ disjoint copies indexed by $(a,j)\in\{0,1,2\}\times\mathbb Z/7\mathbb Z$. For each old vertex $v$ of degree $d_v$, add between its copies the triangles with indices
\[
                 (0,j),\quad(1,j+t),\quad(2,j+2t)
       \qquad\left(0\le t<(12-d_v)/2,\quad j\in\mathbb Z/7\mathbb Z\right).
\]
They are edge-disjoint by the three index differences and give degree twelve. Edges within one copy and edges between copies of a single vertex cannot occur in a mixed triangle, since the third edge would change both indices. These additions always decompose, leaving precisely the old problem in each copy. The fraction of original edges stays bounded below by a positive constant since the old minimum degree is at least four. The given collection extends by the added triangles. The converse certificate is the list of triangles.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Integral-Pairs:hard}]\phantomsection\label{Integral-Pairs:pf:hard}
Use the graph of Lemma~\ref{Integral-Pairs:regular} with every edge of weight $1/2$ and every vertex a terminal. The cut values are integral by even degrees and are at most $6d$ on the listed sets. Each pair value is $12$ minus the edge indicator. The data are saturated and have $n_e=1$ on each edge, so Theorem~\ref{Integral-Pairs:packing} requires a triangle decomposition at scale one. Such a decomposition realizes all sets, independently of the cutoff $d$. The supplied collection gives an integral realization at scale three by the same theorem. Writing the list takes polynomial time for fixed $d$.

For unary membership choose one minimizing shore per requested entry of an integral realization. Mark positive edges crossing at least one chosen shore. Their total capacity is at most the sum of all entries. Contract components of unmarked positive edges, which preserve all the selected shores, and drop any isolated hidden vertices. Terminals stay distinct since every singleton is tested. The number of remaining vertices and the total weight are polynomial in unary length. Minimum cuts verify the certificate. Finally for singleton data alone the conditions are nonnegativity, zero at the empty set and $b_i\le\sum_{j\ne i} b_j$ by subadditivity. A star with spokes $b_i$ suffices.

If a further terminal is excluded from all entries, the singleton construction uses one direct edge of weight $b_i$ to it from each listed terminal. For the hardness construction let $T$ denote all the listed terminals. The inequality for $f(T)$ in Theorem~\ref{Integral-Pairs:odd} uses only singleton and pair data in $T$. Its right side is zero by saturation. Hence no positive path connects any listed terminal to the additional one. Removing its component leaves a realization on the original terminals. Conversely an isolated terminal extends every realization. The unary certificate argument is unchanged since the listed singleton masks separate all distinct terminals.
\end{proof}

\section{Finding the first odd scale and minimizing order}

\begin{maintheorem}\label{Integral-Pairs:gap}
For every fixed odd $t\ge1$ it is NP-hard to distinguish first odd multiplier $t$ from $t+2$ on saturated integer pair data. One can give realizations at scales two and $t+2$, with all $b_i=6t$ and $b_{ij}\in\{12t-1,12t\}$.

For some absolute $\eta>0$, given an integral network on $k$ terminals it is NP-hard to distinguish minimum integral hidden order $2k$ from order at least $(1+\eta)2k$, even when the given network is a sum of terminal edges and unit three-spoke stars and has $b_i=18$, $b_{ij}\in\{33,36\}$. One may ask for preservation of the whole table or just all singleton and pair values.
\end{maintheorem}
\begin{proof}\phantomsection\label{Integral-Pairs:pf:gap}
Use the graph in Lemma~\ref{Integral-Pairs:regular}. For each old edge add $t-1$ new vertices adjacent only to its ends. The old degrees become $12t$. Raise all degrees to $12t$ by the same copy construction, using $\mathbb Z/(6t+1)\mathbb Z$ in place of $\mathbb Z/7\mathbb Z$ and $(12t-d_v)/2$ shifts. Twice the shift determines the shift since the modulus is odd. No mixed triangle occurs and the edges between copies have their own partition.

Give every edge doubled weight one. At an odd scale all $t-1$ private triangles at an old edge are forced by their two private edges. Indeed these belong to no other triangle even after taking copies. At least one more triangle is needed on the old edge by parity. At scale $t$ exactly one more is allowed, giving precisely the partition problem. At scale $t+2$ the supplied collection on the old edges suffices. Theorem~\ref{Integral-Pairs:packing} gives both the claim and the stated realizations.

For the second assertion use the original $12$-regular graph with doubled weights three. The supplied collection gives an integral network by Theorem~\ref{Integral-Pairs:packing}. Each feasible collection has loads one and three. With $e_3$ edges of load three, its cardinality is
\[
                   \frac{6k+2e_3}{3}=2k+\frac{2e_3}3 .
\]
In the positive case a partition attains the lower bound. In the negative case the second part of Lemma~\ref{Integral-Pairs:regular} gives the asserted gap. Saturation makes the two preservation requirements equivalent.
\end{proof}

Thus even when the input is an integral graph, allowing a sufficiently small fixed relative error on the listed values leaves the second gap intact. For example a two-sided relative error below $1/36$ forces agreement by integrality. The same conclusion holds for this family if the relative requirement extends to all terminal sets, since each optimal solution for the listed values already gives all the other values.

\clearpage
\endgroup
\begingroup
\def\theHsection{XIV.\arabic{section}}
\def\theHmaintheorem{XIV.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{XIV.\arabic{figure}}
\def\theHtable{XIV.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{XIV.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{XIV. Odd integral multiples of terminal cut data}{chapterXIV}
\phantomsection\label{part-Odd-Scales}
\markboth{Eren Ercan}{Part XIV}
\begin{center}
{\scshape Part XIV}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Odd integral multiples of terminal cut data\end{minipage}
\end{center}

\newcommand{\pglink}[1]{\hyperref[Odd-Scales:#1]{p.~\pageref*{Odd-Scales:#1}}}
\newcommand{\EE}{\mathbb E}
\newcommand{\FF}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\section{A test for odd multiples}

Let $K$ consist of $k\ge3$ labelled terminals. In a finite undirected network with nonnegative edge weights, write $f(S)$ for the minimum cost of a cut placing exactly the terminals of $S$ on one side. All other vertices are hidden. We consider either $K$ alone or $K$ with one further terminal $p$. In the latter case $p$ never belongs to a requested set.

Given integers $b_i,b_{ij}$ for $i,j\in K$, $i\ne j$, with $b_{ij}=b_{ji}$, a multiplier $l\ge1$ is feasible if some network with integral weights has $f(i)=l b_i$ and $f(ij)=l b_{ij}$. Juxtaposition denotes union. We first assume the values at scale one are realizable over the reals. The inequalities in Section~\ref{Odd-Scales:real} test this directly. Form
\[
        n_{ij}=b_i+b_j-b_{ij},\qquad
        R_i=2b_i-\sum_{j\ne i}n_{ij}.
\]
Both are nonnegative. Call $i$ saturated if $R_i=0$ and put $Z=\{i:R_i=0\}$.

Give the edge $ij$ the integer label $n_{ij}$. Add a new vertex $z$ with edge labels $n_{iz}=R_i$, deleting all edges with zero label. Write $G$ for this simple support graph. The set $O$ of edges with odd label has even degree at every vertex. We regard edge sets as vectors over $\FF_2$. A triangle has boundary the sum of its three edges. The symbol $\partial$ denotes the resulting linear map from triangle sets to edge sets.

\begin{maintheorem}\label{Odd-Scales:scales}
Some odd multiplier is feasible if and only if
\begin{equation}\label{Odd-Scales:equation}
                       \partial C=O
\end{equation}
has a solution in triangles of $G$. Equivalently $O$ is zero in the first homology of its clique complex over $\FF_2$. Put
\[
             s_k=2\lfloor(k-3)/2\rfloor+1 .
\]
If the system is soluble, every odd $l\ge s_k$ is feasible. Every even $l$ is feasible. With an omitted terminal the same assertions apply with $s_k$ replaced by $s_{k+1}$. For every odd $1\le t\le s_k$ there is a list on $k$ terminals whose first odd multiplier is $t$ in both models. With an omitted terminal this holds up to $s_{k+1}$.
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Odd-Scales:scales]{Odd multiples}&A boundary equation decides existence. The sharp upper bound is $s_k$.&\pglink{pf:scales}\\
\hyperref[Odd-Scales:split]{One equality}&A single saturated terminal separates from every integral network representing the full table.&\pglink{pf:split}\\
\hyperref[Odd-Scales:minimum]{Minimum order}&At any scale one can eliminate every saturated terminal, paying one vertex per selected triangle.&\pglink{pf:minimum}\\
\hyperref[Odd-Scales:large]{Large residuals}&A capacity constraint on the boundary equation suffices when the remaining spokes are large.&\pglink{pf:large}\\
\hyperref[Odd-Scales:sharp]{Endpoint}&A network with two types of stars attains the even-$k$ endpoint in the exceptional case.&\pglink{pf:sharp}\\
\hyperref[Odd-Scales:witness]{Binary data}&Near equality away from a logarithmic number of terminals gives short integral witnesses.&\pglink{pf:witness}\\
\bottomrule
\end{tabularx}\end{center}

In particular if every $R_i$ is positive then every list passes the test. Each odd edge on $K$ can be completed to a triangle through $z$. More generally, it suffices to enforce the boundary equation on edges incident to $Z$, using only triangles on $K$ meeting $Z$. Indeed the remaining cycle is supported on $K\setminus Z$ and $z$, so one can fill it by the same construction.

The distinction between one prescribed scale and eventual odd feasibility is substantial. For saturated lists a prescribed odd scale imposes upper capacities on the boundary equation. At scale one this includes partitioning the edges of an even graph into triangles. The decision problem is NP-complete even for simple $12$-regular graphs \hyperref[part-Integral-Pairs]{Part~XIII}. Here Gaussian elimination and an explicit construction suffice to test and realize the last possible threshold. The proof uses no complexity assumption.

\section{Real data and a single equality}\label{Odd-Scales:real}
For disjoint terminal sets define $I(A:B)=f(A)+f(B)-f(AB)$. Subadditivity gives $I\ge0$. Monogamy \cite{hhm} states that
\[
        I(A:BC)\ge I(A:B)+I(A:C)
\]
for disjoint $A,B,C$. To recall the proof, choose minimizing shores on $AB,AC,BC$. Map the three membership bits of each vertex to four by
\begin{equation}\label{Odd-Scales:cube}
000\mapsto0000,\quad 110\mapsto1001,\quad 101\mapsto0101,\quad
011\mapsto0011,\quad \text{all odd words}\mapsto0001.
\end{equation}
Adjacent inputs have adjacent outputs. The output shores separate $A,B,C,ABC$. Comparing the two sums of cut costs proves the inequality. At equality all four shores minimize individually, and Hamming distance is preserved across every positive edge.

In a full network the sum of the mutual informations $I(i:j)$ over all other terminals is at most $2f(i)$ by monogamy and symmetry. This proves $R_i\ge0$ even if $p$ is omitted. In the ordinary model the remaining tests are
\begin{equation}\label{Odd-Scales:balance}
             R_i+R_j\le \tfrac12\sum_{a\in K} R_a \qquad(i\ne j).
\end{equation}
Indeed for $T\subseteq K$ add elements successively and use monogamy to get
\[
       f(T)\le\sum_{i\in T} b_i-\sum_{ij\subseteq T}n_{ij},
\]
where each unordered pair occurs once. Take $T=K\setminus\{i,j\}$ and use symmetry to get \eqref{Odd-Scales:balance}. Conversely take the edges of $G$ with weights half their labels, making $z$ hidden in the ordinary model and taking $z=p$ otherwise. Under \eqref{Odd-Scales:balance} the star cuts its selected spokes for every requested mask. For an omitted terminal this holds automatically. This proves sufficiency of $n,R\ge0$ and, when applicable, \eqref{Odd-Scales:balance}. Doubling the weights settles even multipliers.

\begin{maintheorem}\label{Odd-Scales:split}
Suppose a network has integral weights and $i$ is saturated. Its full cut table is a sum of the tables of
\begin{enumerate}
\item terminal edges incident to $i$ with integral weights,
\item unit three-spoke stars with distinct triples of neighbours, each triple containing $i$,
\item an integral network on the remaining terminals.
\end{enumerate}
The number of stars plus the number of hidden vertices in the remaining network is at most the original number of hidden vertices. Any omitted terminal is allowed among the remaining terminals and is absent from the first two parts.
\end{maintheorem}

\begin{proof}\phantomsection\label{Odd-Scales:pf:split}
Scale one suffices by using the given network's own data. Equality in the summed bound implies $I(i:p)=0$ if $p$ is present. For every set $S$ of other terminals, with complement $T$ among them,
\[
  2f(i)=I(i:S)+I(i:T)\ge\sum_{j\ne i}I(i:j)=2f(i).
\]
Thus $I(i:S)=\sum_{j\in S} I(i:j)$. Monogamy is tight for every triple containing $i$.

For each terminal subset choose its least minimizing shore. These shores are increasing with the terminal set, by uncrossing. Least shores for disjoint sets are disjoint since replacing both by their differences cannot increase the sum of their costs. This follows from submodularity after complementing one shore. Restrict attention first to the pair shores. The family of pairs whose shores contain a vertex is intersecting. Any two members share a terminal, and a third missing that terminal must complete their triangle. In the triangle case no further pair is possible.

For each triple containing $i$ apply \eqref{Odd-Scales:cube} to its three chosen pair shores. Each of the regions with membership in exactly two shores is a minimizing singleton shore for the common terminal. For each terminal $a$ take the union $B_a$ of its least singleton shore and all the singleton regions obtained for $a$. The union is again minimizing by submodularity. These unions are disjoint. Indeed a vertex in two of a triple's shores and absent from the third belongs only to pairs containing the common terminal, by the intersecting-family observation. A vertex of a least singleton shore belongs to every pair shore for that terminal and no disjoint pair shore.

Contract each $B_a$ to $a$. This preserves the whole table. For any minimizing shore adjoining a minimizing singleton on the selected side, or deleting it on the other side, preserves optimality by uncrossing. Use these adjusted pair shores in the quotient. Outside the contracted sets the memberships have not changed.

Consider a remaining vertex belonging to all three pair shores of a triple containing $i$. In \eqref{Odd-Scales:cube} the word $111$ loses distance to $000$ and to every word of weight one. Hence a positive edge from this vertex can only reach another such vertex or a word of weight two. The latter vertices are the three terminals after contraction. To preserve the full table, observe that the region and its incident edges constitute a network on just these three terminals, attached to the rest only there. Its entire contribution is determined by three integer singleton values $u,v,w$ by symmetry. This remains true with repeated components.

The doubled triangle weights $u+v-w,v+w-u,w+u-v$ are nonnegative and have common parity. In even parity use terminal edges. In odd parity subtract one from each, realize the even remainders by edges and add one star with three unit spokes. At most one hidden vertex is used for each nonempty region. Any edges between the two terminals different from $i$ can be left in the remaining graph.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[MidnightBlue!5] (0,0) rectangle (7.25,4.2);
\fill[BurntOrange!7] (7.45,0) rectangle (14.7,4.2);
\node[MidnightBlue] at (3.62,3.77){\textbf{A tight triple}};
\node[MidnightBlue] at (11.07,3.77){\textbf{After removing its contribution}};
\foreach \x/\y/\letter/\word in {1/1/j/101,6.25/1/h/011,3.62/2.98/i/110}{
 \draw[thick,MidnightBlue] (3.62,1.48)--(\x,\y);
 \node[draw=MidnightBlue,fill=white,rounded corners=2pt] at (\x,\y){$\letter$\, $\word$};}
\node[draw=BrickRed,rounded corners=2pt,fill=white] at (3.62,1.48){$111$};
\node at (3.62,.38){only three terminal neighbours};
\node[draw,circle,fill=white,inner sep=2pt] (v) at (11.07,2.96){$i$};
\foreach \x/\y/\lab in {8.9/1.18/j,11.07/1.18/h,13.24/1.18/a}{
 \draw[thick,MidnightBlue] (v)--(\x,\y);
 \draw[draw=BrickRed,fill=white] (\x,\y) ellipse (.84 and .49);
 \node at (\x,\y){$V_{\lab}$};}
\node at (11.07,.34){disjoint remainders of pair shores};
\end{tikzpicture}
\caption{The input order on the left is $ij,ih,jh$. Equality excludes every edge from the $111$ region to a word of weight zero or one. After the three-terminal parts have been removed, equality in the sum forces all remaining sets $V_j$ to be minimizing singleton shores.}
\end{figure}

Remove the entire three-terminal parts just treated and keep their decompositions separately. In the remaining network the restrictions of the pair shores still minimize, since each removed part could be optimized separately. Saturation of $i$ persists since each removed part contributes zero residual. Every remaining hidden vertex is now in at most one pair shore involving $i$. Indeed two such memberships would have caused contraction or removal in that triple.

Let $S_{ij}$ denote these remaining shores. Put $V_j=S_{ij}\setminus\{i\}$ and let $p_j$ be the weight from $i$ to $V_j$. The $V_j$ are disjoint, contain $j$ and no other terminal, and the degree of $i$ is its current singleton value. With $c(V_j)$ denoting boundary weight, all values now taken in the remainder, we have
\[
        I(i:j)=2p_j-\big(c(V_j)-f(j)\big)\le 2p_j.
\]
Summing gives equality throughout since $\sum p_j\le f(i)$. Each $V_j$ can therefore be contracted to $j$ preserving all minima. Every positive edge at $i$ now ends at a terminal. Remove these edges and $i$. The claimed count follows by disjointness of the removed regions. No positive edge or unit star involving both $i$ and $p$ is possible since $I(i:p)=0$ and each contribution is nonnegative.
\end{proof}

\section{Eliminating saturated terminals}
For the next statement, work at the scale in question, multiplying the original data first. Let $P=K\setminus Z$. Write $m_e(C)$ for the load of a set $C$ of distinct triangles on an edge $e$. Use only triangles on $K$ meeting $Z$, and impose
\begin{equation}\label{Odd-Scales:bounded}
 m_e(C)\le n_e\quad(e\subseteq K),\qquad
 m_e(C)\equiv n_e \pmod 2\quad(e\cap Z\ne\varnothing).
\end{equation}
Use $e$ for unordered pairs and assign zero to absent labels. On $P$ keep $R_i$ and set $n'_{ij}=n_{ij}-m_{ij}(C)$. The new singleton values are $(R_i+\sum_{j\in P\setminus\{i\}}n'_{ij})/2$, and the pair values follow by subtraction of $n'_{ij}$. These are integer data since triangle removal changes each degree by an even amount and the remaining edges incident to $Z$ have even labels. The omitted terminal, if present, stays in the problem.

\begin{theorem}\label{Odd-Scales:minimum}
Write $a$ for the minimum number of hidden vertices in an integral realization, with value $+\infty$ if none exists. With the above notation,
\[
        a(K;n,R)=\min_{C\ { \rm satisfying}\ \eqref{Odd-Scales:bounded}}
                    \big(|C|+a(P;n',R|_P)\big).
\]
The empty list has minimum zero.
\end{theorem}
\begin{proof}\phantomsection\label{Odd-Scales:pf:minimum}
Apply Theorem~\ref{Odd-Scales:split} successively at the terminals in $Z$. Ordinary edges and unit stars each have zero residual vector, so subsequent equalities survive. Every star removed contains the terminal being eliminated. Two copies on the same triple could also be replaced by three edges. The remaining doubled weights at the eliminated terminals are even after these triangles have been counted. All ordinary edges between terminals still present can stay in the remainder. This proves the lower bound, with the prescribed residual data.

Conversely add each selected triangle as a unit star and each remaining even incidence at an eliminated terminal as an ordinary edge of half its label. This restores the full list using precisely the asserted number of vertices.
\end{proof}

\begin{corollary}\label{Odd-Scales:large}
If $R_i\ge |P|-1$ for every $i\in P$, integral realization is equivalent to \eqref{Odd-Scales:bounded}. It then admits at most $\binom k2+1$ hidden vertices.
\end{corollary}
\begin{proof}\phantomsection\label{Odd-Scales:pf:large}
Complete the remaining odd edges on $P$ to triangles through $z$. At $i$ their number is at most $|P|-1$ and has the parity of $R_i$. The unused weights in the augmented graph are even. Realize each triangle by a unit star, add the even remainders as ordinary edges, and use $z$ as in Section~\ref{Odd-Scales:real}. On $P$ the balance inequalities persist because all deleted residuals were zero. For the order bound discard a dependent set of triangle columns over $\FF_2$ from a solution of \eqref{Odd-Scales:bounded}, repeating until independent, using only rows incident to $Z$. The loads decrease and the required parities remain. At most $\binom k2-\binom{|P|}2$ triangles remain there. Add at most $\binom{|P|}2$ further stars and possibly $z$.
\end{proof}

\section{The sharp threshold}
\begin{lemma}\label{Odd-Scales:sharp}
If \eqref{Odd-Scales:equation} is soluble and $l$ is odd with $l\ge s_k$ in the ordinary case or $l\ge s_{k+1}$ with an omitted terminal, the scaled list has an integral realization of order polynomial in $k$, constructible in polynomial time in the binary input length including $l$.
\end{lemma}
\begin{proof}\phantomsection\label{Odd-Scales:pf:sharp}
First suppose a terminal is omitted. Use a solution of \eqref{Odd-Scales:equation} on $G$ directly. An edge occurs at most $k-1$ times and its load has the parity of its label. Thus for an odd multiplier at least the largest odd integer at most $k-1$ the load is within capacity, since at label one it must be odd. Replace the triangles by unit stars and the even remainders by terminal edges, with $z=p$.

In the ordinary case use the original unscaled labels $n,R$. When $Z$ is nonempty, solve the equation restricted to pairs meeting $Z$ and choose the resulting triangles on $K$ meeting $Z$. At $l n_e$ with $n_e\ge2$ the load bound holds since $2s_k\ge k-2$. On an edge meeting $Z$ with $n_e=1$ the load is odd, so at most $s_k$. If $P$ is nonempty, \eqref{Odd-Scales:balance} gives $|P|\ge4$. Each edge inside $P$ then occurs at most $k-|P|$ times. The remaining positive residuals at scale $l$ are at least $l$. Corollary~\ref{Odd-Scales:large} applies if $l\ge |P|-1$. In the only smaller case, $k$ is even, $|P|=k-1$ and $l=k-3$. A residual equal to $l$ is odd, so the number of remaining odd neighbours is at most $k-3$. The same proof applies.

It remains to treat $P=K$. The hub construction of Corollary~\ref{Odd-Scales:large} again works except possibly when $k$ is even and $l=k-3$. Remove unit triangles on $K$ whenever all three current edge labels are odd, subtracting one from each. In this paragraph the labels are at scale $l$. This keeps residuals fixed. The remaining odd edges are triangle-free. To fill through the hub, a shortage at $i$ requires $R_i=1$ and all $k-1$ incident edges odd. The odd edges then form precisely the full star at $i$. In particular all $R_j$ are positive odd integers. The problem is to realize these odd interactions without spending two more units on the spoke at $i$ than it has.

Write $H=\tfrac12\sum R_j$ in unscaled units. Call a pair tight if $R_a+R_b=H$. This is the family of pairs of maximum sum whenever it is nonempty. In the present case $H$ is integral by parity. If $k=4$ all residuals coincide by \eqref{Odd-Scales:balance}. The star with two units on the spoke at $i$ and one at each other terminal realizes precisely the required odd pattern with residual one at every terminal. Add the remaining even edge labels as ordinary edges.

For $k\ge6$, if the tight pairs do not have a common endpoint, they are the three pairs on three largest equal entries. Indeed a unique largest entry would occur in every tight pair, and four equal largest entries with a tight pair would leave zero for the others. In this case take the four-terminal star just used, on $i$ and three neighbours chosen to include all endpoints of tight pairs. Subtract its data. Every residual remains nonnegative. Each tight pair loses two from its sum and two from the half total. Any other pair had slack at least $l\ge3$. Thus balance persists. The centre has $k-4$ remaining odd neighbours and residual $l-1=k-4$. All other remaining odd degrees are at most one, so the hub construction finishes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[MidnightBlue!5] (0,0) rectangle (6.95,4.55);
\fill[BurntOrange!7] (7.15,0) rectangle (14.65,4.55);
\node[MidnightBlue] at (3.5,4.14){\textbf{An omitted terminal}};
\node[MidnightBlue] at (10.9,4.14){\textbf{A common tight endpoint}};
\foreach \j/\y in {1/.93,2/1.65,3/2.37,4/3.09}{
 \draw[MidnightBlue] (.86,2.02)--(3.46,\y)--(6.1,2.02);
 \fill[MidnightBlue] (3.46,\y) circle (1.95pt);}
\draw[thick,BrickRed] (.86,2.02) to[bend left=57] (6.1,2.02);
\foreach \x/\lab in {.86/a,6.1/b}{\node[draw,circle,fill=white,inner sep=2pt] at (\x,2.02){$\lab$};}
\node at (3.5,.37){four forced uses of $ab$};
\foreach \j/\y in {1/.93,2/1.65,3/2.37,4/3.09}{
 \draw[MidnightBlue] (8,2.02)--(9.9,\y)--(11.78,2.02);
 \draw[MidnightBlue] (9.9,\y)--(10.86,\y);
 \fill[MidnightBlue] (10.86,\y) circle (2pt);
 \draw[MidnightBlue,fill=white] (9.9,\y) circle (2.2pt);}
\draw[very thick,BrickRed] (11.78,2.02)--node[above]{$3$}(13.83,2.02);
\foreach \x/\lab in {8/i,11.78/z,13.83/h}{\node[draw,circle,fill=white,inner sep=2pt] at (\x,2.02){$\lab$};}
\node at (10.9,.37){one unit star per ordinary leaf};
\end{tikzpicture}
\caption{The two endpoints for $k=6$. On the left the four middle terminals are saturated and each forces its own triangle. On the right each open circle between $i$ and $z$ is a hidden three-spoke centre. The filled leaves are terminals and $z$ is hidden.}
\end{figure}

Now choose a common endpoint $h\ne i$ of the tight pairs if possible, taking any $h\ne i$ if there are none. Such a choice always exists here. If a tight pair contains $i$, then $R_i=1$ is a smallest entry, so its partner is a largest entry and every other entry equals one. That partner belongs to all tight pairs for $k\ge6$. For each $j\notin\{i,h\}$ join $i,j,z$ by a unit star with its own hidden centre. Add the edge $zh$ of weight $l$ and minimize over $z$. Replacing the unit stars temporarily by half-weight triangles gives ordinary doubled labels one on $ij$ for $j\notin\{i,h\}$. The doubled spoke weights to $z$ are
\[
             k-2\ \text{at }i,\qquad 1\ \text{at each }j,\qquad
                       2l\ \text{at }h.
\]
Their half sum is $2k-5$. Only the pair $ih$ exceeds it, by $l$. Thus the network contributes $n_{ih}=l$, one on each other edge at $i$ and zero on the remaining pairs. The residuals it consumes are $l$ at $h$ and one elsewhere.

The label at $ih$ before the triangle subtractions was at least $l$. Any removed triangle must have three edges absent from the final star, as only odd edges are used. Thus all edges at $i$ are intact. After subtracting the network just constructed, all remaining labels and residuals are nonnegative and even. Pairs containing $h$ lose $l+1=k-2$ from their sum and the same from the half total. All pairs missing $h$ had slack at least $l$, and lose only $k-4$ in slack. The balanced remainder has an ordinary integral hub realization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Odd-Scales:scales}]\phantomsection\label{Odd-Scales:pf:scales}
For an odd feasible scale apply Theorem~\ref{Odd-Scales:minimum}. Its triangles have the required parity on every pair touching $Z$. Complete the remaining cycle through $z$. The converse and the threshold follow from Lemma~\ref{Odd-Scales:sharp}. Even multipliers were treated in Section~\ref{Odd-Scales:real}. Adding realizations by identifying corresponding terminals also shows that the feasible set is the positive evens together with an optional final interval of odd integers.

For odd $t\le k-2$ use $a,b$ joined to each other and to $t$ further vertices, each adjacent just to $a,b$. Take all doubled labels one, all residuals zero and pad with isolated vertices. The degrees are even. At an odd scale every private edge forces its triangle in \eqref{Odd-Scales:bounded}, so $ab$ must have capacity at least $t$. The $t$ triangles work at that scale. With $p$ omitted the identical construction works for $t=k-1$ when $k$ is even by using $t-1=k-2$ further vertices instead, setting $R_a=R_b=1$ and every other residual zero. The $k-2$ private triangles are forced at every odd scale because their private vertices are saturated. The first possible odd scale is therefore $k-1$, which works by the lemma. The four-cycle with unit doubled labels and zero residuals gives the evens alone when $k\ge4$.
\end{proof}

\section{Short integral witnesses with large entries}

A near equality also controls the size of a witness. Write $N$ for the number of terminals including $p$ when present. Suppose $B$ is a nonnegative integer and exactly $s$ of the observed residuals exceed $B$. Set $u=s$ in the ordinary case and $u=s+1$ with an omitted terminal.

\begin{maintheorem}\label{Odd-Scales:witness}
At a prescribed scale, calculate the residuals after scaling. Every integrally realizable list has a witness with
\[
                       O(N^3+u2^u+N^9 B)
\]
vertices and weights at most the largest listed value. In particular for each fixed $D$, recognition with binary entries is in $\mathrm{NP}$ under the restriction $B\le N^D$, $s\le D\log_2 N$. This permits all singleton and pair values to be large.
\end{maintheorem}

The proof preserves designated minimum shores by replacing long paths with edges. A second requirement is essential. For each requested mask we must retain a flow certifying that the new minimum is at least the old one.

\begin{lemma}\label{Odd-Scales:block}
Fix $q$ prescribed terminal masks in an integral graph. Let $U$ contain just one terminal $i$ and have boundary capacity $b_i+\eta$, where $b_i=f(i)$ and $\eta\ge0$. One can replace the inside of $U$, keeping $i$, with $O((q+1)^3\eta)$ hidden vertices, preserving the $q$ minima. Every boundary edge retains its weight and outside endpoint, allowing subdivision of weights into units.
\end{lemma}
\begin{proof}\phantomsection\label{Odd-Scales:pf:block}
Orient each prescribed mask by complementing if necessary to include $i$. Choose minimizing shores and merge vertices in $U$ with identical membership vectors in these $q$ shores, including $i$ in the merging. This preserves the chosen minima. The new singleton minimum $b'_i$ can only rise and is at most the same boundary capacity. Use $\eta'=c(U)-b'_i\le\eta$.

Regard integral capacities as parallel units. Take a maximum singleton flow from $i$ and stop each of its $b'_i$ unit paths on first leaving $U$. Call this the reference flow. All but $\eta'$ boundary units carry it outwards. Mark an internal unit if it is unused and crosses a chosen shore, or carries reference flow entering a chosen shore from its complement. There are at most $q\eta'$ marked units. Indeed, for a chosen shore $S$ put $D=U\setminus S$. Let $a,b$ count internal units of flow entering and leaving $D$, and $e$ the unused units between $D$ and $U\cap S$. Adjoining $D$ to $S$ saves $a+b+e$ inside and adds at most $a-b+\eta'$ outside by conservation in $D$. Thus $2b+e\le\eta'$. Every unused internal unit is marked because adjacent profiles differ. On every unmarked directed path the profile is coordinatewise decreasing with a strict change at each step. Such paths have length at most $q$.

For each chosen mask $A$ there is a signed integral flow on the graph with outward imbalance $b'_i$ at $i$, zero imbalance at hidden vertices and total outward imbalance $f(A)$ on $A$. A terminal in $A$ may absorb flow. To see existence, order the terminals starting with $i$, then the rest of $A$, then all others. Prescribe as imbalances the successive increments of the cut function of this graph on the prefixes. The increments sum to zero and their sum over any subset $T$ is at most its cut value, by diminishing marginal returns. Submodularity follows by taking unions and intersections of minimum shores. A supersource delivering the positive imbalances and a supersink receiving the negative ones now satisfy the max-flow cut conditions, proving the claim by integrality.

Subtract the reference flow on the interior and boundary of $U$ from this flow. The sum of absolute differences on the boundary is at most $2\eta'$, since each flow has total outward value $b'_i$ and each is bounded above by one per outward unit. Inside $U$ the difference is balanced, counting the boundary ends. Cancel directed cycles of the difference inside $U$, moving the tested flow towards the reference on those units. Capacities and imbalances are preserved. The difference now splits into at most $\eta'$ unit paths between boundary ends. On marked internal units its total absolute mass is at most $2q\eta'$. On all other internal units the difference runs backwards along the reference, so each intervening stretch has length at most $q$. Thus at most $O((q+1)^2\eta')$ units, including boundary units, differ for this test.

Retain a reference path if any of its units differs in at least one adjusted test flow. There are $O((q+1)^3\eta')$ such paths. Shorten stretches on which all adjusted flows follow the reference. Specifically, split every reference path immediately before and after each internal unit with a difference for some test, treating the last boundary unit separately. Replace every intervening stretch by one edge between its endpoints. Its endpoint positions in any chosen shore cost no more than the previous path, by the triangle inequality on two signs. Each adjusted flow can pass along the new edge with its old value, proving the reverse bound for every minimum by its net imbalance on the mask. If the entire path agrees for all tests, replace it including its last unit by one edge from $i$ to the outside endpoint. Keep unused units. All replacements are on separate edge units and may share vertices. After deleting isolated hidden vertices only endpoints of changed units, unused units and boundary units of retained paths can remain inside besides $i$. This gives the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Odd-Scales:witness}]\phantomsection\label{Odd-Scales:pf:witness}
Start with an integral realization and include all singleton and pair shores of $p$ as well, using the values in this graph. Thus $q=N+\binom N2$. Call an observed terminal small if $R_i\le B$. Its residual after including $p$ is at most $B$. Choose least minimizing shores throughout.

For a triple $i,j,h$ with at least one small member, the slack in monogamy is at most $B$. Indeed the slack
\[
          I(i:jh)-I(i:j)-I(i:h)
\]
is symmetric in the triple and at most the full residual at $i$ by grouping the other terminals in the summed inequality. Use the small member as $i$. Each weight-two region in \eqref{Odd-Scales:cube} is a singleton shore with excess at most $B$, since all four output excesses sum to at most this slack.

For each terminal $a$ form $U_a$ from its least singleton shore and the union of the singleton regions for $a$ just obtained. As in Theorem~\ref{Odd-Scales:split} the $U_a$ are disjoint. Submodularity bounds the excess of a union by the sum of excesses because its intersection at each step still isolates $a$. Thus each excess is at most $\binom{N-1}2 B$. Apply Lemma~\ref{Odd-Scales:block} successively. The boundary capacity of a later block stays fixed and all singleton minima are preserved. The total number inside the blocks is $O(N+N^9B)$.

Outside the blocks the original memberships can still be used in minimizing shores, by the construction. Merge equal profiles there. Singleton coordinates are zero. The pair coordinates give an intersecting family. Empty families, one pair and triangles account for $O(N^3)$ profiles. Every other family has a common centre and at least two leaves. If the centre or a leaf were small, two pairs in the family would have produced a weight-two region in a tested triple, putting the vertex in a block. Thus at most $u2^u$ further profiles occur. Merge parallel edges and cap each weight at the largest listed value. Any shore whose cost drops then still costs at least that value. Only listed minima need to survive this last step. A graph of the indicated size can be checked by integral minimum cuts in polynomial time under the stated restrictions.
\end{proof}

\begin{research}\label{question-4}
Does every integrally realizable list of binary-encoded singleton and pair values have an integral network whose description length is polynomial in the input length?
\end{research}
\endgroup
\par\medskip

\par\Needspace{7\baselineskip}


\begin{thebibliography}{99}\raggedright
\bibitem{hip} A. Hippel\"ainen, \emph{On the computational complexity of deciding holographic entropy inequalities}, \href{https://hexagonmath.org/pdf/2612.12261v1}{Hexagon 2612.12261v1}, 2026.
\bibitem{pap} C. H. Papadimitriou, On the complexity of integer programming, \emph{J. ACM} \textbf{28} (1981), 765--768.
\bibitem{avis} D. Avis and S. Hern\'andez-Cuenca, On the foundations and extremal structure of the holographic entropy cone, \emph{Discrete Appl. Math.} \textbf{328} (2023), 16--39. Problem numbering as in \href{https://arxiv.org/abs/2102.07535}{arXiv:2102.07535}.
\bibitem{kor} D. Kleitman, On Dedekind's problem: the number of monotone Boolean functions, \emph{Proc. Amer. Math. Soc.} \textbf{21} (1969), 677--682.
\bibitem{fan} E. Ercan, \emph{Graph cuts, the fan conjecture and the minimum number of auxiliary variables}, \href{https://doi.org/10.5281/zenodo.25773883}{Zenodo, 2026}.
\bibitem{real} G. Grimaldi, M. Headrick, V. E. Hubeny and P. Shteyner, \emph{Real contraction maps and holographic entropy inequalities}, \href{https://arxiv.org/abs/2612.19239v1}{arXiv:2612.19239v1}, 2026.
\bibitem{bh} H. Buhrman and J. M. Hitchcock, NP-hard sets are exponentially dense unless $\mathrm{coNP}\subseteq\mathrm{NP}/\mathrm{poly}$, \emph{Proc. 23rd IEEE Conference on Computational Complexity} (2008), 1--7.
\bibitem{lenstra} H. W. Lenstra, Jr., Integer programming with a fixed number of variables, \emph{Math. Oper. Res.} \textbf{8} (1983), 538--548.
\bibitem{dinur} I. Dinur, The PCP theorem by gap amplification, \emph{J. ACM} \textbf{54} (2007), article 12. The numbering is from the \href{https://www.cs.toronto.edu/~toni/Courses/PCP/handouts/pcp-dinur.pdf}{author's manuscript}.
\bibitem{erik} L. Eriksson, \emph{Doubly exponential lower bounds for exact mimicking networks and extreme holographic rays}, AIRR, version 2, 30 December 2026, \href{https://airr.science/papers/ARR-2026-6RRPV8EZFK8RZA91/ARR-2026-6RRPV8EZFK8RZA91-v2.pdf}{ARR-2026-6RRPV8EZFK8RZA91}.
\bibitem{kas} M. Kassabov, \emph{Universal lattices and unbounded rank expanders}, \href{https://arxiv.org/abs/math/0502237}{arXiv:math/0502237}, 2005.
\bibitem{bao} N. Bao, S. Nezami, H. Ooguri, B. Stoica, J. Sully and M. Walter, The holographic entropy cone, \emph{J. High Energy Phys.} \textbf{09} (2015), 130.
\bibitem{gg} O. Gabber and Z. Galil, Explicit constructions of linear-sized superconcentrators, \emph{J. Comput. System Sci.} \textbf{22} (1981), 407--420.
\bibitem{chal} P. Chalermsook, S. Das, B. Laekhanukit, Y. Kook, Y. P. Liu, R. Peng, M. Sellke and D. Vaz, \emph{Vertex sparsification for edge connectivity}, \href{https://arxiv.org/abs/2007.07862}{arXiv:2007.07862}, 2020.
\bibitem{hhm} P. Hayden, M. Headrick and A. Maloney, Holographic mutual information is monogamous, \emph{Phys. Rev. D} \textbf{87} (2013), 046003.
\bibitem{kl} P. K. Kothari and A. D. Lin, \emph{Exponential lower bounds on semidefinite programming relaxations for CSPs}, \href{https://arxiv.org/abs/2612.02300v2}{arXiv:2612.02300v2}, 2026.
\bibitem{km} R. Krauthgamer and R. Mosenzon, \emph{Exact flow sparsification requires unbounded size}, \href{https://arxiv.org/abs/2207.07363}{arXiv:2207.07363}, 2022.
\bibitem{zthesis} S. \v Zivn\'y, \emph{The Complexity and Expressive Power of Valued
Constraints}, D.Phil.\ thesis, University of Oxford, 2009,
\href{https://www.cs.ox.ac.uk/standa.zivny/homepage/publications/SZivny09DPhil.pdf}{Chapters 6 and 7}.
\bibitem{zcj} S. \v{Z}ivn\'y, D. A. Cohen and P. G. Jeavons, The expressive power of binary submodular functions, \emph{Discrete Appl. Math.} \textbf{157} (2009), 3347--3358.
\bibitem{hier} S. Arora and B. Barak, \emph{Computational Complexity. A Modern Approach}, Cambridge University Press, 2009, Chapter 3.
\bibitem{hlw} S. Hoory, N. Linial and A. Wigderson, Expander graphs and their applications, \emph{Bull. Amer. Math. Soc.} \textbf{43} (2006), 439--561.
\bibitem{mv} S. Mendelson and R. Vershynin, Entropy and the combinatorial dimension, \emph{Invent. Math.} \textbf{152} (2003), 37--55, \href{https://arxiv.org/abs/math/0203275}{arXiv:math/0203275}.
\bibitem{gj} W. Gay and F. Granha Jeronimo, \emph{Constant-query PCPs of length $O(n\log n)$ for Circuit-SAT via code-to-PCP holography}, \href{https://arxiv.org/abs/2611.37771v1}{arXiv:2611.37771v1}, 2026.
\bibitem{hoeff} W. Hoeffding, Probability inequalities for sums of bounded random variables, \emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), 13--30.
\bibitem{ct} Y. Chen and Z. Tan, Cut-preserving vertex sparsifiers for planar and quasi-bipartite graphs, \emph{ICALP 2025}, LIPIcs \textbf{334} (2025), article 53, \href{https://arxiv.org/abs/2407.10852}{arXiv:2407.10852}.
\bibitem{cty} Y. Chen, Z. Tan and M. Yang, \emph{Lower bounds on flow sparsifiers with Steiner nodes}, \href{https://arxiv.org/abs/2602.12645}{arXiv:2602.12645}, 2026.
\bibitem{holyer} I. Holyer, The NP-completeness of some edge-partition problems, \emph{SIAM J. Comput.} \textbf{10} (1981), 713--717, \href{https://doi.org/10.1137/0210054}{doi:10.1137/0210054}.
\bibitem{feige} U. Feige, A threshold of $\ln n$ for approximating set cover, \emph{J. ACM} \textbf{45} (1998), 634--652. See Section 2.1 of the \href{https://thibaut.horel.org/submodularity/papers/feige1998.pdf}{manuscript}.
\end{thebibliography}
\end{document}